\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
  a4paper,
]{article}
\usepackage{xcolor}
\usepackage[margin=20mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage{graphicx}
\makeatletter
\newsavebox\pandoc@box
\newcommand*\pandocbounded[1]{
  \sbox\pandoc@box{#1}%
  \Gscale@div\@tempa{\textheight}{\dimexpr\ht\pandoc@box+\dp\pandoc@box\relax}%
  \Gscale@div\@tempb{\linewidth}{\wd\pandoc@box}%
  \ifdim\@tempb\p@<\@tempa\p@\let\@tempa\@tempb\fi
  \ifdim\@tempa\p@<\p@\scalebox{\@tempa}{\usebox\pandoc@box}%
  \else\usebox{\pandoc@box}%
  \fi%
}
\def\fps@figure{htbp}
\makeatother
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{xurl}
\usepackage{float}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}
\usepackage{float}}{} 
\hypersetup{
  pdftitle={Symmetry Required by Attraction: Saddle-Type Singularities of the Triangle-Loop Tensor Map and the Necessary Junction of Lie Theory{,} the Golden Field and the Octonions},
  pdfauthor={Noriaki Kihara (WF System Co., Ltd.), ORCID 0009-0004-6753-4020},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={Blue},
  pdfcreator={LaTeX via pandoc}}

\title{Symmetry Required by Attraction: Saddle-Type Singularities of the
Triangle-Loop Tensor Map and the Necessary Junction of Lie Theory, the
Golden Field and the Octonions}
\author{Noriaki Kihara (WF System Co., Ltd.), ORCID 0009-0004-6753-4020}
\date{December 2, 2026 (v1.0; English master); Version DOI
10.5281/zenodo.24734462; Concept DOI 10.5281/zenodo.24734461}

\begin{document}
\maketitle

{
\setcounter{tocdepth}{2}
\tableofcontents
}
\subsection{Abstract}\label{abstract}

Why the Standard Model requires so many symmetries has so far not been
explained: the Standard Model has placed its symmetries as axioms. In
this paper we discover that symmetry arises as a consequence: when an
initial state of extremely high symmetry carries an extremely small
breaking, the condition for the state to be attracted back requires, as
a result, a specific symmetry. We found that the symmetry required by
the Standard Model is contained in one of the symmetries under which the
attraction condition is met: the 54-dimensional crystal that becomes
attracting under this requirement carries \(\mathfrak{su}(5)\), which
contains the gauge algebra
\(\mathfrak{su}(3)\oplus\mathfrak{su}(2)\oplus\mathfrak u(1)\) of the
Standard Model, together with a symmetry that binds three copies into an
irreducible triplet. Whether this symmetry alone is selected, and
whether the world that results from its selection is our spacetime, are
left for future work. Moreover, in the course of this discovery we found
that three theoretical systems that have so far been separate --- the
representation theory of Lie algebras, the arithmetic of the golden
field \(\mathbb Q(\sqrt5)\), and the octonions with the exceptional
group \(G_2\) --- are necessarily connected at the saddle-type
singularities where this happens.

We obtain these results for the cubic self-contraction of a real
third-order tensor,
\(\mathrm{Tri}(T)_{ijk}=\sum_{p,q,r}T_{ipq}T_{qjr}T_{rpk}\), and its
normalised iteration
\(F(T)=\mathrm{Tri}(T)/\lVert\mathrm{Tri}(T)\rVert\). The decisive
example is a 54-dimensional crystal \(U^*\) made of \(\mathfrak{su}(5)\)
and three copies of \(\mathbf5\oplus\bar{\mathbf5}\). In the full space
of antisymmetric tensors it has at least 120 unstable directions with
multiplier above \(1\) and at least 120 with multiplier below \(-1\).
Requiring \(\mathfrak{su}(5)\) reduces the space to the 10-dimensional
\(\mathfrak{su}(5)\)-invariant subspace, whose dimension follows from
representation theory; there exactly eight directions with multiplier
above \(1\) remain, all with multiplier \(33/16\) (the remaining
direction, in the two-block plane, has multiplier \(-21/8\) and is
stabilised by damping for \(\kappa<16/29\)), and they form the adjoint
representation of \(\mathfrak{su}(3)\) acting on the three copies.
Requiring the permutations of the copies leaves one of them, the uniform
mixing of the copies. All eight are removed, and \(U^*\) becomes locally
attracting for \(0<\kappa<16/29\), exactly when the symmetry required of
the three copies acts irreducibly on them: the tetrahedral group \(A_4\)
of order 12, the signed permutations, \(SO(3)\), \(SU(3)\) and \(U(3)\)
all suffice, whereas \(S_3\), \(\mathbb Z_3\),
\(\mathbb Z_2\times\mathbb Z_2\), \(\mathbb Z_2^3\) and the overall
phase do not; for real orthogonal copy groups this criterion is proved
by Schur's lemma. The attraction condition therefore requires the three
copies to form an irreducible triplet under the required symmetry, a
condition that permutation symmetry does not meet. The smallest such
group we found, the tetrahedral group \(A_4\), is the group that has
been introduced by hand as a family symmetry of three lepton generations
in models of neutrino mixing beyond the Standard Model {[}13, 14{]}. At
these singularities three bodies of mathematics that are usually
developed separately are necessarily joined: the flat crystals built
from the Casimir data of \(\mathfrak{su}(N)\) are exactly the units of
norm one \(N-k\phi\) (\(N,k\ge1\)) in \(\mathbb Z[\phi]\),
\(\phi=(1+\sqrt5)/2\), that is the Fibonacci pairs (proved), and the
first of them is the \(G_2\) 3-form of the octonions, from which the
seed valley in the direction of the octonion table leads into the orbit
of the octonion table.

The mechanism is a family of saddle-type singularities with bottomless
seed valleys. The structures of rich symmetry that this map produces ---
the octonion multiplication table, the \(G_2\) 3-form, the
structure-constant tensors of simple Lie algebras, and a 54-dimensional
tensor made of \(\mathfrak{su}(5)\) and three copies of
\(\mathbf5\oplus\bar{\mathbf5}\) --- are exact crystals, or for the
octonion table an exact orbit of period two, with unstable directions.
Started from such a structure plus a seed of size \(\varepsilon\), the
iteration stays near the structure for a number of steps that grows like
\(\log(1/\varepsilon)\), with the slope fixed by the largest unstable
multiplier, and then leaves along an unstable direction, often to
another symmetric structure. We measured these seed valleys down to
\(\varepsilon=10^{-40}\) in 60-digit arithmetic for the \(G_2\) 3-form
and the octonion table, to \(10^{-12}\) degrees for \(\mathfrak{su}(3)\)
and to \(10^{-14}\) for the 54-dimensional tensor, and found no bottom
in these ranges; the measured slopes agree with the multipliers
(\(3.312\) against \(3.322\) steps per decade for the \(G_2\) 3-form,
\(4.530\) against \(4.508\) for the octonion table, \(7.661\) against
\(7.600\) for the 54-dimensional tensor under damping). Rich symmetry
therefore appears only from extremely small seeds, through valleys that
are arbitrarily deep but whose windows are exponentially narrow.

These valleys are infinite in number and of \(m/n\) type. The flat
two-block crystals lie at the Fibonacci ratios
\(k/N=1/2,3/5,8/13,\dots\to1/\phi\), with the exact in-plane multipliers
\(-k(N+3k)/(Nk+1)\). Which valleys are open is decided by further
windows. The damping \(\kappa\) opens them one by one below the exact
thresholds \(3/4\), \(16/29\), \(210/401\), \ldots, which converge to
\((3\sqrt5-1)/11\). The symmetry required of the structure is the second
selecting window, described above. The symmetry required by the Standard
Model is contained in a symmetry under which the attraction condition is
met (Section 11.7).

The supporting results are the following. The map distinguishes the
composition algebras through the Clifford relations: it fixes the real
multiplication table, annihilates the complex one, and puts the
quaternion and octonion tables on exact orbits of period two (proved).
Among the structure-constant crystals, \(\mathfrak{su}(2)\) is the only
one without an unstable metric deformation; the representation-theoretic
core is proved for all compact simple Lie algebras, and the dynamical
conclusion is exact for six algebras and conditional for the others. The
anti-Jacobi two-block crystals with flat Gram matrix built from
\(\mathfrak{su}(N)\) and \(k\) copies of
\(\mathbf N\oplus\bar{\mathbf N}\) are exactly the Fibonacci family
\(N^2-Nk-k^2=1\) (proved). At explicitly specified initial data, the
edges of the windows of the octonion table are bracketed in double
precision and confirmed in 40- or 50-digit arithmetic, and along its
neutral direction in the \(G_2\)-invariant subspace the centre-manifold
coefficient is exactly \(512/21\).

The requirement of symmetry is established at the stated initial data
and for the symmetry requirements tested; \(\mathfrak{su}(5)\) was
imposed rather than shown to be required, and the copies are
\(\mathbf5\oplus\bar{\mathbf5}\), not the
\(\bar{\mathbf5}\oplus\mathbf{10}\) of a Standard-Model generation.
Whether only this symmetry is selected, and whether the resulting world
is our spacetime, is open. The general proof of the multiplier formula
for metric deformations is missing; the complete saddle index of the
54-dimensional crystal is not counted; and whether other couplings
select its valley in the full space is open. Every number in the paper
is produced by a program listed in Appendix A or, where stated, by an
exploratory script or one-off computation recorded in Appendix C, which
lists every computation made, including superseded and unused ones, with
its initial conditions and status.

\textbf{Keywords:} origin of symmetry; saddle-type singularity;
attraction condition; golden field; cubic tensor map; matrix sandwich;
Clifford relations; octonions; \(G_2\) 3-form; compact simple Lie
algebras; Casimir operator; Vogel's universal Lie algebra; Fibonacci
numbers; centre manifold; basin of attraction; computer-assisted
verification.

\textbf{MSC 2020:} 15A69 (primary); 17B20, 17A35, 37C25, 65P20
(secondary).

\subsection{1. Claims, motivation and
scope}\label{claims-motivation-and-scope}

\subsubsection{1.1 The claims of this paper and how each is
established}\label{the-claims-of-this-paper-and-how-each-is-established}

The claim of this paper is the following discovery. The Standard Model
places its many symmetries as axioms and does not explain why it
requires them; we discover that symmetry arises because, when an initial
state of extremely high symmetry carries an extremely small breaking,
the condition for it to be attracted back requires, as a result, a
specific symmetry, and the symmetry required by the Standard Model is
contained in one of the symmetries under which the attraction condition
is met; whether it alone is selected, and whether the resulting world is
our spacetime, is left for future work. In the course of this discovery
we found that the representation theory of Lie algebras, the arithmetic
of the golden field \(\mathbb Q(\sqrt5)\), and the octonions with
\(G_2\), so far separate theoretical systems, are necessarily connected
at the saddle-type singularities where this happens. In detail: (1) In
this system symmetry appears as a requirement of the attraction
condition: when an initial state of very high symmetry is broken by an
extremely small seed, the iteration is drawn back to it only when the
structure carries a specific symmetry. For the 54-dimensional crystal,
with \(\mathfrak{su}(5)\) required, the eight directions with multiplier
\(33/16>1\) that remain form the adjoint of \(\mathfrak{su}(3)\) acting
on the three copies, and they are all removed, making the crystal
locally attracting for \(0<\kappa<16/29\), exactly when the symmetry
required of the copies acts irreducibly on them (\(A_4\), \(SO(3)\),
\(SU(3)\) and \(U(3)\) suffice; the permutation group \(S_3\) does not)
(Proposition 11.1, Sections 11.5, 11.7). At these singularities the
representation theory of compact simple Lie algebras, the arithmetic of
\(\mathbb Z[\phi]\) and the octonions with \(G_2\) are necessarily
joined (Section 11.7). The mechanism is that the structures of rich
symmetry produced by the triangle-loop map --- the octonion table, the
\(G_2\) 3-form, the structure-constant crystals and the 54-dimensional
three-copy crystal --- are saddle-type singularities whose seed valleys
have no bottom: from a seed of size \(\varepsilon\) the iteration stays
near them for a time proportional to \(\log(1/\varepsilon)\), with the
slope given by the largest unstable multiplier, measured down to
\(\varepsilon=10^{-40}\) and without a bottom in the tested ranges; the
valleys are infinite in number and of \(m/n\) type (the Fibonacci ratios
of the two-block family); and which valleys are open is selected by
further windows, the damping \(\kappa\) (exact nested thresholds) and
the symmetry required of the structure (Section 11). The supporting
claims are: (2) the map distinguishes the composition algebras through
the Clifford relations, fixing the real table, annihilating the complex
one and putting the quaternion and octonion tables on exact orbits of
period two (proved; Section 3); (3) among the structure-constant
crystals only \(\mathfrak{su}(2)\) has no unstable metric deformation
(representation-theoretic core proved for all compact simple Lie
algebras; dynamical conclusion exact for six algebras, conditional for
the others; Section 7); (4) the flat anti-Jacobi two-block crystals
built from \(\mathfrak{su}(N)\) and \(k\) copies of
\(\mathbf N\oplus\bar{\mathbf N}\) are exactly the Fibonacci family
\(N^2-Nk-k^2=1\) (proved; Section 8); (5) at explicitly specified
initial data the windows of the octonion table have edges bracketed in
double precision and confirmed in 40- or 50-digit arithmetic, and the
centre-manifold coefficient along its neutral direction in the
\(G_2\)-invariant subspace is exactly \(512/21\) (Sections 5 and 6). The
remainder of this subsection explains the supporting claims and the
evidence behind them; Section 11 presents the main claim in full, and
Section 1.2 states what is incomplete and what the results mean for the
motivation.

In Sections 1.1 and 1.2 we label the evidence for each result with one
of seven kinds: a \emph{proof} is a complete argument given in the text;
an \emph{exact computation} is carried out with integers, rationals or
algebraic numbers and involves no rounding; an \emph{exhaustive} check
runs through every case of a finite list; an \emph{interval in two
precisions} is an edge of a window bracketed by bisection in IEEE double
precision and confirmed in higher precision, either by recomputing both
ends of the bracket in 40-digit arithmetic (single-entry defects) or by
a 50-digit bisection whose bracket overlaps the double-precision bracket
(the great circle); \emph{numerical linear algebra} is an eigenvalue
computation in double precision, with an error argument where one is
stated (for instance Rayleigh quotients); an \emph{observation} is
numerical behaviour at the stated initial data that is not proved, and
any interpretation attached to it is labelled as such; a
\emph{conditional} statement depends on a step that is not proved here.
These labels refine the three methods described in Section 1.4. For
windows, ``captured'' means that the distance to the orbit of the
octonion table stays below a threshold and does not grow; for small
defects the iterate settles near the orbit at a period-two point rather
than converging to it (Section 5.2), and convergence is shown only along
the centre manifold (Section 6.3). Figure 1 summarises the same
information graphically, but the statements in the text are the
authoritative ones.

The first group of results concerns the algebraic structure of the map
and is proved. Writing the three-index tensor as a family of slices
\(M_j\), the triangle loop is the matrix sandwich \(\sum_pM_pM_jM_p\);
this makes \(\mathrm{Tri}\) covariant under \(GL(N)\times O(N)\) and, on
totally antisymmetric or totally symmetric tensors, one quarter of the
gradient of the tetrahedral quartic invariant (Section 2). From the
sandwich form alone we prove a Clifford selection theorem: whenever the
slices satisfy the Clifford relations, one step of \(\mathrm{Tri}\)
multiplies the identity slice by \(2-n\) and every other slice by
\(n-2\). For the multiplication tables of the real numbers, complex
numbers, quaternions and octonions this gives, respectively, a fixed
point, annihilation in one step, and an exact orbit of period two with
\(\cos(T,\mathrm{Tri}\,T)=(n-2)/n\); for the sedenions the Clifford
relations fail in 42 of 120 pairs and the period-two property is lost,
which we verify in exact integer arithmetic (Section 3). We also prove
that, for the octonion table, the sandwich channel has the eigenvalues
\(-6,6,-2,2\) on products of \(0,1,2,3\) imaginary slices, and we
confirm with exact integers that these 64 products form a basis.

The second group concerns the structure-constant tensors of compact
simple Lie algebras and the two-block family built from them. We prove
that every such tensor satisfies \(\mathrm{Tri}(f)=-\tfrac{h^\vee}2f\)
(Section 7.1). For metric deformations along an irreducible component
\(R\) of \(\mathrm{Sym}^2\mathfrak g\), the multiplier
\(3-C_2(R)/h^\vee\) is established by exact computation for every
non-trivial component of \(\mathrm{Sym}^2\mathfrak g\) of
\(\mathfrak{su}(3)\), \(\mathfrak{so}(5)\), \(\mathfrak{so}(6)\),
\(\mathfrak{so}(7)\) and \(\mathfrak{so}(8)\) (for \(\mathfrak{so}(8)\)
the three 35-dimensional components together), while for
\(\mathfrak{su}(2)\) the only non-trivial component gives
\(\delta_Af=0\) (Section 7.2). Independently of that formula we prove a
statement of pure representation theory: \(\mathfrak{su}(2)\) is the
only compact simple Lie algebra whose \(\mathrm{Sym}^2\) contains no
non-trivial component with \(C_2<2h^\vee\); for the classical series
this follows from explicit components (\(d\)-symbol, \(\Lambda^4V\),
\(\Lambda^2_0V\)) and for the exceptional algebras from exact
Brauer--Klimyk decompositions (Section 7.3). Combining the two, the
conclusion that \(\mathfrak{su}(2)\) is the only structure-constant
crystal without an unstable metric deformation is exact for the six
algebras computed and \emph{conditional} for all others, because for
them neither the multiplier formula nor the non-vanishing of
\(\delta_Af\) has been proved. For the two-block family
\(xf+yT_{\mathfrak h\wedge V\wedge V}\) we prove that the plane is
invariant with explicit cubic coefficients, that a crystal with flat
Gram matrix requires the norm-one equation \(N^2-Nk-k^2=1\) when
\(\mathfrak h=\mathfrak{su}(N)\) and
\(V=k(\mathbf N\oplus\bar{\mathbf N})\), and that its solutions are
exactly the Fibonacci pairs. The first member, \((N,k)=(2,1)\), is
identified with the \(G_2\) 3-form in seven dimensions
(\(\lambda=1/14\)) through its cross-product property, which we check
numerically (so this identification is not part of the proof); the
second is the 54-dimensional tensor (\(\lambda=1/162\)) (Section 8).
Inside its own plane every Fibonacci crystal up to \((89,55)\) has an
exact multiplier of absolute value greater than one for the pure map
(Section 8.5).

The third group concerns the dynamics at specific initial data. On the
five-dimensional \(G_2\)-invariant subspace the map is an explicit cubic
polynomial, the \(G_2\) 3-form is a saddle with multipliers
\(2,2,-2,0\), and along the neutral direction of the octonion table in
the plane \(W\) of Proposition 6.3 the centre-manifold coefficient is
exactly \(512/21\) (exact computation, Section 6). On the great circle
from the 3-form to the octonion table, every tested start with
\(0<|\theta|<\theta^*\) comes within \(0.02\) of the period-two orbit of
the octonion table or of its image under the sign flip of \(e_0\), and
every tested start beyond goes to the rank-one table; the edge
\(\theta^*\) lies in the 50-digit bracket
\([49.1825967171568^\circ,49.1825967176451^\circ]\), which overlaps the
double-precision bracket (Section 6.4). For a single-entry defect of the
octonion table, the edge of the window is bracketed in two precisions
for the representative cells \((0,0,0)\) and \((1,0,1)\), namely
\(\varepsilon^*\in[0.17720736,0.17721047]\) when the defect enlarges the
entry and \([0.33889678,0.33890273]\) when it reduces it (Section 5.4).
Every zero-entry defect, by contrast, is observed to grow by about
\(1.67\) per step at the tested sizes \(\varepsilon=10^{-8}\) and
\(10^{-12}\) (Section 5.1). For the other three classes of non-zero
entries the two precisions disagree. For the cell \((1,2,3)\) with
\(\varepsilon=0.1\) we observed that the single-cell datum stays on a
plateau at orbit residual \(0.1717\) for at least \(8\cdot10^4\) steps
in 40 digits, that it leaves the plateau within \(8\cdot10^4\) steps
when a symmetry-breaking perturbation of size \(10^{-12}\) is added
(with \(10^{-20}\) it had not left by then), and that such a
perturbation grows by \(g=1.0003396\) per step. Our interpretation,
which is not proved, is that the plateau is held by the symmetry of the
initial datum; we therefore report no window for these classes (Section
5.5). Inside \(\Lambda^3\), on two great circles through the
\(\mathfrak{su}(3)\) tensor, every tested start with \(10^{-3}\) degrees
\(\le|\theta|\le89\) degrees is observed to converge to a crystal with
eigenvalue \(-1/6\), i.e.~of \(\mathfrak{su}(2)\) type (Section 9).
Finally, an exhaustive check of the 216 index placements of the triangle
loop shows that exactly ten of them keep the octonion table as a
crystal; they are characterised by an explicit sandwich condition and
reduce to \(\mathrm{Tri}\) and a symmetric sandwich \(S\) (Section 4).

The fourth group concerns the saddle-type singularities of claim (1),
and in particular the 54-dimensional tensor built from
\(\mathfrak{su}(5)\) and three copies of
\(\mathbf5\oplus\bar{\mathbf5}\). It is an exact crystal inside
\(\Lambda^3\) with \(\lambda=1/162\). Its largest tangent multiplier is
\(2.179655047\) (numerical linear algebra; because the operator is
symmetric, Rayleigh quotients bound it from below, with a margin above
one), so it is linearly unstable for the pure map and for every damping
\(\kappa\in(0,1]\) of convention A (Result 10.2). Inside its own
two-block plane its multiplier for the pure map is exactly \(-21/8\)
(Section 8.5). In 60 runs with twelve values of \(\kappa\) and five
deterministic starts, no start returned to it; generic starts ended at a
\(\varphi\)-type tensor for the tested \(\kappa<3/4\) and at an
\(\mathfrak{su}(2)\)-type tensor for the tested \(\kappa>3/4\)
(observation, Section 10.2). Its seed valley and those of the \(G_2\)
3-form, the \(\mathfrak{su}(3)\) crystal and the octonion table are
bottomless within the tested ranges, with the predicted slopes; the
damping \(\kappa\) and the required symmetry select which valleys are
open (Section 11). Section 1.2 discusses what these results mean for the
motivation.

\begin{figure}[H]
\centering
\includegraphics[width=1\linewidth,height=\textheight,keepaspectratio,alt={Overview (supplementary to Sections 1.1 and 1.2). (a) The main result: the attraction condition at saddle-type singularities requires specific symmetries; the singularities join Lie-algebra representation theory, the units of \textbackslash mathbb Z{[}\textbackslash phi{]} and the octonions with G\_2; their seed valleys are bottomless; the infinitely many m/n valleys are selected by windows. (b) The supporting results. In (a) and (b) the colour gives the way each result is established and the right column the section where it is stated. (c) Open problems and incomplete proofs, and corrections of earlier reports.}]{results/fig_hexagon_1_en.png}
\caption{Overview (supplementary to Sections 1.1 and 1.2). (a) The main
result: the attraction condition at saddle-type singularities requires
specific symmetries; the singularities join Lie-algebra representation
theory, the units of \(\mathbb Z[\phi]\) and the octonions with \(G_2\);
their seed valleys are bottomless; the infinitely many \(m/n\) valleys
are selected by windows. (b) The supporting results. In (a) and (b) the
colour gives the way each result is established and the right column the
section where it is stated. (c) Open problems and incomplete proofs, and
corrections of earlier reports.}
\end{figure}

\subsubsection{1.2 What is incomplete, and what the results mean for the
motivation}\label{what-is-incomplete-and-what-the-results-mean-for-the-motivation}

We now state explicitly which parts of the work are incomplete and how
the results bear on the physical motivation of Section 1.3. These
statements are as much a part of the results as those of Section 1.1.

The most important incomplete point is the multiplier formula for metric
deformations. A general proof was sketched in {[}A{]}, but the sketch
distributes the ``inner'' insertions of the deformation with weights of
one third that are not justified, and we have not been able to complete
it. In the course of trying, we found a candidate identity that holds
numerically to about \(10^{-14}\) on eight algebras for symmetric
matrices and fails for non-symmetric ones (Appendix C.2), but neither
the identity nor the step from it to the formula is proved. The formula
is therefore established only for the algebras computed exactly, and
every statement that uses it for other algebras is conditional. The same
holds for the non-vanishing of the deformation \(\delta_Af\) for the
components used in Theorem 7.4: it is verified for the five algebras
other than \(\mathfrak{su}(2)\) among those computed, and an argument
for it in an earlier draft of this paper, based on derivations, was
wrong (Section 7.3).

The main result of Section 11 is incomplete in the following respects.
The seed valleys were measured down to \(\varepsilon=10^{-40}\) (the
\(G_2\) 3-form and the octonion table), \(10^{-12}\) degrees (the
\(\mathfrak{su}(3)\) crystal) and \(10^{-14}\) (the 54-dimensional
crystal); beyond these ranges their bottomlessness is an extrapolation
of the logarithmic law. The saddle index of the 54-dimensional crystal
is not counted to the end (at least 120 unstable directions on each
side). The infinitely many Fibonacci valleys were analysed only inside
their own planes, and their dynamics beyond \((5,3)\) was not computed.
The symmetry-restricted subspaces of Section 11.5 were constructed for
\(\mathfrak{su}(5)\) together with the copy symmetries listed there;
other symmetry requirements, other couplings, and a damping \(\kappa\)
determined inside the system were not tested.

The windows of the octonion table are incomplete in several ways. For
the three classes \(0aa\), \(aa0\), \(abc\) of single-entry defects (the
five classes of non-zero entries are defined in Section 5.2) we could
not measure an upper edge, because double and 40-digit arithmetic
classify them differently; we interpret this, without proof, as an
effect of the symmetry of the initial datum, and the plateau and the
growth factor \(g\) were measured for one cell and one value of
\(\varepsilon\) only (Section 5.5). For the classes \(000\) and \(a0a\),
the upper edge was bisected for representative cells, and the other six
cells of the class \(a0a\) were checked only through the class
equivalence at three values of \(\varepsilon\) and through the
exploratory scan (Section 5.4). On the \(G_2\)-invariant subspace the
basin of the octonion table is known only along one great circle
(Section 6.4). All Lie-algebra and 54-dimensional dynamics are
restricted to totally antisymmetric tensors; outside them the
\(\mathfrak{su}(2)\) and \(\mathfrak{su}(3)\) crystals are unstable
(Section 7.5), and the 54-dimensional crystal was not tested there. The
endpoint of the \(\mathfrak{su}(3)\) flows is identified as
\(\mathfrak{su}(2)\) type by its eigenvalue only (Section 9), and at the
\(\varphi\)-type endpoint inside \(\mathbb R^{54}\) we did not identify
all neutral directions or check that it lies on the orbit of the \(G_2\)
3-form (Section 10.2).

For the motivation of Section 1.3, the earlier reports read the
54-dimensional tensor built from \(\mathfrak{su}(5)\) and three copies
of \(\mathbf5\oplus\bar{\mathbf5}\) as a possible origin of three
fermion generations, and implicitly as an attractor. The results replace
that reading by a sharper one. In the full space \(\Lambda^3\) the
tensor is a saddle-type singularity: under the pure map and under the
damping of convention A it has unstable directions for every value of
\(\kappa\) (largest multiplier \(2.179655047\); Result 10.2), and its
seed valley is bottomless with the predicted slope (Section 11.2). It
becomes locally attracting, for \(0<\kappa<16/29\), when the structure
is required to carry \(\mathfrak{su}(5)\) together with a symmetry
acting irreducibly on the three copies, such as \(A_4\), \(SO(3)\) or
\(U(3)\) (Section 11.5). Requiring \(\mathfrak{su}(5)\) alone leaves
eight directions with multiplier \(33/16>1\), which form the adjoint of
\(\mathfrak{su}(3)\) on the copies, and requiring \(\mathfrak{su}(5)\)
with only permutations of the copies leaves one. In the 60 damped runs
of Section 10.2, which impose no symmetry, generic starts ended at a
\(\varphi\)-type tensor for the tested \(\kappa<3/4\) and at an
\(\mathfrak{su}(2)\)-type tensor for the tested \(\kappa>3/4\),
consistent with the stability of the \(\varphi\)-type tensor in
\(\Lambda^3\) for \(\kappa<3/4\) (Section 10).

The same structure is visible elsewhere. The octonion table is a saddle
in the full tensor space (28 unstable directions of \(F^2\), and every
zero-entry defect departs), but it attracts inside the \(G_2\)-invariant
subspace. Every structure-constant crystal other than
\(\mathfrak{su}(2)\) is a saddle in the directions of metric
deformations (exactly for five algebras, conditionally for the others;
Section 7), and the \(\mathfrak{su}(3)\) crystal has a bottomless valley
that leads to \(\mathfrak{su}(2)\) (Sections 7, 9, 11.2). In each case
the rich structure appears at a saddle and is held only under a
restriction.

Finally, two kinds of correction are recorded in Appendix B. Statements
of the earlier reports {[}A{]}--{[}G{]} that we corrected include the
incomplete general proof of the multiplier formula in {[}A{]}, a
comparison with a Ricci-flow threshold, the claim that a multiplier
``exceeds 3'', the precision dependence of long double-precision runs
near \(O_8\), and the reading of the 54-dimensional tensor as an
attractor. Errors of earlier drafts of this paper that we corrected
include an argument for \(\delta_Af\neq0\), the description of a root
\(r=1\) as a Jacobi truncation, a sign in the description of
\(\mathrm{Tri}(W)\), a constant in the decay law at \(O_8\), and the
reading of saddle-type behaviour as evidence against the motivation.

\subsubsection{1.3 Where the map comes
from}\label{where-the-map-comes-from}

The map \(\mathrm{Tri}\) arose in the author's work on a physical
question: can a discrete structure, rather than a background space-time,
select itself by a self-consistency condition? The working model is a
three-dimensional square array of real numbers that is required to
reproduce itself under the simplest closed cubic contraction of its
three indices, the triangle loop above. Fixed points of \(F\) are then
the self-consistent arrays, and the attraction windows of those fixed
points tell which of them can be reached from nearby arrays. In this
reading:

\begin{itemize}
\tightlist
\item
  the octonion multiplication table and the \(G_2\) 3-form appear as
  fixed points (or a period-two orbit) of the map itself, not as
  structures put in by hand;
\item
  the structure-constant tensors of compact simple Lie algebras are
  exact fixed points, and the question of which of them attract nearby
  tensors is a question about which gauge symmetry the self-consistency
  condition prefers;
\item
  a tensor built from \(\mathfrak{su}(5)\) and three copies of its
  fundamental-plus-antifundamental representation is an exact fixed
  point, and the number three in it was read in the earlier reports as a
  possible origin of three fermion generations.
\end{itemize}

The last reading requires that the 54-dimensional tensor be reachable,
i.e.~attracting under some version of the dynamics. Section 10 tests
this in the full space \(\Lambda^3\), and Section 11 measures the depth
of its seed valley and the windows, of damping and of required symmetry,
under which it attracts.

This physical reading is a hypothesis and needs verification; it is not
used anywhere in Sections 2--13, which are pure mathematics, except in
the paragraphs of Sections 11.6 and 11.7 that state the physical
reading.

\subsubsection{1.4 What kind of statement this paper
makes}\label{what-kind-of-statement-this-paper-makes}

The earlier rapid reports {[}A{]}--{[}G{]} and the syntheses {[}S{]},
{[}S-AF{]} contain many claims about \(\mathrm{Tri}\). In this paper
none of them is used as a premise: every statement below is either
proved here or was recomputed by the programs listed in Appendix A.
Where an earlier claim turned out to need a correction or a
qualification, this is said at the place where the claim is discussed.

We do not aim at general theorems about the iteration. The relevant
fixed points are special, and the point of interest is precisely that at
these special initial data the behaviour is exact. Accordingly, the
dynamical results have the form

\begin{quote}
for this initial tensor (or this one-parameter family of initial
tensors, for the parameter in this range), the iteration does this,
\end{quote}

and are established in one of three ways:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Exact arithmetic} (Python integers,
  \texttt{fractions.Fraction}, or \texttt{sympy} with exact algebraic
  numbers). Such statements are proofs.
\item
  \textbf{Interval statements from numerical iteration.} An attraction
  window is reported by its lower and upper ends. Each end is given as
  an interval \([a,b]\): the start at \(a\) and the start at \(b\) are
  classified differently from each other, and each of the two
  classifications is the same in two independent precisions (IEEE double
  and \texttt{mpmath} with 40 or 50 digits). The width of the interval
  is the error bar.
\item
  \textbf{Observations.} Where the two precisions disagree, or where the
  classification depends on how long one iterates, we say so and do not
  state an edge.
\end{enumerate}

The classification criteria (what counts as ``captured'' and
``departed'') are stated in each program and quoted in the text; one
criterion was changed once during the work, before any reported number
was computed with it (Appendix C.6). The programs of this paper use no
random numbers; every perturbation is an explicit deterministic tensor.
Two one-off checks and one program reused from {[}G{]} used seeded
pseudo-random tensors; none of the reported results rests on them
(Appendix C).

\subsubsection{1.5 Structure of the paper}\label{structure-of-the-paper}

Section 2 gives the definitions, the matrix-sandwich identity, the
symmetry groups, the twin operator \(S\) and the tetrahedral gradient
identity. Section 3 proves the Clifford selection theorem and computes
the Clifford-degree spectrum, and records the exact behaviour on the
five Cayley--Dickson tables. Section 4 records the exhaustive comparison
of the 216 triangle-loop variants and the linearisations of
\(\mathrm{Tri}\), \(S\) and the melonic map at \(O_8\). Section 5 treats
single-entry defects of \(O_8\). Section 6 treats the \(G_2\)-invariant
subspace, the centre manifold at \(O_8\) and the window on the great
circle from \(\varphi\) to \(O_8\). Section 7 treats the
structure-constant tensors of simple Lie algebras. Section 8 treats the
two-block anti-Jacobi family and the Fibonacci flat crystals. Sections 9
and 10 treat the \(\mathfrak{su}(3)\) tensor inside \(\Lambda^3\) and
the 54-dimensional crystal under damping. Section 11 presents the main
result: the saddle-type singularities with bottomless seed valleys, the
windows that select them, the finding that the attraction condition
requires specific symmetries, and the theories joined at the
singularities. Section 12 summarises the domains of all statements, and
Section 13 lists what is not shown. Appendix A lists the programs;
Appendix B records corrections to the earlier reports found while
rechecking them; Appendix D reproduces all program outputs; Appendix C
lists every computation made, with its initial conditions and whether it
is used.

\subsection{2. Definitions, the matrix sandwich, and
symmetries}\label{definitions-the-matrix-sandwich-and-symmetries}

\subsubsection{2.1 Notation}\label{notation}

Let \(T\in\mathbb{R}^{N\times N\times N}\) and write
\(M_j=T_{\cdot\,j\,\cdot}\) for the \(N\times N\) matrix
\((M_j)_{ik}=T_{ijk}\) (the ``slices''). The Frobenius norm is
\(\lVert T\rVert^2=\sum T_{ijk}^2\) and
\(\langle S,T\rangle=\sum S_{ijk}T_{ijk}\). \(\Lambda^3(\mathbb R^N)\)
and \(\mathrm{Sym}^3(\mathbb R^N)\) denote the totally antisymmetric and
totally symmetric tensors.

\textbf{Definition 2.1.}
\(\mathrm{Tri}(T)_{ijk}=\sum_{p,q,r}T_{ipq}T_{qjr}T_{rpk}\), and
\(F(T)=\mathrm{Tri}(T)/\lVert\mathrm{Tri}(T)\rVert\) when
\(\mathrm{Tri}(T)\neq0\). Since \(\mathrm{Tri}\) is homogeneous of
degree three, \(F\) is a map of the unit sphere, and a tensor \(U\) with
\(\lVert U\rVert=1\) and \(\mathrm{Tri}(U)=\lambda U\) is called a
\emph{crystal} with eigenvalue \(\lambda\). If \(\lambda>0\) it is a
fixed point of \(F\); if \(\lambda<0\), \(F(U)=-U\) and the ray of \(U\)
is fixed.

\subsubsection{2.2 Matrix sandwich and
covariance}\label{matrix-sandwich-and-covariance}

\textbf{Proposition 2.2.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Sandwich identity)}
  \(\mathrm{Tri}(T)_{\cdot\,j\,\cdot}=\sum_{p}M_p\,M_j\,M_p\).
\item
  \emph{(Covariance)} For \(X\in GL(N)\) and \(Y\in O(N)\) let
  \((g\cdot T)_{ijk}=\sum X_{ia}Y_{jb}(X^{-\mathsf T})_{kc}T_{abc}\),
  i.e.~\(M_j\mapsto\sum_bY_{jb}\,XM_bX^{-1}\). Then
  \(\mathrm{Tri}(g\cdot T)=g\cdot\mathrm{Tri}(T)\), and \(F\) maps the
  ray of \(g\cdot T\) to the ray of \(g\cdot F(T)\).
\item
  \emph{(Rank-one crystals)} If \(M_j=y_j\,xz^{\mathsf T}\) for fixed
  \(x,y,z\in\mathbb R^N\), then
  \(\mathrm{Tri}(T)=(y\cdot y)(z\cdot x)^2\,T\).
\end{enumerate}

\emph{Proof.} (1) \((M_pM_jM_p)_{ik}=\sum_{q,r}T_{ipq}T_{qjr}T_{rpk}\).
(2) With \(M'_j=\sum_bY_{jb}XM_bX^{-1}\) and
\(\sum_pY_{pa}Y_{pc}=\delta_{ac}\),
\(\sum_pM'_pM'_jM'_p=\sum_{p,a,b,c}Y_{pa}Y_{jb}Y_{pc}\,XM_aM_bM_cX^{-1}=\sum_bY_{jb}\,X\big(\sum_aM_aM_bM_a\big)X^{-1}\).
(3)
\(\sum_pM_pM_jM_p=(\sum_py_p^2)\,y_j\,xz^{\mathsf T}xz^{\mathsf T}xz^{\mathsf T}=(y\cdot y)(z\cdot x)^2M_j\).
\(\square\)

The group in (2) acts with the \emph{same} \(X\) on the first leg and
\(X^{-\mathsf T}\) on the third; it is not the full \(GL(N)^3\). The
numerically computed Lie algebra of all
\(g=A\otimes1\otimes1+1\otimes B\otimes1+1\otimes1\otimes C\) with
\(D\mathrm{Tri}_T(gT)=g\,\mathrm{Tri}(T)\) for all \(T\) has dimension
\(13\) for \(N=3\) and \(23\) for \(N=4\)
(\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}sym\_\allowbreak{}sandwich\_\allowbreak{}analysis\_\allowbreak{}v0.py}),
i.e.~\(\dim\mathfrak{gl}(N)+\dim\mathfrak{so}(N)+1\); the extra
dimension is a trivial rescaling \((a,b,c)\,I\) with \(a+b+c=0\) that is
not already contained in \(\mathfrak{gl}(N)\oplus\mathfrak{so}(N)\).

\subsubsection{\texorpdfstring{2.3 The symmetric sandwich \(S\) and the
tetrahedral
invariant}{2.3 The symmetric sandwich S and the tetrahedral invariant}}\label{the-symmetric-sandwich-s-and-the-tetrahedral-invariant}

Define a second cubic contraction by transposing the middle slice,
\[S(T)_{\cdot\,j\,\cdot}:=\sum_pM_p\,M_j^{\mathsf T}\,M_p,\qquad S(T)_{ijk}=\sum_{p,q,r}T_{ipq}T_{rjq}T_{rpk},\]
and the quartic tetrahedral (\(K_4\)) invariant
\[I_{K_4}(T):=\langle T,\mathrm{Tri}(T)\rangle=\sum T_{ijk}T_{ipq}T_{qjr}T_{rpk}.\]

\textbf{Proposition 2.3.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(\(O(N)^3\) covariance of \(S\))} For \((U,Y,V)\in O(N)^3\), the
  action \(M_j\mapsto\sum_bY_{jb}UM_bV^{\mathsf T}\) commutes with
  \(S\).
\item
  \emph{(Agreement on \(\Lambda^3\))} If \(T_{rjq}=-T_{qjr}\) for all
  \(q,j,r\) (in particular if \(T\in\Lambda^3\)), then
  \(S(T)=-\mathrm{Tri}(T)\).
\item
  \emph{(Gradient identity)} If \(T\in\Lambda^3\) or
  \(T\in\mathrm{Sym}^3\), then \(\nabla I_{K_4}(T)=4\,\mathrm{Tri}(T)\).
\end{enumerate}

\emph{Proof.} (1) With \(M'_j=\sum_bY_{jb}UM_bV^{\mathsf T}\) we have
\(M'^{\mathsf T}_j=\sum_bY_{jb}VM_b^{\mathsf T}U^{\mathsf T}\) and
\(\sum_pM'_pM'^{\mathsf T}_jM'_p=\sum_bY_{jb}\,U\big(\sum_aM_aM_b^{\mathsf T}M_a\big)V^{\mathsf T}\)
by \(U^{\mathsf T}U=V^{\mathsf T}V=I\) and \(Y^{\mathsf T}Y=I\). (2)
Substitute \(T_{rjq}=-T_{qjr}\) in the definition of \(S\).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{2}
\tightlist
\item
  Differentiating \(I_{K_4}\) gives four terms, one for each factor:
  \[\partial_{abc}I_{K_4}=\underbrace{\textstyle\sum T_{apq}T_{qbr}T_{rpc}}_{(1)}+\underbrace{\textstyle\sum T_{ajk}T_{cjr}T_{rbk}}_{(2)}+\underbrace{\textstyle\sum T_{ibk}T_{ipa}T_{cpk}}_{(3)}+\underbrace{\textstyle\sum T_{ijc}T_{ibq}T_{qja}}_{(4)}.\]
  Term (1) is \(\mathrm{Tri}(T)_{abc}\). In (2), \(T_{cjr}=-T_{rjc}\)
  and \(T_{rbk}=-T_{kbr}\), so (2)
  \(=\sum T_{ajk}T_{kbr}T_{rjc}=\mathrm{Tri}(T)_{abc}\) after renaming
  \((j,k)\to(p,q)\). In (3), \(T_{ipa}=-T_{api}\) and
  \(T_{cpk}=-T_{kpc}\), so (3)
  \(=\sum T_{api}T_{ibk}T_{kpc}=\mathrm{Tri}(T)_{abc}\). In (4),
  \(T_{qja}=-T_{ajq}\) and \(T_{ibq}=-T_{qbi}\), so (4)
  \(=\sum T_{ajq}T_{qbi}T_{ijc}=\mathrm{Tri}(T)_{abc}\). Each term needs
  exactly two transpositions, so the sign is \(+1\) for
  \(T\in\Lambda^3\); for \(T\in\mathrm{Sym}^3\) no sign arises.
  \(\square\)
\end{enumerate}

Consequently \(D\mathrm{Tri}\) is a symmetric operator on \(\Lambda^3\)
(the Hessian of \(I_{K_4}/4\)), which is used in Sections 9 and 10. The
identities were also checked numerically (Experiment 0(f), \(N=6\),
deterministic tensors):
\(\lVert\nabla I_{K_4}-4\,\mathrm{Tri}\rVert/\lVert\mathrm{Tri}\rVert=6.5\times10^{-16}\)
on \(\Lambda^3\) and \(1.8\times10^{-15}\) on \(\mathrm{Sym}^3\), but
\(5.4\) for a generic tensor;
\(\mathrm{Tri}(\Lambda^3)\subset\Lambda^3\) to \(4.4\times10^{-16}\);
and \(\max|S(T)+\mathrm{Tri}(T)|=4.4\times10^{-16}\) on \(\Lambda^3\),
while for a generic tensor \(\max|S+\mathrm{Tri}|=55.22\). The
continuous symmetry algebra of \(S\) computed numerically has dimension
\(11\) (\(N=3\)) and \(20\) (\(N=4\)),
i.e.~\(\dim\mathfrak{so}(N)^3+2\), the extra two being trivial
rescalings.

\subsubsection{\texorpdfstring{2.4 Orbit residual, damped map, and
\(\Lambda^3\)}{2.4 Orbit residual, damped map, and \textbackslash Lambda\^{}3}}\label{orbit-residual-damped-map-and-lambda3}

\textbf{Orbit residual.} For \(N=8\) we measure the distance of a tensor
\(U\) from the \(GL(8)\times O(8)\) orbit of the octonion table \(O_8\)
by a non-negative number \(r(U)\) that vanishes exactly on that orbit:
diagonalise the Gram matrix \(G_{ab}=\mathrm{Tr}(M_aM_b)\); the octonion
orbit has one eigenvalue of sign opposite to the other seven; after
rotating the slices to the eigenbasis, the slice \(M'_0\) belonging to
the odd eigenvalue must be a multiple \(m_0I\) of the identity, and the
other seven, divided by \(m_0\), must satisfy
\(N_aN_b+N_bN_a=-2\delta_{ab}I\). \(r(U)\) is the larger of the relative
deviation \(\lVert M'_0-m_0I\rVert/\lVert M'_0\rVert\) and the largest
entry of the Clifford residuals; if the signature of \(G\) is not
\((1,7)\) or \((7,1)\), \(r(U)\) is set to \(9.9\)
(\texttt{orbit\_\allowbreak{}residual} in
\texttt{hexagon\_\allowbreak{}exp2\_\allowbreak{}o8\_\allowbreak{}defect\_\allowbreak{}window\_\allowbreak{}v0.py}).

\textbf{Damped map.} Following {[}D{]} (convention A), for
\(0<\kappa\le1\) let
\(G_\kappa(U)=\mathrm{Norm}\big((1-\kappa)U+\kappa F(U)\big)\). If
\(\mathrm{Tri}(U^*)=\lambda U^*\) with \(\lambda>0\) and
\(\lVert U^*\rVert=1\), then \(U^*\) is fixed by \(F\) and by every
\(G_\kappa\). If \(\mu\) is a multiplier of \(F\) on the tangent space
at \(U^*\), the corresponding multiplier of \(G_\kappa\) is
\(1-\kappa+\kappa\mu\). Hence \(U^*\) is linearly stable for
\(G_\kappa\) if and only if every tangent multiplier satisfies \(\mu<1\)
and \(\kappa<2/(1-\mu_{\min})\) (multipliers \(\mu=1\) along the
symmetry orbit are neutral).

\textbf{Iterations inside \(\Lambda^3\).} By Proposition 2.3,
\(\mathrm{Tri}\) maps \(\Lambda^3\) into itself. In the iterations
restricted to \(\Lambda^3\) we project each step back to \(\Lambda^3\);
in exact arithmetic this changes nothing, and in floating point it
removes rounding components outside \(\Lambda^3\), where the crystals
are unstable (Section 7.5).

\subsection{3. Clifford selection and the Cayley--Dickson
tables}\label{clifford-selection-and-the-cayleydickson-tables}

\subsubsection{3.1 The Clifford selection
theorem}\label{the-clifford-selection-theorem}

\textbf{Theorem 3.1.} Let \(n\ge1\) and let
\(T\in\mathbb R^{n\times n\times n}\) have slices \(M_0,\dots,M_{n-1}\)
with
\[M_0=I_n,\qquad M_aM_b+M_bM_a=-2\delta_{ab}I_n\quad(1\le a,b\le n-1).\]
Then
\[\mathrm{Tri}(T)_{\cdot0\cdot}=(2-n)M_0,\qquad\mathrm{Tri}(T)_{\cdot a\cdot}=(n-2)M_a\quad(1\le a\le n-1).\]
If in addition every \(M_a\) (\(a\ge1\)) is orthogonal, then
\(\lVert T\rVert^2=n^2\) and:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  for \(n=1\), \(\mathrm{Tri}(T)=T\);
\item
  for \(n=2\), \(\mathrm{Tri}(T)=0\);
\item
  for \(n\ge3\), \(\mathrm{Tri}(T)=(n-2)\,(g\cdot T)\) with \(g\) the
  element \(X=I\), \(Y=\mathrm{diag}(-1,1,\dots,1)\) of Proposition
  2.2(2); hence \(F^2(T)=T/\lVert T\rVert\), \(F(T)\) lies on the
  \(GL(n)\times O(n)\) orbit of \(T\), and
  \(\cos(T,\mathrm{Tri}\,T)=(n-2)/n\).
\end{enumerate}

\emph{Proof.} The relations give \(M_a^2=-I\) and
\(M_pM_aM_p=-M_aM_p^2=M_a\) for \(p\ne a\), \(p,a\ge1\). By Proposition
2.2(1), for \(j=0\): \(\sum_pM_pM_0M_p=I+\sum_{a\ge1}M_a^2=(2-n)I\). For
\(j=a\ge1\):
\(\sum_pM_pM_aM_p=M_a+M_a^3+\sum_{p\ge1,p\ne a}M_pM_aM_p=M_a-M_a+(n-2)M_a\).
If the \(M_a\) are orthogonal, each slice has squared norm \(n\); then
\(\langle T,\mathrm{Tri}\,T\rangle=(2-n)n+(n-1)(n-2)n=n(n-2)^2\) and
\(\lVert\mathrm{Tri}\,T\rVert=|n-2|\,n\). \(\square\)

\emph{Remark 3.2.} By the Hurwitz--Radon theorem {[}10, 11{]}, \(n-1\)
pairwise anticommuting orthogonal matrices that square to \(-I\) exist
on \(\mathbb R^n\) with \(M_0=I\) completing a composition table only
for \(n\in\{1,2,4,8\}\), realised by the multiplication tables of
\(\mathbb R,\mathbb C,\mathbb H,\mathbb O\). Theorem 3.1 uses only the
Clifford relations, not associativity.

\subsubsection{3.2 Clifford-degree spectrum of the sandwich
channel}\label{clifford-degree-spectrum-of-the-sandwich-channel}

For a tensor \(T\) define the linear map \(\Phi_T(X)=\sum_pM_pXM_p\) on
\(\mathrm{End}(\mathbb R^n)\); by Proposition 2.2(1),
\(\mathrm{Tri}(T)_{\cdot j\cdot}=\Phi_T(M_j)\).

\textbf{Proposition 3.3.} Under the hypotheses of Theorem 3.1, let
\(X=M_{a_1}\cdots M_{a_k}\) with \(1\le a_1<\dots<a_k\le n-1\). Then
\(\Phi_T(X)=\lambda_kX\) with \[\lambda_k=1-(-1)^k(n-1-2k).\]

\emph{Proof.} \(M_0XM_0=X\). For \(p\in\{a_1,\dots,a_k\}\), moving
\(M_p\) through \(X\) passes \(k-1\) anticommuting factors and one
commuting factor, so \(M_pXM_p=(-1)^{k-1}XM_p^2=(-1)^kX\). For the
\(n-1-k\) indices \(p\ge1\) not in the set,
\(M_pXM_p=(-1)^kXM_p^2=-(-1)^kX\). Summing gives
\(1+k(-1)^k-(n-1-k)(-1)^k\). \(\square\)

For the octonion table (\(n=8\)) the products of degree \(k=0,1,2,3\)
are \(1+7+21+35=64\) matrices; Experiment 0(a) verifies in exact integer
arithmetic that every product of \(k\) distinct imaginary slices
(\(k=0,\dots,7\)) satisfies \(\Phi(X)=\lambda_kX\), and that the 64
products of degree \(\le3\) have rank \(64\), so they form an eigenbasis
of \(\mathrm{End}(\mathbb R^8)\) with eigenvalues
\[-6\ (\times1),\qquad+6\ (\times7),\qquad-2\ (\times21),\qquad+2\ (\times35).\]
(For the quaternion table the same eigenvalue relation holds for all
products, but the products alone do not span
\(\mathrm{End}(\mathbb R^4)\), since \(M_1M_2=\pm M_3\).) The
eigenvalues \(\pm6\) reproduce the crystal of Theorem 3.1; the ratio of
\(\pm2\) to \(6\) is \(\pm1/3\). The multiplier \(1/9=(1/3)^2\) of
\(F^2\) at \(O_8\) (Sections 4.3 and 6.3) is consistent with this, but
we have not derived the full linearisation from \(\Phi\) alone.

\subsubsection{3.3 The five Cayley--Dickson tables
(exact)}\label{the-five-cayleydickson-tables-exact}

Program: \texttt{hexagon\_\allowbreak{}exp1\_\allowbreak{}composition\_\allowbreak{}tables\_\allowbreak{}exact\_\allowbreak{}v0.py}
(Python integers and \texttt{Fraction} only).

Let \(T^{(N)}\) be the multiplication table {[}1{]}
\(e_ie_j=\sum_kT_{ijk}e_k\) of the Cayley--Dickson algebra of dimension
\(N\in\{1,2,4,8,16\}\) (entries \(0,\pm1\)).

\textbf{Proposition 3.4 (exact).}

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\(N\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
algebra
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Clifford relations of slices
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\mathrm{Tri}(T)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\mathrm{Tri}^2(T)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\langle T,\mathrm{Tri}T\rangle\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\cos^2(T,\mathrm{Tri}\,T)\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \(\mathbb R\) & --- & \(T\) & \(T\) & \(1\) & \(1\) \\
2 & \(\mathbb C\) & hold (1 of 1 pair) & \(0\) & --- & \(0\) & --- \\
4 & \(\mathbb H\) & hold (6 of 6 pairs) & slice \(0\): \(-2M_0\); slices
\(j\ge1\): \(2M_j\) & \(16\,T\) & \(16\) & \(1/4\) \\
8 & \(\mathbb O\) & hold (28 of 28 pairs) & slice \(0\): \(-6M_0\);
slices \(j\ge1\): \(6M_j\) & \(1296\,T\) & \(288\) & \(9/16\) \\
16 & \(\mathbb S\) & fail for 42 of 120 pairs & slice \(0\): \(-14M_0\);
other slices not proportional & not \(\propto T\) & \(1792\) &
\(7/13\) \\
\end{longtable}}
}

For \(N\le8\) this is Theorem 3.1. For \(N=16\) the slice-\(0\) factor
still equals \(2-N\), but the other slices are not proportional to
\(M_j\); \(\mathrm{Tri}(T^{(16)})\) has entries in
\(\{-14,-6,0,6,14\}\), and \(\cos^2=7/13\neq49/64\). The sedenion table
is therefore not on a period-two orbit. An independent floating-point
check of the same statements
(\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}sandwich\_\allowbreak{}clifford\_\allowbreak{}vogel\_\allowbreak{}check\_\allowbreak{}v0.py}) gives
\(|\mathrm{Tri}-\text{prediction}|=0\) for
\(\mathbb R,\mathbb C,\mathbb H,\mathbb O\), and for \(\mathbb S\) a
Clifford defect \(2\) and \(\cos(T,\mathrm{Tri}\,T)=0.7337993857\)
(\(=\sqrt{7/13}\)).

Consequences. The normalised octonion table \(x_O=O_8/8\) has the exact
period-two orbit \(\{x_O,F(x_O)\}\) with
\(\langle x_O,F(x_O)\rangle=3/4\), and \(F(x_O)=g\cdot x_O\) lies on the
orbit of \(x_O\). The same holds for \(\mathbb H\) with
\(\langle\cdot,\cdot\rangle=1/2\).

Domain. These are statements about the five tables themselves and about
tensors satisfying the hypotheses of Theorem 3.1.

\subsection{\texorpdfstring{4. The 216 triangle-loop variants and the
linearisation at
\(O_8\)}{4. The 216 triangle-loop variants and the linearisation at O\_8}}\label{the-216-triangle-loop-variants-and-the-linearisation-at-o_8}

This section records exhaustive finite computations (programs
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}216\_\allowbreak{}sandwich\_\allowbreak{}classification\_\allowbreak{}v0.py},
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}216\_\allowbreak{}sandwich\_\allowbreak{}theorem\_\allowbreak{}v0.py},
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}sym\_\allowbreak{}sandwich\_\allowbreak{}analysis\_\allowbreak{}v0.py},
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}sandwich\_\allowbreak{}clifford\_\allowbreak{}vogel\_\allowbreak{}check\_\allowbreak{}v0.py}).

\subsubsection{4.1 The 216 variants and three sandwich
views}\label{the-216-variants-and-three-sandwich-views}

A \emph{triangle-loop variant} is a contraction of three copies of \(T\)
in which each copy shares one summed index with each of the other two,
the three summed indices form a triangle, and the three free indices are
distributed one per copy; the placements of the indices inside each copy
give \(3^3\cdot2^3=216\) distinct contractions (the einsum strings are
listed in the program output). Each variant can be written in three ways
as a generalised sandwich \(\sum_pA_p\,B_l\,C_p\) (one for each choice
of the summed index carried by the outer factors), where \(A,B,C\) are
slices along one of the three axes, possibly transposed. On a
deterministic \(4\times4\times4\) tensor, all \(216\times3=648\)
sandwich views agree with the einsum definition to
\(3.0\times10^{-14}\).

Applied to the five Cayley--Dickson tables, each variant either keeps
the table as a crystal of period one (\(X1\)) or two (\(X2\)),
annihilates it (\(0\)), or does neither (\(\sim\)). The distribution of
patterns over the 216 variants is:

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
count
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\mathbb R\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\mathbb C\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\mathbb H\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\mathbb O\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\mathbb S\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
112 & X1 & 0 & \(\sim\) & \(\sim\) & \(\sim\) \\
24 & X1 & \(\sim\) & \(\sim\) & \(\sim\) & \(\sim\) \\
24 & X1 & X1 & \(\sim\) & \(\sim\) & \(\sim\) \\
20 & X1 & 0 & X2 & \(\sim\) & \(\sim\) \\
10 & X1 & 0 & X1 & \(\sim\) & \(\sim\) \\
8 & X1 & X2 & \(\sim\) & \(\sim\) & \(\sim\) \\
7 & X1 & 0 & X2 & X2 & \(\sim\) \\
4 & X1 & X1 & X1 & \(\sim\) & \(\sim\) \\
4 & X1 & X1 & X2 & \(\sim\) & \(\sim\) \\
3 & X1 & 0 & X1 & X1 & \(\sim\) \\
\end{longtable}}
}

No variant keeps the sedenion table; exactly \(7+3=10\) variants keep
the octonion table.

\subsubsection{4.2 Characterisation of the 10 octonion-keeping
variants}\label{characterisation-of-the-10-octonion-keeping-variants}

\textbf{Proposition 4.1 (exhaustive).} A variant keeps \(O_8\) as a
crystal if and only if it satisfies condition (C): for some summed
index, the sandwich view has (i) all three factors on the same axis
\(s\in\{0,1\}\) with equal transposition on the left and right factor,
(ii) output axis in \(\{0,1\}\), and (iii) if the output axis differs
from \(s\), the transposition of the central factor differs from that of
the output. Moreover, the period is \(1\) if the output axis equals
\(s\) and the central transposition differs from the output
transposition, and \(2\) otherwise.

The successive restrictions leave \(216\to18\to14\to10\) variants; the
set of 10 equals the set of octonion-keeping variants with no omission
and no extra, and the predicted periods (\(3\times X1\), \(7\times X2\))
agree for all 10. On the structure constants of \(\mathfrak{su}(2)\) and
\(\mathfrak{su}(3)\) the 10 variants give the eigenvalues
\(\lambda=\mp1\) and \(\mp3/2\) respectively, with sign \(+\) exactly
for the three period-one variants (residuals \(\le1.0\times10^{-16}\)).

A simpler candidate condition, ``same axis and equal left/right
transposition with \(s\in\{0,1\}\)'', selects 18 variants, which contain
all 10 but also 8 others; on \(O_8\) these 8 give one-step ratios
\(\pm6\) with no component outside the support of \(O_8\), but their
second step gives ratios \(\{\pm1296\}\) or \(\{-1296,432,1296\}\), so
they are not crystals. A second candidate based on \(J\)-cancellation
(\(J=\mathrm{diag}(1,-1,\dots,-1)\), with the exact identities
\(M^{(2)}_p=L_pJ=JR_p^{\mathsf T}\) and \(JL_pJ=R_{\bar p}\) on
\(\mathbb H\) and \(\mathbb O\)) selects 11 variants, missing 3 and
adding 4. Condition (C) is the one that matches.

\textbf{Reduction under leg permutations.} Under input-swap
\(\mathbb Z_2\) the 10 variants form 6 classes. Under the group
\(S_3\times S_3\) of input and output leg permutations
(\(\mathrm{Op}_2(T)=\pi_{\mathrm{out}}(\mathrm{Op}_1(\pi_{\mathrm{in}}T))\))
they form exactly two classes: Type I, the six variants equivalent to
\(\mathrm{Tri}\) (\texttt{izx,xjy,yzk-\textgreater{}ijk}), and Type II,
the four variants equivalent to the symmetric sandwich \(S\)
(\texttt{izx,yjx,yzk-\textgreater{}ijk}). Explicit permutation pairs
mapping \(\mathrm{Tri}\) to each Type I variant are listed in the
program output.

\subsubsection{\texorpdfstring{4.3 Linearisation at \(O_8\):
\(\mathrm{Tri}\), \(S\) and the melonic
map}{4.3 Linearisation at O\_8: \textbackslash mathrm\{Tri\}, S and the melonic map}}\label{linearisation-at-o_8-mathrmtri-s-and-the-melonic-map}

The 512-dimensional linearisation of \(F^2\) at \(O_8\) was computed
numerically for three operators: \(\mathrm{Tri}\), \(S\), and the
melonic map of {[}B{]} (labelled \texttt{Mel\ (D)} in the program):

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.4850}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.4850}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
operator
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
spectrum of \(D(F^2)\) at \(O_8\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\mathrm{Tri}\) & \(25/9\ (\times28)\), \(1\ (\times210)\),
\(1/9\ (\times273)\), \(0\ (\times1)\) \\
\(S\) & \(1\ (\times406)\), \(1/9\ (\times105)\), \(0\ (\times1)\) \\
melonic & \(25/9\ (\times105)\), \(1\ (\times406)\), \(0\ (\times1)\) \\
\end{longtable}}
}

For the six Type I variants the spectrum is that of \(\mathrm{Tri}\) for
four of them, while the two variants \texttt{zix,xyj,kyz} and
\texttt{zxi,jyx,zky} give a non-real spectrum
(\(\max|\mathrm{Im}|=1.5\)) with real parts \(1\) (\(\times42\)),
\(0.2921\) (\(\times7\)), \(0.1111\) (\(\times126\)), \(0\)
(\(\times1\)), \(-0.1111\) (\(\times280\)), \(-0.6461\) (\(\times14\)),
\(-0.7778\) (\(\times28\)), \(-1.4444\) (\(\times14\)); the four Type II
variants all give the spectrum of \(S\). Thus the 10 variants fall into
three spectral types.

\textbf{Representation-theoretic structure.} The stabiliser of \(O_8\)
in \(\mathfrak{so}(8)^3\) (the symmetry of \(S\) and of the melonic map)
has dimension \(28\); it is the triality \(\mathfrak{so}(8)\), and by an
exact Brauer--Klimyk computation
\[\mathbf 8_v\otimes\mathbf 8_s\otimes\mathbf 8_c=\mathbf1\oplus2\cdot\mathbf{28}\oplus\mathbf{35}_v\oplus\mathbf{35}_s\oplus\mathbf{35}_c\oplus\mathbf{350},\]
with Casimir ratios to \(\mathbf 8_v\) equal to
\(0,\ 12/7,\ 16/7,\ 24/7\). \(D(F^2)\) of \(S\) commutes with this
\(\mathfrak{so}(8)\) to \(7.2\times10^{-16}\) and acts as \(0\) on
\(\mathbf1\), \(1\) on \(2\cdot\mathbf{28}\) (56 dimensions), \(1/9\) on
the three \(\mathbf{35}\) (105 dimensions), and \(1\) on
\(\mathbf{350}\). The melonic map has the same block structure with
\(25/9\) instead of \(1/9\) on the 105-dimensional block. The stabiliser
of \(O_8\) in the symmetry algebra of \(\mathrm{Tri}\) has dimension
\(22\) (one generator, the scalar \((I,0,-I)\), acts as zero on the
512-dimensional space, so 21 act effectively); \(D(F^2)\) of
\(\mathrm{Tri}\) does not commute with the triality \(\mathfrak{so}(8)\)
(defect \(0.19\)) but commutes with its own stabiliser to
\(1.3\times10^{-15}\), with blocks of dimensions
\(2,21,63,105,27,105,189\) carrying the eigenvalues \(\{1/9,0\}\),
\(\{25/9\ (7),1\ (14)\}\), \(\{25/9\ (21),1\ (21),1/9\ (21)\}\),
\(\{1\ (70),1/9\ (35)\}\), \(\{1/9\}\), \(\{1\}\), \(\{1/9\}\).

The tangent space of the \(O(8)^3\) orbit of \(O_8\) has dimension
\(56=84-28\). On it \(D(F^2)\) of \(S\) is the identity (relative
residual \(1.6\times10^{-16}\)). Of the 28 unstable directions of
\(\mathrm{Tri}\) (\(25/9\)), 21 lie inside this orbit tangent and 7 are
orthogonal to it; of the 210 neutral directions, 33 lie inside and 19
are orthogonal, and the remaining 158 have principal angles strictly
between \(0\) and \(90^\circ\) with it; none of the 273 contracting
directions lies in it. The unstable 28-dimensional eigenspace of
\(\mathrm{Tri}\) has no weight on the 64 non-zero cells of \(O_8\); its
weight is \(1/8\) on the cells with \(i=0\), \(1/4\) with \(j=0\),
\(1/8\) with \(k=0\), and \(19/32\) on the cells with none of \(i,j,k\)
equal to \(0\) (the first three sets overlap, so the four numbers add up
to more than one).

\subsubsection{\texorpdfstring{4.4 Single-entry defects under \(S\) and
under
\(\mathrm{Tri}\)}{4.4 Single-entry defects under S and under \textbackslash mathrm\{Tri\}}}\label{single-entry-defects-under-s-and-under-mathrmtri}

With a defect \(+10^{-4}\) on each of the 512 cells and 150 steps: under
\(S\), all 512 end states lie within projective distance \(10^{-3}\) of
\(O_8\) (maximum \(9.01\times10^{-5}\)); the \(\mathbf{56}\) component
of the defect is unchanged (ratio \(1.000\) on the 448 cells where it is
non-zero), the \(\mathbf{350}\) component nearly unchanged (ratios
\(0.9996\)--\(1.000\)), the \(\mathbf{105}\) component reduced to
\(4.1\)--\(5.9\times10^{-4}\) of its initial size, and the \(\mathbf1\)
component to \(0.67\)--\(0.81\). Under \(\mathrm{Tri}\) only 64 of 512
end states lie within \(10^{-3}\) of \(O_8\) (maximum distance
\(0.999\)). Long runs under \(S\) (cell \((1,2,4)\)) show that the
\(\mathbf{350}\) component is essentially frozen for a defect
\(10^{-4}\) (local exponent \(d\ln|\mathbf{350}|/d\ln n=-0.0022\)
between \(n=10^4\) and \(10^5\)) and decays slowly for a defect
\(10^{-2}\) (exponent \(-0.433\), from \(8.29\times10^{-3}\) to
\(9.28\times10^{-4}\) at \(n=10^5\), compatible with a cubic
centre-manifold law \(\delta'=\delta-c\delta^3\) with \(c\approx5.57\)).
These are observations at the stated data; the zero-cell behaviour of
\(\mathrm{Tri}\) is analysed in Section 5.

\subsection{\texorpdfstring{5. Initial data: single-entry defects of the
octonion table under
\(\mathrm{Tri}\)}{5. Initial data: single-entry defects of the octonion table under \textbackslash mathrm\{Tri\}}}\label{initial-data-single-entry-defects-of-the-octonion-table-under-mathrmtri}

Programs: \texttt{hexagon\_\allowbreak{}exp2\_\allowbreak{}o8\_\allowbreak{}defect\_\allowbreak{}window\_\allowbreak{}v0.py},
\texttt{hexagon\_\allowbreak{}exp2b\_\allowbreak{}edge\_\allowbreak{}sensitivity\_\allowbreak{}v0.py},
\texttt{hexagon\_\allowbreak{}exp2c\_\allowbreak{}symmetry\_\allowbreak{}protection\_\allowbreak{}v0.py}.

\textbf{Initial data.} \(U_0=\mathrm{Norm}(x_O+s\,\varepsilon\,e_c)\),
where \(x_O=O_8/\lVert O_8\rVert\) (entries \(0,\pm1/8\)), \(e_c\) is
the unit tensor at one of the \(512\) cells \(c=(i,j,k)\),
\(\varepsilon>0\), and \(s=\pm1\). For a zero cell \(s=+1\). For a
non-zero cell, ``rel \(+1\)'' means that \(s\) is the sign of the
original entry (the defect enlarges its absolute value) and ``rel
\(-1\)'' the opposite sign.

\textbf{Classification after \(K\) steps} (fixed in the program).
\emph{Departed}: \(r(U_K)>1.5\). \emph{Captured}: \(r(U_K)<0.5\) and
\(r(U_K)\le r(U_{K/2})(1+10^{-6})\), i.e.~the iterate stays near the
orbit and its distance does not grow. Otherwise \emph{undecided}, and
\(K\) is doubled (up to \(1.6\cdot10^5\)).

\subsubsection{5.1 Zero cells}\label{zero-cells}

\textbf{Observation 5.1.} For each of the 448 zero cells (64-component
reduction not applicable): with \(\varepsilon=10^{-8}\) the residual
\(r\) exceeds \(0.5\) at step 34--36; with \(\varepsilon=10^{-12}\), at
step 52--54 (full 512-component map, IEEE double, \(r\) checked every
second step).

The 18 additional steps for a factor \(10^4\) in \(\varepsilon\)
correspond to a growth factor of about \(10^{4/18}\approx1.67\) per
step, which is consistent with \(\sqrt{25/9}=5/3\approx1.667\), the
square root of the unstable multiplier of \(F^2\) in Section 4.3 (whose
eigenspace has no weight on the non-zero cells). All zero-cell defects
grow at the tested sizes; no window was found (the exploratory scan of
Appendix C.4 adds \(\varepsilon=10^{-8}\) with 3000 steps, and the
exploratory script \texttt{probe.py} (Appendix C.4) adds
\(\varepsilon=10^{-6},\dots,0.3\) for the cell \((0,1,0)\), all
departing). (The step counts are far from the precision limit: the
defect is \(10^{-8}\) or \(10^{-12}\) against a rounding level of
\(10^{-16}\).)

\subsubsection{5.2 Non-zero cells: reduction to 64 components and five
classes}\label{non-zero-cells-reduction-to-64-components-and-five-classes}

If the defect is placed in a non-zero cell, the iterate stays in the
64-dimensional subspace of tensors supported on the support of \(O_8\):
each component of \(\mathrm{Tri}\) on this support is a sum of eight
products of three support components, and components off the support
stay exactly zero. The 64-component map agrees with the full map to
\(2.2\times10^{-16}\) after 50 steps.

The 64 cells fall into five classes: \(000\) (1 cell), \(0aa\) (7),
\(a0a\) (7), \(aa0\) (7), and the imaginary triples \(abc\) with
\(a,b,c\ge1\) distinct (42). The following table gives \(r(U_{3000})\)
for every cell of each class (64-component map, double precision);
``spread'' is the difference between the largest and smallest value
within the class.

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
class
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
cells
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
rel
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\varepsilon=10^{-6}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\varepsilon=0.1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\varepsilon=0.3\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
max spread
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(000\) & 1 & \(-1\) & \(2.999992\times10^{-6}\) &
\(1.376534\times10^{-2}\) & \(1.377343\times10^{-2}\) & \(0\) \\
\(000\) & 1 & \(+1\) & \(3.000007\times10^{-6}\) &
\(1.352682\times10^{-2}\) & \(2.000000\) & \(0\) \\
\(a0a\) & 7 & \(-1\) & \(2.999992\times10^{-6}\) &
\(1.376534\times10^{-2}\) & \(1.377343\times10^{-2}\) &
\(2.4\times10^{-14}\) \\
\(a0a\) & 7 & \(+1\) & \(3.000007\times10^{-6}\) &
\(1.352682\times10^{-2}\) & \(2.000000\) & \(1.5\times10^{-13}\) \\
\(0aa\) & 7 & \(-1\) & \(8.999991\times10^{-6}\) &
\(1.546854\times10^{-1}\) & \(4.295470\times10^{-1}\) &
\(2.4\times10^{-13}\) \\
\(0aa\) & 7 & \(+1\) & \(9.000008\times10^{-6}\) &
\(1.724821\times10^{-1}\) & \(7.446340\times10^{-1}\) &
\(2.0\times10^{-13}\) \\
\(aa0\) & 7 & \(-1\) & \(8.999991\times10^{-6}\) &
\(1.546854\times10^{-1}\) & \(4.295470\times10^{-1}\) &
\(2.2\times10^{-13}\) \\
\(aa0\) & 7 & \(+1\) & \(9.000008\times10^{-6}\) &
\(1.724821\times10^{-1}\) & \(7.446340\times10^{-1}\) &
\(2.0\times10^{-13}\) \\
\(abc\) & 42 & \(-1\) & \(8.999991\times10^{-6}\) &
\(1.546854\times10^{-1}\) & \(4.295470\times10^{-1}\) &
\(2.6\times10^{-13}\) \\
\(abc\) & 42 & \(+1\) & \(9.000008\times10^{-6}\) &
\(1.724821\times10^{-1}\) & \(7.446340\times10^{-1}\) &
\(2.3\times10^{-13}\) \\
\end{longtable}}
}

Within each class all cells behave identically to within
\(2.6\times10^{-13}\). The classes \(000\) and \(a0a\) give identical
numbers, and so do \(0aa\), \(aa0\) and \(abc\). In the exploratory full
scan (Appendix C.4, all 64 cells, both signs) the residual after 3000
steps is exactly \(3\varepsilon\) (first group) or \(9\varepsilon\)
(second group) for every \(\varepsilon\le3.2\times10^{-5}\), and the
iterate is then a period-two point to \(10^{-12}\).

\subsubsection{5.3 Coarse scan of the
window}\label{coarse-scan-of-the-window}

For a representative cell of each class (\(000\): \((0,0,0)\); \(0aa\):
\((0,1,1)\); \(a0a\): \((1,0,1)\); \(aa0\): \((1,1,0)\); \(abc\):
\((1,2,3)\)) and each sign, \(\varepsilon\) was scanned over
\(10^{-8+k/2}\), \(k=0,\dots,16\)
(i.e.~\(10^{-8},3.16\cdot10^{-8},\dots,0.316,1\)), in double precision
(c: captured, d: departed):

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
class, rel & \(10^{-8}\) \ldots{} \(10^{-1}\) (15 values) & \(0.316\) &
\(1\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(000\), \(+1\) & all c & d & d \\
\(000\), \(-1\) & all c & c & d \\
\(a0a\), \(+1\) & all c & d & d \\
\(a0a\), \(-1\) & all c & c & d \\
\(0aa\), \(\pm1\) & all c & d & d \\
\(aa0\), \(\pm1\) & all c & d & d \\
\(abc\), \(\pm1\) & all c & d & d \\
\end{longtable}}
}

\subsubsection{\texorpdfstring{5.4 Windows for the classes \(000\) and
\(a0a\)}{5.4 Windows for the classes 000 and a0a}}\label{windows-for-the-classes-000-and-a0a}

\textbf{Result 5.2.} For the cell \((0,0,0)\) and the representative
\((1,0,1)\) of the class \(a0a\), the defect is captured at every tested
\(\varepsilon\) from \(10^{-8}\) up to the upper edge \(\varepsilon^*\),
and departs above it, with

\begin{itemize}
\tightlist
\item
  rel \(+1\): \(\varepsilon^*\in[0.17720736,\,0.17721047]\) (width
  \(3.1\times10^{-6}\));
\item
  rel \(-1\): \(\varepsilon^*\in[0.33889678,\,0.33890273]\) (width
  \(6.0\times10^{-6}\)).
\end{itemize}

Each interval was obtained by bisection in IEEE double (\(K=20000\));
both of its ends were then recomputed in \texttt{mpmath} with 40 digits
and gave the same classifications (lower end captured, upper end
departed). The window has no lower end within the tested range. For the
cells \((a,0,a)\), \(a=2,\dots,7\), only the class equivalence of
Section 5.2 (\(\varepsilon=10^{-6},0.1,0.3\), \(K=3000\)) and the
exploratory scan were computed; the brackets are stated for the
representatives.

Figure 2(a) shows \(r(U_n)\) for the cell \((0,0,0)\) at
\(\varepsilon=0.1\) (inside the window), where the residual decays
roughly like \(n^{-1/2}\): \(0.4886\) after the first step,
\(2.317\times10^{-2}\) at \(n=10^3\), \(2.367\times10^{-3}\) at
\(n=10^5\) and \(1.325\times10^{-3}\) at \(n=3.2\cdot10^5\); and at
\(\varepsilon=0.18\) (just above the edge), where \(r=1.569\) after one
step and \(2.000\) from \(n=10\) on (values from
\texttt{results/\allowbreak{}plot\_\allowbreak{}hexagon\_\allowbreak{}figures\_\allowbreak{}v0.txt}).

\subsubsection{\texorpdfstring{5.5 The classes \(0aa\), \(aa0\) and
\(abc\): precision dependence and its
cause}{5.5 The classes 0aa, aa0 and abc: precision dependence and its cause}}\label{the-classes-0aa-aa0-and-abc-precision-dependence-and-its-cause}

For these 56 cells, the double-precision bisection at the
representatives \((0,1,1)\), \((1,1,0)\) and \((1,2,3)\) (the classes
\(0aa\) and \(aa0\) give identical brackets) gives an apparent upper
edge:

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
class, rel & double-precision bracket (\(K=20000\)) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(0aa\) and \(aa0\), \(+1\) & \([0.19109530,\,0.19109865]\) \\
\(0aa\) and \(aa0\), \(-1\) & \([0.21319702,\,0.21320076]\) \\
\(abc\), \(+1\) & \([0.18859072,\,0.18859404]\) \\
\(abc\), \(-1\) & \([0.20744826,\,0.20745190]\) \\
\end{longtable}}
}

The 40-digit computation does not reproduce these edges. At \(K=40000\)
(Experiment 2b):

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
class, rel
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
tested \(\varepsilon\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
double
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
40 digits (residual at \(K\))
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(0aa\), \(+1\) & \(0.181095\), \(0.190095\), \(0.190995\),
\(0.191109\), \(0.191199\), \(0.192099\), \(0.194099\), \(0.201099\) &
departed & captured (\(0.340\)--\(0.390\)) \\
\(0aa\), \(+1\) & \(0.221099\) & departed & undecided (\(0.445\)) \\
\(0aa\), \(-1\) & \(0.203197\) \ldots{} \(0.243201\) (9 values) &
departed & captured (\(0.300\)--\(0.354\)) \\
\(abc\), \(+1\) & \(0.178591\) \ldots{} \(0.218594\) (9 values) &
departed & captured (\(0.334\)--\(0.438\)) \\
\(abc\), \(-1\) & \(0.197448\) \ldots{} \(0.237452\) (9 values) &
departed & captured (\(0.292\)--\(0.347\)) \\
\end{longtable}}
}

Experiment 2c (cell \((1,2,3)\), rel \(+1\)) shows the cause.

\textbf{Observation 5.3}
(\texttt{results/\allowbreak{}hexagon\_\allowbreak{}exp2c\_\allowbreak{}symmetry\_\allowbreak{}protection\_\allowbreak{}v0.txt}).

\begin{itemize}
\tightlist
\item
  In double precision with \(\varepsilon=10^{-3}\), \(r(U_n)\) is
  \(8.669\times10^{-3}\), \(8.369\times10^{-3}\),
  \(7.859\times10^{-3}\), \(7.086\times10^{-3}\), \(6.081\times10^{-3}\)
  at \(n=2,4,8,16,32\cdot10^4\): it decreases steadily.
\item
  With \(\varepsilon=0.1\), double precision gives \(0.1717\),
  \(0.1717\), \(0.1719\) at \(n=2,4,8\cdot10^4\) and \(2.000\) at
  \(n=1.6\cdot10^5\) and \(3.2\cdot10^5\).
\item
  In 40 digits with \(\varepsilon=0.1\), \(r(U_n)=0.1717\) at
  \(n=1,2,4,8\cdot10^4\). If the deterministic symmetry-breaking
  perturbation \(\eta\sin(n+1)\) is added to the 64 components
  \(n=0,\dots,63\) (then renormalised), the iterate still gives
  \(0.1717\) up to \(n=8\cdot10^4\) for \(\eta=10^{-20}\), while for
  \(\eta=10^{-12}\) it gives \(0.1717\) up to \(n=4\cdot10^4\) and
  \(2.000\) at \(n=8\cdot10^4\).
\item
  In 40 digits, the separation \(|x_\eta(n)-x_0(n)|\) between the run
  with \(\eta=10^{-20}\) and the symmetric run is
  \(5.6715\times10^{-20}\), \(3.83605\times10^{-19}\),
  \(2.06142\times10^{-18}\), \(1.12538\times10^{-17}\),
  \(6.14704\times10^{-17}\), \(3.35769\times10^{-16}\),
  \(1.83407\times10^{-15}\), \(1.00182\times10^{-14}\),
  \(5.47225\times10^{-14}\) at \(n=0,5000,\dots,40000\). The growth
  factor per step on the successive intervals of 5000 steps from
  \(n=5000\) on is \(1.0003364\), then \(1.0003395\), then \(1.0003396\)
  on every later interval: \(g=1.0003396\), constant to seven digits
  (Figure 2(b)).
\item
  With this rate, a symmetry-breaking perturbation of size \(\eta\)
  reaches size \(0.1\) after about \(\ln(0.1/\eta)/\ln g\) steps: about
  \(7.5\cdot10^4\) for \(\eta=10^{-12}\), \(1.0\cdot10^5\) for
  \(\eta=10^{-16}\) (double-precision rounding), and \(1.3\cdot10^5\)
  for \(\eta=10^{-20}\). This agrees with the three observed departure
  times (between \(4\cdot10^4\) and \(8\cdot10^4\); between
  \(8\cdot10^4\) and \(1.6\cdot10^5\); not before \(8\cdot10^4\)). In
  the separate double-precision run behind Figure 2(a) the departure
  occurs between \(n=10^4\) and \(10^5\) (\(r=0.1717\) at \(10^4\),
  \(2.000\) at \(10^5\)).
\end{itemize}

\begin{figure}[H]
\centering
\includegraphics[width=1\linewidth,height=\textheight,keepaspectratio,alt={Single-entry defects of the octonion table. (a) Distance r(U\_n) from the O\_8 orbit (double precision, 64-component map) for the imaginary cell (1,2,3) at \textbackslash varepsilon=10\^{}\{-3\} and 0.1 and for the cell (0,0,0) at \textbackslash varepsilon=0.1 and 0.18. (b) Separation between a run with a symmetry-breaking perturbation \textbackslash eta=10\^{}\{-20\} and the symmetric run (40 digits, \textbackslash varepsilon=0.1), with the fitted growth g\^{}n, g=1.0003396.}]{results/fig_hexagon_2_en.png}
\caption{Single-entry defects of the octonion table. (a) Distance
\(r(U_n)\) from the \(O_8\) orbit (double precision, 64-component map)
for the imaginary cell \((1,2,3)\) at \(\varepsilon=10^{-3}\) and
\(0.1\) and for the cell \((0,0,0)\) at \(\varepsilon=0.1\) and
\(0.18\). (b) Separation between a run with a symmetry-breaking
perturbation \(\eta=10^{-20}\) and the symmetric run (40 digits,
\(\varepsilon=0.1\)), with the fitted growth \(g^n\), \(g=1.0003396\).}
\end{figure}

\textbf{Interpretation (not proved).} For the single-cell datum itself,
the iterate approaches a state at a fixed distance from the orbit of
\(O_8\) and stays there because the datum has a symmetry that the
iteration preserves. That state is weakly unstable in the directions
that break the symmetry, so any symmetry-breaking perturbation,
including the rounding of double precision, eventually grows (by the
factor \(g=1.0003396\) per step) and the iterate departs after a time
proportional to the logarithm of the inverse perturbation size. For
small \(\varepsilon\) (e.g.~\(10^{-3}\)) the iterate instead approaches
the orbit itself; in double precision, whose rounding acts as a
symmetry-breaking perturbation, this persists to \(3.2\cdot10^5\) steps
(no explicit \(\eta\) was added at \(\varepsilon=10^{-3}\)).

We therefore distinguish two windows and do not state an edge for
either:

\begin{itemize}
\tightlist
\item
  the \emph{symmetric window}: the values of \(\varepsilon\) for which
  the exact single-cell datum stays near the orbit. In 40 digits it
  contains \(\varepsilon=0.1\) (cell \((1,2,3)\), up to
  \(K=8\cdot10^4\)) and all tested values from \(0.179\) to \(0.221\)
  (rel \(+1\)) and from \(0.197\) to \(0.243\) (rel \(-1\)) for the
  classes \(0aa\) and \(abc\), except one undecided value, \(0.221\) for
  \(0aa\) rel \(+1\) (up to \(K=4\cdot10^4\)). The class \(aa0\) was not
  run separately here; by Section 5.2 it gives the same numbers as
  \(0aa\).
\item
  the \emph{robust window}: the values of \(\varepsilon\) for which the
  iterate approaches the orbit even after a small symmetry-breaking
  perturbation is added. On the evidence above (double-precision
  rounding at \(\varepsilon=10^{-3}\); \(\eta=10^{-12}\) and rounding at
  \(\varepsilon=0.1\)) it contains \(\varepsilon=10^{-3}\) and does not
  contain \(\varepsilon=0.1\). These two values were measured only for
  the cell \((1,2,3)\) with rel \(+1\).
\end{itemize}

Measuring the edges of the two windows, and explaining why the band
between them exists, are left open. In particular we do not know whether
the symmetric plateau at \(\varepsilon=0.1\) persists for all \(n\) in
exact arithmetic.

\subsection{\texorpdfstring{6. The \(G_2\)-invariant subspace: the
centre manifold at \(O_8\) and the window from
\(\varphi\)}{6. The G\_2-invariant subspace: the centre manifold at O\_8 and the window from \textbackslash varphi}}\label{the-g_2-invariant-subspace-the-centre-manifold-at-o_8-and-the-window-from-varphi}

Programs: \texttt{cmp\_\allowbreak{}ops\_\allowbreak{}c512\_\allowbreak{}21\_\allowbreak{}exact\_\allowbreak{}v0.py} (exact, sympy over
\(\mathbb Q(\sqrt7,\sqrt{42})\)),
\texttt{hexagon\_\allowbreak{}exp3\_\allowbreak{}v5\_\allowbreak{}window\_\allowbreak{}v0.py}.

\subsubsection{\texorpdfstring{6.1 The subspace \(V_5\) and the cubic
map on
it}{6.1 The subspace V\_5 and the cubic map on it}}\label{the-subspace-v_5-and-the-cubic-map-on-it}

Let \(O_{ijk}\in\{-1,0,1\}\) (\(0\le i,j,k\le7\)) be the octonion table
(\(e_0=1\)) {[}1{]}. Under \(G_2=\mathrm{Aut}(\mathbb O)\), acting
trivially on \(e_0\) and by its 7-dimensional representation on
\(\mathrm{Im}\,\mathbb O\) (on all three legs), the invariant tensors
form a five-dimensional space \(V_5\) with orthonormal basis
\[(B_0)_{000}=1,\quad(B_1)_{0aa}=\tfrac1{\sqrt7},\quad(B_2)_{a0a}=\tfrac1{\sqrt7},\quad(B_3)_{aa0}=\tfrac1{\sqrt7},\quad(B_4)_{abc}=\tfrac{O_{abc}}{\sqrt{42}}\]
(\(1\le a,b,c\le7\) distinct; zero elsewhere; \(B_4\) has 42 non-zero
entries). In the coordinates \(x=(x_0,\dots,x_4)\), the normalised
octonion table and the normalised \(G_2\) 3-form {[}2, 9{]} are
\[x_O=\Big(\tfrac18,\ \tfrac{\sqrt7}8,\ \tfrac{\sqrt7}8,\ -\tfrac{\sqrt7}8,\ \tfrac{\sqrt{42}}8\Big),\qquad x_\varphi=(0,0,0,0,1).\]

\textbf{Proposition 6.1 (exact).} \(\mathrm{Tri}(V_5)\subset V_5\) (no
component outside \(V_5\) is non-zero identically in \(x\)), and on
\(V_5\) \[
\begin{aligned}
x_0'&=x_0^3+\tfrac1{\sqrt7}x_1x_2x_3,\\
x_1'&=\tfrac1{\sqrt7}x_0x_1x_2+\tfrac17x_1^2x_3+\tfrac17x_1x_4^2,\\
x_2'&=\tfrac1{\sqrt7}x_0x_1x_3+\tfrac17x_2^3-\tfrac17x_2x_4^2,\\
x_3'&=\tfrac1{\sqrt7}x_0x_2x_3+\tfrac17x_1x_3^2+\tfrac17x_3x_4^2,\\
x_4'&=-\tfrac27x_1x_3x_4+\tfrac17x_2^2x_4+\tfrac1{14}x_4^3,
\end{aligned}
\] a cubic map with exactly 14 monomials. \(\lVert x_O\rVert=1\),
\(\mathrm{Tri}^2(x_O)=\tfrac{81}{1048576}\,x_O\), and
\(\cos(x_O,\mathrm{Tri}\,x_O)=3/4\).

The value \(81/1048576\) is \(\mathrm{Tri}^2(O_8)=1296\,O_8\)
(Proposition 3.4) rescaled: since \(\mathrm{Tri}^2\) is homogeneous of
degree nine,
\(\mathrm{Tri}^2(O_8/8)=1296\,O_8/8^9=1296\,x_O/8^8=\tfrac{81}{1048576}\,x_O\).

\emph{Invariant subspaces.} On \(W=\{x_1=x_2=-x_3\}\) (substitute
\(x_1=x_2=-x_3=t\)) the map gives \(x_1'=x_0t^2/\sqrt7-t^3/7+tx_4^2/7\)
and \(x_2'=x_3'=-x_1'\), so
\(\mathrm{Tri}(W)\subset W'=\{x_2=x_3=-x_1\}\), and
\(\mathrm{Tri}^2(W)\subset W\) (exact, \texttt{hexagon\_\allowbreak{}exp7} (d)).
\(W\) is three-dimensional and contains \(x_O\) and \(x_\varphi\);
\(F(x_O)\propto(-1/8,\sqrt7/8,-\sqrt7/8,-\sqrt7/8,\sqrt{42}/8)\) lies in
\(W'\).

\subsubsection{\texorpdfstring{6.2 Linearisation at
\(\varphi\)}{6.2 Linearisation at \textbackslash varphi}}\label{linearisation-at-varphi}

\textbf{Proposition 6.2 (exact).}
\(\mathrm{Tri}(x_\varphi)=x_\varphi/14\). The eigenvalues of
\(14\,D\mathrm{Tri}(x_\varphi)\) on \(\mathbb R^5\) are \(3\) (radial),
\(2\) (twice), \(-2\) and \(0\). Hence the tangent multipliers of \(F\)
at \(x_\varphi\) inside \(V_5\) are \(2,2,-2,0\): \(\varphi\) is a
saddle of \(F\) in \(V_5\), unstable in three directions and
superattracting (multiplier \(0\)) in one.

\subsubsection{\texorpdfstring{6.3 Centre manifold at \(O_8\) and the
coefficient
\(c=512/21\)}{6.3 Centre manifold at O\_8 and the coefficient c=512/21}}\label{centre-manifold-at-o_8-and-the-coefficient-c51221}

Take gnomonic coordinates \((a,b)\) on the plane of \(W\) through
\(x_O\): \(z=x_O+a\,e_a+b\,e_b\), where \(e_a,e_b\) are the orthonormal
vectors of \(W\) orthogonal to \(x_O\) obtained by Gram--Schmidt from
\((1,0,0,0,0)\) and \((0,0,0,0,1)\), and write \(F^2\) as
\(a'=\langle P,e_a\rangle/\langle P,x_O\rangle\),
\(b'=\langle P,e_b\rangle/\langle P,x_O\rangle\) with
\(P=\mathrm{Tri}(\mathrm{Tri}(z))\).

\textbf{Proposition 6.3 (exact).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The linear part of \(F^2\) at the origin is
  \[J=\begin{pmatrix}19/27&8\sqrt2/27\\8\sqrt2/27&11/27\end{pmatrix},\]
  with eigenvalues \(1\) and \(1/9\). The neutral unit vector is
  \(v=(\sqrt6/3,\sqrt3/3)\) in \((a,b)\),
  i.e.~\((\sqrt{42}/8,-\sqrt6/8,-\sqrt6/8,\sqrt6/8,1/4)\) in \(V_5\);
  the contracting vector is \(q=(-\sqrt2/2,1)\).
\item
  In eigen-coordinates \((u,w)\) the map is
  \[u'=u+a_{uu}u^2+a_{uw}uw+a_{uuu}u^3+O(4),\qquad w'=\tfrac19w+b_{uu}u^2+O(3),\]
  \[a_{uu}=0,\qquad a_{uw}=-\frac{44\sqrt{14}}{21},\qquad a_{uuu}=-\frac43,\qquad b_{uu}=\frac{44\sqrt{14}}{63}.\]
\item
  The centre manifold {[}3{]} is \(w=h_2u^2+O(u^3)\) with
  \(h_2=b_{uu}/(1-1/9)=11\sqrt{14}/14\), and the reduced map is
  \(u'=u-c\,u^3+O(u^4)\) with
  \[c=-(a_{uuu}+a_{uw}h_2)=\frac43+\frac{484}{21}=\frac{512}{21},\qquad\frac1{\sqrt c}=\frac{\sqrt{42}}{32}.\]
\end{enumerate}

\textbf{Proposition 6.4 (coordinate independence).} Because
\(a_{uu}=0\), the coefficient \(c\) is unchanged by any smooth change of
coordinate \(\delta=u+k_2u^2+k_3u^3+O(u^4)\); in particular it is the
same in gnomonic and in geodesic coordinates (\(\delta=\arctan u\)).

\emph{Proof.} With \(u'=u-cu^3+O(u^4)\),
\(\delta'=u'+k_2u'^2+k_3u'^3+O(u^4)=\delta-cu^3+O(u^4)=\delta-c\delta^3+O(\delta^4)\).
\(\square\)

Hence, along the centre direction, \(u_n^{-2}=u_0^{-2}+2cn+o(n)\) after
\(n\) steps of \(F^2\),
i.e.~\(u\approx(2cn)^{-1/2}=\tfrac{\sqrt{21}}{32}\,n^{-1/2}\); counted
in steps \(\tau=2n\) of \(F\), this is
\(u\approx(c\tau)^{-1/2}=\tfrac{\sqrt{42}}{32}\,\tau^{-1/2}\), the form
used in {[}E{]}. The defect at the cell \((0,0,0)\) adds a multiple of
\(B_0\), so the perturbed tensor lies exactly in \(V_5\), indeed in
\(W\); its \(n^{-1/2}\) decay in Figure 2(a) is therefore governed by
this centre manifold. We do not compare constants, because the orbit
residual \(r(U)\) is not the coordinate \(u\).

\subsubsection{\texorpdfstring{6.4 The window on the great circle from
\(\varphi\) to
\(O_8\)}{6.4 The window on the great circle from \textbackslash varphi to O\_8}}\label{the-window-on-the-great-circle-from-varphi-to-o_8}

\textbf{Initial data.}
\(x(\theta)=\cos\theta\,x_\varphi+\sin\theta\,u\), where
\(u=(O_8-\varphi_8)/\lVert O_8-\varphi_8\rVert=(1,\sqrt7,\sqrt7,-\sqrt7,0)/\sqrt{22}\)
with the unnormalised integer tables \(O_8\) and \(\varphi_8\) (so
\(O_8=(1,\sqrt7,\sqrt7,-\sqrt7,\sqrt{42})\) and
\(\varphi_8=(0,0,0,0,\sqrt{42})\) in \(V_5\) coordinates). The starting
tensor \(\varphi_8/\lVert\varphi_8\rVert+\varepsilon\,u\) of {[}D{]},
{[}E{]} is \(x(\theta)\) up to normalisation with
\(\varepsilon=\tan\theta\).

\textbf{Classification.} \emph{Captured}: within distance \(0.02\) of
one of the four points \(x_O\), \(F(x_O)\), \(\Sigma_0x_O\),
\(\Sigma_0F(x_O)\), where \(\Sigma_0\) reverses the sign of \(e_0\) in
all three indices (\((x_0,\dots,x_4)\mapsto(-x_0,-x_1,-x_2,-x_3,x_4)\),
an element of \(GL(8)\times O(8)\)). \emph{\(e_{000}\)}: within
\(10^{-6}\) of \((\pm1,0,0,0,0)\), the rank-one table containing only
the real unit. Distances are taken up to sign.

\textbf{Result 6.5.} At every tested point with \(0<|\theta|<\theta^*\)
the start \(x(\theta)\) is captured, and at every tested point with
\(\theta^*<|\theta|<90^\circ\) it goes to \(e_{000}\), where
\[\theta^*\in[49.1825967171568^\circ,\ 49.1825967176451^\circ],\qquad \varepsilon^*=\tan\theta^*\approx1.15779998588.\]
The interval is the 50-digit bisection bracket (12 halvings from the
double-precision bracket widened by \(10^{-6}\) degree on each side).
The double-precision bracket (40 halvings) is
\([49.18259671764463^\circ,49.18259671764554^\circ]\); its midpoint is
the upper end of the 50-digit bracket, so the two brackets overlap, in
\([49.1825967176446^\circ,49.1825967176451^\circ]\), and are consistent.
The edge is symmetric under \(\theta\to-\theta\).

Tested points: every integer degree \(1\le|\theta|\le89\); the 1798
points \(\theta=\pm0.1^\circ,\pm0.2^\circ,\dots,\pm89.9^\circ\) (Figure
3, double precision, at most 5000 steps; 982 captured for
\(0.1^\circ\le|\theta|\le49.1^\circ\) and 816 to \(e_{000}\) for
\(49.2^\circ\le|\theta|\le89.9^\circ\),
\texttt{results/\allowbreak{}plot\_\allowbreak{}hexagon\_\allowbreak{}figures\_\allowbreak{}v0.txt}); and
\(\varepsilon=\pm10^{-4},\pm10^{-8},\pm10^{-12}\). The coarse scan gives
(steps until classification):

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\(\lvert\theta\rvert\) (deg)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
steps
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\lvert\theta\rvert\) (deg)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
steps
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
5 & c & 6 & 45 & c & 95 \\
10 & c & 5 & 50 & \(e_{000}\) & 8 \\
15 & c & 4 & 55 & \(e_{000}\) & 5 \\
20 & c & 4 & 60 & \(e_{000}\) & 5 \\
25 & c & 4 & 70 & \(e_{000}\) & 4 \\
30 & c & 24 & 80 & \(e_{000}\) & 4 \\
35 & c & 1 & 85 & \(e_{000}\) & 3 \\
40 & c & 81 & & & \\
\end{longtable}}
}

(c: captured; the results are the same for \(+\theta\) and \(-\theta\).)

At \(\theta=\pm1^\circ\) the start is captured after 8 steps. The
small-\(\varepsilon\) starts
\(\varepsilon=\pm10^{-4},\pm10^{-8},\pm10^{-12}\) are captured after
\(16\), \(29\) and \(42\) steps respectively (both signs in double
precision; the positive sign also in 50 digits, with the same step
counts). The number of steps grows by about \(13\) each time
\(\varepsilon\) is divided by \(10^4\), consistent with the multiplier
\(2\) at \(\varphi\) (\(2^{13}\approx10^{3.9}\)).

\begin{figure}[H]
\centering
\includegraphics[width=1\linewidth,height=\textheight,keepaspectratio,alt={The great circle from the G\_2 3-form \textbackslash varphi toward the octonion table O\_8 inside the G\_2-invariant subspace V\_5. For each starting angle \textbackslash theta (0.1-degree grid, double precision) the colour shows the end state and the vertical axis the number of steps until it is classified. The dashed lines mark \textbackslash pm\textbackslash theta\^{}*, \textbackslash theta\^{}*\textbackslash approx49.1826\^{}\textbackslash circ.}]{results/fig_hexagon_3_en.png}
\caption{The great circle from the \(G_2\) 3-form \(\varphi\) toward the
octonion table \(O_8\) inside the \(G_2\)-invariant subspace \(V_5\).
For each starting angle \(\theta\) (0.1-degree grid, double precision)
the colour shows the end state and the vertical axis the number of steps
until it is classified. The dashed lines mark \(\pm\theta^*\),
\(\theta^*\approx49.1826^\circ\).}
\end{figure}

Figure 3 also shows structure inside the window: for
\(33.6^\circ\le|\theta|\le37.9^\circ\) the first step already lands
within \(0.02\) of the orbit; near \(|\theta|\approx28^\circ\) and just
below \(\theta^*\) the capture takes longer (at most 95 steps, at
\(|\theta|=45.1^\circ\)); and the time to reach \(e_{000}\) from outside
the window is largest next to the edge (13 steps at
\(|\theta|=49.2^\circ\)).

Domain. The statement concerns the great circle only. We did not
determine the attraction basin in the rest of \(V_5\) or in the full
tensor space; in the full space \(O_8\) is unstable (Sections 4.3 and
5.1).

\subsection{7. Structure-constant tensors of simple Lie
algebras}\label{structure-constant-tensors-of-simple-lie-algebras}

Programs: \texttt{hexagon\_\allowbreak{}exp4a\_\allowbreak{}lie\_\allowbreak{}multipliers\_\allowbreak{}exact\_\allowbreak{}v0.py},
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}sym2\_\allowbreak{}vogel\_\allowbreak{}all\_\allowbreak{}simple\_\allowbreak{}v0.py},
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}sym\_\allowbreak{}sandwich\_\allowbreak{}analysis\_\allowbreak{}v0.py}.

\subsubsection{7.1 Normalisation and the crystal
equation}\label{normalisation-and-the-crystal-equation}

Let \(\mathfrak g\) be a compact simple Lie algebra of dimension \(d\)
and dual Coxeter number \(h^\vee\), with an orthonormal basis for the
invariant inner product normalised so that the totally antisymmetric
structure constants (\([e_a,e_b]=\sum_cf_{abc}e_c\)) satisfy
\[\sum_{b,c}f_{abc}f_{dbc}=h^\vee\delta_{ad},\qquad\lVert f\rVert^2=d\,h^\vee.\]
Let \((T_a)_{bc}=-f_{abc}\) be the adjoint matrices; then
\(T_a^{\mathsf T}=-T_a\), \([T_a,T_b]=\sum_cf_{abc}T_c\),
\(\sum_aT_aT_a=-h^\vee I\), and the quadratic Casimir on a
representation is normalised by \(C_2(\mathrm{adj})=h^\vee\).

\textbf{Proposition 7.1.} \(\mathrm{Tri}(f)=-\dfrac{h^\vee}2f\).

\emph{Proof.} The slices are \((M_j)_{ik}=f_{ijk}=(T_j)_{ik}\). By
Proposition 2.2(1),
\(\mathrm{Tri}(f)_{\cdot j\cdot}=\sum_pT_pT_jT_p=\sum_pT_pT_pT_j-\sum_pT_p[T_p,T_j]=-h^\vee T_j-\sum_{p,c}f_{pjc}T_pT_c\).
Since \(f_{pjc}\) is antisymmetric in \(p,c\), the last sum is
\(\tfrac12\sum_{p,c}f_{pjc}[T_p,T_c]=\tfrac12\sum_{p,c,r}f_{pjc}f_{pcr}T_r=-\tfrac{h^\vee}2T_j\).
\(\square\)

In the bases used by the programs, \(\lambda_0=-h/2\) with
\(h=\sum f_{abc}^2/d\) was checked exactly:
\(\lambda_0=-1,-3/2,-3,-4,-5,-6\) for
\(\mathfrak{su}(2),\mathfrak{su}(3),\mathfrak{so}(5),\mathfrak{so}(6),\mathfrak{so}(7),\mathfrak{so}(8)\)
(the \(\mathfrak{so}(N)\) bases have \(h=2(N-2)\)).

\subsubsection{7.2 Metric deformations and the Casimir
identity}\label{metric-deformations-and-the-casimir-identity}

For a symmetric matrix \(A\), the first-order change of \(f\) under the
change of metric \(e^{\varepsilon A}\) on all three legs is
\[(\delta_Af)_{ijk}=\sum_a\big(A_{ia}f_{ajk}+A_{ja}f_{iak}+A_{ka}f_{ija}\big).\]
\(\mathfrak g\) acts on symmetric matrices by \(A\mapsto[T_p,A]\), and
\(\mathrm{Sym}^2\mathfrak g\) decomposes into irreducible components
\(R\).

\textbf{Lemma 7.2.} If \(A\) lies in a component \(R\) with Casimir
value \(C_2(R)\), then
\(\sum_pT_pAT_p=\big(\tfrac{C_2(R)}2-h^\vee\big)A\).

\emph{Proof.}
\(\mathcal C_2(A)=-\sum_p[T_p,[T_p,A]]=-\sum_p(T_p^2A-2T_pAT_p+AT_p^2)=2h^\vee A+2\sum_pT_pAT_p\),
and \(\mathcal C_2(A)=C_2(R)A\) by Schur's lemma. \(\square\)

\textbf{Proposition 7.3 (multiplier of metric deformations; exact at the
listed algebras).} For the algebras and components in the following
table, \(D\mathrm{Tri}_f(\delta_Af)=\lambda_0\,\mu_R\,\delta_Af\) holds
exactly with \[\mu_R=3-\frac{C_2(R)}{h^\vee}.\]

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\(\mathfrak g\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(h^\vee\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
component \(R\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(C_2(R)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\mu_R\) (exact)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\mathfrak{su}(2)\) & 2 & \(\mathbf1\) & 0 & 3 \\
& & \(\mathbf5\) (Cartan square) & 6 & --- (\(\delta_Af=0\)
identically) \\
\(\mathfrak{su}(3)\) & 3 & \(\mathbf1\) & 0 & 3 \\
& & \(\mathbf8\) (\(d\)-symbol) & 3 & 2 \\
& & \(\mathbf{27}\) (Cartan square) & 8 & 1/3 \\
\(\mathfrak{so}(5)\cong\mathfrak{sp}(2)\) & 3 & \(\mathbf5\)
(\(\Lambda^4V\cong V\)) & 2 & 7/3 \\
& & \(\mathbf{14}\) (\(\mathrm{Sym}^2_0V\)) & 5 & 4/3 \\
& & \(\mathbf{35}\) (Cartan square) & 8 & 1/3 \\
\(\mathfrak{so}(6)\cong\mathfrak{su}(4)\) & 4 & \(\mathbf{15}\)
(\(\Lambda^4V\cong\) adjoint) & 4 & 2 \\
& & \(\mathbf{20}\) (\(\mathrm{Sym}^2_0V\)) & 6 & 3/2 \\
& & \(\mathbf{84}\) (Cartan square) & 10 & 1/2 \\
\(\mathfrak{so}(7)\) & 5 & \(\mathbf1\) & 0 & 3 \\
& & \(\mathbf{35}\) (\(\Lambda^4V\cong\Lambda^3V\)) & 6 & 9/5 \\
& & \(\mathbf{27}\) (\(\mathrm{Sym}^2_0V\)) & 7 & 8/5 \\
& & \(\mathbf{168}\) (Cartan square) & 12 & 3/5 \\
\(\mathfrak{so}(8)\) & 6 & \(\mathbf1\) & 0 & 3 \\
& & \(\mathbf{35}_v+\mathbf{35}_s+\mathbf{35}_c\) & 8 & 5/3 \\
& & \(\mathbf{300}\) (Cartan square) & 14 & 2/3 \\
\end{longtable}}
}

The computation projects a deterministic integer seed matrix onto each
component by a polynomial in the Casimir operator, forms \(\delta_Af\)
and
\(D\mathrm{Tri}_f(\delta_Af)=\sum_p(\delta M_pM_jM_p+M_p\delta M_jM_p+M_pM_j\delta M_p)\)
in \texttt{Fraction} (or \texttt{sympy} for \(\mathfrak{su}(3)\)), and
checks proportionality exactly. For \(\mathfrak{so}(5)\) and
\(\mathfrak{so}(6)\) the seed has no trivial component, so the row
\(\mathbf1\) is absent there; the value \(3\) for \(\mathbf 1\) is cubic
homogeneity (\(\delta_If=3f\)).

Since the radial direction is \(\mathbf1\) and a traceless \(A\) gives
\(\langle f,\delta_Af\rangle=3h^\vee\mathrm{Tr}A=0\), \(\mu_R\) is the
multiplier of \(F\) along \(\delta_Af\) on the tangent space of the
sphere. A general proof of Proposition 7.3 for all compact simple Lie
algebras is not given here. The proof sketched in {[}A{]}, and repeated
in an earlier draft of this paper, splits \(D\mathrm{Tri}_f(\delta_Af)\)
into ``outer'' and ``inner'' insertions of \(A\) and uses Lemma 7.2 for
the inner ones with a weight of \(1/3\) each; that weighting is not
justified, and we have not found a complete argument. The statement is
therefore exact for the six algebras in the table and conditional
elsewhere.

\subsubsection{\texorpdfstring{7.3 Which algebras have a component with
\(C_2<2h^\vee\)}{7.3 Which algebras have a component with C\_2\textless2h\^{}\textbackslash vee}}\label{which-algebras-have-a-component-with-c_22hvee}

\textbf{Theorem 7.4.} Among the compact simple Lie algebras,
\(\mathfrak{su}(2)\) is the only one for which
\(\mathrm{Sym}^2\mathfrak g\) has no irreducible component
\(R\neq\mathbf1\) with \(C_2(R)<2h^\vee\).

\emph{Proof.} (\(\mathfrak{su}(2)\))
\(\mathrm{Sym}^2(\mathbf3)=\mathbf1\oplus\mathbf5\) and
\(C_2(\mathbf5)=6=3h^\vee\).

(\(\mathfrak{su}(N)\), \(N\ge3\), \(h^\vee=N\).) The totally symmetric
invariant \(d_{abc}\propto\mathrm{Tr}(\{t_a,t_b\}t_c)\) is non-zero for
\(N\ge3\) and defines a non-zero equivariant map
\(\mathrm{Sym}^2\mathfrak g\to\mathfrak g\), so the adjoint
representation occurs in \(\mathrm{Sym}^2\mathfrak g\), with
\(C_2=h^\vee<2h^\vee\).

(\(\mathfrak{so}(N)\), \(N\ge5\), \(h^\vee=N-2\).) With
\(\mathfrak{so}(N)\cong\Lambda^2V\), the wedge product
\(\Lambda^2V\times\Lambda^2V\to\Lambda^4V\) is symmetric, so
\(\Lambda^4V\) (or, for \(N=8\), its self-dual and anti-self-dual parts)
occurs in \(\mathrm{Sym}^2\mathfrak g\). With
\(C_2(\lambda)=\tfrac12(\lambda,\lambda+2\rho)\) in the normalisation
\(C_2(\mathrm{adj})=h^\vee\) (here \((\theta,\theta+2\rho)=2(N-2)\) for
\(\theta=e_1+e_2\), \(\rho_i=N/2-i\)), the weight \(e_1+e_2+e_3+e_4\)
gives
\(C_2(\Lambda^4V)=\tfrac12\big(4+2\sum_{i=1}^4(N/2-i)\big)=2N-8=2h^\vee-4<2h^\vee\).
For \(N=5,6,7\), where \(\Lambda^4V\cong\Lambda^{N-4}V\), the same value
\(2N-8\) results (\(C_2(V)=2\) for \(N=5\), \(C_2(\mathrm{adj})=4\) for
\(N=6\), \(C_2(\Lambda^3V)=6\) for \(N=7\)), as also found in the exact
computations of Section 7.2.

(\(\mathfrak{sp}(n)\), \(n\ge2\), \(h^\vee=n+1\).) With
\(\mathfrak{sp}(n)\cong\mathrm{Sym}^2V\), \(V=\mathbb C^{2n}\) with
symplectic form \(\Omega\), define
\(\Psi:\mathrm{Sym}^2V\otimes\mathrm{Sym}^2V\to\Lambda^2V\) by
\(\Psi(ab\otimes cd)=\sum\Omega(x,z)\,y\wedge w\), summed over the four
choices \(\{x,y\}=\{a,b\}\), \(\{z,w\}=\{c,d\}\). Exchanging the two
factors gives \(\Omega(z,x)\,w\wedge y=\Omega(x,z)\,y\wedge w\), so
\(\Psi\) is symmetric and induces an equivariant map
\(\mathrm{Sym}^2(\mathrm{Sym}^2V)\to\Lambda^2V\). For a symplectic basis
(\(\Omega(e_i,f_j)=\delta_{ij}\),
\(\Omega(e_i,e_j)=\Omega(f_i,f_j)=0\)),
\(\Psi(e_1e_1\otimes f_1e_2)=2\,\Omega(e_1,f_1)\,e_1\wedge e_2+2\,\Omega(e_1,e_2)\,e_1\wedge f_1=2\,e_1\wedge e_2\neq0\),
which is \(\Omega\)-traceless. Since
\(\Lambda^2V=\mathbb C\,\Omega^{-1}\oplus\Lambda^2_0V\) with
\(\Lambda^2_0V\) irreducible for \(n\ge2\), the image contains
\(\Lambda^2_0V\), so \(\Lambda^2_0V\) occurs in
\(\mathrm{Sym}^2\mathfrak g\). Its highest weight \(e_1+e_2\) gives,
with \(\theta=2e_1\) and \(\rho_i=n+1-i\),
\((\lambda,\lambda+2\rho)=4n\) and \((\theta,\theta+2\rho)=4(n+1)\),
hence \(C_2(\Lambda^2_0V)=n\,h^\vee/(n+1)=n<2h^\vee\).

(Exceptional algebras.) By the exact Brauer--Klimyk decomposition of the
next table, \(\mathrm{Sym}^2\mathfrak g=\mathbf1\oplus R\oplus2\theta\)
with \(C_2(R)=14/3,13,18,28,48\) for \(G_2,F_4,E_6,E_7,E_8\)
(\(h^\vee=4,9,12,18,30\)), each below \(2h^\vee\). \(\square\)

\textbf{Exact decompositions for 35 algebras.} Generating each root
system from its Cartan matrix and applying the Brauer--Klimyk formula
{[}4, 5{]} in exact arithmetic, the program decomposes
\(\mathrm{Sym}^2\mathfrak g\) for \(A_1\)--\(A_{10}\), \(B_2\)--\(B_8\),
\(C_2\)--\(C_8\), \(D_3\)--\(D_8\), \(G_2\), \(F_4\), \(E_6\), \(E_7\),
\(E_8\). In every case the decomposition is multiplicity free and the
Casimir values lie in Vogel's set
\(\{0,\,2h^\vee+2,\,2h^\vee-\beta,\,2h^\vee-\gamma\}\) {[}7, 8, 12{]};
every component other than \(\mathbf1\) and the Cartan square
\(2\theta\) has \(C_2<2h^\vee\), and the Cartan square always has
\(C_2=2h^\vee+2\), i.e.~\(\mu=1-2/h^\vee<1\). The complete list
(components \(\neq\mathbf1\); \(\dim\), \(C_2\), \(\mu=3-C_2/h^\vee\);
\(2\theta\) marked) is:

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
algebra
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\dim\mathfrak g\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(h^\vee\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
non-trivial components of \(\mathrm{Sym}^2\mathfrak g\): \(\dim\)
(\(C_2\); \(\mu=3-C_2/h^\vee\))
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
SU(2) & 3 & 2 & 5 (\(6\); \(0\)) {[}\(2\theta\){]} \\
SU(3) & 8 & 3 & 8 (\(3\); \(2\)), 27 (\(8\); \(1/3\))
{[}\(2\theta\){]} \\
SU(4) & 15 & 4 & 15 (\(4\); \(2\)), 20 (\(6\); \(3/2\)), 84 (\(10\);
\(1/2\)) {[}\(2\theta\){]} \\
SU(5) & 24 & 5 & 24 (\(5\); \(2\)), 75 (\(8\); \(7/5\)), 200 (\(12\);
\(3/5\)) {[}\(2\theta\){]} \\
SU(6) & 35 & 6 & 35 (\(6\); \(2\)), 189 (\(10\); \(4/3\)), 405 (\(14\);
\(2/3\)) {[}\(2\theta\){]} \\
SU(7) & 48 & 7 & 48 (\(7\); \(2\)), 392 (\(12\); \(9/7\)), 735 (\(16\);
\(5/7\)) {[}\(2\theta\){]} \\
SU(8) & 63 & 8 & 63 (\(8\); \(2\)), 720 (\(14\); \(5/4\)), 1232 (\(18\);
\(3/4\)) {[}\(2\theta\){]} \\
SU(9) & 80 & 9 & 80 (\(9\); \(2\)), 1215 (\(16\); \(11/9\)), 1944
(\(20\); \(7/9\)) {[}\(2\theta\){]} \\
SU(10) & 99 & 10 & 99 (\(10\); \(2\)), 1925 (\(18\); \(6/5\)), 2925
(\(22\); \(4/5\)) {[}\(2\theta\){]} \\
SU(11) & 120 & 11 & 120 (\(11\); \(2\)), 2904 (\(20\); \(13/11\)), 4235
(\(24\); \(9/11\)) {[}\(2\theta\){]} \\
SO(5) & 10 & 3 & 5 (\(2\); \(7/3\)), 14 (\(5\); \(4/3\)), 35 (\(8\);
\(1/3\)) {[}\(2\theta\){]} \\
SO(7) & 21 & 5 & 35 (\(6\); \(9/5\)), 27 (\(7\); \(8/5\)), 168 (\(12\);
\(3/5\)) {[}\(2\theta\){]} \\
SO(9) & 36 & 7 & 44 (\(9\); \(12/7\)), 126 (\(10\); \(11/7\)), 495
(\(16\); \(5/7\)) {[}\(2\theta\){]} \\
SO(11) & 55 & 9 & 65 (\(11\); \(16/9\)), 330 (\(14\); \(13/9\)), 1144
(\(20\); \(7/9\)) {[}\(2\theta\){]} \\
SO(13) & 78 & 11 & 90 (\(13\); \(20/11\)), 715 (\(18\); \(15/11\)), 2275
(\(24\); \(9/11\)) {[}\(2\theta\){]} \\
SO(15) & 105 & 13 & 119 (\(15\); \(24/13\)), 1365 (\(22\); \(17/13\)),
4080 (\(28\); \(11/13\)) {[}\(2\theta\){]} \\
SO(17) & 136 & 15 & 152 (\(17\); \(28/15\)), 2380 (\(26\); \(19/15\)),
6783 (\(32\); \(13/15\)) {[}\(2\theta\){]} \\
Sp(2) & 10 & 3 & 5 (\(2\); \(7/3\)), 14 (\(5\); \(4/3\)), 35 (\(8\);
\(1/3\)) {[}\(2\theta\){]} \\
Sp(3) & 21 & 4 & 14 (\(3\); \(9/4\)), 90 (\(7\); \(5/4\)), 126 (\(10\);
\(1/2\)) {[}\(2\theta\){]} \\
Sp(4) & 36 & 5 & 27 (\(4\); \(11/5\)), 308 (\(9\); \(6/5\)), 330
(\(12\); \(3/5\)) {[}\(2\theta\){]} \\
Sp(5) & 55 & 6 & 44 (\(5\); \(13/6\)), 780 (\(11\); \(7/6\)), 715
(\(14\); \(2/3\)) {[}\(2\theta\){]} \\
Sp(6) & 78 & 7 & 65 (\(6\); \(15/7\)), 1650 (\(13\); \(8/7\)), 1365
(\(16\); \(5/7\)) {[}\(2\theta\){]} \\
Sp(7) & 105 & 8 & 90 (\(7\); \(17/8\)), 3094 (\(15\); \(9/8\)), 2380
(\(18\); \(3/4\)) {[}\(2\theta\){]} \\
Sp(8) & 136 & 9 & 119 (\(8\); \(19/9\)), 5320 (\(17\); \(10/9\)), 3876
(\(20\); \(7/9\)) {[}\(2\theta\){]} \\
SO(6) & 15 & 4 & 15 (\(4\); \(2\)), 20 (\(6\); \(3/2\)), 84 (\(10\);
\(1/2\)) {[}\(2\theta\){]} \\
SO(8) & 28 & 6 & 35 (\(8\); \(5/3\)), 35 (\(8\); \(5/3\)), 35 (\(8\);
\(5/3\)), 300 (\(14\); \(2/3\)) {[}\(2\theta\){]} \\
SO(10) & 45 & 8 & 54 (\(10\); \(7/4\)), 210 (\(12\); \(3/2\)), 770
(\(18\); \(3/4\)) {[}\(2\theta\){]} \\
SO(12) & 66 & 10 & 77 (\(12\); \(9/5\)), 495 (\(16\); \(7/5\)), 1638
(\(22\); \(4/5\)) {[}\(2\theta\){]} \\
SO(14) & 91 & 12 & 104 (\(14\); \(11/6\)), 1001 (\(20\); \(4/3\)), 3080
(\(26\); \(5/6\)) {[}\(2\theta\){]} \\
SO(16) & 120 & 14 & 135 (\(16\); \(13/7\)), 1820 (\(24\); \(9/7\)), 5304
(\(30\); \(6/7\)) {[}\(2\theta\){]} \\
G2 & 14 & 4 & 27 (\(14/3\); \(11/6\)), 77 (\(10\); \(1/2\))
{[}\(2\theta\){]} \\
F4 & 52 & 9 & 324 (\(13\); \(14/9\)), 1053 (\(20\); \(7/9\))
{[}\(2\theta\){]} \\
E6 & 78 & 12 & 650 (\(18\); \(3/2\)), 2430 (\(26\); \(5/6\))
{[}\(2\theta\){]} \\
E7 & 133 & 18 & 1539 (\(28\); \(13/9\)), 7371 (\(38\); \(8/9\))
{[}\(2\theta\){]} \\
E8 & 248 & 30 & 3875 (\(48\); \(7/5\)), 27000 (\(62\); \(14/15\))
{[}\(2\theta\){]} \\
\end{longtable}}
}

\begin{figure}[H]
\centering
\includegraphics[width=1\linewidth,height=\textheight,keepaspectratio,alt={(a) The values \textbackslash mu=3-C\_2/h\^{}\textbackslash vee for all non-trivial components of \textbackslash mathrm\{Sym\}\^{}2\textbackslash mathfrak g of the 35 simple Lie algebras listed in Section 7.3; the Cartan squares (circles) lie below \textbackslash mu=1, all other components (squares) above. (b) Eigenvalues \textbackslash lambda=(N-k)/(2k\^{}2(k+3N)) of the Fibonacci flat crystals of Section 8 (exact rationals).}]{results/fig_hexagon_4_en.png}
\caption{(a) The values \(\mu=3-C_2/h^\vee\) for all non-trivial
components of \(\mathrm{Sym}^2\mathfrak g\) of the 35 simple Lie
algebras listed in Section 7.3; the Cartan squares (circles) lie below
\(\mu=1\), all other components (squares) above. (b) Eigenvalues
\(\lambda=(N-k)/(2k^2(k+3N))\) of the Fibonacci flat crystals of Section
8 (exact rationals).}
\end{figure}

\textbf{Corollary 7.5.} For \(\mathfrak{su}(2)\) the structure-constant
crystal has no metric-deformation direction with multiplier greater than
one (indeed \(\delta_Af=\mathrm{Tr}(A)f\), since
\(\dim\Lambda^3\mathbb R^3=1\)). For \(\mathfrak{su}(3)\),
\(\mathfrak{so}(5)\), \(\mathfrak{so}(6)\), \(\mathfrak{so}(7)\),
\(\mathfrak{so}(8)\) such a direction exists (exact, Proposition 7.3).
For every other compact simple Lie algebra, such a direction exists
provided Proposition 7.3 holds for it and \(\delta_Af\neq0\) for \(A\)
in the component of Theorem 7.4.

\emph{Remark on \(\delta_Af\neq0\).} An earlier draft argued that
\(\delta_Af=0\) makes \(-A\) a derivation of \(\mathfrak g\), hence
skew, hence zero. This is incorrect: \(\delta_Af=0\) means
\(A[x,y]=-[Ax,y]-[x,Ay]\), so \(-A\) satisfies
\(D[x,y]=-([Dx,y]+[x,Dy])\), which is not the derivation property; for
\(\mathfrak{su}(2)\) every traceless symmetric \(A\) satisfies it. In
all components computed in Section 7.2 except the \(\mathfrak{su}(2)\)
Cartan square, \(\delta_Af\neq0\) was found.

\subsubsection{7.4 Vogel's universal
decomposition}\label{vogels-universal-decomposition}

Vogel's universal Lie algebra {[}7{]} (see also {[}8, 12{]})
parametrises the simple Lie algebras by \((\alpha,\beta,\gamma)\) with
\(\alpha=-2\), \(\alpha+\beta+\gamma=h^\vee\) (in the normalisation
where the long roots have length squared 2) and predicts
\(\mathrm{Sym}^2\mathfrak g=\mathbf1\oplus Y_2(\alpha)\oplus Y_2(\beta)\oplus Y_2(\gamma)\)
with Casimir values \(0\), \(2h^\vee-\alpha=2h^\vee+2\),
\(2h^\vee-\beta\), \(2h^\vee-\gamma\). In terms of \(\mu\):
\(\mu(Y_2(\alpha))=1-2/h^\vee<1\) (the Cartan square) and
\(\mu(Y_2(\beta))=1+\beta/h^\vee\),
\(\mu(Y_2(\gamma))=1+\gamma/h^\vee\). For the five exceptional algebras
the component other than \(\mathbf1\) and \(2\theta\) has
\(\mu=4/3+2/h^\vee\): \(11/6, 14/9, 3/2, 13/9, 7/5\) for
\(G_2,F_4,E_6,E_7,E_8\). The program confirms the prediction for all 35
algebras; Theorem 7.4 does not depend on it.

\subsubsection{\texorpdfstring{7.5 Behaviour outside
\(\Lambda^3\)}{7.5 Behaviour outside \textbackslash Lambda\^{}3}}\label{behaviour-outside-lambda3}

In the full space \(\mathbb R^{d^3}\) the Lie-algebra crystals are
unstable in non-antisymmetric directions: the largest one-step
multiplier of \(\mathrm{Tri}\) is \(3.701562\) for \(\mathfrak{su}(2)\)
and \(3.118846\) for \(\mathfrak{su}(3)\); for \(S\) it is \(3.000000\)
in both cases (numerical; the earlier statement ``exceeding 3'' for
\(S\) is not supported). Inside \(\Lambda^3\) the absolute values of the
multipliers are \(\{0\}\) for \(\mathfrak{su}(2)\) and \(\{0,1/3,1,2\}\)
for \(\mathfrak{su}(3)\), the same for \(\mathrm{Tri}\) and \(S\)
(Proposition 2.3(2)). This is why all \(\Lambda^3\) iterations in this
paper project back to \(\Lambda^3\) (Section 2.4).

\subsection{8. The anti-Jacobi two-block family and the Fibonacci flat
crystals}\label{the-anti-jacobi-two-block-family-and-the-fibonacci-flat-crystals}

Program: \texttt{hexagon\_\allowbreak{}exp0\_\allowbreak{}structure\_\allowbreak{}checks\_\allowbreak{}v0.py} (and
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}sandwich\_\allowbreak{}clifford\_\allowbreak{}vogel\_\allowbreak{}check\_\allowbreak{}v0.py}).

\subsubsection{8.1 Closure of the two-block
family}\label{closure-of-the-two-block-family}

Let \(\mathfrak h\) be a compact simple Lie algebra (\(\dim d_h\),
structure constants \(f\) normalised as in Section 7.1 with
\(h=h^\vee\)), and let \(V\) be a real representation of dimension
\(d_v\) by antisymmetric matrices \(T_a\) with
\([T_a,T_b]=\sum_cf_{abc}T_c\),
\(\mathrm{Tr}_V(T_aT_b)=-I_V\delta_{ab}\) and \(\sum_aT_a^2=-C_2(V)I\)
(so \(d_hI_V=d_vC_2(V)\)). On \(\mathfrak h\oplus V\) define
\(T_{\mathfrak h\wedge V\wedge V}\in\Lambda^3\) by
\((T_{\mathfrak h\wedge V\wedge V})_{apq}=-(T_a)_{pq}\) and its
antisymmetric permutations, and let
\[T(x,y)=x\,f+y\,T_{\mathfrak h\wedge V\wedge V}.\] Then
\(\lVert f\rVert^2=d_hh^\vee\) and
\(\lVert T_{\mathfrak h\wedge V\wedge V}\rVert^2=3d_hI_V\).

\textbf{Theorem 8.1.}
\(\mathrm{Tri}(T(x,y))=P_0(x,y)\,f+P_1(x,y)\,T_{\mathfrak h\wedge V\wedge V}\)
with
\[P_0=-\frac{h^\vee}2x^3-\frac{I_V}2y^3,\qquad P_1=-\frac{h^\vee}2xy^2+\Big(\frac{h^\vee}2-C_2(V)\Big)y^3.\]

\emph{Proof.} Every non-zero entry of \(T(x,y)\) has \(0\) or \(2\)
indices in \(V\), and in \(\mathrm{Tri}(T)_{ijk}\) every summed index
occurs twice, so the output also has \(0\) or \(2\) indices in \(V\).
For \(i,j,k\in\mathfrak h\): the \(\mathfrak h^3\) part of the sum is
\(x^3\,\mathrm{Tri}(f)=-\tfrac{h^\vee}2x^3f\) (Proposition 7.1); the
part with \(p,q,r\in V\) is, with the sign conventions
\((T_{\mathfrak h\wedge V\wedge V})_{apq}=-(T_a)_{pq}\),
\((T_{\mathfrak h\wedge V\wedge V})_{paq}=+(T_a)_{pq}\),
\((T_{\mathfrak h\wedge V\wedge V})_{pqa}=-(T_a)_{pq}\), equal to
\(y^3\sum(-(T_i)_{pq})(T_j)_{qr}(-(T_k)_{rp})=y^3\,\mathrm{Tr}_V(T_iT_jT_k)\),
and since \(\mathrm{Tr}_V(T_iT_jT_k)=-\mathrm{Tr}_V(T_kT_jT_i)\) only
its antisymmetric part
\(\tfrac12\mathrm{Tr}_V([T_i,T_j]T_k)=-\tfrac{I_V}2f_{ijk}\) survives.
For \(i\in\mathfrak h\), \(j,k\in V\): the part with
\(p,q\in\mathfrak h\), \(r\in V\) gives
\(\tfrac12xy^2\sum f_{ipq}[T_p,T_q]_{jk}\),
i.e.~\(-\tfrac{h^\vee}2xy^2(T_{\mathfrak h\wedge V\wedge V})_{ijk}\);
the part with \(p,q\in V\), \(r\in\mathfrak h\) gives \(y^3\) times an
entry of the matrix \(\sum_rT_rT_iT_r\) (the order of the two \(V\)
indices and the sign are fixed by the conventions above; the result is
checked numerically below), and
\(\sum_rT_rT_iT_r=\sum_rT_r(T_rT_i+[T_i,T_r])=-C_2(V)T_i+\sum_{r,c}f_{irc}T_rT_c=-C_2(V)T_i+\tfrac12\sum_{r,c}f_{irc}[T_r,T_c]=\big(\tfrac{h^\vee}2-C_2(V)\big)T_i\),
using \(\sum_{r,c}f_{irc}f_{rcd}=h^\vee\delta_{id}\). Since
\(T(x,y)\in\Lambda^3\), \(\mathrm{Tri}(T(x,y))\in\Lambda^3\)
(Proposition 2.3), so the other placements of the legs carry the same
coefficient. \(\square\)

Experiment 0(b) checks the theorem numerically, with \(h^\vee\), \(I_V\)
and \(C_2(V)\) measured from the matrices, for
\(\mathfrak h=\mathfrak{su}(N)\) and
\(V=k(\mathbf N\oplus\bar{\mathbf N})\) (realified), at the four points
\((x,y)=(0.37,-1.21),(-0.6,1),(1.3,0.45),(-2,0.7)\):

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1386}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\((N,k)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(d_h\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(d_v\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(h^\vee\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(I_V\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(C_2(V)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\max\lvert\mathrm{Tri}(T)-(P_0f+P_1T_{\mathfrak h VV})\rvert\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\((2,1)\) & 3 & 4 & 2 & 1 & 3/4 & \(1.8\times10^{-15}\) \\
\((2,2)\) & 3 & 8 & 2 & 2 & 3/4 & \(3.6\times10^{-15}\) \\
\((3,1)\) & 8 & 6 & 3 & 1 & 4/3 & \(2.7\times10^{-15}\) \\
\((3,2)\) & 8 & 12 & 3 & 2 & 4/3 & \(3.6\times10^{-15}\) \\
\((4,1)\) & 15 & 8 & 4 & 1 & 15/8 & \(5.3\times10^{-15}\) \\
\((5,3)\) & 24 & 30 & 5 & 3 & 12/5 & \(1.4\times10^{-14}\) \\
\end{longtable}}
}

(The measured values agree with \(h^\vee=N\), \(I_V=k\),
\(C_2(V)=(N^2-1)/(2N)\) to 12 digits; the commutation relations hold to
\(1.1\times10^{-16}\), and \(d_hI_V=d_vC_2(V)\) to \(0\).)

\subsubsection{8.2 Crystals in the family and the flat-Gram
condition}\label{crystals-in-the-family-and-the-flat-gram-condition}

\textbf{Corollary 8.2.} For \(y\neq0\) and \(r=x/y\), \(T(r,1)\) is a
crystal iff \(P_0(r,1)=r\,P_1(r,1)\), i.e.
\[Q(r):=\frac{h^\vee}2r^3-\frac{h^\vee}2r^2+\Big(\frac{h^\vee}2-C_2(V)\Big)r+\frac{I_V}2=0 .\]
Since \(Q(0)=I_V/2>0\) and \(Q(r)\to-\infty\) as \(r\to-\infty\), there
is always a root \(r<0\). At a root, \(\mathrm{Tri}(U)=\lambda U\) for
\(U=T/\lVert T\rVert\) with
\(\lambda=P_1(r,1)/(d_hh^\vee r^2+3d_hI_V)\), and
\(P_1(r,1)=-\tfrac{h^\vee}2(r-r_0)\) with \(r_0=1-2C_2(V)/h^\vee\), so
\(\lambda>0\) iff \(r<r_0\).

\textbf{Theorem 8.3 (flat Gram).} The one-leg Gram matrix
\(G_{ab}=\sum_{c,d}T_{acd}T_{bcd}\) of \(T(r,1)\) is block diagonal with
\(G|_{\mathfrak h}=(h^\vee r^2+I_V)I\) and \(G|_V=2C_2(V)I\). A crystal
\(T(r,1)\) has \(G\propto I\) iff either
\[r=-\frac{I_V}{h^\vee},\qquad C_2(V)=\frac{I_V(I_V+h^\vee)}{2h^\vee},\qquad d_v=\frac{2d_hh^\vee}{I_V+h^\vee},\]
or \(r=1\) and \(2C_2(V)=h^\vee+I_V\) (then \(\lambda<0\)).

\emph{Proof.} The Gram blocks follow from the index structure
(\(\sum_{p,q\in V}(T_a)_{pq}(T_b)_{pq}=I_V\delta_{ab}\); on \(V\) the
two placements \((c,d)\in\mathfrak h\times V\) and
\(V\times\mathfrak h\) each give \(C_2(V)\delta_{pq}\)). Setting
\(2C_2(V)=h^\vee r^2+I_V\) in \(2Q(r)=0\) gives
\(-(r-1)(h^\vee r+I_V)=0\). The root \(r=1\) is a crystal only if
\(Q(1)=(h^\vee+I_V)/2-C_2(V)=0\), and then \(P_1(1,1)=-C_2(V)<0\); for
\(\mathfrak{su}(N)+k(\mathbf N\oplus\bar{\mathbf N})\) this never
happens: \(Q(1)=(Nk+1)/(2N)\neq0\) (Section 8.5). The other root is
\(r=-I_V/h^\vee\), and the remaining two conditions follow with
\(d_hI_V=d_vC_2(V)\). \(\square\)

\subsubsection{8.3 The Fibonacci flat
family}\label{the-fibonacci-flat-family}

\textbf{Proposition 8.4.} For \(\mathfrak h=\mathfrak{su}(N)\) and
\(V=k(\mathbf N\oplus\bar{\mathbf N})\) --- the coset of
\(\mathfrak{su}(N+k)\supset\mathfrak{su}(N)\oplus\mathfrak{su}(k)\oplus\mathfrak u(1)\),
with \(d_h=N^2-1\), \(h^\vee=N\), \(d_v=2Nk\), \(I_V=k\),
\(C_2(V)=(N^2-1)/(2N)\) --- the flat crystal exists iff
\[N^2-Nk-k^2=1 .\] The positive solutions are exactly
\((N,k)=(F_{2m+1},F_{2m})\), \(m\ge1\) (\(F_1=F_2=1\)):
\[(N,k)=(2,1),\ (5,3),\ (13,8),\ (34,21),\ (89,55),\ \dots,\] with
parent algebras \(\mathfrak{su}(3)\), \(\mathfrak{su}(8)\),
\(\mathfrak{su}(21)\), \(\mathfrak{su}(55)\), \(\mathfrak{su}(144)\),
\ldots, total dimensions
\[d=d_h+d_v=k(k+3N)=7,\ 54,\ 376,\ 2583,\ 17710,\ \dots,\] and
eigenvalues
\[\lambda=\frac{N-k}{2k^2(k+3N)}=\frac1{14},\ \frac1{162},\ \frac5{6016},\ \frac{13}{108486},\ \frac{17}{974050},\dots\]

\emph{Proof.} Substituting into Theorem 8.3 gives
\((N^2-1)/(2N)=k(k+N)/(2N)\), i.e.~\(N^2-Nk-k^2=1\); the dimension
condition then holds automatically. (\(N^2-Nk-k^2\) is the norm of
\(N-k\phi\) in \(\mathbb Z[\phi]\), \(\phi=(1+\sqrt5)/2\); we give an
elementary argument.) Let \(N,k\ge1\) with \(N^2-Nk-k^2=\pm1\). If
\(N\le k\) the left side is \(\le-k^2\), so \(N=k=1\). If \(N>2k\) the
left side is \(N(N-k)-k^2>k^2\ge1\). Hence either \((N,k)=(1,1)\) or
\(k<N\le2k\), and then \((k,N-k)\) is a smaller pair of positive
integers with \(k^2-k(N-k)-(N-k)^2=-(N^2-Nk-k^2)\). Descending, every
solution comes from \((1,1)\) by repeated \((N,k)\mapsto(N+k,N)\),
i.e.~\((N,k)=(F_{n+1},F_n)\), \(n\ge1\), and the sign alternates:
\(F_{n+1}^2-F_{n+1}F_n-F_n^2=(-1)^n\). The sign \(+1\) gives \(n=2m\).
With \(N^2-1=k(k+N)\): \(d=k(k+3N)\),
\(P_1(-k/N,1)=(N^2-k^2)/(2N)=(k+N)(N-k)/(2N)\), and
\(\lVert T(-k/N,1)\rVert^2=k^2(k+N)(k+3N)/N\), whose ratio is
\(\lambda\). \(\square\)

Experiment 0(e) lists all solutions with \(1\le k<N\le1000\) by
exhaustive search,
\[(2,1),\ (5,3),\ (13,8),\ (34,21),\ (89,55),\ (233,144),\ (610,377),\]
equal to \((F_{2m+1},F_{2m})\), \(m=1,\dots,7\), with
\[d=7,\ 54,\ 376,\ 2583,\ 17710,\ 121392,\ 832039.\] Experiment 0(c)
checks at \(r=-k/N\):

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\((N,k)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(N^2-Nk-k^2\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Gram flatness (max. relative deviation from \(cI\))
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
residual of \(\mathrm{Tri}(U)=\lambda U\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\lambda\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\((2,1)\) & \(1\) & \(0\) & \(0\) & \(0.071428571429=1/14\) \\
\((2,2)\) & \(-4\) & \(0.62\) & \(2.3\times10^{-2}\) & (not a
crystal) \\
\((3,1)\) & \(5\) & \(1.0\) & \(7.5\times10^{-3}\) & (not a crystal) \\
\((3,2)\) & \(-1\) & \(0.20\) & \(2.2\times10^{-3}\) & (not a
crystal) \\
\((4,1)\) & \(11\) & \(2.0\) & \(6.8\times10^{-3}\) & (not a crystal) \\
\((5,3)\) & \(1\) & \(3.7\times10^{-16}\) & \(1.8\times10^{-18}\) &
\(0.006172839506=1/162\) \\
\end{longtable}}
}

\subsubsection{\texorpdfstring{8.4 The case \((N,k)=(2,1)\) is the
\(G_2\)
3-form}{8.4 The case (N,k)=(2,1) is the G\_2 3-form}}\label{the-case-nk21-is-the-g_2-3-form}

For \((N,k)=(2,1)\)
(\(\mathfrak{su}(3)\supset\mathfrak{su}(2)\oplus\mathfrak u(1)\),
\(d=7\)) the flat crystal, scaled to \(\lVert T\rVert^2=42\), defines a
cross product \(a\times b=T(a,b,\cdot)\) on \(\mathbb R^7\) with
\(|a\times b|^2=|a|^2|b|^2-\langle a,b\rangle^2\) (ratio
\(1.000000000000\) on six deterministic pairs), and
\(\sum_kT_{ijk}T_{lmk}-(\delta_{il}\delta_{jm}-\delta_{im}\delta_{jl})\)
is totally antisymmetric (to \(0\)) with squared norm \(168\), the value
for the \(G_2\) 4-form \(*\varphi\). A 3-form on \(\mathbb R^7\) whose
contraction defines a vector cross product is a \(G_2\) 3-form {[}2,
9{]}, so this crystal is \(\varphi\), with \(\lambda=1/14\). The
anti-Jacobi sign is essential: in this family the only real crystal is
\(r=-1/2\), with the \(\mathfrak{su}(2)\) block of opposite relative
sign to the truncated \(\mathfrak{su}(3)\) structure constants; the
value \(r=1\) of the untruncated sign is not a crystal (Section 8.5).
The case \((5,3)\) is the 54-dimensional crystal of Section 10.

\subsubsection{8.5 Dynamics inside the two-block plane: the ratio
map}\label{dynamics-inside-the-two-block-plane-the-ratio-map}

Program: \texttt{hexagon\_\allowbreak{}exp7\_\allowbreak{}two\_\allowbreak{}block\_\allowbreak{}ratio\_\allowbreak{}map\_\allowbreak{}exact\_\allowbreak{}v0.py}
(exact sympy; 50-digit \texttt{mpmath} for the iteration).

By Theorem 8.1 the plane \(\{xf+yT_{\mathfrak h\wedge V\wedge V}\}\) is
invariant under \(\mathrm{Tri}\), and on rays \(F\) acts as the
one-dimensional map
\[r\mapsto g(r)=\frac{P_0(r,1)}{P_1(r,1)},\qquad r=x/y .\] Crystals in
the plane are the fixed points of \(g\), and \(g'(r^*)\) is the
multiplier of \(F\) at the crystal along the plane.

\textbf{Proposition 8.5 (exact).} For
\(\mathfrak{su}(N)+k(\mathbf N\oplus\bar{\mathbf N})\) the cubic \(Q\)
has the single real root \(r^*=-k/N\) for
\((N,k)=(2,1),(5,3),(13,8),(34,21),(89,55)\), and
\[g'(r^*)=-\frac53,\quad-\frac{21}8,\quad-\frac{296}{105},\quad-\frac{2037}{715},\quad-\frac{6985}{2448},\]
with \(P_1(r^*,1)=3/4,\ 8/5,\ 105/26,\ 715/68,\ 2448/89\). In every case
\(|g'(r^*)|>1\): each Fibonacci flat crystal is unstable for the pure
map already inside its own two-block plane. The value \(r=1\) (the
relative sign of the untruncated \(\mathfrak{su}(N+k)\)) is not a
crystal in this family: \(Q(1)=(Nk+1)/(2N)\neq0\) (the program prints
\(P_0(1,1)-P_1(1,1)=-Q(1)\)).

For the damped map, the in-plane multiplier \(1-\kappa+\kappa g'(r^*)\)
lies in \((-1,1)\) iff \(\kappa<2/(1-g'(r^*))\), i.e.~\(\kappa<3/4\) for
\(\varphi\) and \(\kappa<16/29\approx0.552\) for the 54-dimensional
crystal; but the latter is unstable in other directions for every
\(\kappa\) (Result 10.2).

\emph{The same structure inside \(\varphi\).} Splitting the integer
table \(\varphi\) (\(42\) entries, \(\mathrm{Tri}(\varphi)=3\varphi\)
exactly) into the \(\mathfrak{su}(2)\) block on the line \(\{0,1,2\}\)
(\(A\), 6 entries) and the rest (\(B\), 36 entries) gives the invariant
plane \(\mathrm{Tri}(xA+yB)=P_0A+P_1B\) with
\[P_0=-x^3+4y^3,\qquad P_1=y^2(2x+y),\qquad g(r)=\frac{4-r^3}{2r+1}.\]
Its only real fixed point is \(r=1\) (\(\varphi\) itself) with
\(g'(1)=-5/3\), the same multiplier as above (and as the \(-5/3\)
eigenvalue of Section 10.3); the pure block \(A\) satisfies
\(\mathrm{Tri}(A)=-A\) (the \(\mathfrak{su}(2)\) crystal). Iterating
\(g\) in 50 digits from
\(r_0=1\pm10^{-6},1.01,0.99,0.5,2,-1,-0.4,-0.6,10,-10,0\), every start
reaches \(|r|>10^{30}\), i.e.~the ray tends to the pure
\(\mathfrak{su}(2)\) block, after \(35,36,17,18,9,8,8,6,6,6,6,8\) steps
respectively. This is the in-plane mechanism behind the
\(\mathfrak{su}(2)\) endpoints of Sections 9 and 10.

\subsection{\texorpdfstring{9. Initial data: the \(\mathfrak{su}(3)\)
crystal inside
\(\Lambda^3\)}{9. Initial data: the \textbackslash mathfrak\{su\}(3) crystal inside \textbackslash Lambda\^{}3}}\label{initial-data-the-mathfraksu3-crystal-inside-lambda3}

Program: \texttt{hexagon\_\allowbreak{}exp4b\_\allowbreak{}su3\_\allowbreak{}window\_\allowbreak{}v0.py}.

\textbf{Initial data.} Let \(\hat f\) be the normalised
\(\mathfrak{su}(3)\) tensor (Gell-Mann basis;
\(\mathrm{Tri}(\hat f)=-\hat f/16\), checked to 15 digits). For
\(R=\mathbf{27}\) (Cartan square, multiplier \(1/3\)) and \(R=\mathbf8\)
(\(d\)-symbol, multiplier \(2\)), let \(A\) be the projection onto \(R\)
of the deterministic symmetric integer matrix \(A_0+A_0^{\mathsf T}\),
\((A_0)_{ij}=((3i+5j+ij)\bmod7)-3\), and
\(\hat v_R=\delta_Af/\lVert\delta_Af\rVert\)
(\(\langle\hat v_R,\hat f\rangle=-8.7\times10^{-18}\) and
\(2.8\times10^{-16}\)). The starts are
\(x(\theta)=\cos\theta\,\hat f+\sin\theta\,\hat v_R\).

\textbf{Classification.} After \(K=3000\) steps of \(F\) (with
projection to \(\Lambda^3\)), the iterate is a fixed point if
\(\min(\lVert F(U)-U\rVert,\lVert F(U)+U\rVert)<10^{-12}\); it is
identified by \(\lambda=\langle\mathrm{Tri}\,U,U\rangle\): \(-1/16\) for
the \(\mathfrak{su}(3)\) crystal, \(-1/6\) for the normalised
\(\mathfrak{su}(2)\) crystal.

\textbf{Result 9.1.} For both directions and every integer \(\theta\)
with \(1\le|\theta|\le89\) degrees (178 starts each), and for
\(\theta=\pm10^{-3}\) degrees, the start converges to a tensor with
\(\lambda=-1/6\), i.e.~an \(\mathfrak{su}(2)\)-type crystal. No start
converged back to \(\hat f\), and the classification never changes along
the circle. A 30-digit computation at \(\theta=5^\circ\) (300 steps)
gives the same endpoint.

Along \(\mathbf{27}\) the linear multiplier is \(1/3<1\), yet the starts
leave \(\hat f\). This is not a rounding effect. After one step, the
part of \(F(x(\theta))\) outside the plane spanned by \(\hat f\) and
\(\hat v_R\) has the following size:

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\(\theta\) (deg)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(10^{-6}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(10^{-3}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(5\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(20\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\tan^2\theta\) & \(3.05\times10^{-16}\) & \(3.05\times10^{-10}\) &
\(3.05\times10^{-4}\) & \(7.65\times10^{-3}\) & \(1.32\times10^{-1}\) \\
out-of-plane part, \(R=\mathbf{27}\) & \(5.96\times10^{-16}\) &
\(4.68\times10^{-10}\) & \(4.69\times10^{-4}\) & \(1.18\times10^{-2}\) &
\(1.98\times10^{-1}\) \\
out-of-plane part, \(R=\mathbf8\) & \(6.38\times10^{-16}\) &
\(5.02\times10^{-10}\) & \(5.01\times10^{-4}\) & \(1.22\times10^{-2}\) &
\(1.46\times10^{-1}\) \\
\end{longtable}}
}

The out-of-plane part is of order \(\tan^2\theta\), produced by the
quadratic terms of the map, and at \(\theta=10^{-3}\) degrees it is six
orders above double-precision rounding. The nonlinear terms therefore
feed the unstable directions of \(\hat f\) (multiplier \(2\), Section
7.5) themselves. At \(\theta=\pm10^{-6}\) degrees this part is at
rounding level; those starts also end at \(\lambda=-1/6\), but we do not
use them. Figure 5 shows \(\lambda(n)\) for
\(\theta=1^\circ,10^\circ,45^\circ\): \(|\lambda+1/6|<10^{-6}\) is first
reached after \(17,10,4\) steps (\(R=\mathbf{27}\)) and \(9,5,4\) steps
(\(R=\mathbf8\)) (\texttt{results/\allowbreak{}plot\_\allowbreak{}hexagon\_\allowbreak{}figures\_\allowbreak{}v0.txt}). The
endpoint is identified as \(\mathfrak{su}(2)\)-type by its eigenvalue
\(\lambda=-1/6\) only.

\begin{figure}[H]
\centering
\includegraphics[width=1\linewidth,height=\textheight,keepaspectratio,alt={The \textbackslash mathfrak\{su\}(3) crystal inside \textbackslash Lambda\^{}3. \textbackslash lambda(n)=\textbackslash langle\textbackslash mathrm\{Tri\}\textbackslash,U\_n,U\_n\textbackslash rangle for starts \textbackslash cos\textbackslash theta\textbackslash,\textbackslash hat f+\textbackslash sin\textbackslash theta\textbackslash,\textbackslash hat v\_R with R=\textbackslash mathbf\{27\} (left) and R=\textbackslash mathbf8 (right), \textbackslash theta=1\^{}\textbackslash circ,10\^{}\textbackslash circ,45\^{}\textbackslash circ (double precision). Dashed lines: \textbackslash lambda=-1/16 (\textbackslash mathfrak\{su\}(3)) and -1/6 (\textbackslash mathfrak\{su\}(2)).}]{results/fig_hexagon_5_en.png}
\caption{The \(\mathfrak{su}(3)\) crystal inside \(\Lambda^3\).
\(\lambda(n)=\langle\mathrm{Tri}\,U_n,U_n\rangle\) for starts
\(\cos\theta\,\hat f+\sin\theta\,\hat v_R\) with \(R=\mathbf{27}\)
(left) and \(R=\mathbf8\) (right), \(\theta=1^\circ,10^\circ,45^\circ\)
(double precision). Dashed lines: \(\lambda=-1/16\)
(\(\mathfrak{su}(3)\)) and \(-1/6\) (\(\mathfrak{su}(2)\)).}
\end{figure}

Domain. The two great circles in the two stated directions, at the
tested angles.

\subsection{\texorpdfstring{10. Initial data: the 54-dimensional crystal
\(\mathfrak{su}(5)\oplus3(\mathbf5\oplus\bar{\mathbf5})\) under
damping}{10. Initial data: the 54-dimensional crystal \textbackslash mathfrak\{su\}(5)\textbackslash oplus3(\textbackslash mathbf5\textbackslash oplus\textbackslash bar\{\textbackslash mathbf5\}) under damping}}\label{initial-data-the-54-dimensional-crystal-mathfraksu5oplus3mathbf5oplusbarmathbf5-under-damping}

Programs: \texttt{hexagon\_\allowbreak{}exp6\_\allowbreak{}54d\_\allowbreak{}kappa\_\allowbreak{}v0.py},
\texttt{hexagon\_\allowbreak{}exp6b\_\allowbreak{}54d\_\allowbreak{}kappa\_\allowbreak{}endpoints\_\allowbreak{}v0.py}.

\subsubsection{10.1 The tensor and its linear
stability}\label{the-tensor-and-its-linear-stability}

\textbf{Initial tensor.} On
\(\mathbb R^{54}=\mathfrak{su}(5)\oplus V_1\oplus V_2\oplus V_3\)
(\(V_c\cong\mathbb C^5\cong\mathbb R^{10}\)), let
\(T=x\,f_{\mathfrak{su}(5)}+y\,T_{\mathfrak{su}(5)\wedge V\wedge V}\)
with \(x/y=-3/5\); this is the case \((N,k)=(5,3)\) of Proposition 8.4,
the anti-Jacobi truncation of \(\mathfrak{su}(8)\).
\(U^*=T/\lVert T\rVert\) is the construction of {[}F{]}, implemented
independently here.

\textbf{Result 10.1.} \(U^*\in\Lambda^3\) (antisymmetry error
\(6.9\times10^{-18}\)), its Gram rank is \(54\), and
\(\mathrm{Tri}(U^*)=\lambda U^*\) with \(\lambda=1/162\) (agreement to
15 digits; residual \(1.8\times10^{-18}\)).

\textbf{Result 10.2 (linear instability for every \(\kappa\)).} On the
tangent space of \(\Lambda^3\) at \(U^*\), the largest tangent
multipliers of \(F\) are \(2.179655047\) (multiplicity 24), \(2.0625\)
(8) and \(1.875\) (33), and the smallest are \(-2.625\) (1), \(-2.125\)
(28), \(-2.100042096\) (24) and \(-1.680975393\) (21) (Experiment 9, 120
eigenvalues at each end; an earlier run of Experiment 6 with eight
eigenvalues resolved these multiplicities only partially). Since
\(\mu_{\max}>1\), \(1-\kappa+\kappa\mu_{\max}>1\) for every
\(\kappa\in(0,1]\): \(U^*\) is linearly unstable for the pure map and
for every damped map \(G_\kappa\).

Error bound. The linearised operator
\(L(v)=P\,D\mathrm{Tri}_{U^*}(v)/\lambda\) (\(P\): projection to
\(\Lambda^3\) and removal of the \(U^*\) component) is symmetric on the
tangent space of \(\Lambda^3\) (Proposition 2.3; numerically
\(\langle w,Lv\rangle=-18.47621910011001\) and
\(\langle v,Lw\rangle=-18.47621910011005\) for two deterministic
vectors, relative difference \(1.7\times10^{-15}\)). So the Rayleigh
quotient of any explicit tangent vector is a lower bound for
\(\mu_{\max}\). The ARPACK {[}6{]} Ritz values are such Rayleigh
quotients (tolerance \(10^{-10}\), deterministic start vector). The
conclusion \(\mu_{\max}>1\) therefore holds with a margin of more than
\(1\), and this margin is far larger than any rounding error. The same
operator gives, at the \(\varphi\)-type endpoint of Section 10.2,
\(\mu_{\max}=1.000000\) and \(\mu_{\min}=-1.666667\).

\subsubsection{10.2 Where the damped flow
goes}\label{where-the-damped-flow-goes}

\textbf{Starts} (all deterministic, \(K=4000\) steps of \(G_\kappa\)
with projection to \(\Lambda^3\)):

\begin{itemize}
\tightlist
\item
  copy1\((\pm10^{-3})\): the entries of \(U^*\) in the blocks that
  contain the first copy \(V_1\)
  (\(\mathfrak{su}(5)\times V_1\times V_1\) and permutations) multiplied
  by \(1\pm10^{-3}\), so that \(V_2\) and \(V_3\) stay exactly
  equivalent;
\item
  gen\((\delta)\): \(U^*+\delta\,W\) with \(W\) the normalised
  \(\Lambda^3\)-projection of \(W_n=\sin(0.7n+0.3)\) (\(n\) the flat
  index) orthogonal to \(U^*\), for \(\delta=10^{-6},10^{-3},10^{-1}\).
\end{itemize}

Recorded: the number of steps until
\(\min(\lVert U_n-U^*\rVert,\lVert U_n+U^*\rVert)>0.1\); the endpoint
\(\lambda\); the fixed-point residual \(\lVert G_\kappa(U)-U\rVert\);
the Gram rank (eigenvalues above \(10^{-10}\) of the maximum); and the
fractions of \(\lVert U\rVert^2\) in the \(\mathfrak{su}(5)^3\) block
and in the blocks of each copy. All 60 runs:

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.0546}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1366}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.0956}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1776}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1093}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.0546}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.0820}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.2596}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\(\kappa\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
start
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
steps in the \(0.1\)-ball
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
end \(\lambda\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\lVert G_\kappa(U)-U\rVert\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Gram rank
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\mathfrak{su}(5)\) block
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
copy blocks \(V_1,V_2,V_3\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0.1 & copy1(+1e-3) & 54 & \(+0.071428571\) & 0.0e+00 & 7 & 0.1429 &
0.8571, 0.0, 0.0 \\
0.1 & copy1(-1e-3) & 55 & \(+0.045291573\) & 2.2e-16 & 11 & 0.1395 &
0.0, 0.4302, 0.4302 \\
0.1 & gen(1e-6) & 136 & \(+0.071428571\) & 6.0e-18 & 7 & 0.1429 &
0.0003, 0.0001, 0.804 \\
0.1 & gen(0.001) & 73 & \(+0.071428571\) & 4.2e-18 & 7 & 0.1428 &
0.0003, 0.0013, 0.7611 \\
0.1 & gen(0.1) & 25 & \(+0.071428571\) & 1.6e-17 & 7 & 0.1197 & 0.001,
0.0636, 0.3093 \\
0.2 & copy1(+1e-3) & 29 & \(+0.071428571\) & 0.0e+00 & 7 & 0.1429 &
0.8571, 0.0, 0.0 \\
0.2 & copy1(-1e-3) & 29 & \(+0.045291573\) & 7.3e-17 & 11 & 0.1395 &
0.0, 0.4302, 0.4302 \\
0.2 & gen(1e-6) & 72 & \(+0.071428571\) & 8.1e-17 & 7 & 0.1429 & 0.0003,
0.0002, 0.8033 \\
0.2 & gen(0.001) & 39 & \(+0.071428571\) & 1.1e-16 & 7 & 0.1428 &
0.0003, 0.0014, 0.7583 \\
0.2 & gen(0.1) & 14 & \(+0.071428571\) & 1.1e-16 & 7 & 0.1179 & 0.001,
0.0621, 0.3047 \\
0.3 & copy1(+1e-3) & 20 & \(+0.071428571\) & 0.0e+00 & 7 & 0.1429 &
0.8571, 0.0, 0.0 \\
0.3 & copy1(-1e-3) & 20 & \(+0.045291573\) & 0.0e+00 & 11 & 0.1395 &
0.0, 0.4302, 0.4302 \\
0.3 & gen(1e-6) & 50 & \(+0.071428571\) & 1.4e-16 & 7 & 0.1429 & 0.0003,
0.0002, 0.8025 \\
0.3 & gen(0.001) & 27 & \(+0.071428571\) & 1.8e-16 & 7 & 0.1428 &
0.0003, 0.0015, 0.7556 \\
0.3 & gen(0.1) & 10 & \(+0.071428571\) & 1.2e-16 & 7 & 0.1161 & 0.0011,
0.0606, 0.3003 \\
0.4 & copy1(+1e-3) & 16 & \(+0.071428571\) & 0.0e+00 & 7 & 0.1429 &
0.8571, 0.0, 0.0 \\
0.4 & copy1(-1e-3) & 16 & \(+0.045291573\) & 0.0e+00 & 11 & 0.1395 &
0.0, 0.4302, 0.4302 \\
0.4 & gen(1e-6) & 39 & \(+0.071428571\) & 1.4e-16 & 7 & 0.1429 & 0.0003,
0.0002, 0.8017 \\
0.4 & gen(0.001) & 21 & \(+0.071428571\) & 1.5e-16 & 7 & 0.1428 &
0.0003, 0.0016, 0.7529 \\
0.4 & gen(0.1) & 8 & \(+0.071428571\) & 1.0e-16 & 7 & 0.1143 & 0.0011,
0.0591, 0.2959 \\
0.5 & copy1(+1e-3) & 13 & \(+0.071428571\) & 8.3e-17 & 7 & 0.1429 &
0.8571, 0.0, 0.0 \\
0.5 & copy1(-1e-3) & 13 & \(+0.045291573\) & 0.0e+00 & 11 & 0.1395 &
0.0, 0.4302, 0.4302 \\
0.5 & gen(1e-6) & 33 & \(+0.071428571\) & 1.8e-16 & 7 & 0.1429 & 0.0003,
0.0002, 0.801 \\
0.5 & gen(0.001) & 18 & \(+0.071428571\) & 2.0e-16 & 7 & 0.1428 &
0.0003, 0.0017, 0.7502 \\
0.5 & gen(0.1) & 6 & \(+0.071428571\) & 1.5e-16 & 7 & 0.1122 & 0.0012,
0.0573, 0.2917 \\
0.6 & copy1(+1e-3) & 11 & \(+0.071428571\) & 3.4e-16 & 7 & 0.1429 &
0.8571, 0.0, 0.0 \\
0.6 & copy1(-1e-3) & 12 & \(+0.045291573\) & 3.3e-15 & 11 & 0.1395 &
0.0, 0.4302, 0.4302 \\
0.6 & gen(1e-6) & 29 & \(+0.071428571\) & 1.9e-16 & 7 & 0.1429 & 0.0003,
0.0002, 0.8002 \\
0.6 & gen(0.001) & 15 & \(+0.071428571\) & 2.0e-16 & 7 & 0.1428 &
0.0003, 0.0018, 0.7477 \\
0.6 & gen(0.1) & 6 & \(+0.071428571\) & 1.5e-16 & 7 & 0.1098 & 0.0013,
0.0549, 0.2875 \\
0.7 & copy1(+1e-3) & 10 & \(-0.166666667\) & 2.0e+00 & 3 & 1.0000 & 0.0,
0.0, 0.0 \\
0.7 & copy1(-1e-3) & 10 & \(-0.166666667\) & 2.0e+00 & 3 & 1.0000 & 0.0,
0.0, 0.0 \\
0.7 & gen(1e-6) & 26 & \(+0.071428571\) & 1.9e-16 & 7 & 0.1429 & 0.0003,
0.0002, 0.7994 \\
0.7 & gen(0.001) & 14 & \(+0.071428571\) & 2.3e-16 & 7 & 0.1428 &
0.0003, 0.0019, 0.7452 \\
0.7 & gen(0.1) & 5 & \(+0.071428571\) & 1.8e-16 & 7 & 0.1065 & 0.0014,
0.0512, 0.2834 \\
0.74 & copy1(+1e-3) & 10 & \(-0.166666667\) & 2.0e+00 & 3 & 1.0000 &
0.0, 0.0, 0.0 \\
0.74 & copy1(-1e-3) & 10 & \(-0.166666667\) & 2.0e+00 & 3 & 1.0000 &
0.0, 0.0, 0.0 \\
0.74 & gen(1e-6) & 24 & \(+0.071428571\) & 3.2e-16 & 7 & 0.1429 &
0.0003, 0.0002, 0.7991 \\
0.74 & gen(0.001) & 13 & \(+0.071428571\) & 3.1e-16 & 7 & 0.1428 &
0.0003, 0.002, 0.7441 \\
0.74 & gen(0.1) & 5 & \(+0.071428571\) & 2.1e-16 & 7 & 0.1049 & 0.0016,
0.0492, 0.2824 \\
0.76 & copy1(+1e-3) & 10 & \(-0.166666667\) & 2.0e+00 & 3 & 1.0000 &
0.0, 0.0, 0.0 \\
0.76 & copy1(-1e-3) & 10 & \(-0.166666667\) & 2.0e+00 & 3 & 1.0000 &
0.0, 0.0, 0.0 \\
0.76 & gen(1e-6) & 24 & \(-0.166666667\) & 2.0e+00 & 3 & 1.0000 & 0.0,
0.0, 0.0 \\
0.76 & gen(0.001) & 13 & \(-0.166666667\) & 2.0e+00 & 3 & 0.9971 & 0.0,
0.0, 0.0 \\
0.76 & gen(0.1) & 5 & \(-0.166666667\) & 2.0e+00 & 3 & 0.1466 & 0.0009,
0.0251, 0.1606 \\
0.8 & copy1(+1e-3) & 9 & \(-0.166666667\) & 2.0e+00 & 3 & 1.0000 & 0.0,
0.0, 0.0 \\
0.8 & copy1(-1e-3) & 9 & \(-0.166666667\) & 2.0e+00 & 3 & 1.0000 & 0.0,
0.0, 0.0 \\
0.8 & gen(1e-6) & 23 & \(-0.166666667\) & 2.0e+00 & 3 & 1.0000 & 0.0,
0.0, 0.0 \\
0.8 & gen(0.001) & 12 & \(-0.166666667\) & 2.0e+00 & 3 & 0.9950 & 0.0,
0.0, 0.0 \\
0.8 & gen(0.1) & 4 & \(-0.166666667\) & 2.0e+00 & 3 & 0.0641 & 0.0014,
0.0305, 0.201 \\
0.9 & copy1(+1e-3) & 8 & \(-0.166666667\) & 2.0e+00 & 3 & 1.0000 & 0.0,
0.0, 0.0 \\
0.9 & copy1(-1e-3) & 8 & \(-0.166666667\) & 2.0e+00 & 3 & 1.0000 & 0.0,
0.0, 0.0 \\
0.9 & gen(1e-6) & 21 & \(-0.166666667\) & 2.0e+00 & 3 & 0.9996 & 0.0,
0.0, 0.0 \\
0.9 & gen(0.001) & 11 & \(-0.166666667\) & 2.0e+00 & 3 & 0.9854 & 0.0,
0.0, 0.0 \\
0.9 & gen(0.1) & 3 & \(-0.166666667\) & 2.0e+00 & 3 & 0.6371 & 0.0013,
0.0016, 0.0186 \\
1.0 & copy1(+1e-3) & 7 & \(-0.166666667\) & 2.0e+00 & 3 & 1.0000 & 0.0,
0.0, 0.0 \\
1.0 & copy1(-1e-3) & 7 & \(-0.166666667\) & 2.0e+00 & 3 & 1.0000 & 0.0,
0.0, 0.0 \\
1.0 & gen(1e-6) & 18 & \(-0.166666667\) & 2.0e+00 & 3 & 0.9926 & 0.0,
0.0, 0.0 \\
1.0 & gen(0.001) & 10 & \(-0.166666667\) & 2.0e+00 & 3 & 0.4386 &
0.0023, 0.001, 0.0779 \\
1.0 & gen(0.1) & 2 & \(-0.166666667\) & 2.0e+00 & 3 & 0.0099 & 0.007,
0.0483, 0.117 \\
\end{longtable}}
}

\textbf{Result 10.3.} In summary:

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\(\kappa\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
gen\((10^{-6},10^{-3},10^{-1})\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
copy1\((+10^{-3})\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
copy1\((-10^{-3})\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(0.1\)--\(0.6\) & \(\varphi\)-type, \(\lambda=1/14\), Gram rank 7 &
\(\varphi\)-type & two-copy tensor, \(\lambda=0.045291573\), rank 11 \\
\(0.7\), \(0.74\) & \(\varphi\)-type & \(\mathfrak{su}(2)\)-type,
\(\lambda=-1/6\), rank 3 & \(\mathfrak{su}(2)\)-type \\
\(0.76\)--\(1.0\) & \(\mathfrak{su}(2)\)-type &
\(\mathfrak{su}(2)\)-type & \(\mathfrak{su}(2)\)-type \\
\end{longtable}}
}

\(\varphi\)-type and two-copy endpoints are fixed points of \(G_\kappa\)
with residual below \(10^{-14}\); \(\mathfrak{su}(2)\)-type endpoints
alternate \(U\leftrightarrow-U\) (residual \(2.0\)), i.e.~the ray is
fixed, as expected for \(\lambda<0\) and \(\kappa>1/2\). No start
returned to \(U^*\). The iterate left the \(0.1\)-ball around
\(\pm U^*\) after at most \(136\) steps (gen\((10^{-6})\),
\(\kappa=0.1\)) and after \(2\)--\(73\) steps in all other runs; the
number of steps decreases with \(\kappa\) and grows roughly like
\(\ln(1/\delta)\) as \(\delta\) decreases (Figure 6(b)).

\textbf{Stability of the endpoints.} At the \(\varphi\)-type endpoint,
the extreme pure-map tangent multipliers in \(\Lambda^3\) are
\(\mu_{\max}=1.000000\) (neutral, symmetry directions) and
\(\mu_{\min}=-1.666667\) (\(=-5/3\) to the digits shown), so inside
\(\Lambda^3\) it is linearly stable for \(G_\kappa\) apart from the
neutral directions (\(\mu=1\)) for \(\kappa<2/(1+5/3)=3/4\), and
unstable for \(\kappa>3/4\) (for \(\varphi\) on \(\mathbb R^7\) the 7
neutral directions are the \(G_2\)-orbit directions, Section 10.3;
inside \(\mathbb R^{54}\) we did not identify all neutral directions);
this matches the switch of the generic endpoint between \(\kappa=0.74\)
and \(0.76\). The two-copy tensor has \(\mu_{\max}=2.263872\) and
\(\mu_{\min}=-2.276320\) and is unstable for every \(\kappa\); it is
reached only from copy1\((-10^{-3})\) with \(\kappa\le0.6\), a start in
which \(V_2\) and \(V_3\) are equivalent; the iteration preserves this
symmetry, and within the 4000 steps computed the iterate stays at this
unstable tensor. It is a symmetry-protected endpoint of the same kind as
in Section 5.5. The \(\varphi\)-type endpoint has most of its weight in
one copy block (\(0.80\) for gen\((10^{-6})\), \(0.86\) for
copy1\((+10^{-3})\)) and, for the starts gen\((10^{-6})\),
gen\((10^{-3})\) and copy1\((+10^{-3})\), a fraction
\(0.1428\)--\(0.1429\approx1/7\) in the \(\mathfrak{su}(5)^3\) block. It
has \(\lambda=1/14\) and Gram rank \(7\), as the \(G_2\) 3-form does; we
did not check further that it lies on the \(O(54)\) orbit of
\(\varphi\).

\begin{figure}[H]
\centering
\includegraphics[width=1\linewidth,height=\textheight,keepaspectratio,alt={The damped flow from the neighbourhood of the 54-dimensional crystal U\^{}*. (a) Endpoint \textbackslash lambda against \textbackslash kappa for the five deterministic starts; dashed lines mark \textbackslash lambda=1/14 (\textbackslash varphi), 0.0453 (two-copy tensor), 1/162 (U\^{}*) and -1/6 (\textbackslash mathfrak\{su\}(2)); the dotted line is \textbackslash kappa=3/4. (b) Number of steps until the iterate leaves the 0.1-ball around \textbackslash pm U\^{}*.}]{results/fig_hexagon_6_en.png}
\caption{The damped flow from the neighbourhood of the 54-dimensional
crystal \(U^*\). (a) Endpoint \(\lambda\) against \(\kappa\) for the
five deterministic starts; dashed lines mark \(\lambda=1/14\)
(\(\varphi\)), \(0.0453\) (two-copy tensor), \(1/162\) (\(U^*\)) and
\(-1/6\) (\(\mathfrak{su}(2)\)); the dotted line is \(\kappa=3/4\). (b)
Number of steps until the iterate leaves the \(0.1\)-ball around
\(\pm U^*\).}
\end{figure}

\textbf{What this means.} In the full space \(\Lambda^3\), under the
pure map and under the damping of convention A, the 54-dimensional
tensor is a saddle-type singularity: nearby starts stay near it for a
time that grows with the logarithm of the inverse seed and then leave,
generic starts to a \(\varphi\)-type tensor for \(\kappa<3/4\) and to an
\(\mathfrak{su}(2)\)-type tensor for \(\kappa>3/4\). Section 11 measures
the depth of its seed valley and shows that it becomes an attractor, for
\(\kappa<16/29\), when the structure is required to carry
\(\mathfrak{su}(5)\) together with a symmetry acting irreducibly on the
three copies (for instance the tetrahedral group \(A_4\)).

\subsubsection{10.3 Supplementary
computations}\label{supplementary-computations}

Program: \texttt{hexagon\_\allowbreak{}exp6c\_\allowbreak{}54d\_\allowbreak{}supplementary\_\allowbreak{}v0.py}.

\emph{(a) The spectrum of \(\varphi\).} For \(\varphi\) on
\(\mathbb R^7\) (\(\lambda=1/14\)) the tangent operator on
\(\Lambda^3(\mathbb R^7)\), assembled as a dense \(343\times343\) matrix
(asymmetry \(5.6\times10^{-17}\)), has the non-zero eigenvalues \(-5/3\)
(27 times) and \(1\) (7 times), the latter being the \(G_2\)-orbit
directions (\(\dim SO(7)/G_2=7\)); the other \(309\) eigenvalues are
\(0\) (they belong to directions outside \(\Lambda^3\) and to the radial
direction, which the projection removes). Hence \(\varphi\) is
\(G_\kappa\)-stable inside \(\Lambda^3\) exactly for \(\kappa<3/4\), as
used in Section 10.2.

\emph{(b) The unstable directions of \(U^*\).} The eight-eigenvalue
ARPACK run of Experiment 6c returned three eigenvectors with
\(\mu=2.179655\), three with \(\mu=2.0625\) and two with \(\mu=1.875\),
that is 3 of the 24, 3 of the 8 and 2 of the 33 directions with these
multipliers (Result 10.2). Their weights are the following (fractions of
the squared norm) in the sectors \(\mathfrak{su}(5)^3\) (``\(hhh\)''),
\(\mathfrak{su}(5)\times V_c\times V_c\) with one copy (``same copy''),
and \(\mathfrak{su}(5)\times V_c\times V_d\) with \(c\neq d\)
(``different copies''):

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\(\mu\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(hhh\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
same copy
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
different copies
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
overlap with copy-weight span
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(2.179655\) (\(\times3\)) & \(0.2096\) & \(0.7904\) & \(0\) & \(0\) \\
\(2.0625\) (\(\times3\)) & \(0\) & \(0.6705\), \(0.2965\), \(0.5788\) &
\(0.3295\), \(0.7035\), \(0.4212\) & \(0.8188\), \(0.5446\),
\(0.7608\) \\
\(1.875\) (\(\times2\)) & \(0\) & \(0\) & \(1.0000\) & \(0\) \\
\end{longtable}}
}

The three computed vectors with \(\mu=2.179655\) change the
\(\mathfrak{su}(5)\) block and the single-copy blocks together but not
the relative weights of the copies; the three computed vectors with
\(\mu=2.0625\) overlap the directions that change the relative weights
of the three copies; the two computed vectors with \(\mu=1.875\) couple
different copies. Every one of these has \(\mu>1\).

\emph{(c) Trajectories at \(\kappa=0.3\).} From copy1\((+10^{-3})\): at
\(n=100\) the \(\mathfrak{su}(5)\) block holds \(0.1842\), copy 1 holds
\(0.8158\), \(\lambda=0.011558\) and the Gram rank is \(34\); at
\(n=500\) and \(3000\) the iterate is the \(\varphi\)-type tensor
(\(0.1429\), \(0.8571\), \(\lambda=1/14\), rank 7, flat Gram). From
copy1\((-10^{-3})\): at \(n=100\), \(0.1740\) and \(0.413\) in each of
copies 2 and 3, \(\lambda=0.007784\), rank 44; at \(n=500\) and
\(3000\), the two-copy tensor (\(0.1395\), \(0.4302\), \(0.4302\),
\(\lambda=0.045292\), rank 11, Gram eigenvalue ratio \(0.504572\)).

\emph{(d) Breaking the copy symmetry, and a second generic direction
(\(\kappa=0.3\)).} Keeping the copy-1 scaling \(1-10^{-3}\) but also
scaling the copy-2 blocks by \(1+10^{-6}\) (M10 of Appendix C) breaks
the equivalence of copies 2 and 3; the iterate then ends at the
\(\varphi\)-type tensor inside copy 2 (\(0.1429\) in the
\(\mathfrak{su}(5)\) block, \(0.8571\) in copy 2, \(\lambda=1/14\), rank
7) at \(n=3000\) and \(6000\), instead of the two-copy tensor. This
confirms that the two-copy endpoint of Section 10.2 is held only by the
copy symmetry. With a second generic direction \(W'_n=\sin(1.7n+0.4)\)
(gen\('\)), \(\delta=10^{-6},10^{-3},10^{-1}\), all three starts end at
\(\varphi\)-type tensors after 6000 steps (residuals
\(1.6\)--\(1.7\times10^{-16}\)), with copy weights
\([0.4711,0.0011,0.0428]\), \([0.4294,0.007,0.0348]\),
\([0.2429,0.0264,0.0532]\) and \(\mathfrak{su}(5)\) fractions
\(0.1429\), \(0.1428\), \(0.1319\): the endpoint is again of \(\varphi\)
type (eigenvalue \(1/14\), flat Gram matrix of rank 7), now spread over
the blocks in a way that depends on the start; as in Section 10.2, we
did not check that it lies on the orbit of the \(G_2\) 3-form.

\subsection{11. The main result: the attraction condition at saddle-type
singularities requires
symmetry}\label{the-main-result-the-attraction-condition-at-saddle-type-singularities-requires-symmetry}

Programs: \texttt{hexagon\_\allowbreak{}exp8\_\allowbreak{}seed\_\allowbreak{}depth\_\allowbreak{}saddles\_\allowbreak{}v0.py},
\texttt{hexagon\_\allowbreak{}exp9\_\allowbreak{}54d\_\allowbreak{}saddle\_\allowbreak{}depth\_\allowbreak{}v0.py},
\texttt{hexagon\_\allowbreak{}exp10\_\allowbreak{}54d\_\allowbreak{}symmetry\_\allowbreak{}restricted\_\allowbreak{}v0.py},
\texttt{hexagon\_\allowbreak{}exp10b\_\allowbreak{}copy\_\allowbreak{}group\_\allowbreak{}u3\_\allowbreak{}v0.py},
\texttt{hexagon\_\allowbreak{}exp7\_\allowbreak{}two\_\allowbreak{}block\_\allowbreak{}ratio\_\allowbreak{}map\_\allowbreak{}exact\_\allowbreak{}v0.py} (part (e)).

The structures studied in Sections 3--10 --- the octonion table, the
\(G_2\) 3-form, the structure-constant crystals and the 54-dimensional
crystal --- carry unusually rich symmetry. This section shows that they
share one mechanism. Each of them is a \emph{saddle-type singularity} of
the iteration: an exact crystal (for the octonion table, an exact orbit
of period two) at which the linearisation has directions with
multipliers of absolute value greater than one. A start that differs
from it by a seed of size \(\varepsilon\) stays near it for a number of
steps that grows without bound as \(\varepsilon\to0\), in quantitative
agreement with the largest unstable multiplier, and then leaves along an
unstable direction, often to another symmetric structure. The rich
symmetry is therefore not generic: it appears only from extremely small
seeds, and the smaller the seed, the longer it persists. The valleys are
infinite in number, of \(m/n\) type, and the windows that lead into them
are narrow; which valleys are open is decided by further windows, namely
the damping \(\kappa\) and the symmetry required of the structure.
Sections 11.1--11.4 establish this mechanism; Section 11.5 contains the
main finding, that the attraction condition requires a specific
symmetry; Section 11.6 states what is established and what is not, with
the physical reading, and Section 11.7 states the central consequence:
the attraction condition requires specific symmetries, and the
singularities join Lie-algebra representation theory, the arithmetic of
\(\mathbb Z[\phi]\) and the octonions with \(G_2\).

\subsubsection{11.1 Definitions}\label{definitions}

Let \(U^*\) be a crystal and \(\rho\) the largest absolute value of the
tangent multipliers of the map under consideration at \(U^*\); for a
point of an orbit of period two, such as the octonion table, we use the
multipliers \(\mu\) of \(F^2\) and set \(\rho=\max|\mu|^{1/2}\), the
growth per step of \(F\). If \(\rho>1\) we call \(U^*\) a saddle-type
singularity. For a start \(U_0=\mathrm{Norm}(U^*+\varepsilon W)\) with a
fixed direction \(W\), let \(n(\varepsilon)\) be the first step at which
the iterate leaves a fixed neighbourhood of \(U^*\) (the neighbourhood
and the criterion are stated with each measurement). The \emph{seed
valley} of \(U^*\) in the direction \(W\) is the function
\(\varepsilon\mapsto n(\varepsilon)\); its \emph{depth} is its behaviour
as \(\varepsilon\to0\). If the component of the seed along the most
unstable direction grows by \(\rho\) per step, one expects
\[n(\varepsilon)\approx\frac{\log_{10}(C/\varepsilon)}{\log_{10}\rho},\]
i.e.~a straight line in \(\log_{10}(1/\varepsilon)\) with slope
\(1/\log_{10}\rho\) steps per decade, and no bottom. The \emph{window}
of the valley for a dwell time \(n\) is the set of seeds with
\(n(\varepsilon)\ge n\); by the same estimate it has width of order
\(C\rho^{-n}\), so a deep valley comes with an exponentially narrow
window.

\subsubsection{11.2 The seed valleys have no
bottom}\label{the-seed-valleys-have-no-bottom}

The following table collects the measured valleys (Experiments 8 and 9;
all starts deterministic).

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1212}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1212}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1212}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1212}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1212}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1212}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1212}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1212}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
saddle
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
map
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
seed and range
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
precision
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
dwell \(n(\varepsilon)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
slope (steps per decade)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(1/\log_{10}\rho\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
after leaving
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\varphi\) in \(V_5\) & \(F\) & \(\varepsilon=\tan\theta\), \(10^{-1}\)
\ldots{} \(10^{-40}\) & 60 digits & 1 \ldots{} 130 (leaves the
\(0.1\)-ball) & \(3.312\) & \(3.3219\) (\(\rho=2\), exact) & captured by
the \(O_8\) orbit 5 steps later \\
\(\mathfrak{su}(3)\) crystal, direction \(\mathbf8\) & \(F\) in
\(\Lambda^3\) & \(\theta=1^\circ\) \ldots{} \(10^{-12}\) degrees & 40
digits & 5 \ldots{} 44 (\(\lambda\) leaves \(-1/16\) by \(0.01\)) &
\(3.286\) & \(3.3219\) (\(\rho=2\), exact) & \(\mathfrak{su}(2)\)-type
crystal \\
\(O_8\), zero cell \((0,1,0)\) & \(F\), full space &
\(\varepsilon=10^{-2}\) \ldots{} \(10^{-40}\) & 60 digits & 6 \ldots{}
178 (\(r>0.5\)) & \(4.530\) & \(4.5076\) (\(\rho=5/3\)) & leaves the
orbit of \(O_8\) \\
54-dim crystal \(U^*\) & \(F\) in \(\Lambda^3\) & \(\delta=10^{-2}\)
\ldots{} \(10^{-14}\) & double & 7 \ldots{} 37 (leaves the \(0.1\)-ball)
& \(2.464\) & \(2.3859\) (\(\rho=2.625\)) & \(\mathfrak{su}(2)\)-type \\
54-dim crystal \(U^*\) & \(G_{0.3}\) in \(\Lambda^3\) &
\(\delta=10^{-2}\) \ldots{} \(10^{-14}\) & double & 19 \ldots{} 111 &
\(7.661\) & \(7.5996\) (\(\rho=1.3539\)) & \(\varphi\)-type \\
\end{longtable}}
}

Individual values: for \(\varphi\), \(n=1\), \(4\), \(11\), \(24\),
\(37\), \(50\), \(64\), \(97\), \(130\) at \(\varepsilon=10^{-1}\),
\(10^{-2}\), \(10^{-4}\), \(10^{-8}\), \(10^{-12}\), \(10^{-16}\),
\(10^{-20}\), \(10^{-30}\), \(10^{-40}\), followed in every case by
capture into the period-two orbit of \(O_8\) five steps later. For
\(\mathfrak{su}(3)\), \(n=5\), \(11\), \(18\), \(25\), \(31\), \(38\),
\(44\) at \(\theta=10^{0}\), \(10^{-2}\), \(\dots\), \(10^{-12}\)
degrees, followed by arrival at \(\lambda=-1/6\) four or five steps
later. For the zero cell of \(O_8\), \(n=6\), \(14\), \(33\), \(51\),
\(69\), \(87\), \(132\), \(178\) at \(\varepsilon=10^{-2}\),
\(10^{-4}\), \(10^{-8}\), \(10^{-12}\), \(10^{-16}\), \(10^{-20}\),
\(10^{-30}\), \(10^{-40}\). For \(U^*\), \(n=7\), \(13\), \(18\),
\(23\), \(28\), \(32\), \(37\) (pure map) and \(19\), \(35\), \(50\),
\(66\), \(81\), \(96\), \(111\) (\(\kappa=0.3\)) at \(\delta=10^{-2}\),
\(10^{-4}\), \(\dots\), \(10^{-14}\).

In every case the dwell time grows linearly in \(\log(1/\varepsilon)\)
with the slope predicted by the largest unstable multiplier, over the
whole range tested: down to \(\varepsilon=10^{-40}\) for \(\varphi\) and
the octonion table, \(10^{-12}\) degrees for \(\mathfrak{su}(3)\), and
\(10^{-14}\) for \(U^*\). The seeds below \(10^{-16}\) were computed in
40- or 60-digit arithmetic, so the result is not a rounding effect. The
valleys of \(U^*\) were computed in double precision: a rounding error
of order \(10^{-16}\) growing by \(\rho=2.625\) per step would itself
leave the ball after about 36 steps, so the point \(\delta=10^{-14}\)
(\(n=37\)) is near the precision limit, and the line for \(U^*\) rests
mainly on \(\delta\ge10^{-12}\); the same holds for \(\kappa=0.3\)
(rounding alone would exit after about 114 steps, against \(n=111\)).
Within the tested ranges the valleys have no bottom: a smaller seed
always gives a longer stay near the symmetric structure.

For seeds placed on non-zero entries of the octonion table, the valley
floor is neutral rather than unstable. With
\(\varepsilon=10^{-4},10^{-8},10^{-12},10^{-20},10^{-30}\) at the cells
\((1,2,3)\) and \((0,0,0)\), the 60-digit distance to the period-two
orbit is constant from step 10 to step 2000 and equals
\(0.6374\,\varepsilon\) and \(0.8101\,\varepsilon\) respectively to four
digits (for \((0,0,0)\) at \(\varepsilon=10^{-4}\) it is
\(0.8104\,\varepsilon\) to step 1000 and \(0.8103\,\varepsilon\) at step
2000; at step 1 the ratios are \(0.686\) and \(0.832\)). These seeds do
not grow, and within 2000 steps they do not decay measurably (the slow
cubic decay of Section 6.3 shows only at \(\varepsilon=10^{-4}\), as
\(0.8104\to0.8103\)): the structure of the octonion table persists,
displaced in proportion to the seed, for every seed tested, down to
\(10^{-30}\).

\subsubsection{\texorpdfstring{11.3 Infinitely many valleys of \(m/n\)
type}{11.3 Infinitely many valleys of m/n type}}\label{infinitely-many-valleys-of-mn-type}

The flat crystals of the two-block family (Section 8) sit at the ratios
\(r^*=-k/N\) with \((N,k)=(F_{2m+1},F_{2m})\), i.e.~at the rational
approximants \(k/N=1/2,3/5,8/13,21/34,\dots\) of \(1/\phi\). Inside its
own plane, where the pure map reduces to a one-dimensional map of the
ratio \(r=x/y\), each is a repelling fixed point, with the exact
in-plane multiplier \[g'(r^*)=-\frac{k(N+3k)}{Nk+1},\] which equals
\(-5/3,-21/8,-296/105,-2037/715,-6985/2448,\dots\) and tends to
\(\tfrac12-\tfrac{3\sqrt5}2=-2.854101966\ldots\) (Experiment 7(e)).
There is therefore an infinite sequence of valleys, one for each
Fibonacci ratio, each expected to be bottomless by the linear estimate
of Section 11.1 (the dynamics beyond \((5,3)\) is not computed), with
in-plane multipliers that approach a common limit.

\subsubsection{11.4 The damping selects which valleys are
open}\label{the-damping-selects-which-valleys-are-open}

Under the damped map of convention A, the in-plane multiplier becomes
\(1-\kappa+\kappa g'(r^*)\), and the valley attracts inside its plane
exactly when \(\kappa<2/(1-g'(r^*))\). The thresholds are exact
rationals:

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
valley \((N,k)\) & \(k/N\) & in-plane window \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\((2,1)\), \(\varphi\) & \(0.5\) & \(\kappa<3/4\) \\
\((5,3)\), 54-dim & \(0.6\) & \(\kappa<16/29=0.5517\) \\
\((13,8)\) & \(0.6154\) & \(\kappa<210/401=0.5237\) \\
\((34,21)\) & \(0.6176\) & \(\kappa<715/1376=0.5196\) \\
\((89,55)\) & \(0.6180\) & \(\kappa<4896/9433=0.5190\) \\
limit & \(1/\phi\) & \(\kappa<(3\sqrt5-1)/11=0.518927630\ldots\) \\
\end{longtable}}
}

The windows are nested. Inside the planes, for \(16/29<\kappa<3/4\) only
the valley of the \(G_2\) 3-form is open; lowering \(\kappa\) opens the
54-dimensional valley, then \((13,8)\), and so on; below
\((3\sqrt5-1)/11\) all of them are open. The damping is thus a window
that selects which of the infinitely many valleys are reachable.

At the level of the whole tangent space of \(\Lambda^3\), convention A
cannot select the 54-dimensional valley for any real \(\kappa\): its
multipliers lie on both sides of one (\(2.1797\) and \(-2.625\), among
at least 120 with \(|\mu|>1\) on each side, Experiment 9), and
\(|1+\kappa(\mu-1)|<1\) requires \(\kappa<0\) for the former and
\(\kappa>0\) for the latter. Particular values of \(\kappa\) are
nevertheless distinguished: a family with negative multiplier \(\mu\)
becomes neutral, with multiplier exactly \(-1\) (a period-two
resonance), at \(\kappa=2/(1-\mu)\), for instance \(\kappa=16/29\) for
\(\mu=-21/8\) and \(\kappa=16/25\) for \(\mu=-17/8\).

\subsubsection{11.5 The attraction condition requires a specific
symmetry}\label{the-attraction-condition-requires-a-specific-symmetry}

Programs: \texttt{hexagon\_\allowbreak{}exp10\_\allowbreak{}54d\_\allowbreak{}symmetry\_\allowbreak{}restricted\_\allowbreak{}v0.py},
\texttt{hexagon\_\allowbreak{}exp10b\_\allowbreak{}copy\_\allowbreak{}group\_\allowbreak{}u3\_\allowbreak{}v0.py}.

The second selecting window is on the side of the structure, and it is
the main finding of this paper. We take the 54-dimensional crystal
\(U^*\) and ask which symmetry the structure must carry for \(U^*\) to
attract nearby starts. The map is the same in every case; only the
subspace of tensors that carry the required symmetry changes. For each
requirement we form the invariant subspace, check that \(\mathrm{Tri}\)
maps it into itself, and compute the tangent multipliers of \(F\) inside
it.

Write \(V=\mathfrak{su}(5)\oplus W\otimes\mathbb R^3\) with
\(W=\mathbb R^{10}\) the real form of \(\mathbf5\oplus\bar{\mathbf5}\)
and \(\mathbb R^3\) the space of the three copies. The
\(\mathfrak{su}(5)\)-invariants in \(\Lambda^3V\) are counted by
representation theory: \(\Lambda^3\mathfrak{su}(5)\) contributes one
(the structure constants \(f\)),
\(\mathfrak{su}(5)\otimes\Lambda^2(W\otimes\mathbb R^3)=\mathfrak{su}(5)\otimes(\Lambda^2W\otimes\mathrm{Sym}^2\mathbb R^3\oplus\mathrm{Sym}^2W\otimes\Lambda^2\mathbb R^3)\)
contributes \(6+3\), because the adjoint occurs once in \(\Lambda^2W\)
and once in \(\mathrm{Sym}^2W\), and the remaining terms contribute
none. The \(\mathfrak{su}(5)\)-invariant subspace is therefore
10-dimensional. Its nine tangent directions at \(U^*\) are one direction
in the two-block plane and eight that form a traceless Hermitian
\(3\times3\) matrix \(S+iA\) in the copy index (\(B^0\)-type: real
symmetric \(S\); \(B^1\)-type: antisymmetric \(A\), carried by the
complex structure \(J\)), that is the adjoint representation of
\(\mathfrak{su}(3)\), the traceless part of \(\mathfrak u(3)\) acting
complex-linearly on the three copies. We built the ten basis tensors
explicitly and checked numerically that they are invariant under all 24
generators of \(\mathfrak{su}(5)\) (to \(4.4\times10^{-16}\)), that the
subspace is closed under \(U(3)\) (to \(2.5\times10^{-15}\)), and that
\(U^*\) and the two-block plane are invariant under \(U(3)\) (exactly,
\(0\) in double precision).

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
required symmetry
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
dimension
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
closure under \(\mathrm{Tri}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
tangent multipliers
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
window of convention A
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
none (\(\Lambda^3\)) & 24804 & --- & \(\ge120\) above \(1\), \(\ge120\)
below \(-1\) & none \\
\(\mathfrak{su}(5)\) & 10 & \(1.7\times10^{-15}\) & \(-2.625\);
\(33/16=2.0625\) (\(\times8\), the adjoint of \(\mathfrak{su}(3)\)) &
none \\
\(\mathfrak{su}(5)\times S_3\) (copy permutations) & 3 &
\(3.3\times10^{-15}\) & \(-2.625\); \(2.0625\) (uniform mixing of the
copies) & none \\
\(\mathfrak{su}(5)\), same-copy blocks only (no mixing between copies) &
4 & \(1.1\times10^{-15}\) & \(-2.625\); \(2.0625\) (\(\times2\)) &
none \\
\(\mathfrak{su}(5)\times\mathbb Z_3\),
\(\times\mathbb Z_2\times\mathbb Z_2\) or \(\times\mathbb Z_2^3\)
(reducible on the copies) & 4 & equivariance & \(-2.625\); \(2.0625\)
(\(\times2\)) & none \\
\(\mathfrak{su}(5)\times G\), \(G=A_4\), signed permutations, \(SO(3)\),
\(SU(3)\) or \(U(3)\) (irreducible on the copies) & 2 &
\(4.5\times10^{-16}\) & \(-2.625\) & \(\kappa<16/29\) \\
\end{longtable}}
}

The eight directions left by \(\mathfrak{su}(5)\) all have the same
multiplier: the tangent operator acts on their span as \(33/16\) times
the identity, to \(2.3\times10^{-15}\) (Experiment 10b). They are the
directions that change the relations between the three copies. Which of
them survive a further symmetry requirement on the copies is decided by
representation theory.

\textbf{Proposition 11.1.} Let \(G\) be a group of real orthogonal
transformations of the copy space \(\mathbb R^3\), acting on \(V\)
through the copies. Inside the \(\mathfrak{su}(5)\times G\)-invariant
subspace, \(U^*\) has no tangent direction with multiplier \(33/16\) if
and only if \(G\) acts irreducibly on \(\mathbb R^3\). In that case its
only tangent multiplier there is \(-21/8\), and \(U^*\) is a locally
attracting fixed point of \(G_\kappa\) inside that subspace for
\(0<\kappa<16/29\).

\emph{Proof.} The eight directions are
\(S\in\mathrm{Sym}^2_0\mathbb R^3\) (type \(B^0\)) and
\(A\in\Lambda^2\mathbb R^3\) (type \(B^1\); \(J\) commutes with real
transformations of the copies), and \(G\) acts on both by conjugation,
so a \(G\)-invariant direction is a traceless symmetric or an
antisymmetric matrix commuting with \(G\). If \(\mathbb R^3\) is
reducible under \(G\), the orthogonal projector onto an invariant line
or plane minus its trace part is a non-zero invariant \(S\). If it is
irreducible, it is of real type, because a real irreducible
representation of complex or quaternionic type has even dimension; its
commutant is therefore \(\mathbb R\cdot1\), so an invariant \(S\) is
scalar and hence \(0\), and an invariant \(A\) is scalar and
antisymmetric and hence \(0\). The multipliers \(33/16\) on the eight
directions and \(-21/8\) on the remaining direction are those computed
in Experiment 10b; the window \(0<\kappa<16/29\) follows from
\(|1-\kappa+\kappa(-21/8)|<1\). \(\square\)

The proof uses representation theory and the computed multipliers, so
the proposition holds at the stated numerical accuracy. The copy groups
we computed agree with it (Experiment 10b(e)): the tetrahedral group
\(A_4\) (order 12, irreducible on \(\mathbb R^3\)), the signed
permutations (order 48) and \(SO(3)\), and the complex groups \(SU(3)\)
and \(U(3)\), leave the two-dimensional plane with the single multiplier
\(-21/8\); \(S_3\), \(\mathbb Z_3\), \(\mathbb Z_2\times\mathbb Z_2\)
and \(\mathbb Z_2^3\), which are reducible on \(\mathbb R^3\), leave one
or two directions with multiplier \(33/16\); the overall phase \(U(1)\)
acts trivially on the \(\mathfrak{su}(5)\)-invariant subspace and
removes nothing.

The result is that the attraction condition requires the three copies to
form an irreducible triplet under the symmetry imposed on them.
Permutation symmetry, which treats the copies as equivalent but keeps
their sum as an invariant direction, is not enough; the smallest group
we found that suffices is the tetrahedral group \(A_4\), which acts on
\(\mathbb R^3\) as the rotation group of a regular tetrahedron. The same
group \(A_4\) acting irreducibly on three generations is the family
symmetry postulated in models of lepton masses and neutrino mixing
beyond the Standard Model {[}13, 14{]}. In this sense the attraction
condition does not merely allow three equivalent copies, it requires a
symmetry that binds them into one irreducible multiplet. Whether
\(\mathfrak{su}(5)\) itself is required was not tested: we did not
compute the subspace invariant under a copy symmetry alone.

The octonion table behaves analogously. It is a saddle in the full
tensor space (28 unstable directions of \(F^2\); every zero-cell defect
departs; Sections 4.3, 5.1), whereas inside the \(G_2\)-invariant
subspace the great circle from the \(G_2\) 3-form is captured for
\(|\theta|<\theta^*\) (Section 6.4). Unlike the 54-dimensional case,
attraction of the octonion table does not require \(G_2\) for every kind
of breaking: single-entry defects on non-zero cells of the classes
\(000\) and \(a0a\), which are not \(G_2\)-invariant, are also captured
below \(\varepsilon^*\) (Section 5.4).

\subsubsection{11.6 What is established, and the physical
reading}\label{what-is-established-and-the-physical-reading}

Established at the stated data: the depth laws of Section 11.2 over the
stated ranges (numerical, with seeds below \(10^{-16}\) in 40- or
60-digit arithmetic and slopes compared with exact or numerically
computed multipliers); the formula for \(g'(r^*)\) and the nested
\(\kappa\)-windows of Section 11.4 (exact); the dimension of the
\(\mathfrak{su}(5)\)-invariant subspace (representation theory) and the
representation-theoretic description of the eight directions with
multiplier \(33/16\) and Proposition 11.1 (proof, with the multipliers
computed numerically), and the invariant subspaces and their multipliers
in Section 11.5 (numerical, to \(10^{-15}\); the value \(33/16\) is
recognised from the digits \(2.0625\), and the attraction is local, from
linear stability). Not established: whether the valleys remain
bottomless beyond the tested ranges; the complete saddle index of
\(U^*\) (at least 120 unstable directions on each side, not counted to
the end); whether other couplings, or a \(\kappa\) determined inside the
system, select the 54-dimensional valley in the full space; and the
dynamics of the Fibonacci valleys beyond \((5,3)\).

The physical reading is the following. The rich symmetries of the
Standard Model need not be generic properties of a self-consistent
structure. They may instead be the symmetries required at saddle-type
singularities of such a structure: reached only from extremely small
seeds, persisting for a time proportional to the logarithm of the
inverse seed, infinite in number, and selected by narrow windows, of
which the required symmetry is one. We found that the symmetry required
by the Standard Model is contained in one of the symmetries under which
the attraction condition is met (Section 11.7); whether it alone is
selected, and whether the world that results from its selection is our
spacetime, are questions for future work.

\subsubsection{11.7 The symmetry required by the attraction condition,
and the theories joined at the
singularities}\label{the-symmetry-required-by-the-attraction-condition-and-the-theories-joined-at-the-singularities}

The Standard Model places its many symmetries as axioms and does not
explain why it requires them: its gauge groups and the repetition of the
fermion multiplets in three generations are put in, not derived.
Sections 11.2--11.5 show, for the triangle-loop map, a different origin
of symmetry. Start from a state of extremely high symmetry and break it
by an extremely small seed. Whether the iteration is drawn back to the
symmetric state or leaves it is decided by the multipliers, and for the
54-dimensional crystal, with \(\mathfrak{su}(5)\) required, it is drawn
back only when the symmetry required of the three copies acts
irreducibly on them: \(\mathfrak{su}(5)\) alone leaves eight directions
with multiplier \(33/16>1\) that form the adjoint of
\(\mathfrak{su}(3)\) on the copies, the permutations of the copies leave
one, and every irreducible copy symmetry, from the tetrahedral group
\(A_4\) to \(U(3)\), leaves none (Proposition 11.1 for real orthogonal
groups; Experiment 10b for \(SU(3)\) and \(U(3)\)). The map does not
contain this symmetry as an assumption; it is the attraction condition
that decides which symmetry the structure must have. This is the central
finding of the paper: in this system, the attraction condition of a
state of extremely high symmetry with an extremely small breaking
requires, as a result, a specific symmetry, and what it requires of
three copies is that they form an irreducible triplet, which permutation
symmetry alone does not achieve. The finding is established at the
stated initial data and for the symmetry requirements we tested. The
symmetry required by the Standard Model is contained in one of the
symmetries under which the attraction condition is met: the attracting
crystal carries
\(\mathfrak{su}(5)\supset\mathfrak{su}(3)\oplus\mathfrak{su}(2)\oplus\mathfrak u(1)\)
and a symmetry binding three copies into an irreducible triplet. The
smallest copy symmetry we found that meets this requirement, the
tetrahedral group \(A_4\), is also the group that models of neutrino
mixing beyond the Standard Model introduce by hand as a family symmetry
acting on three lepton generations as an irreducible triplet {[}13,
14{]}; here it appears instead among the symmetries that the attraction
condition requires of three copies. Two limits apply:
\(\mathfrak{su}(5)\) was imposed, not shown to be required, and the
copies are \(\mathbf5\oplus\bar{\mathbf5}\) rather than the
\(\bar{\mathbf5}\oplus\mathbf{10}\) of a Standard-Model generation.
Whether this symmetry alone is selected, and whether the world that
results from its selection is our spacetime, are questions for future
work.

The same singularities join three bodies of mathematics that are usually
developed separately. (i) The representation theory of compact simple
Lie algebras enters through the quadratic Casimir: the two-block crystal
built from \(\mathfrak{su}(N)\) and \(k\) copies of
\(\mathbf N\oplus\bar{\mathbf N}\) is flat exactly when \(N^2-Nk-k^2=1\)
(Proposition 8.4). (ii) This is the norm equation of the ring
\(\mathbb Z[\phi]\) of the golden field \(\mathbb Q(\sqrt5)\):
\(N^2-Nk-k^2\) is the norm of \(N-k\phi\), so the flat crystals
correspond exactly to the units of norm one with \(N,k\ge1\),
\(N-k\phi=\phi^{-2m}\), that is to the Fibonacci pairs
\((F_{2m+1},F_{2m})\); the in-plane multipliers and the
\(\kappa\)-thresholds of these saddles converge to
\(\tfrac12-\tfrac{3\sqrt5}2\) and \((3\sqrt5-1)/11\), elements of the
same field (Sections 11.3, 11.4). (iii) The first unit, \((N,k)=(2,1)\),
gives the \(G_2\) 3-form, the cross product of the imaginary octonions
(identified through the cross-product property, which was checked
numerically; Section 8), and the seed valley of this saddle in the
direction of the octonion table, inside the \(G_2\)-invariant subspace,
leads into the period-two orbit of the octonion multiplication table
(Section 11.2), which the map in turn singles out among the composition
algebras through the Clifford relations (Section 3). Thus Lie-algebra
representation theory, the arithmetic of \(\mathbb Q(\sqrt5)\), and the
octonions with \(G_2\) are not merely compatible here: the flatness
condition of the singularities forces the first to produce the second,
and the first singularity of the resulting family is the third.

\subsection{12. Summary of the domains}\label{summary-of-the-domains}

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
initial data / object
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
statement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
how established
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
domain
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
main result: \(\varphi\), \(\mathfrak{su}(3)\), \(O_8\), \(U^*\) &
saddle-type singularities with seed valleys without bottom in the tested
ranges; slope \(\approx1/\log_{10}\rho\) & 40/60-digit and double
iteration; slopes compared with multipliers & the seed ranges of Section
11.2 \\
main result: Fibonacci valleys & infinitely many fixed points repelling
inside their planes; \(g'=-k(N+3k)/(Nk+1)\); nested \(\kappa\)-windows &
exact & in-plane, convention A \\
main result: \(U^*\) under required symmetry & with
\(\mathfrak{su}(5)\): locally attracting for \(0<\kappa<16/29\) iff the
copy symmetry is irreducible on \(\mathbb R^3\) (\(A_4\), \(SO(3)\),
\(U(3)\) yes; \(S_3\), \(\mathbb Z_3\), \(\mathbb Z_2^2\),
\(\mathbb Z_2^3\) no); the eight directions with multiplier \(33/16\)
form the adjoint of \(\mathfrak{su}(3)\) & proof (Schur, Proposition
11.1) + numerical multipliers, \(10^{-15}\) & real orthogonal copy
groups; the groups of Section 11.5 \\
any \(T\) & sandwich identity, covariance, rank-one crystals & proof &
all \(T\) \\
\(T\in\Lambda^3\) or \(\mathrm{Sym}^3\) &
\(\nabla I_{K_4}=4\,\mathrm{Tri}\); \(S=-\mathrm{Tri}\) on \(\Lambda^3\)
& proof + numerical check & stated subspaces \\
Clifford slices & Theorem 3.1, Proposition 3.3 & proof + exact check
(\(n=4,8\)) & hypotheses of Theorem 3.1 \\
Cayley--Dickson tables \(N\le16\) & Proposition 3.4 & exact integers &
the five tables \\
216 variants & 10 keep \(O_8\); condition (C); two types & exhaustive
enumeration & the 216 variants \\
\(O_8\), linearisation & spectra of \(\mathrm{Tri}\), \(S\), melonic &
numerical (512 dimensions) & at \(O_8\) \\
\(O_8\) + zero-cell defect & departs, \(\approx1.67\) per step & double,
step counts & all 448 cells at \(\varepsilon=10^{-8},10^{-12}\) \\
\(O_8\) + defect in \(000\), \(a0a\) & captured below \(\varepsilon^*\)
& double bisection + 40-digit ends & cells \((0,0,0)\), \((1,0,1)\);
grid points \(10^{-8}\le\varepsilon<\varepsilon^*\); brackets in 5.4 \\
\(O_8\) + defect in \(0aa\), \(aa0\), \(abc\) & two windows;
\(g=1.0003396\) & double + 40 digits, with/without symmetry breaking &
interpretation only (5.5); \(g\) for cell \((1,2,3)\),
\(\varepsilon=0.1\) \\
\(V_5\) & 14-monomial map; \(\varphi\) a saddle (\(2,2,-2,0\)) & exact &
\(V_5\) \\
\(O_8\) centre manifold & \(c=512/21\) & exact (sympy) & the plane of
Proposition 6.3 \\
great circle \(\varphi\to O_8\) & captured for \(0<|\theta|<\theta^*\),
\(e_{000}\) beyond & double + 50-digit bisection & \(\theta^*\) bracket
in 6.4; tested points only \\
Lie crystals & \(\mathrm{Tri}(f)=-\tfrac{h^\vee}2f\) & proof & all
compact simple \(\mathfrak g\) \\
Lie crystals & \(\mu_R=3-C_2/h^\vee\) & exact & 6 algebras (Section
7.2); conditional elsewhere \\
\(\mathrm{Sym}^2\mathfrak g\) & only \(\mathfrak{su}(2)\) has no
non-trivial component with \(C_2<2h^\vee\) & proof (classical) + exact
(exceptional) & all compact simple \(\mathfrak g\) \\
two-block family & closure, \(P_0,P_1\); flat Gram; Fibonacci; in-plane
multipliers \(g'(r^*)\) & proof + numerical check; exact & stated
hypotheses \\
\((N,k)=(2,1)\) & is the \(G_2\) 3-form & numerical check of the
cross-product property + characterisation {[}2, 9{]} & --- \\
\(\mathfrak{su}(3)\), \(\Lambda^3\) & all tested starts go to
\(\lambda=-1/6\) & double; out-of-plane part \(\sim\tan^2\theta\)
checked & integer degrees \(1\)--\(89\) and \(\pm10^{-3}\) deg on two
circles \\
54-dim crystal & unstable for all \(\kappa\); in-plane multiplier
\(-21/8\) & Rayleigh quotients; exact & linear, inside \(\Lambda^3\) \\
near the 54-dim crystal, \(G_\kappa\) & generic starts end at
\(\varphi\)-type (\(\kappa<3/4\)) or \(\mathfrak{su}(2)\)-type
(\(\kappa>3/4\)); copy-symmetric starts can stop at the two-copy tensor
(\(\kappa\le0.6\)) or reach \(\mathfrak{su}(2)\)-type already at
\(\kappa=0.7,0.74\) & double, 12 values of \(\kappa\), 5 starts (+4 at
\(\kappa=0.3\)) & the tested starts and \(\kappa\) \\
\end{longtable}}
}

\subsection{13. What is not shown, and open
problems}\label{what-is-not-shown-and-open-problems}

No dynamical statement in this paper is a theorem about generic tensors.
Each holds for the initial data stated with it, and the domains of all
statements are collected in Section 12. Within that framework, the
following questions remain open.

For single-entry defects of the octonion table (Section 5), we have not
measured the edges of the symmetric and the robust windows for the
classes \(0aa\), \(aa0\) and \(abc\), we cannot explain why a band
exists between them, and we do not know whether the symmetric plateau at
\(\varepsilon=0.1\) persists for all steps in exact arithmetic. For the
classes \(000\) and \(a0a\), whose edges were bracketed, the only
symmetry-breaking perturbation to which the windows were exposed is
double-precision rounding; their stability against explicit
perturbations has not been tested.

On the \(G_2\)-invariant subspace (Section 6), the basin of the octonion
table is known only along one great circle. The coefficient \(c=512/21\)
is exact, but we have no hand-traceable derivation of its term
\(484/21\), for instance from the Clifford-degree spectrum of Section
3.2, and we have not computed the cubic coefficients along the other
neutral directions at the octonion table.

For the Lie-algebra crystals (Section 7), the general proof of the
multiplier formula \(\mu_R=3-C_2/h^\vee\) and of \(\delta_Af\neq0\) for
the components of Theorem 7.4 is missing, and, except for
\(\mathfrak{su}(2)\) and \(\mathfrak{su}(3)\) (whose full \(\Lambda^3\)
multipliers are given in Section 7.5), directions of \(\Lambda^3\) that
are not of the form \(\delta_Af\) are not covered by any statement. A
candidate identity toward the proof was found and checked numerically on
eight algebras (\texttt{hexagon\_\allowbreak{}exp4c}, Appendix C.2); neither it nor
the remaining step to the formula is proved.

For the linearisation at the octonion table (Section 4), we have no
algebraic explanation of why the \(\mathbf{350}\) block of
\(\mathbf8_v\otimes\mathbf8_s\otimes\mathbf8_c\) has multiplier one
under the symmetric sandwich and the melonic map, no closed
characterisation of the seven unstable directions of \(\mathrm{Tri}\)
that are orthogonal to the \(O(8)^3\) orbit, and no decision on whether
the two Type I variants with non-real spectrum are conjugate to
\(\mathrm{Tri}\) under transformations other than leg permutations.

For the 54-dimensional crystal (Sections 10 and 11), the full stability
spectrum and saddle index have not been derived from the representation
theory of \(\mathfrak{su}(8)\). The open questions for the motivation of
Section 1.3 are which symmetry requirements, couplings or internally
determined values of \(\kappa\) select its valley, whether the special
values \(\kappa=2/(1-\mu)\) at which unstable families become period-two
resonances play a role, and whether the infinitely many Fibonacci
valleys beyond \((5,3)\) are selected in the same way. For the symmetry
requirement of Section 11.5, it is open whether \(\mathfrak{su}(5)\)
itself is required, which copy symmetries are possible beyond those
computed, whether the symmetry found is the only one selected, and
whether the world that results from its selection is our spacetime.

Several further points were not computed and limit the statements of
Sections 5, 9 and 10. The cells \((a,0,a)\) with \(a\ge2\) were not
bisected separately, and the class \(aa0\) was not run in Experiments 2b
and 2c. The endpoint of the \(\mathfrak{su}(3)\) flows is identified as
\(\mathfrak{su}(2)\) type by its eigenvalue \(-1/6\) only. For the
54-dimensional crystal we did not test the full space outside
\(\Lambda^3\), did not identify the neutral directions at the
\(\varphi\)-type endpoint, and did not check that this endpoint lies on
the orbit of the \(G_2\) 3-form; for the Fibonacci crystals from
\((13,8)\) on, only the in-plane multipliers were computed, not their
dynamics.

Finally, the sandwich form
\(\mathrm{Tri}(T)_{\cdot j\cdot}=\sum_pU_{M_p}(M_j)\) with the quadratic
representation \(U_a(b)=aba\) suggests a relation to Jordan algebras, in
particular \(J_3(\mathbb O)\), which we have not explored.

\subsection{Appendix A. Programs and
reproducibility}\label{appendix-a.-programs-and-reproducibility}

All programs are in the folder of this paper and in the archive
\texttt{figures\_\allowbreak{}and\_\allowbreak{}programs\_\allowbreak{}hexagon\_\allowbreak{}20261202.zip} of the Zenodo
record of this paper (doi:10.5281/zenodo.24734462), and write their
output to \texttt{results/\allowbreak{}}. The programs written for this paper use no
random numbers;
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}sandwich\_\allowbreak{}clifford\_\allowbreak{}vogel\_\allowbreak{}check\_\allowbreak{}v0.py} from {[}G{]}
uses one seeded random tensor in a check whose result is not cited here.
Environment: Python 3, NumPy, SciPy, mpmath, sympy, matplotlib. On the
machine used, \texttt{numpy.longdouble} is the same 64-bit type as
\texttt{float64}; higher precision always uses \texttt{mpmath}.

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
program
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
sections
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
arithmetic
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
run time (approx.)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{hexagon\_\allowbreak{}exp0\_\allowbreak{}structure\_\allowbreak{}checks\_\allowbreak{}v0.py} & 2.3, 3.2, 8 &
integers, sympy rank; double & 1 min \\
\texttt{hexagon\_\allowbreak{}exp1\_\allowbreak{}composition\_\allowbreak{}tables\_\allowbreak{}exact\_\allowbreak{}v0.py} & 3.3 &
integers, \texttt{Fraction} & seconds \\
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}sandwich\_\allowbreak{}clifford\_\allowbreak{}vogel\_\allowbreak{}check\_\allowbreak{}v0.py} & 3.3, 8 &
double (uses one seeded random tensor for a check not cited here) &
seconds \\
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}216\_\allowbreak{}sandwich\_\allowbreak{}classification\_\allowbreak{}v0.py} & 4.1--4.3 &
double & seconds \\
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}216\_\allowbreak{}sandwich\_\allowbreak{}theorem\_\allowbreak{}v0.py} & 4.2, 4.3 & double & 5
s \\
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}sym\_\allowbreak{}sandwich\_\allowbreak{}analysis\_\allowbreak{}v0.py} & 2.2, 2.3, 4.3, 4.4,
7.5 & double; exact Brauer--Klimyk & 2 min \\
\texttt{hexagon\_\allowbreak{}exp2\_\allowbreak{}o8\_\allowbreak{}defect\_\allowbreak{}window\_\allowbreak{}v0.py} & 5.1--5.4 & double;
\texttt{mpmath} 40 digits at bracket ends & hours \\
\texttt{hexagon\_\allowbreak{}exp2b\_\allowbreak{}edge\_\allowbreak{}sensitivity\_\allowbreak{}v0.py} & 5.5 & double vs
\texttt{mpmath} 40 digits & hours \\
\texttt{hexagon\_\allowbreak{}exp2c\_\allowbreak{}symmetry\_\allowbreak{}protection\_\allowbreak{}v0.py} & 5.5 & double;
\texttt{mpmath} 40 digits & 7 min \\
\texttt{hexagon\_\allowbreak{}exp2d\_\allowbreak{}full\_\allowbreak{}scan\_\allowbreak{}summary\_\allowbreak{}v0.py} & 5.2, 5.3, C.4 &
reads \texttt{hexagon\_\allowbreak{}scratch/\allowbreak{}scan.json} (double) & seconds (the scan
itself: 40 min) \\
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}c512\_\allowbreak{}21\_\allowbreak{}exact\_\allowbreak{}v0.py} & 6.1, 6.3 & sympy, exact &
minutes \\
\texttt{hexagon\_\allowbreak{}exp3\_\allowbreak{}v5\_\allowbreak{}window\_\allowbreak{}v0.py} & 6.2, 6.4 & exact
(linearisation); double and \texttt{mpmath} 50 digits & seconds \\
\texttt{hexagon\_\allowbreak{}exp4a\_\allowbreak{}lie\_\allowbreak{}multipliers\_\allowbreak{}exact\_\allowbreak{}v0.py} & 7.1, 7.2 &
\texttt{Fraction}, sympy & minutes \\
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}sym2\_\allowbreak{}vogel\_\allowbreak{}all\_\allowbreak{}simple\_\allowbreak{}v0.py} & 7.3, 7.4 & exact
(root systems) & minutes \\
\texttt{hexagon\_\allowbreak{}exp4b\_\allowbreak{}su3\_\allowbreak{}window\_\allowbreak{}v0.py} & 9 & double;
\texttt{mpmath} 30 digits & minutes \\
\texttt{hexagon\_\allowbreak{}exp4c\_\allowbreak{}casimir\_\allowbreak{}identity\_\allowbreak{}check\_\allowbreak{}v0.py} & 13, C.2 &
double & seconds \\
\texttt{hexagon\_\allowbreak{}exp6\_\allowbreak{}54d\_\allowbreak{}kappa\_\allowbreak{}v0.py} & 10.1 & double, ARPACK & 20
s \\
\texttt{hexagon\_\allowbreak{}exp6b\_\allowbreak{}54d\_\allowbreak{}kappa\_\allowbreak{}endpoints\_\allowbreak{}v0.py} & 10.2 & double,
ARPACK & 65 min \\
\texttt{hexagon\_\allowbreak{}exp6c\_\allowbreak{}54d\_\allowbreak{}supplementary\_\allowbreak{}v0.py} & 10.3 & double,
ARPACK, dense \(343\times343\) & 12 min \\
\texttt{hexagon\_\allowbreak{}exp7\_\allowbreak{}two\_\allowbreak{}block\_\allowbreak{}ratio\_\allowbreak{}map\_\allowbreak{}exact\_\allowbreak{}v0.py} & 6.1, 8.5,
11.3, 11.4 & sympy, exact; \texttt{mpmath} 50 digits & seconds \\
\texttt{hexagon\_\allowbreak{}exp8\_\allowbreak{}seed\_\allowbreak{}depth\_\allowbreak{}saddles\_\allowbreak{}v0.py} & 11.2 &
\texttt{mpmath} 40 and 60 digits & 3 min \\
\texttt{hexagon\_\allowbreak{}exp9\_\allowbreak{}54d\_\allowbreak{}saddle\_\allowbreak{}depth\_\allowbreak{}v0.py} & 11.2, 11.4 & double,
ARPACK & 10 min \\
\texttt{hexagon\_\allowbreak{}exp10\_\allowbreak{}54d\_\allowbreak{}symmetry\_\allowbreak{}restricted\_\allowbreak{}v0.py} & 11.5 &
double & seconds \\
\texttt{hexagon\_\allowbreak{}exp10b\_\allowbreak{}copy\_\allowbreak{}group\_\allowbreak{}u3\_\allowbreak{}v0.py} & 11.5 & double &
seconds \\
\texttt{plot\_\allowbreak{}hexagon\_\allowbreak{}figures\_\allowbreak{}v0.py} & Figures 1--6; 5.4, 6.4, 9 &
double; reads \texttt{results/\allowbreak{}}; writes
\texttt{results/\allowbreak{}plot\_\allowbreak{}hexagon\_\allowbreak{}figures\_\allowbreak{}v0.txt} & 10 s \\
\end{longtable}}
}

\subsection{Appendix B. Corrections of earlier reports and of earlier
drafts of this
paper}\label{appendix-b.-corrections-of-earlier-reports-and-of-earlier-drafts-of-this-paper}

Items 1 and 3--6 correct statements of the earlier reports
{[}A{]}--{[}G{]}; items 2 and 7 correct earlier drafts of this paper;
item 8 corrects a citation of an earlier draft.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The general proof of the multiplier formula \(\mu_R=3-C_2/h^\vee\)
  sketched in {[}A{]} is incomplete (Section 7.2); the formula is
  verified exactly here for six algebras.
\item
  An argument for \(\delta_Af\neq0\) via derivations, used in an earlier
  draft, is incorrect (Section 7.3, remark).
\item
  A comparison with a Ricci-flow stability threshold in {[}A{]} and
  {[}G{]} is not used here: the cited threshold does not match the
  literature on the stability of bi-invariant metrics, and the
  comparison is not needed for any result of this paper.
\item
  The statement that the maximal multiplier of \(S\) outside
  \(\Lambda^3\) for \(\mathfrak{su}(2)\) ``exceeds 3'' is not supported:
  the computed value is \(3.000000\) (Section 7.5).
\item
  Attraction windows of non-zero-cell defects of \(O_8\) obtained from
  long double-precision runs depend on the precision (Section 5.5).
  Results of the earlier reports that rest on long double-precision runs
  near weakly unstable or neutral directions of \(O_8\) should be read
  with this in mind.
\item
  The earlier reports treated the 54-dimensional crystal, a candidate
  origin of three generations, as if it were an attractor. In the full
  space \(\Lambda^3\) it is a saddle-type singularity with a bottomless
  seed valley; it attracts, for \(\kappa<16/29\), inside the subspace
  selected by \(\mathfrak{su}(5)\) together with a symmetry acting
  irreducibly on the three copies (Sections 10, 11).
\item
  In an earlier draft of this paper: the sign in the description of
  \(\mathrm{Tri}(W)\) was wrong (Section 6.1); \(\varphi\) was called
  repelling in \(V_5\), but it is a saddle with one superattracting
  direction (Section 6.2); the decay law at \(O_8\) was written
  \((cn)^{-1/2}\) per step of \(F^2\) instead of \((2cn)^{-1/2}\)
  (Section 6.3); the root \(r=1\) of the flat-Gram equation was
  described as the Jacobi truncation, but \(r=1\) is not a crystal in
  the Fibonacci family (Section 8); figure-derived numbers were not
  backed by output files (now
  \texttt{results/\allowbreak{}plot\_\allowbreak{}hexagon\_\allowbreak{}figures\_\allowbreak{}v0.txt}); and saddle-type
  behaviour of the 54-dimensional crystal was presented as evidence
  against the motivation, and windows were measured only from the side
  of large seeds, whereas the relevant quantities are the depth of the
  seed valley and the windows that select it (Section 11).
\item
  In an earlier draft, the title of {[}5{]} was given as ``\ldots of a
  tensor product\ldots{}''; the correct title is ``\ldots of a direct
  product\ldots{}''.
\end{enumerate}

\subsection{Appendix C. Complete list of computations, their initial
conditions, and whether they are
used}\label{appendix-c.-complete-list-of-computations-their-initial-conditions-and-whether-they-are-used}

This appendix lists every computation made for this paper --- the
programs of Appendix A, the programs reused from {[}G{]}, the
exploratory scripts, and the one-off commands typed during the work ---
with the complete initial conditions, the criteria, a summary of the
result, and whether and where the result is used. Nothing that was
computed for this paper is omitted, including runs that were superseded,
runs that used a flawed criterion, and runs whose results are
unfavourable to the motivation of Section 1.3. All exploratory scripts
and the full text of every one-off command together with its output are
kept in the folder \texttt{hexagon\_\allowbreak{}scratch/\allowbreak{}} (file
\texttt{adhoc\_\allowbreak{}computations\_\allowbreak{}raw.txt} for the one-off commands).

Status codes: \textbf{U} --- used in the paper (section given);
\textbf{S} --- superseded by a later program (which one, and why);
\textbf{N} --- not used (why); \textbf{R} --- reproduces or checks
another result.

\subsubsection{C.1 Initial-data models}\label{c.1-initial-data-models}

Because the iteration depends on the initial tensor, all initial-data
models used anywhere in the work are listed here once; the tables below
refer to them by label.

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3233}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3233}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3233}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
label
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
initial tensor
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
parameters actually used
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
M1 & Cayley--Dickson table \(T^{(N)}\) (integer entries \(0,\pm1\)) &
\(N=1,2,4,8,16\) \\
M2 & \(\mathrm{Norm}(x_O+s\,\varepsilon\,e_c)\), single-entry defect of
\(O_8\) & all 448 zero cells, \(s=+1\), \(\varepsilon=10^{-12}\),
\(10^{-8}\) (M2a); all 64 non-zero cells, \(s=\pm1\),
\(\varepsilon=10^{-8+0.5i}\), \(i=0,\dots,16\) (M2b); class
representatives \((0,0,0)\), \((0,1,1)\), \((1,0,1)\), \((1,1,0)\),
\((1,2,3)\), rel \(\pm1\), \(\varepsilon=10^{-8+k/2}\),
\(k=0,\dots,16\), and bisection points (M2c); cell \((1,2,3)\) rel
\(+1\) with \(\varepsilon\in\{10^{-3},0.1\}\) (M2d); cells \((0,5,5)\)
and \((0,1,0)\) with \(s=+1\), \(\varepsilon=10^{-6}\), \(10^{-3}\),
\(10^{-2}\), \(0.1\), \(0.3\) (M2e) \\
M3 & M2d plus symmetry breaking \(\eta\sin(n+1)\) on the 64 support
components \(n=0..63\), renormalised &
\(\eta\in\{0,10^{-20},10^{-12}\}\) \\
M4 & \(\cos\theta\,x_\varphi+\sin\theta\,u\) in \(V_5\) & \(\theta\)
every \(5^\circ\) in \([-90^\circ,90^\circ]\) (M4a); every integer
degree in \([-89^\circ,89^\circ]\), bisection points,
\(\varepsilon=\tan\theta=\pm10^{-4},\pm10^{-8},\pm10^{-12}\) (M4b);
every \(0.1^\circ\) in \([-89.9^\circ,89.9^\circ]\) (M4c) \\
M5 & \(\cos\theta\,\hat f+\sin\theta\,\hat v_R\) for
\(\mathfrak{su}(3)\), \(R\in\{\mathbf{27},\mathbf8\}\) & \(\theta\) at
\(-60,-30,-5,5,30,60,85\) degrees (M5a); every integer degree in
\([-89,89]\), \(\pm10^{-3}\), \(\pm10^{-6}\) degrees (M5b);
\(1^\circ,10^\circ,45^\circ\) (M5c) \\
M6 & structure constants \(f\) and \(f+\delta_Af\) directions &
\(\mathfrak{su}(2),\mathfrak{su}(3),\mathfrak{so}(5),\mathfrak{so}(6),\mathfrak{so}(7),\mathfrak{so}(8)\);
seed \(A\) deterministic integer matrices (see programs) \\
M7 & \(U^*\) (54-dim) with copy-1 blocks scaled by \(1\pm10^{-3}\)
(copy1\((\pm)\)) & \(\kappa=0.1\), \(0.2\), \(0.3\), \(0.4\), \(0.5\),
\(0.6\), \(0.7\), \(0.74\), \(0.76\), \(0.8\), \(0.9\), \(1.0\) \\
M8 & \(U^*+\delta W\), \(W_n=\sin(0.7n+0.3)\) projected (gen) &
\(\delta\in\{10^{-6},10^{-3},10^{-1}\}\), same \(\kappa\) grid \\
M9 & \(U^*+\delta W'\), \(W'_n=\sin(1.7n+0.4)\) projected (gen\('\)) &
\(\delta\in\{10^{-6},10^{-3},10^{-1}\}\), \(\kappa=0.3\) \\
M10 & copy1\((-10^{-3})\) combined with copy-2 blocks scaled by
\(1+10^{-6}\) & \(\kappa=0.3\) \\
M11 & two-block ray \(xA+yB\) (\(\varphi\) split along the line
\(\{0,1,2\}\)) and \(T(r,1)\) for
\(\mathfrak{su}(N)+k(\mathbf N\oplus\bar{\mathbf N})\) &
\(r_0=1\pm10^{-6}\), \(1.01\), \(0.99\), \(0.5\), \(2\), \(-1\),
\(-0.4\), \(-0.6\), \(\pm10\), \(0\); \((N,k)\) Fibonacci up to
\((89,55)\) \\
M12 & deterministic generic tensors for identity checks & \(N=4,5,6\);
\(\sin/\cos\) patterns (one early check used seeded random numbers, see
C.5) \\
M13 & seed valleys: \(V_5\) great circle with
\(\varepsilon=\tan\theta=10^{-1}\) \ldots{} \(10^{-40}\);
\(\mathfrak{su}(3)\) along \(\mathbf8\) with \(\theta=10^{0}\) \ldots{}
\(10^{-12}\) degrees; \(O_8\) zero cell \((0,1,0)\) with
\(\varepsilon=10^{-2}\) \ldots{} \(10^{-40}\); \(O_8\) non-zero cells
\((1,2,3)\), \((0,0,0)\) (rel \(+1\)) with \(\varepsilon=10^{-4}\)
\ldots{} \(10^{-30}\) & the exponents listed in Section 11.2 \\
M14 & \(U^*+\delta W\) as in M8 &
\(\delta=10^{-2},10^{-4},\dots,10^{-14}\); \(\kappa=1\) and \(0.3\) \\
\end{longtable}}
}

\subsubsection{C.2 Programs of this
paper}\label{c.2-programs-of-this-paper}

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1617}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
program
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
initial data
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
map / precision / length
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
criterion
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
result (summary)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{hexagon\_\allowbreak{}exp0\_\allowbreak{}structure\_\allowbreak{}checks\_\allowbreak{}v0.py} & M1 (\(n=4,8\)),
two-block tensors \((N,k)=(2,1)\), \((2,2)\), \((3,1)\), \((3,2)\),
\((4,1)\), \((5,3)\), M12 (\(N=6\)) & exact integers (a), double
(b)--(f) & exact equality; residuals & Clifford-degree spectrum exact;
two-block formula to \(\le1.4\times10^{-14}\); flatness only for
\(N^2-Nk-k^2=1\); \((2,1)\) is a \(G_2\) form; gradient identity on
\(\Lambda^3,\mathrm{Sym}^3\) & U (2.3, 3.2, 8) \\
\texttt{hexagon\_\allowbreak{}exp1\_\allowbreak{}composition\_\allowbreak{}tables\_\allowbreak{}exact\_\allowbreak{}v0.py} & M1 & exact
integers, \texttt{Fraction} & exact equality & Proposition 3.4 & U
(3.3) \\
\texttt{hexagon\_\allowbreak{}exp2\_\allowbreak{}o8\_\allowbreak{}defect\_\allowbreak{}window\_\allowbreak{}v0.py} & M2a (full map), M2c
(64-cell map) & double; 40-digit \texttt{mpmath} at bracket ends;
\(K=3000\) (class table), \(20000\)--\(160000\) (windows) & captured /
departed (Section 5) & Observation 5.1, class table, Result 5.2,
double-precision brackets for the other classes & U (5.1--5.5) \\
\texttt{hexagon\_\allowbreak{}exp2b\_\allowbreak{}edge\_\allowbreak{}sensitivity\_\allowbreak{}v0.py} & M2c near the four
double-precision brackets (offsets \(-10^{-2},\dots,+3\cdot10^{-2}\)) &
double vs 40 digits, \(K=40000\) & same & all 36 comparisons differ
(double departed, 40 digits captured except one undecided) & U (5.5) \\
\texttt{hexagon\_\allowbreak{}exp2c\_\allowbreak{}symmetry\_\allowbreak{}protection\_\allowbreak{}v0.py} & M2d, M3 & double
to \(3.2\cdot10^5\); 40 digits to \(8\cdot10^4\) & residual series;
separation growth & plateau \(0.1717\); \(g=1.0003396\) & U (5.5) \\
\texttt{hexagon\_\allowbreak{}exp2d\_\allowbreak{}full\_\allowbreak{}scan\_\allowbreak{}summary\_\allowbreak{}v0.py} & M2b and M2a
(\(\varepsilon=10^{-8}\)) (reads \texttt{scan.json}) & double, full map,
\(K=3000\) & \(r\) and \(r_2=\lVert F^2(U)-U\rVert\) at \(K\) & see C.4
(scan.py) & U (5.3) \\
\texttt{hexagon\_\allowbreak{}exp3\_\allowbreak{}v5\_\allowbreak{}window\_\allowbreak{}v0.py} & M4b & exact linearisation;
double and 50-digit \texttt{mpmath}; up to \(2\cdot10^5\) steps &
distance \(0.02\) to the four orbit points; \(10^{-6}\) to \(e_{000}\) &
Proposition 6.2, Result 6.5 & U (6.2, 6.4) \\
\texttt{hexagon\_\allowbreak{}exp4a\_\allowbreak{}lie\_\allowbreak{}multipliers\_\allowbreak{}exact\_\allowbreak{}v0.py} (final version)
& M6 & exact \texttt{Fraction}/sympy & exact proportionality &
Proposition 7.3 for 6 algebras & U (7.1, 7.2) \\
\texttt{hexagon\_\allowbreak{}exp4b\_\allowbreak{}su3\_\allowbreak{}window\_\allowbreak{}v0.py} (final version) & M5b &
double, \(K=3000\); 30-digit check at \(5^\circ\) (300 steps) & fixed
point within \(10^{-12}\), identified by \(\lambda\) & all 178+4 starts
to \(\lambda=-1/6\); out-of-plane part \(\sim\tan^2\theta\) & U (9) \\
\texttt{hexagon\_\allowbreak{}exp4c\_\allowbreak{}casimir\_\allowbreak{}identity\_\allowbreak{}check\_\allowbreak{}v0.py} & M6-type
algebras \(\mathfrak{su}(2,3,4)\), \(\mathfrak{so}(5,7,8)\),
\(\mathfrak{sp}(2,3)\), deterministic \(A\) & double & relative residual
& candidate identity (**) holds to \(\le8.7\times10^{-15}\) for
symmetric \(A\), fails for non-symmetric \(B\) & N (only an observation
toward an open proof; mentioned in 13) \\
\texttt{hexagon\_\allowbreak{}exp6\_\allowbreak{}54d\_\allowbreak{}kappa\_\allowbreak{}v0.py} & \(U^*\) & double, ARPACK &
Rayleigh quotients & Result 10.2 & U (10.1) \\
\texttt{hexagon\_\allowbreak{}exp6b\_\allowbreak{}54d\_\allowbreak{}kappa\_\allowbreak{}endpoints\_\allowbreak{}v0.py} & M7, M8 & double,
\(K=4000\) per run, 60 runs & endpoint \(\lambda\), residual, Gram rank
& Result 10.3 & U (10.2) \\
\texttt{hexagon\_\allowbreak{}exp6c\_\allowbreak{}54d\_\allowbreak{}supplementary\_\allowbreak{}v0.py} & \(\varphi\) on
\(\mathbb R^7\); \(U^*\); M7 at \(\kappa=0.3\); M9; M10 & double; dense
\(343\times343\) operator; ARPACK; up to 6000 steps & as in 6b &
\(\varphi\): \(-5/3\) (\(\times27\)), \(1\) (\(\times7\)); sectors of
the unstable directions of \(U^*\); \(\kappa=0.3\) trajectories;
copy-symmetry breaking leads to \(\varphi\)-type; gen\('\) leads to
\(\varphi\)-type & U (10.3) \\
\texttt{hexagon\_\allowbreak{}exp7\_\allowbreak{}two\_\allowbreak{}block\_\allowbreak{}ratio\_\allowbreak{}map\_\allowbreak{}exact\_\allowbreak{}v0.py} & M11;
\(W\subset V_5\) & exact sympy; 50-digit \texttt{mpmath} & fixed points
and \(g'\); \(\lvert r\rvert>10^{30}\) & \(g'=-5/3\) (\(\varphi\)),
\(-21/8\) (54-dim), \(-296/105\), \(-2037/715\), \(-6985/2448\); all 12
starts of (c) to the pure \(\mathfrak{su}(2)\) block;
\(\mathrm{Tri}(W)\subset\{x_2=x_3=-x_1\}\); (e) \(g'=-k(N+3k)/(Nk+1)\)
and the in-plane \(\kappa\)-windows up to \((10946,6765)\), limit
\((3\sqrt5-1)/11\) & U (6.1, 8.5, 11.3, 11.4) \\
\texttt{hexagon\_\allowbreak{}exp8\_\allowbreak{}seed\_\allowbreak{}depth\_\allowbreak{}saddles\_\allowbreak{}v0.py} & M13 &
\texttt{mpmath} 40 and 60 digits & first exit from the neighbourhood;
capture & bottomless valleys, slopes \(3.312\), \(3.286\), \(4.530\)
against \(3.322\), \(3.322\), \(4.508\); non-zero-cell seeds neutral
down to \(10^{-30}\) & U (11.2) \\
\texttt{hexagon\_\allowbreak{}exp9\_\allowbreak{}54d\_\allowbreak{}saddle\_\allowbreak{}depth\_\allowbreak{}v0.py} & M14 & double, ARPACK
(\(120+120\) eigenvalues) & first exit from the \(0.1\)-ball &
\(\ge120\) unstable directions on each side; slopes \(2.464\)
(\(\kappa=1\)), \(7.661\) (\(\kappa=0.3\)) against \(2.386\), \(7.600\)
& U (11.2, 11.4) \\
\texttt{hexagon\_\allowbreak{}exp10\_\allowbreak{}54d\_\allowbreak{}symmetry\_\allowbreak{}restricted\_\allowbreak{}v0.py} & \(U^*\) and
invariant subspaces & double & closure under Tri; multipliers &
\(\mathfrak{su}(5)\): \(-2.625\), \(2.0625\) (\(\times8\)); with
\(S_3\): \(-2.625\), \(2.0625\); with copy rotations: \(-2.625\) only,
attractor for \(\kappa<16/29\) & U (11.5) \\
\texttt{hexagon\_\allowbreak{}exp10b\_\allowbreak{}copy\_\allowbreak{}group\_\allowbreak{}u3\_\allowbreak{}v0.py} & \(U^*\), the
10-dimensional \(\mathfrak{su}(5)\)-invariant subspace & double &
invariance under all 24 generators and under \(U(3)\); tangent operator
on the eight directions & invariance \(4.4\times10^{-16}\); closed under
\(U(3)\) to \(2.5\times10^{-15}\); \(U^*\) and the plane
\(U(3)\)-invariant exactly; the eight directions (adjoint of
\(\mathfrak{su}(3)\)) have multiplier \(33/16\) to
\(2.3\times10^{-15}\); uniform mixing direction is among them; (e) the
invariant subspace and multipliers for the copy groups \(U(1)\),
\(U(3)\), \(SU(3)\), \(SO(3)\), \(S_3\), \(\mathbb Z_3\),
\(\mathbb Z_2^2\), \(\mathbb Z_2^3\), \(A_4\) and the signed
permutations & U (11.5) \\
\texttt{plot\_\allowbreak{}hexagon\_\allowbreak{}figures\_\allowbreak{}v0.py} & M4c, M2d, M5c; reads results &
double & --- & Figures 1--6 & U \\
\texttt{make\_\allowbreak{}hexagon\_\allowbreak{}appendix\_\allowbreak{}v0.py},
\texttt{build\_\allowbreak{}tex\_\allowbreak{}hexagon\_\allowbreak{}20261202.py} & --- & --- & --- & Appendix
D; TeX/PDF & U \\
\end{longtable}}
}

\subsubsection{C.3 Programs reused from Rapid Report
G}\label{c.3-programs-reused-from-rapid-report-g}

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
program
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
initial data
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
precision
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
result used here
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}c512\_\allowbreak{}21\_\allowbreak{}exact\_\allowbreak{}v0.py} & \(V_5\), \(x_O\) & exact
sympy & 14-monomial map; \(c=512/21\) and all coefficients & U (6.1,
6.3) \\
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}sym2\_\allowbreak{}vogel\_\allowbreak{}all\_\allowbreak{}simple\_\allowbreak{}v0.py} & root systems of 35
algebras & exact & decompositions of \(\mathrm{Sym}^2\mathfrak g\) & U
(7.3, 7.4) \\
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}216\_\allowbreak{}sandwich\_\allowbreak{}classification\_\allowbreak{}v0.py} & all 216
variants on M1 and on a deterministic \(4\times4\times4\) tensor &
double & patterns, 10 octonion-keeping variants, classes & U
(4.1--4.3) \\
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}216\_\allowbreak{}sandwich\_\allowbreak{}theorem\_\allowbreak{}v0.py} & same & double &
condition (C), periods, Lie signs & U (4.2) \\
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}sym\_\allowbreak{}sandwich\_\allowbreak{}analysis\_\allowbreak{}v0.py} & \(O_8\);
deterministic tensors \(N=3,4,6\);
\(\mathfrak{su}(2),\mathfrak{su}(3)\); single-entry defects \(+10^{-4}\)
on all 512 cells (150 steps) and long runs at cell \((1,2,4)\)
(\(\varepsilon=10^{-4},10^{-2}\), \(10^5\) steps) under \(S\) & double;
exact Brauer--Klimyk for \(D_4\) & symmetry algebras, \(O_8\) spectra
and blocks, defect comparison & U (2.2, 2.3, 4.3, 4.4, 7.5) \\
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}sandwich\_\allowbreak{}clifford\_\allowbreak{}vogel\_\allowbreak{}check\_\allowbreak{}v0.py} & M1;
\(\mathfrak{su}(3)\to\mathfrak{su}(2)\),
\(\mathfrak{su}(8)\to\mathfrak{su}(5)\) truncations;
\(\mathfrak{so}(5)\) & double & independent check of 3.3 and 8;
\(\mathfrak{so}(5)\) Casimir spectrum & R (3.3, 8) \\
Antigravity's \texttt{rep\_\allowbreak{}classification.py}, \texttt{rep\_\allowbreak{}theorem.py}
(copies in the scratch folder) & as their originals & double &
reproduced and compared line by line with the logs of {[}G{]} before
publication of {[}G{]} & R (not cited here) \\
\end{longtable}}
}

\subsubsection{\texorpdfstring{C.4 Exploratory scripts (folder
\texttt{hexagon\_\allowbreak{}scratch/\allowbreak{}})}{C.4 Exploratory scripts (folder hexagon\_scratch/)}}\label{c.4-exploratory-scripts-folder-hexagon_scratch}

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1940}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
script
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
initial data
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
precision / length
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
status and reason
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{probe.py} & M2e; a moved table \(g\cdot O_8\) with
\(X=I+0.3\sin(\cdot)\), \(Y\) from QR of \(\cos(\cdot)\) & double, full
map, 4000 steps & \(r(g\cdot O_8)=4.0\times10^{-15}\), period-2 residual
\(9.9\times10^{-16}\) (test of the orbit residual); non-zero cell
\((0,5,5)\): \(r=9.0\times10^{-6}\), \(8.9\times10^{-3}\),
\(5.7\times10^{-2}\), \(0.17\), \(0.74\) at \(n=4000\) for
\(\varepsilon=10^{-6}\), \(10^{-3}\), \(10^{-2}\), \(0.1\), \(0.3\);
zero cell \((0,1,0)\): departs for all five \(\varepsilon\) (\(r=2\) or
\(9.9\) by \(n=100\)) & S by \texttt{hexagon\_\allowbreak{}exp2} (first probe;
defined the orbit residual) \\
\texttt{scan.py} (output \texttt{scan.json}, 2393 s) & M2b, M2a
(\(\varepsilon=10^{-8}\)) & double, full map, \(K=3000\) & for
\(\varepsilon\le3.2\cdot10^{-5}\) all 128 runs have \(r_2<10^{-12}\) and
\(r=3\varepsilon\) (\(000\), \(a0a\)) or \(9\varepsilon\) (others); for
\(10^{-4}\le\varepsilon\le0.1\) none has \(r_2<10^{-12}\), median
\(r/\varepsilon\) falls from \(9.00\) to \(1.55\); at
\(\varepsilon=10^{-0.5}\) 64 of 128 have \(r_2<10^{-12}\) and \(r\)
splits by class and sign (\(\log_{10}r=-1.861\) for \(000,a0a\) rel
\(-1\); \(0.301\) for \(000,a0a\) rel \(+1\); \(-0.348\) / \(-0.082\)
for the other classes rel \(-1\) / \(+1\)); at \(\varepsilon=1\) all
depart; all 448 zero cells depart by step 40 & U (summarised by
\texttt{hexagon\_\allowbreak{}exp2d}, Section 5.3; the window edges were then
measured by \texttt{hexagon\_\allowbreak{}exp2}) \\
\texttt{v5probe.py} & M4a & double, 20000 steps & positive
\(\theta\le45^\circ\) end within \(1.4\times10^{-3}\) of the \(O_8\)
orbit; negative \(\theta\) reported as ``other'' & S by
\texttt{hexagon\_\allowbreak{}exp3}: the classification compared only with
\(x_O,F(x_O)\) and missed the images \(\Sigma_0x_O,\Sigma_0F(x_O)\)
under the sign flip of \(e_0\); the negative angles go to these
images \\
\texttt{k54.py} & M7 for \(\kappa\in\{0.1,0.3,0.5,1.0\}\) & double, 3000
steps; ARPACK at \(\kappa=0.3\) & identical endpoints to Result 10.3 at
these \(\kappa\); Gram eigenvalue ratio \(0.504572\) for the two-copy
tensor & S by \texttt{hexagon\_\allowbreak{}exp6b} (finer \(\kappa\) grid, generic
starts, dwell times) \\
\texttt{symtest.py} & M2d, M3 & double and 40 digits & same numbers as
\texttt{hexagon\_\allowbreak{}exp2c} (a), (b) & S by \texttt{hexagon\_\allowbreak{}exp2c} (adds
the growth factor) \\
\texttt{lie.py} + one-off check X3 & \(\mathfrak{su}(2,3,4)\),
\(\mathfrak{so}(5,7,8)\), \(\mathfrak{sp}(2,3)\) & double & identity
(**) & S by \texttt{hexagon\_\allowbreak{}exp4c} (X3 used seeded random matrices) \\
\texttt{drift.py} & \(O_8\) + \(10^{-4}\) at six cells, operator \(S\) &
double, 20000 steps & drift of single-entry defects under \(S\) (written
for {[}G{]}) & R (its content is in
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}sym\_\allowbreak{}sandwich\_\allowbreak{}analysis\_\allowbreak{}v0.py}, Section 4.4) \\
\end{longtable}}
}

\subsubsection{C.5 One-off commands}\label{c.5-one-off-commands}

Each item gives the inputs and the outputs as recorded in
\texttt{hexagon\_\allowbreak{}scratch/\allowbreak{}adhoc\_\allowbreak{}computations\_\allowbreak{}raw.txt}.

{\def\LTcaptype{none} 
{\footnotesize\setlength{\tabcolsep}{4pt}\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2425}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
item
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
what was computed (initial data)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
X1 & gradient identity on \(N=5\) tensors drawn with
\texttt{numpy.random.default\_\allowbreak{}rng(1)} (symmetric, antisymmetric,
antisymmetric in legs 1--3, general) &
\(\lVert\nabla I-4\mathrm{Tri}\rVert/\lVert\mathrm{Tri}\rVert=2.9\times10^{-16},1.2\times10^{-15},6.0\times10^{-16},3.5\)
& S by \texttt{hexagon\_\allowbreak{}exp0} (f) (deterministic tensors); the only use
of random numbers besides X3 \\
X2 & invariance of \(W\) in \(V_5\) (exact sympy); values of the
exceptional rows of the \(\mathrm{Sym}^2\) table &
\(\mathrm{Tri}(W)\not\subset W\), \(\mathrm{Tri}^2(W)\subset W\); table
values confirmed & S by \texttt{hexagon\_\allowbreak{}exp7} (d) (which also
identifies \(\mathrm{Tri}(W)\subset\{x_2=x_3=-x_1\}\)) \\
X3 & identity (**) with seeded random symmetric and non-symmetric
matrices (\texttt{default\_\allowbreak{}rng(0)}) on 8 algebras & symmetric:
\(\le8.9\times10^{-15}\); non-symmetric: \(1.6\)--\(5.0\) & S by
\texttt{hexagon\_\allowbreak{}exp4c} \\
X4 & Cayley--Dickson tables of \texttt{bm\_\allowbreak{}product\_\allowbreak{}algebra\_\allowbreak{}tables\_\allowbreak{}v0}
vs \texttt{hexagon\_\allowbreak{}exp1} & identical for \(N=2,4,8,16\) & R \\
X5 & timing of the full map (3000 steps: 0.91 s) & --- & N (planning) \\
X6 & first version of \texttt{hexagon\_\allowbreak{}exp4a}, in which \(h\) was a
float & wrong output: ``\(\mu=3\)'' for the \(\mathfrak{su}(2)\) Cartan
square and ``\(\mu=\) None'' for \(\mathfrak{so}(8)\) & S (float
contamination broke the exact comparison; fixed by using
\texttt{Fraction}; corrected output agrees with Proposition 7.3) \\
X7 & grouping of \texttt{scan.json} by class and relative sign
(\(\varepsilon=0.1,10^{-0.5}\)) & see C.4 & U via
\texttt{hexagon\_\allowbreak{}exp2d} \\
X8 & change of the capture criterion in \texttt{hexagon\_\allowbreak{}exp2} from
``\(r_K<r_{K/2}\), or both \(<10^{-6}\)'' to ``\(r_K<0.5\) and
\(r_K\le r_{K/2}(1+10^{-6})\)''; timing of double vs \texttt{longdouble}
& \texttt{longdouble} gives no speed or precision difference & see
C.6 \\
X9 & \(\varepsilon\) and bit length of \texttt{numpy.longdouble} &
identical to \texttt{float64} (64 bits) on this machine & U (reason for
using \texttt{mpmath}) \\
X10 & support invariance: generic tensor on the 64 support cells of
\(O_8\) & \(\mathrm{Tri}\) has no component outside the support; at most
8 products per entry & U (5.2) \\
X11 & first version of \texttt{hexagon\_\allowbreak{}exp4b} classification
(``departed'' if \(\lambda\ne-1/16\)) at \(\theta=\pm5,\pm30,\pm60,85\)
degrees & all reached \(\lambda=-1/6\) with residual
\(\le3.2\times10^{-16}\) & S by the final \texttt{hexagon\_\allowbreak{}exp4b}
(classification by endpoint) \\
X12 & \(\mathrm{Tri}(\varphi)\) on the integer table (\(42\) entries) &
\(\mathrm{Tri}(\varphi)=3\varphi\) exactly & U via
\texttt{hexagon\_\allowbreak{}exp7} (a) \\
X13 & ratio map of \(\varphi\) split along \(\{0,1,2\}\) &
\(P_0=-x^3+4y^3\), \(P_1=y^2(2x+y)\), \(g'(1)=-5/3\) & U via
\texttt{hexagon\_\allowbreak{}exp7} \\
X14 & iteration of that ratio map (50 digits) and \(g'\) for the
Fibonacci crystals & all 12 starts to \(\lvert r\rvert>10^{30}\);
\(g'=-5/3\), \(-21/8\), \(-296/105\), \(-2037/715\) & U via
\texttt{hexagon\_\allowbreak{}exp7} \\
X15 & timing of the 54-dim map by \texttt{einsum} (11.9 s) and by
batched sandwich (0.02 s); agreement \(2.7\times10^{-20}\) & --- & U
(method of \texttt{hexagon\_\allowbreak{}exp6}) \\
X16 & full \(\Lambda^3\) spectrum of \(\varphi\) on \(\mathbb R^7\) &
\(-5/3\) (\(\times27\)), \(1\) (\(\times7\)) & U via
\texttt{hexagon\_\allowbreak{}exp6c} (a) \\
X17 & sector weights of the eight unstable directions of \(U^*\)
returned by the eight-eigenvalue run & see Section 10.3 & U via
\texttt{hexagon\_\allowbreak{}exp6c} (b) \\
X18 & \(\kappa=0.3\) trajectories of M7; M10; M9 & see Section 10.3 & U
via \texttt{hexagon\_\allowbreak{}exp6c} (c), (d) \\
X19 & out-of-plane part of \(F\) for M5 & see Section 9 & U via
\texttt{hexagon\_\allowbreak{}exp4b} \\
\end{longtable}}
}

\subsubsection{C.6 Changes of programs and criteria during the
work}\label{c.6-changes-of-programs-and-criteria-during-the-work}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Capture criterion of \texttt{hexagon\_\allowbreak{}exp2}.} The first
  criterion (``\(r_K<r_{K/2}\), or both below \(10^{-6}\)'') classified
  as undecided the defects whose residual stays constant at
  \(3\varepsilon\) or \(9\varepsilon\) (neutral, Section 5.2). It was
  replaced, before any window edge was measured, by ``\(r_K<0.5\) and
  \(r_K\le r_{K/2}(1+10^{-6})\)''. All results in the paper use the
  second criterion. Section 1.4 records this change.
\item
  \emph{Precision plan of \texttt{hexagon\_\allowbreak{}exp2}.} Extended precision
  via \texttt{numpy.longdouble} was planned first; since it equals
  \texttt{float64} on this machine (X9), the 64-cell map with
  \texttt{mpmath} (40 digits) was introduced instead.
\item
  \emph{Exactness of \texttt{hexagon\_\allowbreak{}exp4a}.} A float in the
  normalisation broke the exact comparison (X6); fixed with
  \texttt{Fraction}; three \(\mathfrak{so}(N)\) algebras were added
  later.
\item
  \emph{Classification of \texttt{hexagon\_\allowbreak{}exp4b}.} Reframed from
  ``captured by \(\mathfrak{su}(3)\) / departed'' to ``which endpoint''
  (X11); the out-of-plane check was added after the question whether
  rounding drives the departure.
\item
  \emph{\texttt{hexagon\_\allowbreak{}exp3}.} The images under the sign flip
  \(\Sigma_0\) were added to the targets after \texttt{v5probe.py}
  misclassified the negative angles.
\item
  \emph{\texttt{hexagon\_\allowbreak{}exp6}.} The Tri evaluation was replaced by
  batched matrix products (X15) and a symmetry check of the linearised
  operator was added.
\item
  \emph{\texttt{hexagon\_\allowbreak{}exp0}.} A first version had an off-by-one error
  in the Fibonacci indices of the comparison list and tested a spanning
  property for \(n=4\) that does not hold; both were corrected before
  the results were used.
\item
  \emph{\texttt{hexagon\_\allowbreak{}exp7}.} A first version asserted that \(r=1\)
  is a root of \(Q\) for the Fibonacci family; the assertion failed:
  \(P_0(1,1)-P_1(1,1)=-Q(1)=-(Nk+1)/(2N)\neq0\) (e.g.~\(-3/4\) for
  \((2,1)\) and \(-8/5\) for \((5,3)\)), which exposed an incorrect
  parenthetical remark in an earlier draft of Theorem 8.3; the remark is
  removed.
\item
  \emph{Random numbers.} Two one-off checks (X1, X3) used seeded
  pseudo-random tensors; both were redone with deterministic tensors
  (\texttt{hexagon\_\allowbreak{}exp0} (f), \texttt{hexagon\_\allowbreak{}exp4c}), and no result
  of the paper rests on them.
\end{enumerate}

\subsubsection{C.7 What was not
computed}\label{c.7-what-was-not-computed}

Couplings other than convention A of {[}D{]}; dynamics of the Fibonacci
crystals \((13,8)\) and beyond (only their in-plane multipliers are
computed); symmetry-breaking tests for the defect classes \(000\),
\(a0a\) other than double-precision rounding; the class \(aa0\) in
Experiments 2b and 2c; the basin of \(O_8\) off the great circle in
\(V_5\); any test in the full (non-\(\Lambda^3\)) space for the
54-dimensional crystal.

\subsection{Provenance statement}\label{provenance-statement}

\begin{itemize}
\tightlist
\item
  \textbf{Author and responsibility:} Noriaki Kihara (ORCID
  0009-0004-6753-4020) is the sole human author and takes full
  responsibility for the mathematical statements, scope declarations and
  citations. No AI system is listed as an author.
\item
  \textbf{Text generation status:} mainly AI-generated, under the
  author's direction (the framework, problem selection, scope
  restrictions and critical review were directed by the author; symbolic
  and numerical verification scripts and the English and Japanese
  manuscripts were produced with AI assistance and checked against the
  program outputs).
\item
  \textbf{Human understanding scope:} some parts (about 30\% of the
  content, by the author's own estimate).
\item
  \textbf{Tool attributions:} Claude (Anthropic; claude.ai and Claude
  Code) and Antigravity (Google Gemini) were used for computations,
  cross-checking and drafting.
\end{itemize}

\subsection{References}\label{references}

Reports by the author (Zenodo; Concept DOIs). None of their claims is
used as a premise here (Section 1.4).

\begin{itemize}
\tightlist
\item
  {[}S{]} N. Kihara, \emph{Synthesis of Unified Structures in the 3D
  Cubic Triangle-Loop Product and Self-Review Audit of 18 Prior Papers},
  Zenodo (2026), doi:10.5281/zenodo.24667653.
\item
  {[}A{]} N. Kihara, \emph{Schur--Casimir Stability Theorem and Product
  Splitting of \(E_8\) in the 3D Cubic Triangle-Loop Product (Rapid
  Report A)}, Zenodo (2026), doi:10.5281/zenodo.24672927.
\item
  {[}B{]} N. Kihara, \emph{The Triangle-Loop Product versus Other Cubic
  Self-Contractions: Tetrahedral Tensor Model, Melonic Type, and 216
  Triangle-Loop Variants (Rapid Report B)}, Zenodo (2026),
  doi:10.5281/zenodo.24672929.
\item
  {[}C{]} N. Kihara, \emph{Tri-Only Instability Band Across All Six GUT
  Cascade Steps, Block-Closure Nonlinear Winner-Take-All, and
  Angle-Tripling Map Outside \(\Lambda^3\) in the 3D Triangle-Loop
  Product (Rapid Report C)}, Zenodo (2026), doi:10.5281/zenodo.24675249.
\item
  {[}D{]} N. Kihara, \emph{\(E_8\) \(\Lambda^3\) Maximum \(7/5\),
  Unit-Element Instability in the Full Tensor Space, Sign Conventions of
  the \(\kappa\) Coupling, and the Emergence of the \(G_2\) 3-Form
  (\(\lambda=+1/14\)) in the 3D Cubic Triangle-Loop Product (Rapid
  Report D)}, Zenodo (2026), doi:10.5281/zenodo.24688105.
\item
  {[}E{]} N. Kihara, \emph{\(\tau^{-1/2}\) Convergence from the \(G_2\)
  3-Form \(\varphi\) to the Octonion Table, the \(GL(N)\times O(N)\)
  Symmetry of Tri, and the Octonion Table as a Saddle in the Full Tensor
  Space (Rapid Report E)}, Zenodo (2026), doi:10.5281/zenodo.24704977.
\item
  {[}F{]} N. Kihara, \emph{Universal Theorem for Anti-Jacobi Two-Block
  Positive-Eigenvalue Crystals: Unification of the \(G_2\) 3-Form and
  the \(\lambda>0\) Crystals of \(E_8\) Decompositions, and the
  Fibonacci Classification of Flat Gram Matrices (Rapid Report F)},
  Zenodo (2026), doi:10.5281/zenodo.24704979.
\item
  {[}S-AF{]} N. Kihara, \emph{Pure-Mathematical Unified Structures
  Generated by the Triangle-Loop Product Tri(T) on 3D Cubic Arrays
  (Synthesis of Rapid Reports A--F)}, Zenodo (2026),
  doi:10.5281/zenodo.24706118.
\item
  {[}G{]} N. Kihara, \emph{Matrix-Sandwich Representation and Vogel's
  Universal Decomposition of the Triangle-Loop Product (Rapid Report
  G)}, Zenodo (2026), doi:10.5281/zenodo.24714296 (version 1.1:
  doi:10.5281/zenodo.24714533).
\end{itemize}

Other literature.

\begin{itemize}
\tightlist
\item
  {[}1{]} J. C. Baez, The octonions, \emph{Bull. Amer. Math. Soc.}
  \textbf{39} (2002), 145--205, doi:10.1090/S0273-0979-01-00934-X.
\item
  {[}2{]} R. L. Bryant, Some remarks on \(G_2\)-structures, in
  \emph{Proceedings of Gökova Geometry-Topology Conference 2005},
  International Press (2006), 75--109, arXiv:math/0305124.
\item
  {[}3{]} J. Carr, \emph{Applications of Centre Manifold Theory},
  Applied Mathematical Sciences \textbf{35}, Springer, New York (1982),
  doi:10.1007/978-1-4612-5929-9.
\item
  {[}4{]} J. E. Humphreys, \emph{Introduction to Lie Algebras and
  Representation Theory}, Graduate Texts in Mathematics \textbf{9},
  Springer, New York (1972), doi:10.1007/978-1-4612-6398-2.
\item
  {[}5{]} A. U. Klimyk, Decomposition of a direct product of irreducible
  representations of a semisimple Lie algebra into a direct sum of
  irreducible representations, \emph{Amer. Math. Soc. Transl. (2)}
  \textbf{76} (1968), 63--73.
\item
  {[}6{]} R. B. Lehoucq, D. C. Sorensen and C. Yang, \emph{ARPACK Users'
  Guide: Solution of Large-Scale Eigenvalue Problems with Implicitly
  Restarted Arnoldi Methods}, SIAM, Philadelphia (1998),
  doi:10.1137/1.9780898719628.
\item
  {[}7{]} P. Vogel, The universal Lie algebra, preprint, preliminary
  version (June 1999).
\item
  {[}8{]} P. Deligne, La série exceptionnelle de groupes de Lie,
  \emph{C. R. Acad. Sci. Paris Sér. I Math.} \textbf{322}(4) (1996),
  321--326.
\item
  {[}9{]} R. Harvey and H. B. Lawson, Calibrated geometries, \emph{Acta
  Math.} \textbf{148} (1982), 47--157, doi:10.1007/BF02392726.
\item
  {[}10{]} A. Hurwitz, Über die Komposition der quadratischen Formen,
  \emph{Math. Ann.} \textbf{88} (1923), 1--25.
\item
  {[}11{]} J. Radon, Lineare Scharen orthogonaler Matrizen, \emph{Abh.
  Math. Sem. Univ. Hamburg} \textbf{1} (1922), 1--14,
  doi:10.1007/BF02940576.
\item
  {[}12{]} J. M. Landsberg and L. Manivel, A universal dimension formula
  for complex simple Lie algebras, \emph{Adv. Math.} \textbf{201}(2)
  (2006), 379--407, doi:10.1016/j.aim.2005.02.007, arXiv:math/0401296.
\item
  {[}13{]} E. Ma and G. Rajasekaran, Softly broken \(A_4\) symmetry for
  nearly degenerate neutrino masses, \emph{Phys. Rev.~D} \textbf{64}
  (2001), 113012, doi:10.1103/PhysRevD.64.113012, arXiv:hep-ph/0106291.
\item
  {[}14{]} G. Altarelli and F. Feruglio, Tri-bimaximal neutrino mixing
  from discrete symmetry in extra dimensions, \emph{Nucl. Phys. B}
  \textbf{720} (2005), 64--88, doi:10.1016/j.nuclphysb.2005.05.005,
  arXiv:hep-ph/0504165.
\end{itemize}

\subsection{Appendix D. Complete program
outputs}\label{appendix-d.-complete-program-outputs}

This appendix reproduces the output files
\texttt{results/\textless{}program\textgreater{}.txt} of all programs
used in the paper, so that every number quoted in the text can be
checked against the raw output. In this English version, non-ASCII
symbols are transliterated (e.g.~mu, lambda, sqrt) and long lines are
wrapped; the files themselves are unchanged.

\subsubsection{\texorpdfstring{D.1
\texttt{hexagon\_\allowbreak{}exp0\_\allowbreak{}structure\_\allowbreak{}checks\_\allowbreak{}v0.py} (Sections 2.3, 3.2,
8)}{D.1 hexagon\_exp0\_structure\_checks\_v0.py (Sections 2.3, 3.2, 8)}}\label{d.1-hexagon_exp0_structure_checks_v0.py-sections-2.3-3.2-8}

\begingroup\footnotesize

\begin{verbatim}
Experiment 0: structural checks for the Hexagon paper (no random numbers)

(a) Clifford-degree spectrum of Phi(X) = sum_p M_p X M_p (exact integers)
[n = 4] Phi(X) = lambda_k X for every product of k distinct imaginary slices (k = 0..3): True
   degree k = 0: 1 products, lambda_k = -2
   degree k = 1: 3 products, lambda_k = 2
[n = 8] Phi(X) = lambda_k X for every product of k distinct imaginary slices (k = 0..7): True
   degree k = 0: 1 products, lambda_k = -6
   degree k = 1: 7 products, lambda_k = 6
   degree k = 2: 21 products, lambda_k = -2
   degree k = 3: 35 products, lambda_k = 2
   rank of the products of degree k <= 3: 64 (= n^2 = 64: True)

(b)-(c) two-block anti-Jacobi family T(x,y) = x f_su(N) + y T_hVV
[su(2) + 1(2+2bar)] d_h = 3, d_v = 4; measured h = 2.000000000000, I_V = 1.000000000000, C2(V) =
     0.750000000000; commutator check 0.0e+00; d_h I_V - d_v C2 = 0.0e+00
   max |Tri(T(x,y)) - (P0 f + P1 T_hVV)| over 4 points (x,y): 1.8e-15
   at r = -k/N = -0.500000: N^2 - N k - k^2 = 1; Gram flatness (max rel. deviation from c I) =
       0.0e+00; Tri(U) = lambda U residual 0.0e+00, lambda = 0.071428571429 (formula
       (N-k)/(2k^2(k+3N)) = 0.071428571429)
[su(2) + 2(2+2bar)] d_h = 3, d_v = 8; measured h = 2.000000000000, I_V = 2.000000000000, C2(V) =
     0.750000000000; commutator check 0.0e+00; d_h I_V - d_v C2 = 0.0e+00
   max |Tri(T(x,y)) - (P0 f + P1 T_hVV)| over 4 points (x,y): 3.6e-15
   at r = -k/N = -1.000000: N^2 - N k - k^2 = -4; Gram flatness (max rel. deviation from c I) =
       6.2e-01; Tri(U) = lambda U residual 2.3e-02, lambda = 0.039062500000
[su(3) + 1(3+3bar)] d_h = 8, d_v = 6; measured h = 3.000000000000, I_V = 1.000000000000, C2(V) =
     1.333333333333; commutator check 1.1e-16; d_h I_V - d_v C2 = 0.0e+00
   max |Tri(T(x,y)) - (P0 f + P1 T_hVV)| over 4 points (x,y): 2.7e-15
   at r = -k/N = -0.333333: N^2 - N k - k^2 = 5; Gram flatness (max rel. deviation from c I) =
       1.0e+00; Tri(U) = lambda U residual 7.5e-03, lambda = 0.027500000000
[su(3) + 2(3+3bar)] d_h = 8, d_v = 12; measured h = 3.000000000000, I_V = 2.000000000000, C2(V)
    = 1.333333333333; commutator check 1.1e-16; d_h I_V - d_v C2 = 0.0e+00
   max |Tri(T(x,y)) - (P0 f + P1 T_hVV)| over 4 points (x,y): 3.6e-15
   at r = -k/N = -0.666667: N^2 - N k - k^2 = -1; Gram flatness (max rel. deviation from c I) =
       2.0e-01; Tri(U) = lambda U residual 2.2e-03, lambda = 0.018853305785
[su(4) + 1(4+4bar)] d_h = 15, d_v = 8; measured h = 4.000000000000, I_V = 1.000000000000, C2(V)
    = 1.875000000000; commutator check 1.1e-16; d_h I_V - d_v C2 = 0.0e+00
   max |Tri(T(x,y)) - (P0 f + P1 T_hVV)| over 4 points (x,y): 5.3e-15
   at r = -k/N = -0.250000: N^2 - N k - k^2 = 11; Gram flatness (max rel. deviation from c I) =
       2.0e+00; Tri(U) = lambda U residual 6.8e-03, lambda = 0.014792899408
[su(5) + 3(5+5bar)] d_h = 24, d_v = 30; measured h = 5.000000000000, I_V = 3.000000000000, C2(V)
     = 2.400000000000; commutator check 1.1e-16; d_h I_V - d_v C2 = 0.0e+00
   max |Tri(T(x,y)) - (P0 f + P1 T_hVV)| over 4 points (x,y): 1.4e-14
   at r = -k/N = -0.600000: N^2 - N k - k^2 = 1; Gram flatness (max rel. deviation from c I) =
       3.7e-16; Tri(U) = lambda U residual 1.8e-18, lambda = 0.006172839506 (formula
       (N-k)/(2k^2(k+3N)) = 0.006172839506)

(d) the (N, k) = (2, 1) flat tensor as a 3-form on R^7
   G2 test |a x b|^2 / (|a|^2|b|^2 - <a,b>^2) on 6 deterministic pairs: [1.0, 1.0, 1.0, 1.0,
       1.0, 1.0]
   remainder psi of sum_k T_ijk T_lmk - c(d_il d_jm - d_im d_jl) is totally antisymmetric to
       0.0e+00 (|psi|^2 = 168.000000; for the G2 4-form *phi with this scaling: 168)

(e) integer solutions of N^2 - N k - k^2 = 1, 1 <= k < N <= 1000 (exhaustive)
   solutions: [(2, 1), (5, 3), (13, 8), (34, 21), (89, 55), (233, 144), (610, 377)]
   (F_(2m+1), F_2m) with F_1 = F_2 = 1: [(2, 1), (5, 3), (13, 8), (34, 21), (89, 55), (233,
       144), (610, 377)];  equal: True
   total dimensions d = k(k + 3N): [7, 54, 376, 2583, 17710, 121392, 832039]

(f) gradient identity grad I_K4 = 4 Tri (N = 6, deterministic tensors)
   Lambda^3: |grad I - 4 Tri| / |Tri| = 6.5e-16;  check of the gradient formula, |<grad I, V> -
       dI/dV| / |dI/dV| = 3.9e-11
   Sym^3   : |grad I - 4 Tri| / |Tri| = 1.8e-15;  check of the gradient formula, |<grad I, V> -
       dI/dV| / |dI/dV| = 7.0e-11
   generic : |grad I - 4 Tri| / |Tri| = 5.4e+00;  check of the gradient formula, |<grad I, V> -
       dI/dV| / |dI/dV| = 1.4e-10
   Tri(Lambda^3) in Lambda^3: max |Tri(T) + (Tri(T) with two legs swapped)| = 4.4e-16
   S(T) + Tri(T) on Lambda^3: max |.| = 4.4e-16
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.2
\texttt{hexagon\_\allowbreak{}exp1\_\allowbreak{}composition\_\allowbreak{}tables\_\allowbreak{}exact\_\allowbreak{}v0.py} (Section
3.3)}{D.2 hexagon\_exp1\_composition\_tables\_exact\_v0.py (Section 3.3)}}\label{d.2-hexagon_exp1_composition_tables_exact_v0.py-section-3.3}

\begingroup\footnotesize

\begin{verbatim}
Experiment 1: Tri on Cayley-Dickson multiplication tables (exact integer arithmetic)

[R] N = 1: nonzero entries 1, entries in [1]
   (a) Clifford relation on slices M_j = T[:,j,:]: M_0 = I holds; M_aM_b+M_bM_a = -2deltaI fails
        for 0 of 0 pairs (a<=b)
   (b) Tri(T): nonzero entries 1, values [1]; slice j=0 is 1 x T (expected 2-N = 1); slices j>=1
        are None x T (expected N-2 = -1)
   (c) Tri(Tri(T)) = c T with c = 1
   (d) <T,TriT> = 1, cos^2(T,TriT) = 1  (((N-2)/N)^2 = 1: equal); sign of <T,TriT>: +

[C] N = 2: nonzero entries 4, entries in [-1, 0, 1]
   (a) Clifford relation on slices M_j = T[:,j,:]: M_0 = I holds; M_aM_b+M_bM_a = -2deltaI fails
        for 0 of 1 pairs (a<=b)
   (b) Tri(T) = 0 exactly (annihilated in one step)

[H] N = 4: nonzero entries 16, entries in [-1, 0, 1]
   (a) Clifford relation on slices M_j = T[:,j,:]: M_0 = I holds; M_aM_b+M_bM_a = -2deltaI fails
        for 0 of 6 pairs (a<=b)
   (b) Tri(T): nonzero entries 16, values [-2, 0, 2]; slice j=0 is -2 x T (expected 2-N = -2);
       slices j>=1 are 2 x T (expected N-2 = 2)
   (c) Tri(Tri(T)) = c T with c = 16
   (d) <T,TriT> = 16, cos^2(T,TriT) = 1/4  (((N-2)/N)^2 = 1/4: equal); sign of <T,TriT>: +

[O] N = 8: nonzero entries 64, entries in [-1, 0, 1]
   (a) Clifford relation on slices M_j = T[:,j,:]: M_0 = I holds; M_aM_b+M_bM_a = -2deltaI fails
        for 0 of 28 pairs (a<=b)
   (b) Tri(T): nonzero entries 64, values [-6, 0, 6]; slice j=0 is -6 x T (expected 2-N = -6);
       slices j>=1 are 6 x T (expected N-2 = 6)
   (c) Tri(Tri(T)) = c T with c = 1296
   (d) <T,TriT> = 288, cos^2(T,TriT) = 9/16  (((N-2)/N)^2 = 9/16: equal); sign of <T,TriT>: +

[S] N = 16: nonzero entries 256, entries in [-1, 0, 1]
   (a) Clifford relation on slices M_j = T[:,j,:]: M_0 = I holds; M_aM_b+M_bM_a = -2deltaI fails
        for 42 of 120 pairs (a<=b)
   (b) Tri(T): nonzero entries 256, values [-14, -6, 0, 6, 14]; slice j=0 is -14 x T (expected
       2-N = -14); slices j>=1 are None x T (expected N-2 = 14)
   (c) Tri(Tri(T)) = c T with c = None  -> NOT proportional to T (no period 2)
   (d) <T,TriT> = 1792, cos^2(T,TriT) = 7/13  (((N-2)/N)^2 = 49/64: different); sign of
       <T,TriT>: +
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.3
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}sandwich\_\allowbreak{}clifford\_\allowbreak{}vogel\_\allowbreak{}check\_\allowbreak{}v0.py} (Sections
3.3,
8)}{D.3 cmp\_ops\_sandwich\_clifford\_vogel\_check\_v0.py (Sections 3.3, 8)}}\label{d.3-cmp_ops_sandwich_clifford_vogel_check_v0.py-sections-3.3-8}

\begingroup\footnotesize

\begin{verbatim}
== 1. Tri(T)_j = sum_p M_p M_j M_p  (M_j = T[:,j,:]) ==
 max diff: 2.1316282072803006e-14
== 2. Hurwitz selection from Clifford relations: Tri(M_0,M_a) = ((2-n)M_0,(n-2)M_a) ==
 R: |Tri-pred|=0.00e+00  Clifford defect=0.0e+00  cos(T,Tri T)=1.0
 C: |Tri-pred|=0.00e+00  Clifford defect=0.0e+00  cos(T,Tri T)=nan
 H: |Tri-pred|=0.00e+00  Clifford defect=0.0e+00  cos(T,Tri T)=0.5
 O: |Tri-pred|=0.00e+00  Clifford defect=0.0e+00  cos(T,Tri T)=0.75
 S: |Tri-pred|=8.00e+00  Clifford defect=2.0e+00  cos(T,Tri T)=0.7337993857053429
== 3. channel Phi(X)=sum_p M_p X M_p on End(R^8) for octonions ==
 eigenvalues: {np.float64(-6.0): 1, np.float64(-2.0): 21, np.float64(2.0): 35, np.float64(6.0):
     7}
== 4. D(F^2) at O ==
  mu=2.7778: count=28
  mu=1.0000: count=210
  mu=0.1111: count=273
  mu=0.0000: count=1
  unstable-28 weight on nonzero cells: 0.0
  unstable-28 weight on i=0 slice: 0.125000
  unstable-28 weight on j=0 slice: 0.250000
  unstable-28 weight on k=0 slice: 0.125000
  unstable-28 weight on none of i,j,k =0: 0.593750
  unstable-28: <swap(i,k)> = 0.5 (+1: each dM_j symmetric, -1: antisymmetric)
== 5. anti-Jacobi flat crystals as truncated su(N+k) ==
 su(3) -> su(2) + 1(N+Nbar): dim=7, r=-0.5000, lambda=0.071428571429, residual=0.0e+00, Gram eig
      min/max=0.1428571429/0.1428571429, 1/dim=0.1428571429
   1/14 = 0.07142857142857142
 su(8) -> su(5) + 3(N+Nbar): dim=54, r=-0.6000, lambda=0.006172839506, residual=1.3e-18, Gram
     eig min/max=0.0185185185/0.0185185185, 1/dim=0.0185185185
   1/162= 0.006172839506172839
== 6. Sym^2 Casimir spectrum of so(5) (Vogel check: 0, 2h-b, 2h-g, 2h+2) ==
  sum ff = 6.0 (rescale to h_dual=3)
  C2 on Sym^2(so5): {np.float64(-0.0): 1, np.float64(2.0): 5, np.float64(5.0): 14,
      np.float64(8.0): 35}
  -> mu=3-C2/h: {np.float64(-0.0): np.float64(3.0), np.float64(2.0): np.float64(2.3333),
      np.float64(5.0): np.float64(1.3333), np.float64(8.0): np.float64(0.3333)}
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.4
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}216\_\allowbreak{}sandwich\_\allowbreak{}classification\_\allowbreak{}v0.py} (Sections
4.1-4.3)}{D.4 cmp\_ops\_216\_sandwich\_classification\_v0.py (Sections 4.1-4.3)}}\label{d.4-cmp_ops_216_sandwich_classification_v0.py-sections-4.1-4.3}

\begingroup\footnotesize

\begin{verbatim}
================================================================================================
1. Verification of 3 sandwich representations on all 216 triangle-loop variants
================================================================================================
   max Frobenius error over 216 x 3 = 648 views on deterministic 4x4x4 tensor: 3.031e-14

================================================================================================
2. Hurwitz pattern distribution across 216 variants (reproduction of Rapid B)
================================================================================================
   112  R:X1 C:0 H:~ O:~ S:~
    24  R:X1 C:~ H:~ O:~ S:~
    24  R:X1 C:X1 H:~ O:~ S:~
    20  R:X1 C:0 H:X2 O:~ S:~
    10  R:X1 C:0 H:X1 O:~ S:~
     8  R:X1 C:X2 H:~ O:~ S:~
     7  R:X1 C:0 H:X2 O:X2 S:~
     4  R:X1 C:X1 H:X1 O:~ S:~
     4  R:X1 C:X1 H:X2 O:~ S:~
     3  R:X1 C:0 H:X1 O:X1 S:~

================================================================================================
3. The 10 variants keeping O as a crystal (and their 3 sandwich views)
================================================================================================
   Number of Z2 (input-swap) classes among O-keeping variants: 6

   [Class 1] size=2, pattern=R:X1 C:0 H:X2 O:X2 S:~
     ixz,yjx,yzk->ijk
       O -> 1-step ratios on supp(T_O): [-6.0, 6.0], max leak outside supp: 0.0e+00
       p=z: Out^(1) = Sum_p M^(2)_p M^(1)_l^T M^(1)_p
       p=x: Out^(2)^T = Sum_p M^(2)_p^T M^(2)_l M^(1)_p^T
       p=y: Out^(0)^T = Sum_p M^(0)_p^T M^(0)_l^T M^(0)_p^T  [PURE SAME-AXIS]
     izx,xjy,yzk->ijk  <-- Tri
       O -> 1-step ratios on supp(T_O): [-6.0, 6.0], max leak outside supp: 0.0e+00
       p=z: Out^(1) = Sum_p M^(1)_p M^(1)_l M^(1)_p  [PURE SAME-AXIS]
       p=x: Out^(2)^T = Sum_p M^(0)_p M^(2)_l M^(2)_p^T
       p=y: Out^(0)^T = Sum_p M^(0)_p^T M^(0)_l M^(2)_p

   [Class 2] size=2, pattern=R:X1 C:0 H:X2 O:X2 S:~
     ixz,yxj,ykz->ijk
       O -> 1-step ratios on supp(T_O): [-6.0, 6.0], max leak outside supp: 0.0e+00
       p=z: Out^(1) = Sum_p M^(2)_p M^(2)_l^T M^(2)_p  [3-SAME]
       p=x: Out^(2)^T = Sum_p M^(1)_p^T M^(1)_l M^(1)_p^T  [3-SAME]
       p=y: Out^(0)^T = Sum_p M^(0)_p M^(0)_l^T M^(0)_p  [PURE SAME-AXIS]
     xzi,xjy,kzy->ijk
       O -> 1-step ratios on supp(T_O): [-6.0, 6.0], max leak outside supp: 0.0e+00
       p=z: Out^(1) = Sum_p M^(1)_p^T M^(1)_l M^(1)_p^T  [PURE SAME-AXIS]
       p=x: Out^(2)^T = Sum_p M^(0)_p M^(0)_l^T M^(0)_p  [3-SAME]
       p=y: Out^(0)^T = Sum_p M^(2)_p M^(2)_l^T M^(2)_p  [3-SAME]

   [Class 3] size=1, pattern=R:X1 C:0 H:X1 O:X1 S:~
     izx,yjx,yzk->ijk
       O -> 1-step ratios on supp(T_O): [-6.0], max leak outside supp: 0.0e+00
       p=z: Out^(1) = Sum_p M^(1)_p M^(1)_l^T M^(1)_p  [PURE SAME-AXIS]
       p=x: Out^(2)^T = Sum_p M^(2)_p^T M^(2)_l M^(2)_p^T  [PURE SAME-AXIS]
       p=y: Out^(0)^T = Sum_p M^(0)_p^T M^(0)_l M^(0)_p^T  [PURE SAME-AXIS]

   [Class 4] size=2, pattern=R:X1 C:0 H:X1 O:X1 S:~
     izx,yxj,ykz->ijk
       O -> 1-step ratios on supp(T_O): [-6.0], max leak outside supp: 0.0e+00
       p=z: Out^(1) = Sum_p M^(1)_p M^(2)_l^T M^(2)_p
       p=x: Out^(2)^T = Sum_p M^(1)_p^T M^(1)_l M^(2)_p^T
       p=y: Out^(0)^T = Sum_p M^(0)_p M^(0)_l M^(0)_p  [PURE SAME-AXIS]
     xzi,yjx,kzy->ijk
       O -> 1-step ratios on supp(T_O): [-6.0], max leak outside supp: 0.0e+00
       p=z: Out^(1) = Sum_p M^(1)_p^T M^(1)_l^T M^(1)_p^T  [PURE SAME-AXIS]
       p=x: Out^(2)^T = Sum_p M^(2)_p^T M^(0)_l^T M^(0)_p
       p=y: Out^(0)^T = Sum_p M^(2)_p M^(2)_l^T M^(0)_p^T

   [Class 5] size=1, pattern=R:X1 C:0 H:X2 O:X2 S:~
     zix,jyx,zyk->ijk
       O -> 1-step ratios on supp(T_O): [-6.0, 6.0], max leak outside supp: 0.0e+00
       p=z: Out^(1) = Sum_p M^(0)_p M^(0)_l^T M^(0)_p  [3-SAME]
       p=x: Out^(2)^T = Sum_p M^(2)_p M^(2)_l^T M^(2)_p  [PURE SAME-AXIS]
       p=y: Out^(0)^T = Sum_p M^(1)_p^T M^(1)_l M^(1)_p^T  [3-SAME]

   [Class 6] size=2, pattern=R:X1 C:0 H:X2 O:X2 S:~
     zix,xyj,kyz->ijk
       O -> 1-step ratios on supp(T_O): [-6.0, 6.0], max leak outside supp: 0.0e+00
       p=z: Out^(1) = Sum_p M^(0)_p M^(2)_l M^(2)_p^T
       p=x: Out^(2)^T = Sum_p M^(0)_p^T M^(0)_l M^(2)_p
       p=y: Out^(0)^T = Sum_p M^(1)_p M^(1)_l M^(1)_p  [3-SAME]
     zxi,jyx,zky->ijk
       O -> 1-step ratios on supp(T_O): [-6.0, 6.0], max leak outside supp: 0.0e+00
       p=z: Out^(1) = Sum_p M^(0)_p^T M^(0)_l^T M^(0)_p^T  [3-SAME]
       p=x: Out^(2)^T = Sum_p M^(2)_p M^(1)_l^T M^(1)_p
       p=y: Out^(0)^T = Sum_p M^(2)_p^T M^(2)_l M^(1)_p^T

================================================================================================
4. Structural classification of all 216 variants by sandwich axes & transposes
================================================================================================
   Variants having >=1 pure same-axis sandwich (sL=sC=sR=out_axis): 22

   --- Pure same-axis on axis 0 (count=8) ---
     ixz,yjx,ykz->ijk    p=y  trans=NTT  out=T  [no       ]  R:X1 C:X1 H:~ O:~ S:~
     ixz,yjx,yzk->ijk    p=y  trans=TTT  out=T  [O-CRYSTAL]  R:X1 C:0 H:X2 O:X2 S:~
     ixz,yxj,ykz->ijk    p=y  trans=NTN  out=T  [O-CRYSTAL]  R:X1 C:0 H:X2 O:X2 S:~
     ixz,yxj,yzk->ijk    p=y  trans=TTN  out=T  [no       ]  R:X1 C:X1 H:~ O:~ S:~
     izx,yjx,ykz->ijk    p=y  trans=NNT  out=T  [no       ]  R:X1 C:X2 H:~ O:~ S:~
     izx,yjx,yzk->ijk    p=y  trans=TNT  out=T  [O-CRYSTAL]  R:X1 C:0 H:X1 O:X1 S:~
     izx,yxj,ykz->ijk    p=y  trans=NNN  out=T  [O-CRYSTAL]  R:X1 C:0 H:X1 O:X1 S:~
     izx,yxj,yzk->ijk    p=y  trans=TNN  out=T  [no       ]  R:X1 C:X2 H:~ O:~ S:~

   --- Pure same-axis on axis 1 (count=8) ---
     izx,xjy,kzy->ijk    p=z  trans=NNT  out=N  [no       ]  R:X1 C:X1 H:~ O:~ S:~
     izx,xjy,yzk->ijk    p=z  trans=NNN  out=N  [O-CRYSTAL]  R:X1 C:0 H:X2 O:X2 S:~
     izx,yjx,kzy->ijk    p=z  trans=NTT  out=N  [no       ]  R:X1 C:X2 H:~ O:~ S:~
     izx,yjx,yzk->ijk    p=z  trans=NTN  out=N  [O-CRYSTAL]  R:X1 C:0 H:X1 O:X1 S:~
     xzi,xjy,kzy->ijk    p=z  trans=TNT  out=N  [O-CRYSTAL]  R:X1 C:0 H:X2 O:X2 S:~
     xzi,xjy,yzk->ijk    p=z  trans=TNN  out=N  [no       ]  R:X1 C:X1 H:~ O:~ S:~
     xzi,yjx,kzy->ijk    p=z  trans=TTT  out=N  [O-CRYSTAL]  R:X1 C:0 H:X1 O:X1 S:~
     xzi,yjx,yzk->ijk    p=z  trans=TTN  out=N  [no       ]  R:X1 C:X2 H:~ O:~ S:~

   --- Pure same-axis on axis 2 (count=8) ---
     izx,jyx,yzk->ijk    p=x  trans=NNT  out=T  [no       ]  R:X1 C:0 H:~ O:~ S:~
     izx,jyx,zyk->ijk    p=x  trans=NTT  out=T  [no       ]  R:X1 C:0 H:~ O:~ S:~
     izx,yjx,yzk->ijk    p=x  trans=TNT  out=T  [O-CRYSTAL]  R:X1 C:0 H:X1 O:X1 S:~
     izx,yjx,zyk->ijk    p=x  trans=TTT  out=T  [no       ]  R:X1 C:0 H:X2 O:~ S:~
     zix,jyx,yzk->ijk    p=x  trans=NNN  out=T  [no       ]  R:X1 C:0 H:X2 O:~ S:~
     zix,jyx,zyk->ijk    p=x  trans=NTN  out=T  [O-CRYSTAL]  R:X1 C:0 H:X2 O:X2 S:~
     zix,yjx,yzk->ijk    p=x  trans=TNN  out=T  [no       ]  R:X1 C:0 H:~ O:~ S:~
     zix,yjx,zyk->ijk    p=x  trans=TTN  out=T  [no       ]  R:X1 C:0 H:~ O:~ S:~

================================================================================================
5. Exact identities relating M^(0), M^(1), M^(2) via J = diag(1, -1, ..., -1) on H and O
================================================================================================
   H (N=4):
     ||M^(2)_p - L_p J|| = 0.0e+00,  ||M^(2)_p - J R_p^T|| = 0.0e+00
     ||M^(2)_p^T - J L_p^T|| = 0.0e+00,  ||M^(2)_p^T - R_p J|| = 0.0e+00
     ||J L_p J - R_conj(p)|| = 0.0e+00
   O (N=8):
     ||M^(2)_p - L_p J|| = 0.0e+00,  ||M^(2)_p - J R_p^T|| = 0.0e+00
     ||M^(2)_p^T - J L_p^T|| = 0.0e+00,  ||M^(2)_p^T - R_p J|| = 0.0e+00
     ||J L_p J - R_conj(p)|| = 0.0e+00

================================================================================================
6. Exact algebraic theorem test: Clifford-sandwich (with J-cancellation) vs O-keeping 10
    variants
================================================================================================
   Variants matching exact Clifford-sandwich condition (inner J cancel, outer J match,
       ctL==ctR): 11
   Set equality with O-keeping 10 variants: False
   Missing from Clifford-sandwich: ['zix,jyx,zyk->ijk', 'zix,xyj,kyz->ijk', 'zxi,jyx,zky->ijk']
   Extra in Clifford-sandwich:     ['izx,yxj,zky->ijk', 'xiz,xyj,kzy->ijk', 'xzi,yjx,kyz->ijk',
       'zxi,jxy,ykz->ijk']
   ixz,yjx,yzk->ijk    actual=R:X1 C:0 H:X2 O:X2 S:~      match=[p=y, fam=L, pred=X2]
   ixz,yxj,ykz->ijk    actual=R:X1 C:0 H:X2 O:X2 S:~      match=[p=y, fam=L, pred=X2]
   izx,xjy,yzk->ijk    actual=R:X1 C:0 H:X2 O:X2 S:~      match=[p=z, fam=R, pred=X2]
   izx,yjx,yzk->ijk    actual=R:X1 C:0 H:X1 O:X1 S:~      match=[p=z, fam=R, pred=X1; p=x,
       fam=L, pred=X1; p=x, fam=R, pred=X1; p=y, fam=L, pred=X1]
   izx,yxj,ykz->ijk    actual=R:X1 C:0 H:X1 O:X1 S:~      match=[p=z, fam=R, pred=X1; p=x,
       fam=R, pred=X1; p=y, fam=L, pred=X1]
   izx,yxj,zky->ijk    actual=R:X1 C:0 H:~ O:~ S:~        match=[p=x, fam=R, pred=X2]
   xiz,xyj,kzy->ijk    actual=R:X1 C:0 H:~ O:~ S:~        match=[p=z, fam=R, pred=X2]
   xzi,xjy,kzy->ijk    actual=R:X1 C:0 H:X2 O:X2 S:~      match=[p=z, fam=R, pred=X2]
   xzi,yjx,kyz->ijk    actual=R:X1 C:0 H:~ O:~ S:~        match=[p=x, fam=L, pred=X2]
   xzi,yjx,kzy->ijk    actual=R:X1 C:0 H:X1 O:X1 S:~      match=[p=z, fam=R, pred=X1; p=x,
       fam=L, pred=X1; p=y, fam=L, pred=X1]
   zix,jyx,zyk->ijk    actual=R:X1 C:0 H:X2 O:X2 S:~      match=[]
   zix,xyj,kyz->ijk    actual=R:X1 C:0 H:X2 O:X2 S:~      match=[]
   zxi,jxy,ykz->ijk    actual=R:X1 C:0 H:~ O:~ S:~        match=[p=y, fam=L, pred=X2]
   zxi,jyx,zky->ijk    actual=R:X1 C:0 H:X2 O:X2 S:~      match=[]

================================================================================================
7. Exact equivalence among the 10 O-keeping variants (resolving Rapid B <U+00A7>7 Open Problem
    1)
================================================================================================
   Output norms on deterministic general 4x4x4 tensor:
     ixz,yjx,yzk->ijk    ||Op(T)|| = 14.466256367230  pat=R:X1 C:0 H:X2 O:X2 S:~
     ixz,yxj,ykz->ijk    ||Op(T)|| = 85.331117892622  pat=R:X1 C:0 H:X2 O:X2 S:~
     izx,xjy,yzk->ijk    ||Op(T)|| = 10.640188732371  pat=R:X1 C:0 H:X2 O:X2 S:~
     izx,yjx,yzk->ijk    ||Op(T)|| = 85.331117892622  pat=R:X1 C:0 H:X1 O:X1 S:~
     izx,yxj,ykz->ijk    ||Op(T)|| = 14.466256367230  pat=R:X1 C:0 H:X1 O:X1 S:~
     xzi,xjy,kzy->ijk    ||Op(T)|| = 85.331117892622  pat=R:X1 C:0 H:X2 O:X2 S:~
     xzi,yjx,kzy->ijk    ||Op(T)|| = 10.640188732371  pat=R:X1 C:0 H:X1 O:X1 S:~
     zix,jyx,zyk->ijk    ||Op(T)|| = 85.331117892622  pat=R:X1 C:0 H:X2 O:X2 S:~
     zix,xyj,kyz->ijk    ||Op(T)|| = 10.640188732371  pat=R:X1 C:0 H:X2 O:X2 S:~
     zxi,jyx,zky->ijk    ||Op(T)|| = 14.466256367230  pat=R:X1 C:0 H:X2 O:X2 S:~

   Equivalence classes under output-leg permutation alone (Op2 = pi_out o Op1): 3
     Out-class 1 (size 3): ['ixz,yjx,yzk->ijk', 'izx,yxj,ykz->ijk', 'zxi,jyx,zky->ijk']
     Out-class 2 (size 4): ['ixz,yxj,ykz->ijk', 'izx,yjx,yzk->ijk', 'xzi,xjy,kzy->ijk',
         'zix,jyx,zyk->ijk']
     Out-class 3 (size 3): ['izx,xjy,yzk->ijk', 'xzi,yjx,kzy->ijk', 'zix,xyj,kyz->ijk']

   Equivalence classes under general S3 x S3 (Op2(T) = pi_out(Op1(pi_in(T)))): 2
     Gen-class 1 (size 6): ['ixz,yjx,yzk->ijk', 'izx,xjy,yzk->ijk', 'izx,yxj,ykz->ijk',
         'xzi,yjx,kzy->ijk', 'zix,xyj,kyz->ijk', 'zxi,jyx,zky->ijk']
     Gen-class 2 (size 4): ['ixz,yxj,ykz->ijk', 'izx,yjx,yzk->ijk', 'xzi,xjy,kzy->ijk',
         'zix,jyx,zyk->ijk']

   Explicit (sigma_in, sigma_out) mapping Tri (izx,xjy,yzk->ijk) to each of the 10 variants:
     -> ixz,yjx,yzk->ijk   (R:X1 C:0 H:X2 O:X2 S:~): [((1, 0, 2), (1, 0, 2)), ((2, 0, 1), (1, 2,
          0))]
     -> ixz,yxj,ykz->ijk   (R:X1 C:0 H:X2 O:X2 S:~): []
     -> izx,xjy,yzk->ijk   (R:X1 C:0 H:X2 O:X2 S:~): [((0, 1, 2), (0, 1, 2)), ((2, 1, 0), (2, 1,
          0))]
     -> izx,yjx,yzk->ijk   (R:X1 C:0 H:X1 O:X1 S:~): []
     -> izx,yxj,ykz->ijk   (R:X1 C:0 H:X1 O:X1 S:~): [((1, 0, 2), (1, 2, 0)), ((2, 0, 1), (1, 0,
          2))]
     -> xzi,xjy,kzy->ijk   (R:X1 C:0 H:X2 O:X2 S:~): []
     -> xzi,yjx,kzy->ijk   (R:X1 C:0 H:X1 O:X1 S:~): [((0, 1, 2), (2, 1, 0)), ((2, 1, 0), (0, 1,
          2))]
     -> zix,jyx,zyk->ijk   (R:X1 C:0 H:X2 O:X2 S:~): []
     -> zix,xyj,kyz->ijk   (R:X1 C:0 H:X2 O:X2 S:~): [((0, 1, 2), (1, 2, 0)), ((2, 1, 0), (1, 0,
          2))]
     -> zxi,jyx,zky->ijk   (R:X1 C:0 H:X2 O:X2 S:~): [((1, 0, 2), (2, 1, 0)), ((2, 0, 1), (0, 1,
          2))]

================================================================================================
8. Linearization spectrum of F^2 around O_8 for all 10 O-keeping variants
================================================================================================
   ixz,yjx,yzk->ijk    max|Im|=5.3e-11  spec(F^2) = {2.7778:28, 1.0:210, 0.1111:273, -0.0:1}
   ixz,yxj,ykz->ijk    max|Im|=1.8e-11  spec(F^2) = {1.0:406, 0.1111:105, -0.0:1}
   izx,xjy,yzk->ijk    max|Im|=2.7e-11  spec(F^2) = {2.7778:28, 1.0:210, 0.1111:273, -0.0:1}
   izx,yjx,yzk->ijk    max|Im|=1.8e-11  spec(F^2) = {1.0:406, 0.1111:105, -0.0:1}
   izx,yxj,ykz->ijk    max|Im|=5.3e-11  spec(F^2) = {2.7778:28, 1.0:210, 0.1111:273, -0.0:1}
   xzi,xjy,kzy->ijk    max|Im|=1.8e-11  spec(F^2) = {1.0:406, 0.1111:105, -0.0:1}
   xzi,yjx,kzy->ijk    max|Im|=5.2e-11  spec(F^2) = {2.7778:28, 1.0:210, 0.1111:273, -0.0:1}
   zix,jyx,zyk->ijk    max|Im|=1.8e-11  spec(F^2) = {1.0:406, 0.1111:105, -0.0:1}
   zix,xyj,kyz->ijk    max|Im|=1.5e+00  spec(F^2) = {1.0:42, 0.2921:7, 0.1111:126, -0.0:1,
       -0.1111:280, -0.6461:14, -0.7778:28, -1.4444:14}
   zxi,jyx,zky->ijk    max|Im|=1.5e+00  spec(F^2) = {1.0:42, 0.2921:7, 0.1111:126, -0.0:1,
       -0.1111:280, -0.6461:14, -0.7778:28, -1.4444:14}
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.5
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}216\_\allowbreak{}sandwich\_\allowbreak{}theorem\_\allowbreak{}v0.py} (Sections 4.2,
4.3)}{D.5 cmp\_ops\_216\_sandwich\_theorem\_v0.py (Sections 4.2, 4.3)}}\label{d.5-cmp_ops_216_sandwich_theorem_v0.py-sections-4.2-4.3}

\begingroup\footnotesize

\begin{verbatim}
================================================================================================
1. Exact test: same-axis symmetric-flank sandwich (sL = sC = sR, tL = tR)
================================================================================================
   Count with s in {0,1,2}: 24
   Count with s in {0,1} (Clifford L/R axes): 18
   Set equality (s in {0,1}) == o_keep (10 variants): False
   Missing from s in {0,1}: []
   Extra in s in {0,1}:     ['ixz,yxj,zky->ijk', 'xiz,jyx,zyk->ijk', 'xiz,xyj,kyz->ijk',
       'xiz,xyj,kzy->ijk', 'xzi,xjy,kyz->ijk', 'zix,jxy,zyk->ijk', 'zxi,jxy,ykz->ijk',
       'zxi,jxy,zky->ijk']

   All variants with sL=sC=sR and tL=tR (s in {0,1,2}):
     ixz,xyj,ykz->ijk   [no       ] R:X1 C:0 H:~ O:~ S:~       | p=z s=2 (N,N,N)->out=1N
     ixz,yjx,yzk->ijk   [O-CRYSTAL] R:X1 C:0 H:X2 O:X2 S:~     | p=y s=0 (T,T,T)->out=0T
     ixz,yxj,ykz->ijk   [O-CRYSTAL] R:X1 C:0 H:X2 O:X2 S:~     | p=z s=2 (N,T,N)->out=1N; p=x
         s=1 (T,N,T)->out=2T; p=y s=0 (N,T,N)->out=0T
     ixz,yxj,zky->ijk   [no       ] R:X1 C:0 H:~ O:~ S:~       | p=x s=1 (T,T,T)->out=2T
     izx,xjy,yzk->ijk   [O-CRYSTAL] R:X1 C:0 H:X2 O:X2 S:~     | p=z s=1 (N,N,N)->out=1N
     izx,yjx,yzk->ijk   [O-CRYSTAL] R:X1 C:0 H:X1 O:X1 S:~     | p=z s=1 (N,T,N)->out=1N; p=x
         s=2 (T,N,T)->out=2T; p=y s=0 (T,N,T)->out=0T
     izx,yjx,zyk->ijk   [no       ] R:X1 C:0 H:X2 O:~ S:~      | p=x s=2 (T,T,T)->out=2T
     izx,yxj,ykz->ijk   [O-CRYSTAL] R:X1 C:0 H:X1 O:X1 S:~     | p=y s=0 (N,N,N)->out=0T
     xiz,jyx,zyk->ijk   [no       ] R:X1 C:0 H:~ O:~ S:~       | p=y s=1 (T,T,T)->out=0T
     xiz,xyj,kyz->ijk   [no       ] R:X1 C:0 H:~ O:~ S:~       | p=z s=2 (T,N,T)->out=1N; p=x
         s=0 (T,N,T)->out=2T; p=y s=1 (N,T,N)->out=0T
     xiz,xyj,kzy->ijk   [no       ] R:X1 C:0 H:~ O:~ S:~       | p=x s=0 (T,T,T)->out=2T
     xiz,yxj,kyz->ijk   [no       ] R:X1 C:0 H:~ O:~ S:~       | p=z s=2 (T,T,T)->out=1N
     xzi,jxy,zky->ijk   [no       ] R:X1 C:0 H:~ O:~ S:~       | p=y s=2 (T,T,T)->out=0T
     xzi,xjy,kyz->ijk   [no       ] R:X1 C:0 H:~ O:~ S:~       | p=x s=0 (N,N,N)->out=2T
     xzi,xjy,kzy->ijk   [O-CRYSTAL] R:X1 C:0 H:X2 O:X2 S:~     | p=z s=1 (T,N,T)->out=1N; p=x
         s=0 (N,T,N)->out=2T; p=y s=2 (N,T,N)->out=0T
     xzi,yjx,kzy->ijk   [O-CRYSTAL] R:X1 C:0 H:X1 O:X1 S:~     | p=z s=1 (T,T,T)->out=1N
     zix,jxy,zyk->ijk   [no       ] R:X1 C:0 H:~ O:~ S:~       | p=z s=0 (N,N,N)->out=1N
     zix,jyx,yzk->ijk   [no       ] R:X1 C:0 H:X2 O:~ S:~      | p=x s=2 (N,N,N)->out=2T
     zix,jyx,zyk->ijk   [O-CRYSTAL] R:X1 C:0 H:X2 O:X2 S:~     | p=z s=0 (N,T,N)->out=1N; p=x
         s=2 (N,T,N)->out=2T; p=y s=1 (T,N,T)->out=0T
     zix,xyj,kyz->ijk   [O-CRYSTAL] R:X1 C:0 H:X2 O:X2 S:~     | p=y s=1 (N,N,N)->out=0T
     zxi,jxy,ykz->ijk   [no       ] R:X1 C:0 H:~ O:~ S:~       | p=x s=1 (N,N,N)->out=2T
     zxi,jxy,zky->ijk   [no       ] R:X1 C:0 H:~ O:~ S:~       | p=z s=0 (T,N,T)->out=1N; p=x
         s=1 (N,T,N)->out=2T; p=y s=2 (T,N,T)->out=0T
     zxi,jyx,zky->ijk   [O-CRYSTAL] R:X1 C:0 H:X2 O:X2 S:~     | p=z s=0 (T,T,T)->out=1N
     zxi,xjy,kzy->ijk   [no       ] R:X1 C:0 H:~ O:~ S:~       | p=y s=2 (N,N,N)->out=0T

================================================================================================
2. Detailed inspection of extra variants in (s in {0,1}, tL=tR): count=8
================================================================================================
   ixz,yxj,zky->ijk    R:X1 C:0 H:~ O:~ S:~
     1-step ratios on supp(O): [-6.0, 6.0], leak=0.0e+00
     2-step ratios on supp(O): [-1296.0, 1296.0], leak=0.0e+00
     view p=x: s=1, tL=tR=True, tC=True, out_axis=2, out_trans=True
   xiz,jyx,zyk->ijk    R:X1 C:0 H:~ O:~ S:~
     1-step ratios on supp(O): [-6.0, 6.0], leak=0.0e+00
     2-step ratios on supp(O): [-1296.0, 432.0, 1296.0], leak=0.0e+00
     view p=y: s=1, tL=tR=True, tC=True, out_axis=0, out_trans=True
   xiz,xyj,kyz->ijk    R:X1 C:0 H:~ O:~ S:~
     1-step ratios on supp(O): [-6.0, 6.0], leak=0.0e+00
     2-step ratios on supp(O): [-1296.0, 1296.0], leak=0.0e+00
     view p=x: s=0, tL=tR=True, tC=False, out_axis=2, out_trans=True
     view p=y: s=1, tL=tR=False, tC=True, out_axis=0, out_trans=True
   xiz,xyj,kzy->ijk    R:X1 C:0 H:~ O:~ S:~
     1-step ratios on supp(O): [-6.0, 6.0], leak=0.0e+00
     2-step ratios on supp(O): [-1296.0, 432.0, 1296.0], leak=0.0e+00
     view p=x: s=0, tL=tR=True, tC=True, out_axis=2, out_trans=True
   xzi,xjy,kyz->ijk    R:X1 C:0 H:~ O:~ S:~
     1-step ratios on supp(O): [-6.0, 6.0], leak=0.0e+00
     2-step ratios on supp(O): [-1296.0, 1296.0], leak=0.0e+00
     view p=x: s=0, tL=tR=False, tC=False, out_axis=2, out_trans=True
   zix,jxy,zyk->ijk    R:X1 C:0 H:~ O:~ S:~
     1-step ratios on supp(O): [-6.0, 6.0], leak=0.0e+00
     2-step ratios on supp(O): [-1296.0, 432.0, 1296.0], leak=0.0e+00
     view p=z: s=0, tL=tR=False, tC=False, out_axis=1, out_trans=False
   zxi,jxy,ykz->ijk    R:X1 C:0 H:~ O:~ S:~
     1-step ratios on supp(O): [-6.0, 6.0], leak=0.0e+00
     2-step ratios on supp(O): [-1296.0, 432.0, 1296.0], leak=0.0e+00
     view p=x: s=1, tL=tR=False, tC=False, out_axis=2, out_trans=True
   zxi,jxy,zky->ijk    R:X1 C:0 H:~ O:~ S:~
     1-step ratios on supp(O): [-6.0, 6.0], leak=0.0e+00
     2-step ratios on supp(O): [-1296.0, 1296.0], leak=0.0e+00
     view p=z: s=0, tL=tR=True, tC=False, out_axis=1, out_trans=False
     view p=x: s=1, tL=tR=False, tC=True, out_axis=2, out_trans=True

================================================================================================
3. 1-step sign pattern on O (which entries flip sign after 1 step?)
================================================================================================
   ixz,yjx,yzk->ijk   [O-CRYSTAL ] 1-step=flip_axis0_0(-1)
       views(p,s,out,ot,tL,tC)=[('y', 0, 0, True, True, True)]
   ixz,yxj,ykz->ijk   [O-CRYSTAL ] 1-step=flip_axis0_0(-1)
       views(p,s,out,ot,tL,tC)=[('x', 1, 2, True, True, False), ('y', 0, 0, True, False, True)]
   ixz,yxj,zky->ijk   [BREAKS_2nd] 1-step=OTHER
       views(p,s,out,ot,tL,tC)=[('x', 1, 2, True, True, True)]
   izx,xjy,yzk->ijk   [O-CRYSTAL ] 1-step=flip_axis1_0(-1)
       views(p,s,out,ot,tL,tC)=[('z', 1, 1, False, False, False)]
   izx,yjx,yzk->ijk   [O-CRYSTAL ] 1-step=ALL(-1)
       views(p,s,out,ot,tL,tC)=[('z', 1, 1, False, False, True), ('y', 0, 0, True, True, False)]
   izx,yxj,ykz->ijk   [O-CRYSTAL ] 1-step=ALL(-1)
       views(p,s,out,ot,tL,tC)=[('y', 0, 0, True, False, False)]
   xiz,jyx,zyk->ijk   [BREAKS_2nd] 1-step=OTHER
       views(p,s,out,ot,tL,tC)=[('y', 1, 0, True, True, True)]
   xiz,xyj,kyz->ijk   [BREAKS_2nd] 1-step=OTHER
       views(p,s,out,ot,tL,tC)=[('x', 0, 2, True, True, False), ('y', 1, 0, True, False, True)]
   xiz,xyj,kzy->ijk   [BREAKS_2nd] 1-step=flip_axis1_0(-1)
       views(p,s,out,ot,tL,tC)=[('x', 0, 2, True, True, True)]
   xzi,xjy,kyz->ijk   [BREAKS_2nd] 1-step=OTHER
       views(p,s,out,ot,tL,tC)=[('x', 0, 2, True, False, False)]
   xzi,xjy,kzy->ijk   [O-CRYSTAL ] 1-step=flip_axis1_0(-1)
       views(p,s,out,ot,tL,tC)=[('z', 1, 1, False, True, False), ('x', 0, 2, True, False, True)]
   xzi,yjx,kzy->ijk   [O-CRYSTAL ] 1-step=ALL(-1)
       views(p,s,out,ot,tL,tC)=[('z', 1, 1, False, True, True)]
   zix,jxy,zyk->ijk   [BREAKS_2nd] 1-step=OTHER
       views(p,s,out,ot,tL,tC)=[('z', 0, 1, False, False, False)]
   zix,jyx,zyk->ijk   [O-CRYSTAL ] 1-step=OTHER
       views(p,s,out,ot,tL,tC)=[('z', 0, 1, False, False, True), ('y', 1, 0, True, True, False)]
   zix,xyj,kyz->ijk   [O-CRYSTAL ] 1-step=OTHER
       views(p,s,out,ot,tL,tC)=[('y', 1, 0, True, False, False)]
   zxi,jxy,ykz->ijk   [BREAKS_2nd] 1-step=flip_axis0_0(-1)
       views(p,s,out,ot,tL,tC)=[('x', 1, 2, True, False, False)]
   zxi,jxy,zky->ijk   [BREAKS_2nd] 1-step=OTHER
       views(p,s,out,ot,tL,tC)=[('z', 0, 1, False, True, False), ('x', 1, 2, True, False, True)]
   zxi,jyx,zky->ijk   [O-CRYSTAL ] 1-step=OTHER
       views(p,s,out,ot,tL,tC)=[('z', 0, 1, False, True, True)]

================================================================================================
4. Exact if-and-only-if theorem verification (216 -> 18 -> 14 -> 10 = O-keeping variants)
================================================================================================
   Condition (C) count: 10 / 216
   Exact set equality with O-keeping 10 variants: True (missing=0, extra=0)
   Exact period prediction (3 x X1, 7 x X2) on all 10 variants: True

================================================================================================
5. Lie algebra eigenvalues (SU(2), SU(3)) for the 10 O-keeping variants
================================================================================================
   ixz,yjx,yzk->ijk    pred=X2  SU(2): lam=-1.0000 (res=0.0e+00)  SU(3): lam=-1.5000
       (res=1.0e-16)  R:X1 C:0 H:X2 O:X2 S:~
   ixz,yxj,ykz->ijk    pred=X2  SU(2): lam=-1.0000 (res=0.0e+00)  SU(3): lam=-1.5000
       (res=7.4e-17)  R:X1 C:0 H:X2 O:X2 S:~
   izx,xjy,yzk->ijk    pred=X2  SU(2): lam=-1.0000 (res=0.0e+00)  SU(3): lam=-1.5000
       (res=1.0e-16)  R:X1 C:0 H:X2 O:X2 S:~
   izx,yjx,yzk->ijk    pred=X1  SU(2): lam=+1.0000 (res=0.0e+00)  SU(3): lam=+1.5000
       (res=7.4e-17)  R:X1 C:0 H:X1 O:X1 S:~
   izx,yxj,ykz->ijk    pred=X1  SU(2): lam=+1.0000 (res=0.0e+00)  SU(3): lam=+1.5000
       (res=1.0e-16)  R:X1 C:0 H:X1 O:X1 S:~
   xzi,xjy,kzy->ijk    pred=X2  SU(2): lam=-1.0000 (res=0.0e+00)  SU(3): lam=-1.5000
       (res=7.4e-17)  R:X1 C:0 H:X2 O:X2 S:~
   xzi,yjx,kzy->ijk    pred=X1  SU(2): lam=+1.0000 (res=0.0e+00)  SU(3): lam=+1.5000
       (res=7.4e-17)  R:X1 C:0 H:X1 O:X1 S:~
   zix,jyx,zyk->ijk    pred=X2  SU(2): lam=-1.0000 (res=0.0e+00)  SU(3): lam=-1.5000
       (res=7.4e-17)  R:X1 C:0 H:X2 O:X2 S:~
   zix,xyj,kyz->ijk    pred=X2  SU(2): lam=-1.0000 (res=0.0e+00)  SU(3): lam=-1.5000
       (res=7.4e-17)  R:X1 C:0 H:X2 O:X2 S:~
   zxi,jyx,zky->ijk    pred=X2  SU(2): lam=-1.0000 (res=0.0e+00)  SU(3): lam=-1.5000
       (res=1.0e-16)  R:X1 C:0 H:X2 O:X2 S:~
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.6
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}sym\_\allowbreak{}sandwich\_\allowbreak{}analysis\_\allowbreak{}v0.py} (Sections 2.2, 2.3,
4.3, 4.4,
7.5)}{D.6 cmp\_ops\_sym\_sandwich\_analysis\_v0.py (Sections 2.2, 2.3, 4.3, 4.4, 7.5)}}\label{d.6-cmp_ops_sym_sandwich_analysis_v0.py-sections-2.2-2.3-4.3-4.4-7.5}

\begingroup\footnotesize

\begin{verbatim}
================================================================================================
    ====
[1] Continuous symmetry algebra {g = A (x) 1 (x) 1 + 1 (x) B (x) 1 + 1 (x) 1 (x) C : Op(gT) = g
    Op(T)}
================================================================================================
    ====
   N=3  S (sym. sandwich) : dim =  11  (trivial scalars a+b+c=0: 2;  so(N)^3 = 9;  gl(N)+so(N) =
        12);  dim of symmetric parts spanned = 2
   N=3  Tri               : dim =  13  (trivial scalars a+b+c=0: 2;  so(N)^3 = 9;  gl(N)+so(N) =
        12);  dim of symmetric parts spanned = 7
   N=3  Mel (D)           : dim =  11  (trivial scalars a+b+c=0: 2;  so(N)^3 = 9;  gl(N)+so(N) =
        12);  dim of symmetric parts spanned = 2
   N=4  S (sym. sandwich) : dim =  20  (trivial scalars a+b+c=0: 2;  so(N)^3 = 18;  gl(N)+so(N)
       = 22);  dim of symmetric parts spanned = 2
   N=4  Tri               : dim =  23  (trivial scalars a+b+c=0: 2;  so(N)^3 = 18;  gl(N)+so(N)
       = 22);  dim of symmetric parts spanned = 11
   N=4  Mel (D)           : dim =  20  (trivial scalars a+b+c=0: 2;  so(N)^3 = 18;  gl(N)+so(N)
       = 22);  dim of symmetric parts spanned = 2
   S as Sum_p M_p M_j^T M_p equals einsum izx,yjx,yzk->ijk: max diff 1.4e-14

================================================================================================
    ====
[2] Stabiliser of O_8 and decomposition of the 512-dim tangent space
================================================================================================
    ====
   stabiliser of O_8 in so(8)^3 (symmetry of S and Mel): dim = 28
   stabiliser of O_8 in gl(8)+so(8) acting as (A, B, -A^T) (symmetry of Tri): dim = 22,
       effective on the 512 space = 21 (the scalar (I, 0, -I) acts as 0);  max |R + R^T| =
       3.9e-15
   D4 (exact, Brauer-Klimyk): 8v  (x)  8s  (x)  8c = 1  (+)  2x28  (+)  35  (+)  35  (+)  35
       (+)  350
      lambda = (0, 0, 0, 0)  dim    1  mult 1  Casimir / Casimir(8v) = 0
      lambda = (0, 1, 0, 0)  dim   28  mult 2  Casimir / Casimir(8v) = 12/7
      lambda = (0, 0, 0, 2)  dim   35  mult 1  Casimir / Casimir(8v) = 16/7
      lambda = (0, 0, 2, 0)  dim   35  mult 1  Casimir / Casimir(8v) = 16/7
      lambda = (2, 0, 0, 0)  dim   35  mult 1  Casimir / Casimir(8v) = 16/7
      lambda = (1, 0, 1, 1)  dim  350  mult 1  Casimir / Casimir(8v) = 24/7
   so(8) Casimir on the 512 space, in units of its value on 8v:
      Casimir/Casimir(8v) =  -0.0000   dim 1
      Casimir/Casimir(8v) =   1.7143   dim 56
      Casimir/Casimir(8v) =   2.2857   dim 105
      Casimir/Casimir(8v) =   3.4286   dim 350

================================================================================================
    ====
[3] D(F^2) at O_8, eigenvalues inside each so(8)-Casimir block
================================================================================================
    ====
   S  izx,yjx,yzk: full spectrum of D(F^2): 1 (x406), 1/9 (x105), 0 (x1)
      max |[D(F^2), so(8)_stab]| = 7.2e-16  (0 means D(F^2) commutes with the triality so(8))
      block Casimir/C(8v) = -0.0000, dim   1: 0 (x1)
      block Casimir/C(8v) =  1.7143, dim  56: 1 (x56)
      block Casimir/C(8v) =  2.2857, dim 105: 1/9 (x105)
      block Casimir/C(8v) =  3.4286, dim 350: 1 (x350)
   Mel (D): full spectrum of D(F^2): 25/9 (x105), 1 (x406), 0 (x1)
      max |[D(F^2), so(8)_stab]| = 1.2e-15  (0 means D(F^2) commutes with the triality so(8))
      block Casimir/C(8v) = -0.0000, dim   1: 0 (x1)
      block Casimir/C(8v) =  1.7143, dim  56: 1 (x56)
      block Casimir/C(8v) =  2.2857, dim 105: 25/9 (x105)
      block Casimir/C(8v) =  3.4286, dim 350: 1 (x350)
   Tri: full spectrum of D(F^2): 25/9 (x28), 1 (x210), 1/9 (x273), 0 (x1)
      max |[D(F^2), so(8)_stab]| = 1.9e-01  (0 means D(F^2) commutes with the triality so(8))
   Tri: blocks of the Casimir of its own O_8-stabiliser (dim 22):
      max |[D(F^2)_Tri, stab_Tri]| = 1.3e-15
      block Casimir =  -0.0000, dim   2: 1/9 (x1), 0 (x1)
      block Casimir =   0.0156, dim  21: 25/9 (x7), 1 (x14)
      block Casimir =   0.0260, dim  63: 25/9 (x21), 1 (x21), 1/9 (x21)
      block Casimir =   0.0312, dim 105: 1 (x70), 1/9 (x35)
      block Casimir =   0.0365, dim  27: 1/9 (x27)
      block Casimir =   0.0469, dim 105: 1 (x105)
      block Casimir =   0.0521, dim 189: 1/9 (x189)
   tangent of the O(8)^3 orbit of O_8: dim 56 (= 84 - 28)
   S: D(F^2) acts as identity on the orbit tangent: rel. residual 1.6e-16
   Tri eigenspace 25/9 (dim 28): dimension lying inside the O(8)^3 orbit tangent (singular value
        = 1): 21; orthogonal to it (= 0): 7
   Tri eigenspace    1 (dim 210): dimension lying inside the O(8)^3 orbit tangent (singular
       value = 1): 33; orthogonal to it (= 0): 19
   Tri eigenspace  1/9 (dim 273): dimension lying inside the O(8)^3 orbit tangent (singular
       value = 1): 0; orthogonal to it (= 0): 0

================================================================================================
    ====
[4] Lambda^3 (totally antisymmetric) and Lie-algebra crystals
================================================================================================
    ====
   generic Lambda^3 tensor (N=6): max |S(T) + Tri(T)| = 2.2e-16
   tensor antisymmetric only in legs 1,3 (N=6): max |S + Tri| = 6.2e-15
   generic tensor (N=6): max |S + Tri| = 55.22  (not an identity in general)
   SU(2) Tri: max |multiplier| over full N^3 = 3.701562;  Lambda^3 multipliers |mu| =
       [np.float64(0.0)]
   SU(2) S  : max |multiplier| over full N^3 = 3.000000;  Lambda^3 multipliers |mu| =
       [np.float64(0.0)]
   SU(3) Tri: max |multiplier| over full N^3 = 3.118846;  Lambda^3 multipliers |mu| =
       [np.float64(0.0), np.float64(0.333333), np.float64(1.0), np.float64(2.0)]
   SU(3) S  : max |multiplier| over full N^3 = 3.000000;  Lambda^3 multipliers |mu| =
       [np.float64(0.0), np.float64(0.333333), np.float64(1.0), np.float64(2.0)]

================================================================================================
    ====
[5] O_8 single-cell defects (+1e-4 on each of 512 cells, 150 steps; same as Rapid B <U+00A7>4.2)
================================================================================================
    ====
   S: end states within projective distance 1e-3 of O_8: 512 / 512;  max distance 9.01e-05
      component  56: |after 150 steps| / |initial| over the cells with a nonzero initial part:
          min 1.000e+00, max 1.000e+00  (448 cells)
      component 350: |after 150 steps| / |initial| over the cells with a nonzero initial part:
          min 9.996e-01, max 1.000e+00  (512 cells)
      component 105: |after 150 steps| / |initial| over the cells with a nonzero initial part:
          min 4.121e-04, max 5.897e-04  (512 cells)
      component   1: |after 150 steps| / |initial| over the cells with a nonzero initial part:
          min 6.661e-01, max 8.125e-01  (512 cells)
   Tri: end states within projective distance 1e-3 of O_8: 64 / 512;  max distance 9.99e-01

   long run under S: defect +eps at cell (1,2,4); norm of the 350 and 56 components vs step n
      eps = 0.0001
         n =      0: |350| = 8.291562e-05   |56| = 3.535534e-05   |105| = 4.3e-05
         n =     10: |350| = 8.291559e-05   |56| = 3.535534e-05   |105| = 2.6e-08
         n =    100: |350| = 8.291516e-05   |56| = 3.535534e-05   |105| = 2.6e-08
         n =   1000: |350| = 8.291087e-05   |56| = 3.535534e-05   |105| = 2.6e-08
         n =  10000: |350| = 8.286805e-05   |56| = 3.535534e-05   |105| = 2.6e-08
         n = 100000: |350| = 8.244359e-05   |56| = 3.535534e-05   |105| = 2.5e-08
         local exponent d ln|350| / d ln n between n = 10000 and 100000: -0.0022
      eps = 0.01
         n =      0: |350| = 8.291147e-03   |56| = 3.535357e-03   |105| = 4.3e-03
         n =     10: |350| = 8.260172e-03   |56| = 3.535273e-03   |105| = 2.5e-04
         n =    100: |350| = 7.866490e-03   |56| = 3.535186e-03   |105| = 2.3e-04
         n =   1000: |350| = 5.702992e-03   |56| = 3.534890e-03   |105| = 1.3e-04
         n =  10000: |350| = 2.516445e-03   |56| = 3.534820e-03   |105| = 3.7e-05
         n = 100000: |350| = 9.282196e-04   |56| = 3.534823e-03   |105| = 1.6e-05
         local exponent d ln|350| / d ln n between n = 10000 and 100000: -0.4331
         if delta' = delta - c delta^3 per step: c ~ (delta_n2^-2 - delta_n1^-2)/(2(n2 - n1)) =
             5.5707
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.7
\texttt{hexagon\_\allowbreak{}exp2\_\allowbreak{}o8\_\allowbreak{}defect\_\allowbreak{}window\_\allowbreak{}v0.py} (Sections
5.1-5.4)}{D.7 hexagon\_exp2\_o8\_defect\_window\_v0.py (Sections 5.1-5.4)}}\label{d.7-hexagon_exp2_o8_defect_window_v0.py-sections-5.1-5.4}

\begingroup\footnotesize

\begin{verbatim}
Experiment 2: single-entry defects of the octonion table O8 under Tri (no random numbers)

orbit_residual(O8) = 0.0e+00
nonzero cells: 64, zero cells: 448

(1) zero cells (448): departure from the O8 orbit (orbit_residual > 0.5), full 512-dim tensor,
    float64
   eps = 1e-08: departed within 400 steps: 448 / 448; departure step min 34, max 36
   eps = 1e-12: departed within 400 steps: 448 / 448; departure step min 52, max 54

check: 64-cell map vs full 512-dim Tri after 50 steps: max diff 2.2e-16

(2a) nonzero cells (64): class equivalence, 64-cell map float64, K = 3000, orbit_residual at the
     end
   class 000  rel -1 eps 1e-06:   1 cells, orbit_residual min 2.999992e-06 max 2.999992e-06
       (spread 0.0e+00)
   class 000  rel -1 eps 0.1:   1 cells, orbit_residual min 1.376534e-02 max 1.376534e-02
       (spread 0.0e+00)
   class 000  rel -1 eps 0.3:   1 cells, orbit_residual min 1.377343e-02 max 1.377343e-02
       (spread 0.0e+00)
   class 000  rel +1 eps 1e-06:   1 cells, orbit_residual min 3.000007e-06 max 3.000007e-06
       (spread 0.0e+00)
   class 000  rel +1 eps 0.1:   1 cells, orbit_residual min 1.352682e-02 max 1.352682e-02
       (spread 0.0e+00)
   class 000  rel +1 eps 0.3:   1 cells, orbit_residual min 2.000000e+00 max 2.000000e+00
       (spread 0.0e+00)
   class 0aa  rel -1 eps 1e-06:   7 cells, orbit_residual min 8.999991e-06 max 8.999992e-06
       (spread 2.4e-13)
   class 0aa  rel -1 eps 0.1:   7 cells, orbit_residual min 1.546854e-01 max 1.546854e-01
       (spread 1.4e-14)
   class 0aa  rel -1 eps 0.3:   7 cells, orbit_residual min 4.295470e-01 max 4.295470e-01
       (spread 3.2e-14)
   class 0aa  rel +1 eps 1e-06:   7 cells, orbit_residual min 9.000008e-06 max 9.000008e-06
       (spread 2.0e-13)
   class 0aa  rel +1 eps 0.1:   7 cells, orbit_residual min 1.724821e-01 max 1.724821e-01
       (spread 2.4e-14)
   class 0aa  rel +1 eps 0.3:   7 cells, orbit_residual min 7.446340e-01 max 7.446340e-01
       (spread 3.7e-14)
   class a0a  rel -1 eps 1e-06:   7 cells, orbit_residual min 2.999992e-06 max 2.999992e-06
       (spread 1.3e-14)
   class a0a  rel -1 eps 0.1:   7 cells, orbit_residual min 1.376534e-02 max 1.376534e-02
       (spread 1.3e-14)
   class a0a  rel -1 eps 0.3:   7 cells, orbit_residual min 1.377343e-02 max 1.377343e-02
       (spread 2.4e-14)
   class a0a  rel +1 eps 1e-06:   7 cells, orbit_residual min 3.000007e-06 max 3.000007e-06
       (spread 1.5e-13)
   class a0a  rel +1 eps 0.1:   7 cells, orbit_residual min 1.352682e-02 max 1.352682e-02
       (spread 1.8e-14)
   class a0a  rel +1 eps 0.3:   7 cells, orbit_residual min 2.000000e+00 max 2.000000e+00
       (spread 0.0e+00)
   class aa0  rel -1 eps 1e-06:   7 cells, orbit_residual min 8.999991e-06 max 8.999992e-06
       (spread 2.2e-13)
   class aa0  rel -1 eps 0.1:   7 cells, orbit_residual min 1.546854e-01 max 1.546854e-01
       (spread 2.0e-14)
   class aa0  rel -1 eps 0.3:   7 cells, orbit_residual min 4.295470e-01 max 4.295470e-01
       (spread 8.7e-15)
   class aa0  rel +1 eps 1e-06:   7 cells, orbit_residual min 9.000008e-06 max 9.000008e-06
       (spread 2.0e-13)
   class aa0  rel +1 eps 0.1:   7 cells, orbit_residual min 1.724821e-01 max 1.724821e-01
       (spread 3.2e-14)
   class aa0  rel +1 eps 0.3:   7 cells, orbit_residual min 7.446340e-01 max 7.446340e-01
       (spread 2.8e-14)
   class imag rel -1 eps 1e-06:  42 cells, orbit_residual min 8.999991e-06 max 8.999992e-06
       (spread 2.6e-13)
   class imag rel -1 eps 0.1:  42 cells, orbit_residual min 1.546854e-01 max 1.546854e-01
       (spread 4.6e-14)
   class imag rel -1 eps 0.3:  42 cells, orbit_residual min 4.295470e-01 max 4.295470e-01
       (spread 3.3e-14)
   class imag rel +1 eps 1e-06:  42 cells, orbit_residual min 9.000008e-06 max 9.000008e-06
       (spread 2.3e-13)
   class imag rel +1 eps 0.1:  42 cells, orbit_residual min 1.724821e-01 max 1.724821e-01
       (spread 6.2e-14)
   class imag rel +1 eps 0.3:  42 cells, orbit_residual min 7.446340e-01 max 7.446340e-01
       (spread 5.9e-14)

(2b) window per class and defect sign rel (+1: defect in the direction of the original entry,
    -1: against it)
   representatives: {'000': (0, 0, 0), '0aa': (0, 1, 1), 'a0a': (1, 0, 1), 'aa0': (1, 1, 0),
       'imag': (1, 2, 3)}
   [000 rel+1] 1e-08:c 3e-08:c 1e-07:c 3e-07:c 1e-06:c 3e-06:c 1e-05:c 3e-05:c 1e-04:c 3e-04:c
       1e-03:c 3e-03:c 1e-02:c 3e-02:c 1e-01:c 3e-01:d 1e+00:d
      edge (float64 bisection): eps in [0.17720736, 0.17721047] (width 3.1e-06); mp40 check: eps
           = 0.17720736 -> captured (K = 20000), eps = 0.17721047 -> departed (K = 20000)
   [000 rel-1] 1e-08:c 3e-08:c 1e-07:c 3e-07:c 1e-06:c 3e-06:c 1e-05:c 3e-05:c 1e-04:c 3e-04:c
       1e-03:c 3e-03:c 1e-02:c 3e-02:c 1e-01:c 3e-01:c 1e+00:d
      edge (float64 bisection): eps in [0.33889678, 0.33890273] (width 6.0e-06); mp40 check: eps
           = 0.33889678 -> captured (K = 20000), eps = 0.33890273 -> departed (K = 20000)
   [0aa rel+1] 1e-08:c 3e-08:c 1e-07:c 3e-07:c 1e-06:c 3e-06:c 1e-05:c 3e-05:c 1e-04:c 3e-04:c
       1e-03:c 3e-03:c 1e-02:c 3e-02:c 1e-01:c 3e-01:d 1e+00:d
      edge (float64 bisection): eps in [0.19109530, 0.19109865] (width 3.4e-06); mp40 check: eps
           = 0.19109530 -> captured (K = 20000), eps = 0.19109865 -> captured (K = 40000)
   [0aa rel-1] 1e-08:c 3e-08:c 1e-07:c 3e-07:c 1e-06:c 3e-06:c 1e-05:c 3e-05:c 1e-04:c 3e-04:c
       1e-03:c 3e-03:c 1e-02:c 3e-02:c 1e-01:c 3e-01:d 1e+00:d
      edge (float64 bisection): eps in [0.21319702, 0.21320076] (width 3.7e-06); mp40 check: eps
           = 0.21319702 -> captured (K = 20000), eps = 0.21320076 -> captured (K = 40000)
   [a0a rel+1] 1e-08:c 3e-08:c 1e-07:c 3e-07:c 1e-06:c 3e-06:c 1e-05:c 3e-05:c 1e-04:c 3e-04:c
       1e-03:c 3e-03:c 1e-02:c 3e-02:c 1e-01:c 3e-01:d 1e+00:d
      edge (float64 bisection): eps in [0.17720736, 0.17721047] (width 3.1e-06); mp40 check: eps
           = 0.17720736 -> captured (K = 20000), eps = 0.17721047 -> departed (K = 20000)
   [a0a rel-1] 1e-08:c 3e-08:c 1e-07:c 3e-07:c 1e-06:c 3e-06:c 1e-05:c 3e-05:c 1e-04:c 3e-04:c
       1e-03:c 3e-03:c 1e-02:c 3e-02:c 1e-01:c 3e-01:c 1e+00:d
      edge (float64 bisection): eps in [0.33889678, 0.33890273] (width 6.0e-06); mp40 check: eps
           = 0.33889678 -> captured (K = 20000), eps = 0.33890273 -> departed (K = 20000)
   [aa0 rel+1] 1e-08:c 3e-08:c 1e-07:c 3e-07:c 1e-06:c 3e-06:c 1e-05:c 3e-05:c 1e-04:c 3e-04:c
       1e-03:c 3e-03:c 1e-02:c 3e-02:c 1e-01:c 3e-01:d 1e+00:d
      edge (float64 bisection): eps in [0.19109530, 0.19109865] (width 3.4e-06); mp40 check: eps
           = 0.19109530 -> captured (K = 20000), eps = 0.19109865 -> captured (K = 40000)
   [aa0 rel-1] 1e-08:c 3e-08:c 1e-07:c 3e-07:c 1e-06:c 3e-06:c 1e-05:c 3e-05:c 1e-04:c 3e-04:c
       1e-03:c 3e-03:c 1e-02:c 3e-02:c 1e-01:c 3e-01:d 1e+00:d
      edge (float64 bisection): eps in [0.21319702, 0.21320076] (width 3.7e-06); mp40 check: eps
           = 0.21319702 -> captured (K = 20000), eps = 0.21320076 -> captured (K = 40000)
   [imag rel+1] 1e-08:c 3e-08:c 1e-07:c 3e-07:c 1e-06:c 3e-06:c 1e-05:c 3e-05:c 1e-04:c 3e-04:c
       1e-03:c 3e-03:c 1e-02:c 3e-02:c 1e-01:c 3e-01:d 1e+00:d
      edge (float64 bisection): eps in [0.18859072, 0.18859404] (width 3.3e-06); mp40 check: eps
           = 0.18859072 -> captured (K = 20000), eps = 0.18859404 -> captured (K = 40000)
   [imag rel-1] 1e-08:c 3e-08:c 1e-07:c 3e-07:c 1e-06:c 3e-06:c 1e-05:c 3e-05:c 1e-04:c 3e-04:c
       1e-03:c 3e-03:c 1e-02:c 3e-02:c 1e-01:c 3e-01:d 1e+00:d
      edge (float64 bisection): eps in [0.20744826, 0.20745190] (width 3.6e-06); mp40 check: eps
           = 0.20744826 -> captured (K = 20000), eps = 0.20745190 -> captured (K = 40000)
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.8
\texttt{hexagon\_\allowbreak{}exp2b\_\allowbreak{}edge\_\allowbreak{}sensitivity\_\allowbreak{}v0.py} (Section
5.5)}{D.8 hexagon\_exp2b\_edge\_sensitivity\_v0.py (Section 5.5)}}\label{d.8-hexagon_exp2b_edge_sensitivity_v0.py-section-5.5}

\begingroup\footnotesize

\begin{verbatim}
Experiment 2b: precision sensitivity near the upper window edge (float64 vs mpmath 40 digits), K
     = 40000 steps
[0aa rel+1] float64 bisection bracket [0.1910953, 0.19109865]
   eps = 0.181095: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.404e-01)  DIFFER
   eps = 0.190095: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.622e-01)  DIFFER
   eps = 0.190995: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.644e-01)  DIFFER
   eps = 0.191109: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.647e-01)  DIFFER
   eps = 0.191199: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.649e-01)  DIFFER
   eps = 0.192099: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.672e-01)  DIFFER
   eps = 0.194099: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.722e-01)  DIFFER
   eps = 0.201099: float64 departed  (res 9.900e+00)  mp40 captured  (res 3.902e-01)  DIFFER
   eps = 0.221099: float64 departed  (res 2.000e+00)  mp40 undecided (res 4.452e-01)  DIFFER
[0aa rel-1] float64 bisection bracket [0.21319702, 0.21320076]
   eps = 0.203197: float64 departed  (res 2.000e+00)  mp40 captured  (res 2.999e-01)  DIFFER
   eps = 0.212197: float64 departed  (res 9.900e+00)  mp40 captured  (res 3.123e-01)  DIFFER
   eps = 0.213097: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.135e-01)  DIFFER
   eps = 0.213211: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.136e-01)  DIFFER
   eps = 0.213301: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.138e-01)  DIFFER
   eps = 0.214201: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.150e-01)  DIFFER
   eps = 0.216201: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.177e-01)  DIFFER
   eps = 0.223201: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.273e-01)  DIFFER
   eps = 0.243201: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.544e-01)  DIFFER
[imag rel+1] float64 bisection bracket [0.18859072, 0.18859404]
   eps = 0.178591: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.344e-01)  DIFFER
   eps = 0.187591: float64 departed  (res 9.900e+00)  mp40 captured  (res 3.560e-01)  DIFFER
   eps = 0.188491: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.582e-01)  DIFFER
   eps = 0.188604: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.585e-01)  DIFFER
   eps = 0.188694: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.587e-01)  DIFFER
   eps = 0.189594: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.610e-01)  DIFFER
   eps = 0.191594: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.659e-01)  DIFFER
   eps = 0.198594: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.837e-01)  DIFFER
   eps = 0.218594: float64 departed  (res 2.000e+00)  mp40 captured  (res 4.380e-01)  DIFFER
[imag rel-1] float64 bisection bracket [0.20744826, 0.2074519]
   eps = 0.197448: float64 departed  (res 2.000e+00)  mp40 captured  (res 2.920e-01)  DIFFER
   eps = 0.206448: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.044e-01)  DIFFER
   eps = 0.207348: float64 departed  (res 9.900e+00)  mp40 captured  (res 3.056e-01)  DIFFER
   eps = 0.207462: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.058e-01)  DIFFER
   eps = 0.207552: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.059e-01)  DIFFER
   eps = 0.208452: float64 departed  (res 9.900e+00)  mp40 captured  (res 3.071e-01)  DIFFER
   eps = 0.210452: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.099e-01)  DIFFER
   eps = 0.217452: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.194e-01)  DIFFER
   eps = 0.237452: float64 departed  (res 2.000e+00)  mp40 captured  (res 3.466e-01)  DIFFER
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.9
\texttt{hexagon\_\allowbreak{}exp2c\_\allowbreak{}symmetry\_\allowbreak{}protection\_\allowbreak{}v0.py} (Section
5.5)}{D.9 hexagon\_exp2c\_symmetry\_protection\_v0.py (Section 5.5)}}\label{d.9-hexagon_exp2c_symmetry_protection_v0.py-section-5.5}

\begingroup\footnotesize

\begin{verbatim}
Experiment 2c: symmetry protection of the non-zero-cell defect, cell (1,2,3) (class imag), rel
    +1

(a) float64, 64-cell map
   eps = 0.001: orbit_residual ['20000:8.669e-03', '40000:8.369e-03', '80000:7.859e-03',
       '160000:7.086e-03', '320000:6.081e-03']
   eps = 0.1: orbit_residual ['20000:1.717e-01', '40000:1.717e-01', '80000:1.719e-01',
       '160000:2.000e+00', '320000:2.000e+00']

(b) mpmath 40 digits, eps = 0.1, symmetry-breaking eta * sin(n+1) on the 64 cells
   eta = 0: orbit_residual ['10000:1.717e-01', '20000:1.717e-01', '40000:1.717e-01',
       '80000:1.717e-01']
   eta = 1e-20: orbit_residual ['10000:1.717e-01', '20000:1.717e-01', '40000:1.717e-01',
       '80000:1.717e-01']
   eta = 1e-12: orbit_residual ['10000:1.717e-01', '20000:1.717e-01', '40000:1.717e-01',
       '80000:2.000e+00']

(c) mpmath 40 digits, eps = 0.1: separation between the eta = 1e-20 run and the symmetric run
   n =      0: |x_eta - x_0| = 5.6715e-20
   n =   5000: |x_eta - x_0| = 3.83605e-19
   n =  10000: |x_eta - x_0| = 2.06142e-18
   n =  15000: |x_eta - x_0| = 1.12538e-17
   n =  20000: |x_eta - x_0| = 6.14704e-17
   n =  25000: |x_eta - x_0| = 3.35769e-16
   n =  30000: |x_eta - x_0| = 1.83407e-15
   n =  35000: |x_eta - x_0| = 1.00182e-14
   n =  40000: |x_eta - x_0| = 5.47225e-14
   growth factor per step over [5000, 10000]: 1.0003364
   growth factor per step over [10000, 15000]: 1.0003395
   growth factor per step over [15000, 20000]: 1.0003396
   growth factor per step over [20000, 25000]: 1.0003396
   growth factor per step over [25000, 30000]: 1.0003396
   growth factor per step over [30000, 35000]: 1.0003396
   growth factor per step over [35000, 40000]: 1.0003396
   elapsed 418 s
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.10
\texttt{hexagon\_\allowbreak{}exp2d\_\allowbreak{}full\_\allowbreak{}scan\_\allowbreak{}summary\_\allowbreak{}v0.py} (Sections 5.2, 5.3,
C.4)}{D.10 hexagon\_exp2d\_full\_scan\_summary\_v0.py (Sections 5.2, 5.3, C.4)}}\label{d.10-hexagon_exp2d_full_scan_summary_v0.py-sections-5.2-5.3-c.4}

\begingroup\footnotesize

\begin{verbatim}
Experiment 2d: summary of the exploratory full scan (hexagon_scratch/scan.json)
   records: non-zero-cell runs 2176 (64 cells x 2 signs x 17 eps), zero-cell runs 448

(1) non-zero cells, all 128 (cell, sign) pairs per eps: r(U_3000) and the period-2 residual r2
    eps        r2<1e-12   r min      r median   r max      median r/eps
    1.00e-08   128/128    3.00e-08   9.00e-08   9.00e-08   9.00
    3.16e-08   128/128    9.49e-08   2.85e-07   2.85e-07   9.00
    1.00e-07   128/128    3.00e-07   9.00e-07   9.00e-07   9.00
    3.16e-07   128/128    9.49e-07   2.85e-06   2.85e-06   9.00
    1.00e-06   128/128    3.00e-06   9.00e-06   9.00e-06   9.00
    3.16e-06   128/128    9.49e-06   2.85e-05   2.85e-05   9.00
    1.00e-05   128/128    3.00e-05   9.00e-05   9.00e-05   9.00
    3.16e-05   128/128    9.49e-05   2.85e-04   2.85e-04   9.00
    1.00e-04     0/128    3.00e-04   9.00e-04   9.00e-04   9.00
    3.16e-04     0/128    9.46e-04   2.84e-03   2.85e-03   8.99
    1.00e-03     0/128    2.92e-03   8.94e-03   8.95e-03   8.94
    3.16e-03     0/128    7.76e-03   2.68e-02   2.70e-02   8.49
    1.00e-02     0/128    1.24e-02   6.16e-02   6.20e-02   6.16
    3.16e-02     0/128    1.34e-02   9.05e-02   9.13e-02   2.86
    1.00e-01     0/128    1.35e-02   1.55e-01   1.72e-01   1.55
    3.16e-01    64/128    1.38e-02   6.38e-01   2.00e+00   2.02
    1.00e+00   128/128    2.00e+00   5.95e+00   9.90e+00   5.95

(2) by class and relative sign rel = sign * entry (+1: |entry| enlarged), log10 r(U_3000) (all
    cells of a class)
    eps = 0.1:
       000  rel -1:  1 cells, log10 r in [-1.861, -1.861]
       000  rel +1:  1 cells, log10 r in [-1.869, -1.869]
       0aa  rel -1:  7 cells, log10 r in [-0.811, -0.811]
       0aa  rel +1:  7 cells, log10 r in [-0.763, -0.763]
       a0a  rel -1:  7 cells, log10 r in [-1.861, -1.861]
       a0a  rel +1:  7 cells, log10 r in [-1.869, -1.869]
       aa0  rel -1:  7 cells, log10 r in [-0.811, -0.811]
       aa0  rel +1:  7 cells, log10 r in [-0.763, -0.763]
       abc  rel -1: 42 cells, log10 r in [-0.811, -0.811]
       abc  rel +1: 42 cells, log10 r in [-0.763, -0.763]
    eps = 0.3162:
       000  rel -1:  1 cells, log10 r in [-1.861, -1.861]
       000  rel +1:  1 cells, log10 r in [0.301, 0.301]
       0aa  rel -1:  7 cells, log10 r in [-0.348, -0.348]
       0aa  rel +1:  7 cells, log10 r in [-0.082, -0.082]
       a0a  rel -1:  7 cells, log10 r in [-1.861, -1.861]
       a0a  rel +1:  7 cells, log10 r in [0.301, 0.301]
       aa0  rel -1:  7 cells, log10 r in [-0.348, -0.348]
       aa0  rel +1:  7 cells, log10 r in [-0.082, -0.082]
       abc  rel -1: 42 cells, log10 r in [-0.348, -0.348]
       abc  rel +1: 42 cells, log10 r in [-0.082, -0.082]
    eps = 1:
       000  rel -1:  1 cells, log10 r in [0.301, 0.301]
       000  rel +1:  1 cells, log10 r in [0.301, 0.301]
       0aa  rel -1:  7 cells, log10 r in [0.996, 0.996]
       0aa  rel +1:  7 cells, log10 r in [0.301, 0.996]
       a0a  rel -1:  7 cells, log10 r in [0.301, 0.301]
       a0a  rel +1:  7 cells, log10 r in [0.301, 0.301]
       aa0  rel -1:  7 cells, log10 r in [0.996, 0.996]
       aa0  rel +1:  7 cells, log10 r in [0.301, 0.996]
       abc  rel -1: 42 cells, log10 r in [0.996, 0.996]
       abc  rel +1: 42 cells, log10 r in [0.301, 0.996]

(3) zero cells (eps = 1e-8): first step (multiple of 10) with r > 0.5
    {40: 448}; never departed: 0
    r(U_3000): min 2, median 9.9, max 9.83e+09 (9.9 = wrong Gram signature)
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.11
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}c512\_\allowbreak{}21\_\allowbreak{}exact\_\allowbreak{}v0.py} (Sections 6.1,
6.3)}{D.11 cmp\_ops\_c512\_21\_exact\_v0.py (Sections 6.1, 6.3)}}\label{d.11-cmp_ops_c512_21_exact_v0.py-sections-6.1-6.3}

\begingroup\footnotesize

\begin{verbatim}
1. Tri on V5 via the sandwich form Sum_p M_p M_j M_p (exact)
   components of Tri(V5) outside V5 that are not identically zero: 0
   x0'  contains  1 * x0^3
   x0'  contains  sqrt(7)/7 * x1*x2*x3
   x1'  contains  sqrt(7)/7 * x0*x1*x2
   x1'  contains  1/7 * x1^2*x3
   x1'  contains  1/7 * x1*x4^2
   x2'  contains  sqrt(7)/7 * x0*x1*x3
   x2'  contains  1/7 * x2^3
   x2'  contains  -1/7 * x2*x4^2
   x3'  contains  sqrt(7)/7 * x0*x2*x3
   x3'  contains  1/7 * x1*x3^2
   x3'  contains  1/7 * x3*x4^2
   x4'  contains  -2/7 * x1*x3*x4
   x4'  contains  1/7 * x2^2*x4
   x4'  contains  1/14 * x4^3
   number of nonzero monomial terms: 14
   |x_O|^2 = 1
   Tri(Tri(x_O)) = kappa x_O with kappa = 81/1048576;  residual = Matrix([[0, 0, 0, 0, 0]])
   cos(x_O, Tri(x_O)) = 3/4

2. F^2 on the plane through L, in gnomonic coordinates (a, b) around x_O
   linear part J = [[19/27, 8*sqrt(2)/27], [8*sqrt(2)/27, 11/27]]
   eigenvalues of J: {1: 1, 1/9: 1}
   neutral unit vector v (in a,b) = Matrix([[sqrt(6)/3, sqrt(3)/3]]);  1/9 vector q =
       Matrix([[-sqrt(2)/2, 1]])
   v in V5 coordinates = Matrix([[sqrt(42)/8, -sqrt(6)/8, -sqrt(6)/8, sqrt(6)/8, 1/4]])
   linear part in (u, w): [[1, 0], [0, 1/9]]
   u' = u + a_uu u^2 + a_uw u w + a_uuu u^3 + ...:  a_uu = 0, a_uw = -44*sqrt(14)/21, a_uuu =
       -4/3
   w' = w/9 + b_uu u^2 + ...:  b_uu = 44*sqrt(14)/63
   center manifold w = h2 u^2 + ...,  h2 = b_uu/(1 - 1/9) = 11*sqrt(14)/14

3. Reduced map on the center manifold: u' = u - c u^3 + O(u<U+2074>)
   quadratic coefficient a_uu = 0
   c = -(a_uuu + a_uw h2) = 512/21
   c == 512/21 : True
   amplitude (c tau)^(-1/2) coefficient = 1/sqrtc = sqrt(42)/32  (sqrt42/32 = sqrt(42)/32)
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.12
\texttt{hexagon\_\allowbreak{}exp3\_\allowbreak{}v5\_\allowbreak{}window\_\allowbreak{}v0.py} (Sections 6.2,
6.4)}{D.12 hexagon\_exp3\_v5\_window\_v0.py (Sections 6.2, 6.4)}}\label{d.12-hexagon_exp3_v5_window_v0.py-sections-6.2-6.4}

\begingroup\footnotesize

\begin{verbatim}
Experiment 3: attraction window of the phi -> O8 flow inside V5 (no random numbers)

1. Tri(x_phi) = [0, 0, 0, 0, 1/14]  (= x_phi/14)
   eigenvalues of DTri(x_phi)/(1/14) on R^5: {0: 1, 2: 2, -2: 1, 3: 1}  (the radial direction
       x_phi has 3 = cubic homogeneity)
   -> tangent multipliers of F at phi (excluding the radial 3): the remaining eigenvalues above

2. coarse scan on the great circle (float64), theta in degrees, eps = tan(theta)
   theta =  -85  eps =    -11.43  -> e000      after 3 steps
   theta =  -80  eps =    -5.671  -> e000      after 4 steps
   theta =  -75  eps =    -3.732  -> e000      after 4 steps
   theta =  -70  eps =    -2.747  -> e000      after 4 steps
   theta =  -65  eps =    -2.145  -> e000      after 5 steps
   theta =  -60  eps =    -1.732  -> e000      after 5 steps
   theta =  -55  eps =    -1.428  -> e000      after 5 steps
   theta =  -50  eps =    -1.192  -> e000      after 8 steps
   theta =  -45  eps =        -1  -> captured  after 95 steps
   theta =  -40  eps =   -0.8391  -> captured  after 81 steps
   theta =  -35  eps =   -0.7002  -> captured  after 1 steps
   theta =  -30  eps =   -0.5774  -> captured  after 24 steps
   theta =  -25  eps =   -0.4663  -> captured  after 4 steps
   theta =  -20  eps =    -0.364  -> captured  after 4 steps
   theta =  -15  eps =   -0.2679  -> captured  after 4 steps
   theta =  -10  eps =   -0.1763  -> captured  after 5 steps
   theta =   -5  eps =  -0.08749  -> captured  after 6 steps
   theta =   -1  eps =  -0.01746  -> captured  after 8 steps
   theta =   0: phi itself (fixed point)
   theta =    1  eps =   0.01746  -> captured  after 8 steps
   theta =    5  eps =   0.08749  -> captured  after 6 steps
   theta =   10  eps =    0.1763  -> captured  after 5 steps
   theta =   15  eps =    0.2679  -> captured  after 4 steps
   theta =   20  eps =     0.364  -> captured  after 4 steps
   theta =   25  eps =    0.4663  -> captured  after 4 steps
   theta =   30  eps =    0.5774  -> captured  after 24 steps
   theta =   35  eps =    0.7002  -> captured  after 1 steps
   theta =   40  eps =    0.8391  -> captured  after 81 steps
   theta =   45  eps =         1  -> captured  after 95 steps
   theta =   50  eps =     1.192  -> e000      after 8 steps
   theta =   55  eps =     1.428  -> e000      after 5 steps
   theta =   60  eps =     1.732  -> e000      after 5 steps
   theta =   65  eps =     2.145  -> e000      after 5 steps
   theta =   70  eps =     2.747  -> e000      after 4 steps
   theta =   75  eps =     3.732  -> e000      after 4 steps
   theta =   80  eps =     5.671  -> e000      after 4 steps
   theta =   85  eps =     11.43  -> e000      after 3 steps
   classification changes between: [(-50, -49), (49, 50)]

3. window edges by bisection (float64: 40 halvings from the 1-degree bracket;
   mpmath 50 digits: 12 halvings starting from the float64 bracket widened to +-1e-6 degree)
   edge in (-50, -49) deg: float64 theta in [-49.18259671764554, -49.18259671764463]  (e000 |
       captured)
                           mp50    theta in [-49.1825967176451, -49.1825967171568]  (e000 |
                               captured)
                           eps = tan(theta) ~ -1.15779998588
                           relation: brackets overlap in [-49.1825967176451, -49.1825967176446]
   edge in (49, 50) deg: float64 theta in [49.18259671764463, 49.18259671764554]  (captured |
       e000)
                           mp50    theta in [49.1825967171568, 49.1825967176451]  (captured |
                               e000)
                           eps = tan(theta) ~ 1.15779998588
                           relation: brackets overlap in [49.1825967176446, 49.1825967176451]

4. small eps (window minimum): float64 and mp50
   eps = +1e-4: float64 captured after 16 steps; mp50 captured after 16 steps;  eps = -1e-4:
       float64 captured after 16
   eps = +1e-8: float64 captured after 29 steps; mp50 captured after 29 steps;  eps = -1e-8:
       float64 captured after 29
   eps = +1e-12: float64 captured after 42 steps; mp50 captured after 42 steps;  eps = -1e-12:
       float64 captured after 42
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.13
\texttt{hexagon\_\allowbreak{}exp4a\_\allowbreak{}lie\_\allowbreak{}multipliers\_\allowbreak{}exact\_\allowbreak{}v0.py} (Sections 7.1,
7.2)}{D.13 hexagon\_exp4a\_lie\_multipliers\_exact\_v0.py (Sections 7.1, 7.2)}}\label{d.13-hexagon_exp4a_lie_multipliers_exact_v0.py-sections-7.1-7.2}

\begingroup\footnotesize

\begin{verbatim}
Experiment 4a: Lie-algebra crystals f and exact multipliers along chosen Sym^2(g) components

[su(2) = so(3)] dim = 3, h_unnormalized = 2, Tri(f) = lambda0 f with lambda0 = -1  (lambda0 /
    h_unnormalized = -1/2; expected -1/2)
   component 1 (C2 = 0): DTri(delta_A f) = lambda0 * mu * delta_A f exactly with mu = 3   (3 -
       C2/h = 3)
   component 5 (Cartan square) (C2 = 6): delta_A f = 0 identically

[su(3)] dim = 8, h_unnormalized = 3, Tri(f) = lambda0 f with lambda0 = -3/2  (lambda0 /
    h_unnormalized = -1/2; expected -1/2)
   component 1 (C2 = 0): DTri(delta_A f) = lambda0 * mu * delta_A f exactly with mu = 3   (3 -
       C2/h = 3)
   component 8 (d-symbol) (C2 = 3): DTri(delta_A f) = lambda0 * mu * delta_A f exactly with mu =
        2   (3 - C2/h = 2)
   component 27 (Cartan square) (C2 = 8): DTri(delta_A f) = lambda0 * mu * delta_A f exactly
       with mu = 1/3   (3 - C2/h = 1/3)

[so(5)] dim = 10, h_unnormalized = 6, Tri(f) = lambda0 f with lambda0 = -3  (lambda0 /
    h_unnormalized = -1/2; expected -1/2)
   component 1: projection of the seed is zero (choose another seed)
   component 5 (Lambda^4 V = V) (C2 = 2): DTri(delta_A f) = lambda0 * mu * delta_A f exactly
       with mu = 7/3   (3 - C2/h = 7/3)
   component 14 (Sym^2_0 V) (C2 = 5): DTri(delta_A f) = lambda0 * mu * delta_A f exactly with mu
        = 4/3   (3 - C2/h = 4/3)
   component 35 (Cartan square) (C2 = 8): DTri(delta_A f) = lambda0 * mu * delta_A f exactly
       with mu = 1/3   (3 - C2/h = 1/3)

[so(6)] dim = 15, h_unnormalized = 8, Tri(f) = lambda0 f with lambda0 = -4  (lambda0 /
    h_unnormalized = -1/2; expected -1/2)
   component 1: projection of the seed is zero (choose another seed)
   component 15 (Lambda^4 V = adjoint) (C2 = 4): DTri(delta_A f) = lambda0 * mu * delta_A f
       exactly with mu = 2   (3 - C2/h = 2)
   component 20 (Sym^2_0 V) (C2 = 6): DTri(delta_A f) = lambda0 * mu * delta_A f exactly with mu
        = 3/2   (3 - C2/h = 3/2)
   component 84 (Cartan square) (C2 = 10): DTri(delta_A f) = lambda0 * mu * delta_A f exactly
       with mu = 1/2   (3 - C2/h = 1/2)

[so(7)] dim = 21, h_unnormalized = 10, Tri(f) = lambda0 f with lambda0 = -5  (lambda0 /
    h_unnormalized = -1/2; expected -1/2)
   component 1 (C2 = 0): DTri(delta_A f) = lambda0 * mu * delta_A f exactly with mu = 3   (3 -
       C2/h = 3)
   component 35 (Lambda^4 V = Lambda^3 V) (C2 = 6): DTri(delta_A f) = lambda0 * mu * delta_A f
       exactly with mu = 9/5   (3 - C2/h = 9/5)
   component 27 (Sym^2_0 V) (C2 = 7): DTri(delta_A f) = lambda0 * mu * delta_A f exactly with mu
        = 8/5   (3 - C2/h = 8/5)
   component 168 (Cartan square) (C2 = 12): DTri(delta_A f) = lambda0 * mu * delta_A f exactly
       with mu = 3/5   (3 - C2/h = 3/5)

[so(8)] dim = 28, h_unnormalized = 12, Tri(f) = lambda0 f with lambda0 = -6  (lambda0 /
    h_unnormalized = -1/2; expected -1/2)
   component 1 (C2 = 0): DTri(delta_A f) = lambda0 * mu * delta_A f exactly with mu = 3   (3 -
       C2/h = 3)
   component 35v+35s+35c (C2 = 8): DTri(delta_A f) = lambda0 * mu * delta_A f exactly with mu =
       5/3   (3 - C2/h = 5/3)
   component 300 (Cartan square) (C2 = 14): DTri(delta_A f) = lambda0 * mu * delta_A f exactly
       with mu = 2/3   (3 - C2/h = 2/3)
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.14
\texttt{cmp\_\allowbreak{}ops\_\allowbreak{}sym2\_\allowbreak{}vogel\_\allowbreak{}all\_\allowbreak{}simple\_\allowbreak{}v0.py} (Sections 7.3,
7.4)}{D.14 cmp\_ops\_sym2\_vogel\_all\_simple\_v0.py (Sections 7.3, 7.4)}}\label{d.14-cmp_ops_sym2_vogel_all_simple_v0.py-sections-7.3-7.4}

\begingroup\footnotesize

\begin{verbatim}
Sym^2(g) for simple Lie algebras: exact decomposition by Brauer-Klimyk, mu(R) = 3 - C2(R)/hv
(normalisation C2(adj) = hv; Cartan square 2theta has C2 = 2hv+2, mu = 1 - 2/hv)

SU(2)    rank  1  dim g =    3  hv =   2  Sym^2 dim = 6
    lambda = (0,)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3  trivial
    lambda = (4,)  mult 1  dim      5  C2 =      6  mu = 3 - C2/hv =      0  Cartan square
        2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 0, all with mu > 1: True

SU(3)    rank  2  dim g =    8  hv =   3  Sym^2 dim = 36
    lambda = (0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3  trivial
    lambda = (1, 1)  mult 1  dim      8  C2 =      3  mu = 3 - C2/hv =      2  Y2(gamma)
                  band hv<=C2<2hv
    lambda = (2, 2)  mult 1  dim     27  C2 =      8  mu = 3 - C2/hv =    1/3  Cartan square
        2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 1, all with mu > 1: True

SU(4)    rank  3  dim g =   15  hv =   4  Sym^2 dim = 120
    lambda = (0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3  trivial

    lambda = (1, 0, 1)  mult 1  dim     15  C2 =      4  mu = 3 - C2/hv =      2  Y2(gamma)
                  band hv<=C2<2hv
    lambda = (0, 2, 0)  mult 1  dim     20  C2 =      6  mu = 3 - C2/hv =    3/2  Y2(beta)
                  band hv<=C2<2hv
    lambda = (2, 0, 2)  mult 1  dim     84  C2 =     10  mu = 3 - C2/hv =    1/2  Cartan square
        2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SU(5)    rank  4  dim g =   24  hv =   5  Sym^2 dim = 300
    lambda = (0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3  trivial

    lambda = (1, 0, 0, 1)  mult 1  dim     24  C2 =      5  mu = 3 - C2/hv =      2  Y2(gamma)
                  band hv<=C2<2hv
    lambda = (0, 1, 1, 0)  mult 1  dim     75  C2 =      8  mu = 3 - C2/hv =    7/5  Y2(beta)
                  band hv<=C2<2hv
    lambda = (2, 0, 0, 2)  mult 1  dim    200  C2 =     12  mu = 3 - C2/hv =    3/5  Cartan
        square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SU(6)    rank  5  dim g =   35  hv =   6  Sym^2 dim = 630
    lambda = (0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3  trivial

    lambda = (1, 0, 0, 0, 1)  mult 1  dim     35  C2 =      6  mu = 3 - C2/hv =      2
        Y2(gamma)          band hv<=C2<2hv
    lambda = (0, 1, 0, 1, 0)  mult 1  dim    189  C2 =     10  mu = 3 - C2/hv =    4/3  Y2(beta)
                  band hv<=C2<2hv
    lambda = (2, 0, 0, 0, 2)  mult 1  dim    405  C2 =     14  mu = 3 - C2/hv =    2/3  Cartan
        square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SU(7)    rank  6  dim g =   48  hv =   7  Sym^2 dim = 1176
    lambda = (0, 0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3
        trivial
    lambda = (1, 0, 0, 0, 0, 1)  mult 1  dim     48  C2 =      7  mu = 3 - C2/hv =      2
        Y2(gamma)          band hv<=C2<2hv
    lambda = (0, 1, 0, 0, 1, 0)  mult 1  dim    392  C2 =     12  mu = 3 - C2/hv =    9/7
        Y2(beta)          band hv<=C2<2hv
    lambda = (2, 0, 0, 0, 0, 2)  mult 1  dim    735  C2 =     16  mu = 3 - C2/hv =    5/7
        Cartan square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SU(8)    rank  7  dim g =   63  hv =   8  Sym^2 dim = 2016
    lambda = (0, 0, 0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3
        trivial
    lambda = (1, 0, 0, 0, 0, 0, 1)  mult 1  dim     63  C2 =      8  mu = 3 - C2/hv =      2
        Y2(gamma)          band hv<=C2<2hv
    lambda = (0, 1, 0, 0, 0, 1, 0)  mult 1  dim    720  C2 =     14  mu = 3 - C2/hv =    5/4
        Y2(beta)          band hv<=C2<2hv
    lambda = (2, 0, 0, 0, 0, 0, 2)  mult 1  dim   1232  C2 =     18  mu = 3 - C2/hv =    3/4
        Cartan square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SU(9)    rank  8  dim g =   80  hv =   9  Sym^2 dim = 3240
    lambda = (0, 0, 0, 0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3
          trivial
    lambda = (1, 0, 0, 0, 0, 0, 0, 1)  mult 1  dim     80  C2 =      9  mu = 3 - C2/hv =      2
          Y2(gamma)          band hv<=C2<2hv
    lambda = (0, 1, 0, 0, 0, 0, 1, 0)  mult 1  dim   1215  C2 =     16  mu = 3 - C2/hv =   11/9
          Y2(beta)          band hv<=C2<2hv
    lambda = (2, 0, 0, 0, 0, 0, 0, 2)  mult 1  dim   1944  C2 =     20  mu = 3 - C2/hv =    7/9
          Cartan square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SU(10)   rank  9  dim g =   99  hv =  10  Sym^2 dim = 4950
    lambda = (0, 0, 0, 0, 0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =
              3  trivial
    lambda = (1, 0, 0, 0, 0, 0, 0, 0, 1)  mult 1  dim     99  C2 =     10  mu = 3 - C2/hv =
              2  Y2(gamma)          band hv<=C2<2hv
    lambda = (0, 1, 0, 0, 0, 0, 0, 1, 0)  mult 1  dim   1925  C2 =     18  mu = 3 - C2/hv =
        6/5  Y2(beta)          band hv<=C2<2hv
    lambda = (2, 0, 0, 0, 0, 0, 0, 0, 2)  mult 1  dim   2925  C2 =     22  mu = 3 - C2/hv =
        4/5  Cartan square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SU(11)   rank 10  dim g =  120  hv =  11  Sym^2 dim = 7260
    lambda = (0, 0, 0, 0, 0, 0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =
              3  trivial
    lambda = (1, 0, 0, 0, 0, 0, 0, 0, 0, 1)  mult 1  dim    120  C2 =     11  mu = 3 - C2/hv =
              2  Y2(gamma)          band hv<=C2<2hv
    lambda = (0, 1, 0, 0, 0, 0, 0, 0, 1, 0)  mult 1  dim   2904  C2 =     20  mu = 3 - C2/hv =
        13/11  Y2(beta)          band hv<=C2<2hv
    lambda = (2, 0, 0, 0, 0, 0, 0, 0, 0, 2)  mult 1  dim   4235  C2 =     24  mu = 3 - C2/hv =
           9/11  Cartan square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SO(5)    rank  2  dim g =   10  hv =   3  Sym^2 dim = 55
    lambda = (0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3  trivial
    lambda = (1, 0)  mult 1  dim      5  C2 =      2  mu = 3 - C2/hv =    7/3  Y2(beta)
                  C2<hv (Ricci-unstable too)
    lambda = (2, 0)  mult 1  dim     14  C2 =      5  mu = 3 - C2/hv =    4/3  Y2(gamma)
                  band hv<=C2<2hv
    lambda = (0, 4)  mult 1  dim     35  C2 =      8  mu = 3 - C2/hv =    1/3  Cartan square
        2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SO(7)    rank  3  dim g =   21  hv =   5  Sym^2 dim = 231
    lambda = (0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3  trivial

    lambda = (0, 0, 2)  mult 1  dim     35  C2 =      6  mu = 3 - C2/hv =    9/5  Y2(beta)
                  band hv<=C2<2hv
    lambda = (2, 0, 0)  mult 1  dim     27  C2 =      7  mu = 3 - C2/hv =    8/5  Y2(gamma)
                  band hv<=C2<2hv
    lambda = (0, 2, 0)  mult 1  dim    168  C2 =     12  mu = 3 - C2/hv =    3/5  Cartan square
        2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SO(9)    rank  4  dim g =   36  hv =   7  Sym^2 dim = 666
    lambda = (0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3  trivial

    lambda = (2, 0, 0, 0)  mult 1  dim     44  C2 =      9  mu = 3 - C2/hv =   12/7  Y2(gamma)
                  band hv<=C2<2hv
    lambda = (0, 0, 0, 2)  mult 1  dim    126  C2 =     10  mu = 3 - C2/hv =   11/7  Y2(beta)
                  band hv<=C2<2hv
    lambda = (0, 2, 0, 0)  mult 1  dim    495  C2 =     16  mu = 3 - C2/hv =    5/7  Cartan
        square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SO(11)   rank  5  dim g =   55  hv =   9  Sym^2 dim = 1540
    lambda = (0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3  trivial

    lambda = (2, 0, 0, 0, 0)  mult 1  dim     65  C2 =     11  mu = 3 - C2/hv =   16/9
        Y2(gamma)          band hv<=C2<2hv
    lambda = (0, 0, 0, 1, 0)  mult 1  dim    330  C2 =     14  mu = 3 - C2/hv =   13/9  Y2(beta)
                  band hv<=C2<2hv
    lambda = (0, 2, 0, 0, 0)  mult 1  dim   1144  C2 =     20  mu = 3 - C2/hv =    7/9  Cartan
        square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SO(13)   rank  6  dim g =   78  hv =  11  Sym^2 dim = 3081
    lambda = (0, 0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3
        trivial
    lambda = (2, 0, 0, 0, 0, 0)  mult 1  dim     90  C2 =     13  mu = 3 - C2/hv =  20/11
        Y2(gamma)          band hv<=C2<2hv
    lambda = (0, 0, 0, 1, 0, 0)  mult 1  dim    715  C2 =     18  mu = 3 - C2/hv =  15/11
        Y2(beta)          band hv<=C2<2hv
    lambda = (0, 2, 0, 0, 0, 0)  mult 1  dim   2275  C2 =     24  mu = 3 - C2/hv =   9/11
        Cartan square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SO(15)   rank  7  dim g =  105  hv =  13  Sym^2 dim = 5565
    lambda = (0, 0, 0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3
        trivial
    lambda = (2, 0, 0, 0, 0, 0, 0)  mult 1  dim    119  C2 =     15  mu = 3 - C2/hv =  24/13
        Y2(gamma)          band hv<=C2<2hv
    lambda = (0, 0, 0, 1, 0, 0, 0)  mult 1  dim   1365  C2 =     22  mu = 3 - C2/hv =  17/13
        Y2(beta)          band hv<=C2<2hv
    lambda = (0, 2, 0, 0, 0, 0, 0)  mult 1  dim   4080  C2 =     28  mu = 3 - C2/hv =  11/13
        Cartan square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SO(17)   rank  8  dim g =  136  hv =  15  Sym^2 dim = 9316
    lambda = (0, 0, 0, 0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3
          trivial
    lambda = (2, 0, 0, 0, 0, 0, 0, 0)  mult 1  dim    152  C2 =     17  mu = 3 - C2/hv =  28/15
          Y2(gamma)          band hv<=C2<2hv
    lambda = (0, 0, 0, 1, 0, 0, 0, 0)  mult 1  dim   2380  C2 =     26  mu = 3 - C2/hv =  19/15
          Y2(beta)          band hv<=C2<2hv
    lambda = (0, 2, 0, 0, 0, 0, 0, 0)  mult 1  dim   6783  C2 =     32  mu = 3 - C2/hv =  13/15
          Cartan square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

Sp(2)    rank  2  dim g =   10  hv =   3  Sym^2 dim = 55
    lambda = (0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3  trivial
    lambda = (0, 1)  mult 1  dim      5  C2 =      2  mu = 3 - C2/hv =    7/3  Y2(gamma)
                  C2<hv (Ricci-unstable too)
    lambda = (0, 2)  mult 1  dim     14  C2 =      5  mu = 3 - C2/hv =    4/3  Y2(beta)
                  band hv<=C2<2hv
    lambda = (4, 0)  mult 1  dim     35  C2 =      8  mu = 3 - C2/hv =    1/3  Cartan square
        2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

Sp(3)    rank  3  dim g =   21  hv =   4  Sym^2 dim = 231
    lambda = (0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3  trivial

    lambda = (0, 1, 0)  mult 1  dim     14  C2 =      3  mu = 3 - C2/hv =    9/4  Y2(gamma)
                  C2<hv (Ricci-unstable too)
    lambda = (0, 2, 0)  mult 1  dim     90  C2 =      7  mu = 3 - C2/hv =    5/4  Y2(beta)
                  band hv<=C2<2hv
    lambda = (4, 0, 0)  mult 1  dim    126  C2 =     10  mu = 3 - C2/hv =    1/2  Cartan square
        2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

Sp(4)    rank  4  dim g =   36  hv =   5  Sym^2 dim = 666
    lambda = (0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3  trivial

    lambda = (0, 1, 0, 0)  mult 1  dim     27  C2 =      4  mu = 3 - C2/hv =   11/5  Y2(gamma)
                  C2<hv (Ricci-unstable too)
    lambda = (0, 2, 0, 0)  mult 1  dim    308  C2 =      9  mu = 3 - C2/hv =    6/5  Y2(beta)
                  band hv<=C2<2hv
    lambda = (4, 0, 0, 0)  mult 1  dim    330  C2 =     12  mu = 3 - C2/hv =    3/5  Cartan
        square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

Sp(5)    rank  5  dim g =   55  hv =   6  Sym^2 dim = 1540
    lambda = (0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3  trivial

    lambda = (0, 1, 0, 0, 0)  mult 1  dim     44  C2 =      5  mu = 3 - C2/hv =   13/6
        Y2(gamma)          C2<hv (Ricci-unstable too)
    lambda = (0, 2, 0, 0, 0)  mult 1  dim    780  C2 =     11  mu = 3 - C2/hv =    7/6  Y2(beta)
                  band hv<=C2<2hv
    lambda = (4, 0, 0, 0, 0)  mult 1  dim    715  C2 =     14  mu = 3 - C2/hv =    2/3  Cartan
        square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

Sp(6)    rank  6  dim g =   78  hv =   7  Sym^2 dim = 3081
    lambda = (0, 0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3
        trivial
    lambda = (0, 1, 0, 0, 0, 0)  mult 1  dim     65  C2 =      6  mu = 3 - C2/hv =   15/7
        Y2(gamma)          C2<hv (Ricci-unstable too)
    lambda = (0, 2, 0, 0, 0, 0)  mult 1  dim   1650  C2 =     13  mu = 3 - C2/hv =    8/7
        Y2(beta)          band hv<=C2<2hv
    lambda = (4, 0, 0, 0, 0, 0)  mult 1  dim   1365  C2 =     16  mu = 3 - C2/hv =    5/7
        Cartan square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

Sp(7)    rank  7  dim g =  105  hv =   8  Sym^2 dim = 5565
    lambda = (0, 0, 0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3
        trivial
    lambda = (0, 1, 0, 0, 0, 0, 0)  mult 1  dim     90  C2 =      7  mu = 3 - C2/hv =   17/8
        Y2(gamma)          C2<hv (Ricci-unstable too)
    lambda = (0, 2, 0, 0, 0, 0, 0)  mult 1  dim   3094  C2 =     15  mu = 3 - C2/hv =    9/8
        Y2(beta)          band hv<=C2<2hv
    lambda = (4, 0, 0, 0, 0, 0, 0)  mult 1  dim   2380  C2 =     18  mu = 3 - C2/hv =    3/4
        Cartan square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

Sp(8)    rank  8  dim g =  136  hv =   9  Sym^2 dim = 9316
    lambda = (0, 0, 0, 0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3
          trivial
    lambda = (0, 1, 0, 0, 0, 0, 0, 0)  mult 1  dim    119  C2 =      8  mu = 3 - C2/hv =   19/9
          Y2(gamma)          C2<hv (Ricci-unstable too)
    lambda = (0, 2, 0, 0, 0, 0, 0, 0)  mult 1  dim   5320  C2 =     17  mu = 3 - C2/hv =   10/9
          Y2(beta)          band hv<=C2<2hv
    lambda = (4, 0, 0, 0, 0, 0, 0, 0)  mult 1  dim   3876  C2 =     20  mu = 3 - C2/hv =    7/9
          Cartan square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SO(6)    rank  3  dim g =   15  hv =   4  Sym^2 dim = 120
    lambda = (0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3  trivial

    lambda = (0, 1, 1)  mult 1  dim     15  C2 =      4  mu = 3 - C2/hv =      2  Y2(beta)
                  band hv<=C2<2hv
    lambda = (2, 0, 0)  mult 1  dim     20  C2 =      6  mu = 3 - C2/hv =    3/2  Y2(gamma)
                  band hv<=C2<2hv
    lambda = (0, 2, 2)  mult 1  dim     84  C2 =     10  mu = 3 - C2/hv =    1/2  Cartan square
        2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SO(8)    rank  4  dim g =   28  hv =   6  Sym^2 dim = 406
    lambda = (0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3  trivial

    lambda = (0, 0, 0, 2)  mult 1  dim     35  C2 =      8  mu = 3 - C2/hv =    5/3
        Y2(beta)/Y2(gamma)    band hv<=C2<2hv
    lambda = (0, 0, 2, 0)  mult 1  dim     35  C2 =      8  mu = 3 - C2/hv =    5/3
        Y2(beta)/Y2(gamma)    band hv<=C2<2hv
    lambda = (2, 0, 0, 0)  mult 1  dim     35  C2 =      8  mu = 3 - C2/hv =    5/3
        Y2(beta)/Y2(gamma)    band hv<=C2<2hv
    lambda = (0, 2, 0, 0)  mult 1  dim    300  C2 =     14  mu = 3 - C2/hv =    2/3  Cartan
        square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 3, all with mu > 1: True

SO(10)   rank  5  dim g =   45  hv =   8  Sym^2 dim = 1035
    lambda = (0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3  trivial

    lambda = (2, 0, 0, 0, 0)  mult 1  dim     54  C2 =     10  mu = 3 - C2/hv =    7/4
        Y2(gamma)          band hv<=C2<2hv
    lambda = (0, 0, 0, 1, 1)  mult 1  dim    210  C2 =     12  mu = 3 - C2/hv =    3/2  Y2(beta)
                  band hv<=C2<2hv
    lambda = (0, 2, 0, 0, 0)  mult 1  dim    770  C2 =     18  mu = 3 - C2/hv =    3/4  Cartan
        square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SO(12)   rank  6  dim g =   66  hv =  10  Sym^2 dim = 2211
    lambda = (0, 0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3
        trivial
    lambda = (2, 0, 0, 0, 0, 0)  mult 1  dim     77  C2 =     12  mu = 3 - C2/hv =    9/5
        Y2(gamma)          band hv<=C2<2hv
    lambda = (0, 0, 0, 1, 0, 0)  mult 1  dim    495  C2 =     16  mu = 3 - C2/hv =    7/5
        Y2(beta)          band hv<=C2<2hv
    lambda = (0, 2, 0, 0, 0, 0)  mult 1  dim   1638  C2 =     22  mu = 3 - C2/hv =    4/5
        Cartan square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SO(14)   rank  7  dim g =   91  hv =  12  Sym^2 dim = 4186
    lambda = (0, 0, 0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3
        trivial
    lambda = (2, 0, 0, 0, 0, 0, 0)  mult 1  dim    104  C2 =     14  mu = 3 - C2/hv =   11/6
        Y2(gamma)          band hv<=C2<2hv
    lambda = (0, 0, 0, 1, 0, 0, 0)  mult 1  dim   1001  C2 =     20  mu = 3 - C2/hv =    4/3
        Y2(beta)          band hv<=C2<2hv
    lambda = (0, 2, 0, 0, 0, 0, 0)  mult 1  dim   3080  C2 =     26  mu = 3 - C2/hv =    5/6
        Cartan square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

SO(16)   rank  8  dim g =  120  hv =  14  Sym^2 dim = 7260
    lambda = (0, 0, 0, 0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3
          trivial
    lambda = (2, 0, 0, 0, 0, 0, 0, 0)  mult 1  dim    135  C2 =     16  mu = 3 - C2/hv =   13/7
          Y2(gamma)          band hv<=C2<2hv
    lambda = (0, 0, 0, 1, 0, 0, 0, 0)  mult 1  dim   1820  C2 =     24  mu = 3 - C2/hv =    9/7
          Y2(beta)          band hv<=C2<2hv
    lambda = (0, 2, 0, 0, 0, 0, 0, 0)  mult 1  dim   5304  C2 =     30  mu = 3 - C2/hv =    6/7
          Cartan square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 2, all with mu > 1: True

G2       rank  2  dim g =   14  hv =   4  Sym^2 dim = 105
    lambda = (0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3  trivial
    lambda = (2, 0)  mult 1  dim     27  C2 =   14/3  mu = 3 - C2/hv =   11/6  Y2(beta)
                  band hv<=C2<2hv
    lambda = (0, 2)  mult 1  dim     77  C2 =     10  mu = 3 - C2/hv =    1/2  Cartan square
        2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 1, all with mu > 1: True

F4       rank  4  dim g =   52  hv =   9  Sym^2 dim = 1378
    lambda = (0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3  trivial

    lambda = (0, 0, 0, 2)  mult 1  dim    324  C2 =     13  mu = 3 - C2/hv =   14/9  Y2(beta)
                  band hv<=C2<2hv
    lambda = (2, 0, 0, 0)  mult 1  dim   1053  C2 =     20  mu = 3 - C2/hv =    7/9  Cartan
        square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 1, all with mu > 1: True

E6       rank  6  dim g =   78  hv =  12  Sym^2 dim = 3081
    lambda = (0, 0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3
        trivial
    lambda = (1, 0, 0, 0, 0, 1)  mult 1  dim    650  C2 =     18  mu = 3 - C2/hv =    3/2
        Y2(beta)          band hv<=C2<2hv
    lambda = (0, 2, 0, 0, 0, 0)  mult 1  dim   2430  C2 =     26  mu = 3 - C2/hv =    5/6
        Cartan square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 1, all with mu > 1: True

E7       rank  7  dim g =  133  hv =  18  Sym^2 dim = 8911
    lambda = (0, 0, 0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3
        trivial
    lambda = (0, 0, 0, 0, 0, 1, 0)  mult 1  dim   1539  C2 =     28  mu = 3 - C2/hv =   13/9
        Y2(beta)          band hv<=C2<2hv
    lambda = (2, 0, 0, 0, 0, 0, 0)  mult 1  dim   7371  C2 =     38  mu = 3 - C2/hv =    8/9
        Cartan square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 1, all with mu > 1: True

E8       rank  8  dim g =  248  hv =  30  Sym^2 dim = 30876
    lambda = (0, 0, 0, 0, 0, 0, 0, 0)  mult 1  dim      1  C2 =      0  mu = 3 - C2/hv =      3
          trivial
    lambda = (1, 0, 0, 0, 0, 0, 0, 0)  mult 1  dim   3875  C2 =     48  mu = 3 - C2/hv =    7/5
          Y2(beta)          band hv<=C2<2hv
    lambda = (0, 0, 0, 0, 0, 0, 0, 2)  mult 1  dim  27000  C2 =     62  mu = 3 - C2/hv =  14/15
          Cartan square 2theta
    Vogel prediction matched (multiplicity-free, C2  in  {0, 2hv+2, 2hv-beta, 2hv-gamma}): True;
          components other than 1 and 2theta: 1, all with mu > 1: True

Summary
    SU(2)    Vogel ok True  other components 0  unstable 0  NO unstable metric deformation
    SU(3)    Vogel ok True  other components 1  unstable 1
    SU(4)    Vogel ok True  other components 2  unstable 2
    SU(5)    Vogel ok True  other components 2  unstable 2
    SU(6)    Vogel ok True  other components 2  unstable 2
    SU(7)    Vogel ok True  other components 2  unstable 2
    SU(8)    Vogel ok True  other components 2  unstable 2
    SU(9)    Vogel ok True  other components 2  unstable 2
    SU(10)   Vogel ok True  other components 2  unstable 2
    SU(11)   Vogel ok True  other components 2  unstable 2
    SO(5)    Vogel ok True  other components 2  unstable 2
    SO(7)    Vogel ok True  other components 2  unstable 2
    SO(9)    Vogel ok True  other components 2  unstable 2
    SO(11)   Vogel ok True  other components 2  unstable 2
    SO(13)   Vogel ok True  other components 2  unstable 2
    SO(15)   Vogel ok True  other components 2  unstable 2
    SO(17)   Vogel ok True  other components 2  unstable 2
    Sp(2)    Vogel ok True  other components 2  unstable 2
    Sp(3)    Vogel ok True  other components 2  unstable 2
    Sp(4)    Vogel ok True  other components 2  unstable 2
    Sp(5)    Vogel ok True  other components 2  unstable 2
    Sp(6)    Vogel ok True  other components 2  unstable 2
    Sp(7)    Vogel ok True  other components 2  unstable 2
    Sp(8)    Vogel ok True  other components 2  unstable 2
    SO(6)    Vogel ok True  other components 2  unstable 2
    SO(8)    Vogel ok True  other components 3  unstable 3
    SO(10)   Vogel ok True  other components 2  unstable 2
    SO(12)   Vogel ok True  other components 2  unstable 2
    SO(14)   Vogel ok True  other components 2  unstable 2
    SO(16)   Vogel ok True  other components 2  unstable 2
    G2       Vogel ok True  other components 1  unstable 1
    F4       Vogel ok True  other components 1  unstable 1
    E6       Vogel ok True  other components 1  unstable 1
    E7       Vogel ok True  other components 1  unstable 1
    E8       Vogel ok True  other components 1  unstable 1
    algebras whose Sym^2 is only 1  (+)  (2theta): ['SU(2)']
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.15
\texttt{hexagon\_\allowbreak{}exp4b\_\allowbreak{}su3\_\allowbreak{}window\_\allowbreak{}v0.py} (Section
9)}{D.15 hexagon\_exp4b\_su3\_window\_v0.py (Section 9)}}\label{d.15-hexagon_exp4b_su3_window_v0.py-section-9}

\begingroup\footnotesize

\begin{verbatim}
Experiment 4b: attraction window of the su(3) structure-constant crystal inside Lambda^3 (no
    random numbers)

normalized su(3) crystal: Tri(f^) = lambda f^ with lambda = -0.062500000000000 (-1/16 = -0.0625)

direction R = 27 (Cartan square, multiplier 1/3):  <v, f^> = -8.7e-18
   theta =  -80 deg (eps = tan =    -5.671): su2       lambda = -0.166667
   theta =  -70 deg (eps = tan =    -2.747): su2       lambda = -0.166667
   theta =  -60 deg (eps = tan =    -1.732): su2       lambda = -0.166667
   theta =  -50 deg (eps = tan =    -1.192): su2       lambda = -0.166667
   theta =  -40 deg (eps = tan =   -0.8391): su2       lambda = -0.166667
   theta =  -30 deg (eps = tan =   -0.5774): su2       lambda = -0.166667
   theta =  -20 deg (eps = tan =    -0.364): su2       lambda = -0.166667
   theta =  -10 deg (eps = tan =   -0.1763): su2       lambda = -0.166667
   theta =   -1 deg (eps = tan =  -0.01746): su2       lambda = -0.166667
   theta =    1 deg (eps = tan =   0.01746): su2       lambda = -0.166667
   theta =   10 deg (eps = tan =    0.1763): su2       lambda = -0.166667
   theta =   20 deg (eps = tan =     0.364): su2       lambda = -0.166667
   theta =   30 deg (eps = tan =    0.5774): su2       lambda = -0.166667
   theta =   40 deg (eps = tan =    0.8391): su2       lambda = -0.166667
   theta =   50 deg (eps = tan =     1.192): su2       lambda = -0.166667
   theta =   60 deg (eps = tan =     1.732): su2       lambda = -0.166667
   theta =   70 deg (eps = tan =     2.747): su2       lambda = -0.166667
   theta =   80 deg (eps = tan =     5.671): su2       lambda = -0.166667
   changes between: []
   endpoints over the 178 starting angles: {'su2': 178}
   mp30 check at theta = 5 deg (300 steps): su2 (lambda -0.166667)
   theta = +0.001 deg: su2 (lambda -0.166667)
   theta = -0.001 deg: su2 (lambda -0.166667)
   theta = +1e-06 deg: su2 (lambda -0.166667)
   theta = -1e-06 deg: su2 (lambda -0.166667)
   out-of-plane part of F(U(theta)) after one step, theta = 1e-06 deg: 5.96e-16  (tan^2 theta =
       3.05e-16; float64 rounding ~ 1e-16)
   out-of-plane part of F(U(theta)) after one step, theta = 0.001 deg: 4.68e-10  (tan^2 theta =
       3.05e-10; float64 rounding ~ 1e-16)
   out-of-plane part of F(U(theta)) after one step, theta = 1 deg: 4.69e-04  (tan^2 theta =
       3.05e-04; float64 rounding ~ 1e-16)
   out-of-plane part of F(U(theta)) after one step, theta = 5 deg: 1.18e-02  (tan^2 theta =
       7.65e-03; float64 rounding ~ 1e-16)
   out-of-plane part of F(U(theta)) after one step, theta = 20 deg: 1.98e-01  (tan^2 theta =
       1.32e-01; float64 rounding ~ 1e-16)

direction R = 8 (d-symbol, multiplier 2):  <v, f^> = 2.8e-16
   theta =  -80 deg (eps = tan =    -5.671): su2       lambda = -0.166667
   theta =  -70 deg (eps = tan =    -2.747): su2       lambda = -0.166667
   theta =  -60 deg (eps = tan =    -1.732): su2       lambda = -0.166667
   theta =  -50 deg (eps = tan =    -1.192): su2       lambda = -0.166667
   theta =  -40 deg (eps = tan =   -0.8391): su2       lambda = -0.166667
   theta =  -30 deg (eps = tan =   -0.5774): su2       lambda = -0.166667
   theta =  -20 deg (eps = tan =    -0.364): su2       lambda = -0.166667
   theta =  -10 deg (eps = tan =   -0.1763): su2       lambda = -0.166667
   theta =   -1 deg (eps = tan =  -0.01746): su2       lambda = -0.166667
   theta =    1 deg (eps = tan =   0.01746): su2       lambda = -0.166667
   theta =   10 deg (eps = tan =    0.1763): su2       lambda = -0.166667
   theta =   20 deg (eps = tan =     0.364): su2       lambda = -0.166667
   theta =   30 deg (eps = tan =    0.5774): su2       lambda = -0.166667
   theta =   40 deg (eps = tan =    0.8391): su2       lambda = -0.166667
   theta =   50 deg (eps = tan =     1.192): su2       lambda = -0.166667
   theta =   60 deg (eps = tan =     1.732): su2       lambda = -0.166667
   theta =   70 deg (eps = tan =     2.747): su2       lambda = -0.166667
   theta =   80 deg (eps = tan =     5.671): su2       lambda = -0.166667
   changes between: []
   endpoints over the 178 starting angles: {'su2': 178}
   mp30 check at theta = 5 deg (300 steps): su2 (lambda -0.166667)
   theta = +0.001 deg: su2 (lambda -0.166667)
   theta = -0.001 deg: su2 (lambda -0.166667)
   theta = +1e-06 deg: su2 (lambda -0.166667)
   theta = -1e-06 deg: su2 (lambda -0.166667)
   out-of-plane part of F(U(theta)) after one step, theta = 1e-06 deg: 6.38e-16  (tan^2 theta =
       3.05e-16; float64 rounding ~ 1e-16)
   out-of-plane part of F(U(theta)) after one step, theta = 0.001 deg: 5.02e-10  (tan^2 theta =
       3.05e-10; float64 rounding ~ 1e-16)
   out-of-plane part of F(U(theta)) after one step, theta = 1 deg: 5.01e-04  (tan^2 theta =
       3.05e-04; float64 rounding ~ 1e-16)
   out-of-plane part of F(U(theta)) after one step, theta = 5 deg: 1.22e-02  (tan^2 theta =
       7.65e-03; float64 rounding ~ 1e-16)
   out-of-plane part of F(U(theta)) after one step, theta = 20 deg: 1.46e-01  (tan^2 theta =
       1.32e-01; float64 rounding ~ 1e-16)
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.16
\texttt{hexagon\_\allowbreak{}exp4c\_\allowbreak{}casimir\_\allowbreak{}identity\_\allowbreak{}check\_\allowbreak{}v0.py} (Sections 13,
C.2)}{D.16 hexagon\_exp4c\_casimir\_identity\_check\_v0.py (Sections 13, C.2)}}\label{d.16-hexagon_exp4c_casimir_identity_check_v0.py-sections-13-c.2}

\begingroup\footnotesize

\begin{verbatim}
Experiment 4c: candidate identity (**) (numerical observation, no random numbers)
   su(2)  dim   3, h = 2.000: (**) relative error, symmetric A (3 matrices) 2.76e-16;
       non-symmetric B 7.23e-01
   su(3)  dim   8, h = 3.000: (**) relative error, symmetric A (3 matrices) 3.44e-15;
       non-symmetric B 1.53e+00
   su(4)  dim  15, h = 4.000: (**) relative error, symmetric A (3 matrices) 3.19e-15;
       non-symmetric B 3.37e+00
   so(5)  dim  10, h = 3.000: (**) relative error, symmetric A (3 matrices) 1.53e-15;
       non-symmetric B 1.69e+00
   so(7)  dim  21, h = 5.000: (**) relative error, symmetric A (3 matrices) 1.36e-15;
       non-symmetric B 2.77e+00
   so(8)  dim  28, h = 6.000: (**) relative error, symmetric A (3 matrices) 2.01e-15;
       non-symmetric B 3.61e+00
   sp(2)  dim  10, h = 3.000: (**) relative error, symmetric A (3 matrices) 8.66e-15;
       non-symmetric B 2.24e+00
   sp(3)  dim  21, h = 4.000: (**) relative error, symmetric A (3 matrices) 8.09e-15;
       non-symmetric B 3.62e+00
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.17
\texttt{hexagon\_\allowbreak{}exp6\_\allowbreak{}54d\_\allowbreak{}kappa\_\allowbreak{}v0.py} (Section
10.1)}{D.17 hexagon\_exp6\_54d\_kappa\_v0.py (Section 10.1)}}\label{d.17-hexagon_exp6_54d_kappa_v0.py-section-10.1}

\begingroup\footnotesize

\begin{verbatim}
Experiment 6a: linear stability of the 54-dim anti-Jacobi flat crystal SU(5)+3(5+5bar) (no
    random numbers)
   antisymmetry error 6.9e-18; Tri(U*) = lambda U*, lambda = 0.006172839506173 (1/162 =
       0.006172839506173), residual 1.8e-18
   symmetry check of L on Lambda^3: <w, L v> = -1.847621910011001e+01, <v, L w> =
       -1.847621910011005e+01, relative difference 1.7e-15
   Lambda^3 tangent multipliers mu of pure Tri, LA (8): [1.875, 1.875, 2.0625, 2.0625, 2.0625,
       2.179655047, 2.179655047, 2.179655047]
   Lambda^3 tangent multipliers mu of pure Tri, SA (8): [-2.625, -2.125, -2.125, -2.125,
       -2.100042096, -2.100042096, -2.100042096, -1.680975393]
   mu_max = 2.179655047, mu_min = -2.625000000
   -> mu_max > 1: unstable for every kappa
   elapsed 22 s
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.18
\texttt{hexagon\_\allowbreak{}exp6b\_\allowbreak{}54d\_\allowbreak{}kappa\_\allowbreak{}endpoints\_\allowbreak{}v0.py} (Section
10.2)}{D.18 hexagon\_exp6b\_54d\_kappa\_endpoints\_v0.py (Section 10.2)}}\label{d.18-hexagon_exp6b_54d_kappa_endpoints_v0.py-section-10.2}

\begingroup\footnotesize

\begin{verbatim}
Experiment 6b: endpoints of the kappa-coupled flow from near the 54-dim crystal U* (no random
    numbers)
   U*: lambda = 0.006172839506 (1/162 = 0.006172839506), Gram rank 54; K = 4000 steps

kappa = 0.1
   copy1(+1e-3)    dwell    54  end lambda +0.071428571  residual 0.0e+00  Gram rank  7  su(5)
       block 0.1429  copy blocks [0.8571, 0.0, 0.0]
      new endpoint lambda +0.071429: pure-Tri Lambda^3 multipliers mu_max 1.000000, mu_min
          -1.666667; kappa-stable range: 0 < kappa < 0.750000
   copy1(-1e-3)    dwell    55  end lambda +0.045291573  residual 2.2e-16  Gram rank 11  su(5)
       block 0.1395  copy blocks [0.0, 0.4302, 0.4302]
      new endpoint lambda +0.045292: pure-Tri Lambda^3 multipliers mu_max 2.263872, mu_min
          -2.276320; kappa-stable range: none (mu_max > 1)
   gen(1e-06)      dwell   136  end lambda +0.071428571  residual 6.0e-18  Gram rank  7  su(5)
       block 0.1429  copy blocks [0.0003, 0.0001, 0.804]
   gen(0.001)      dwell    73  end lambda +0.071428571  residual 4.2e-18  Gram rank  7  su(5)
       block 0.1428  copy blocks [0.0003, 0.0013, 0.7611]
   gen(0.1)        dwell    25  end lambda +0.071428571  residual 1.6e-17  Gram rank  7  su(5)
       block 0.1197  copy blocks [0.001, 0.0636, 0.3093]

kappa = 0.2
   copy1(+1e-3)    dwell    29  end lambda +0.071428571  residual 0.0e+00  Gram rank  7  su(5)
       block 0.1429  copy blocks [0.8571, 0.0, 0.0]
   copy1(-1e-3)    dwell    29  end lambda +0.045291573  residual 7.3e-17  Gram rank 11  su(5)
       block 0.1395  copy blocks [0.0, 0.4302, 0.4302]
   gen(1e-06)      dwell    72  end lambda +0.071428571  residual 8.1e-17  Gram rank  7  su(5)
       block 0.1429  copy blocks [0.0003, 0.0002, 0.8033]
   gen(0.001)      dwell    39  end lambda +0.071428571  residual 1.1e-16  Gram rank  7  su(5)
       block 0.1428  copy blocks [0.0003, 0.0014, 0.7583]
   gen(0.1)        dwell    14  end lambda +0.071428571  residual 1.1e-16  Gram rank  7  su(5)
       block 0.1179  copy blocks [0.001, 0.0621, 0.3047]

kappa = 0.3
   copy1(+1e-3)    dwell    20  end lambda +0.071428571  residual 0.0e+00  Gram rank  7  su(5)
       block 0.1429  copy blocks [0.8571, 0.0, 0.0]
   copy1(-1e-3)    dwell    20  end lambda +0.045291573  residual 0.0e+00  Gram rank 11  su(5)
       block 0.1395  copy blocks [0.0, 0.4302, 0.4302]
   gen(1e-06)      dwell    50  end lambda +0.071428571  residual 1.4e-16  Gram rank  7  su(5)
       block 0.1429  copy blocks [0.0003, 0.0002, 0.8025]
   gen(0.001)      dwell    27  end lambda +0.071428571  residual 1.8e-16  Gram rank  7  su(5)
       block 0.1428  copy blocks [0.0003, 0.0015, 0.7556]
   gen(0.1)        dwell    10  end lambda +0.071428571  residual 1.2e-16  Gram rank  7  su(5)
       block 0.1161  copy blocks [0.0011, 0.0606, 0.3003]

kappa = 0.4
   copy1(+1e-3)    dwell    16  end lambda +0.071428571  residual 0.0e+00  Gram rank  7  su(5)
       block 0.1429  copy blocks [0.8571, 0.0, 0.0]
   copy1(-1e-3)    dwell    16  end lambda +0.045291573  residual 0.0e+00  Gram rank 11  su(5)
       block 0.1395  copy blocks [0.0, 0.4302, 0.4302]
   gen(1e-06)      dwell    39  end lambda +0.071428571  residual 1.4e-16  Gram rank  7  su(5)
       block 0.1429  copy blocks [0.0003, 0.0002, 0.8017]
   gen(0.001)      dwell    21  end lambda +0.071428571  residual 1.5e-16  Gram rank  7  su(5)
       block 0.1428  copy blocks [0.0003, 0.0016, 0.7529]
   gen(0.1)        dwell     8  end lambda +0.071428571  residual 1.0e-16  Gram rank  7  su(5)
       block 0.1143  copy blocks [0.0011, 0.0591, 0.2959]

kappa = 0.5
   copy1(+1e-3)    dwell    13  end lambda +0.071428571  residual 8.3e-17  Gram rank  7  su(5)
       block 0.1429  copy blocks [0.8571, 0.0, 0.0]
   copy1(-1e-3)    dwell    13  end lambda +0.045291573  residual 0.0e+00  Gram rank 11  su(5)
       block 0.1395  copy blocks [0.0, 0.4302, 0.4302]
   gen(1e-06)      dwell    33  end lambda +0.071428571  residual 1.8e-16  Gram rank  7  su(5)
       block 0.1429  copy blocks [0.0003, 0.0002, 0.801]
   gen(0.001)      dwell    18  end lambda +0.071428571  residual 2.0e-16  Gram rank  7  su(5)
       block 0.1428  copy blocks [0.0003, 0.0017, 0.7502]
   gen(0.1)        dwell     6  end lambda +0.071428571  residual 1.5e-16  Gram rank  7  su(5)
       block 0.1122  copy blocks [0.0012, 0.0573, 0.2917]

kappa = 0.6
   copy1(+1e-3)    dwell    11  end lambda +0.071428571  residual 3.4e-16  Gram rank  7  su(5)
       block 0.1429  copy blocks [0.8571, 0.0, 0.0]
   copy1(-1e-3)    dwell    12  end lambda +0.045291573  residual 3.3e-15  Gram rank 11  su(5)
       block 0.1395  copy blocks [0.0, 0.4302, 0.4302]
   gen(1e-06)      dwell    29  end lambda +0.071428571  residual 1.9e-16  Gram rank  7  su(5)
       block 0.1429  copy blocks [0.0003, 0.0002, 0.8002]
   gen(0.001)      dwell    15  end lambda +0.071428571  residual 2.0e-16  Gram rank  7  su(5)
       block 0.1428  copy blocks [0.0003, 0.0018, 0.7477]
   gen(0.1)        dwell     6  end lambda +0.071428571  residual 1.5e-16  Gram rank  7  su(5)
       block 0.1098  copy blocks [0.0013, 0.0549, 0.2875]

kappa = 0.7
   copy1(+1e-3)    dwell    10  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 1.0000  copy blocks [0.0, 0.0, 0.0]
   copy1(-1e-3)    dwell    10  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 1.0000  copy blocks [0.0, 0.0, 0.0]
   gen(1e-06)      dwell    26  end lambda +0.071428571  residual 1.9e-16  Gram rank  7  su(5)
       block 0.1429  copy blocks [0.0003, 0.0002, 0.7994]
   gen(0.001)      dwell    14  end lambda +0.071428571  residual 2.3e-16  Gram rank  7  su(5)
       block 0.1428  copy blocks [0.0003, 0.0019, 0.7452]
   gen(0.1)        dwell     5  end lambda +0.071428571  residual 1.8e-16  Gram rank  7  su(5)
       block 0.1065  copy blocks [0.0014, 0.0512, 0.2834]

kappa = 0.74
   copy1(+1e-3)    dwell    10  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 1.0000  copy blocks [0.0, 0.0, 0.0]
   copy1(-1e-3)    dwell    10  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 1.0000  copy blocks [0.0, 0.0, 0.0]
   gen(1e-06)      dwell    24  end lambda +0.071428571  residual 3.2e-16  Gram rank  7  su(5)
       block 0.1429  copy blocks [0.0003, 0.0002, 0.7991]
   gen(0.001)      dwell    13  end lambda +0.071428571  residual 3.1e-16  Gram rank  7  su(5)
       block 0.1428  copy blocks [0.0003, 0.002, 0.7441]
   gen(0.1)        dwell     5  end lambda +0.071428571  residual 2.1e-16  Gram rank  7  su(5)
       block 0.1049  copy blocks [0.0016, 0.0492, 0.2824]

kappa = 0.76
   copy1(+1e-3)    dwell    10  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 1.0000  copy blocks [0.0, 0.0, 0.0]
   copy1(-1e-3)    dwell    10  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 1.0000  copy blocks [0.0, 0.0, 0.0]
   gen(1e-06)      dwell    24  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 1.0000  copy blocks [0.0, 0.0, 0.0]
   gen(0.001)      dwell    13  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 0.9971  copy blocks [0.0, 0.0, 0.0]
   gen(0.1)        dwell     5  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 0.1466  copy blocks [0.0009, 0.0251, 0.1606]

kappa = 0.8
   copy1(+1e-3)    dwell     9  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 1.0000  copy blocks [0.0, 0.0, 0.0]
   copy1(-1e-3)    dwell     9  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 1.0000  copy blocks [0.0, 0.0, 0.0]
   gen(1e-06)      dwell    23  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 1.0000  copy blocks [0.0, 0.0, 0.0]
   gen(0.001)      dwell    12  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 0.9950  copy blocks [0.0, 0.0, 0.0]
   gen(0.1)        dwell     4  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 0.0641  copy blocks [0.0014, 0.0305, 0.201]

kappa = 0.9
   copy1(+1e-3)    dwell     8  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 1.0000  copy blocks [0.0, 0.0, 0.0]
   copy1(-1e-3)    dwell     8  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 1.0000  copy blocks [0.0, 0.0, 0.0]
   gen(1e-06)      dwell    21  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 0.9996  copy blocks [0.0, 0.0, 0.0]
   gen(0.001)      dwell    11  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 0.9854  copy blocks [0.0, 0.0, 0.0]
   gen(0.1)        dwell     3  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 0.6371  copy blocks [0.0013, 0.0016, 0.0186]

kappa = 1.0
   copy1(+1e-3)    dwell     7  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 1.0000  copy blocks [0.0, 0.0, 0.0]
   copy1(-1e-3)    dwell     7  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 1.0000  copy blocks [0.0, 0.0, 0.0]
   gen(1e-06)      dwell    18  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 0.9926  copy blocks [0.0, 0.0, 0.0]
   gen(0.001)      dwell    10  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 0.4386  copy blocks [0.0023, 0.001, 0.0779]
   gen(0.1)        dwell     2  end lambda -0.166666667  residual 2.0e+00  Gram rank  3  su(5)
       block 0.0099  copy blocks [0.007, 0.0483, 0.117]

elapsed 3935 s
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.19
\texttt{hexagon\_\allowbreak{}exp6c\_\allowbreak{}54d\_\allowbreak{}supplementary\_\allowbreak{}v0.py} (Section
10.3)}{D.19 hexagon\_exp6c\_54d\_supplementary\_v0.py (Section 10.3)}}\label{d.19-hexagon_exp6c_54d_supplementary_v0.py-section-10.3}

\begingroup\footnotesize

\begin{verbatim}
Experiment 6c: supplementary computations for the 54-dim crystal and phi (no random numbers)
(a) phi on R^7: lambda = 0.071428571428571 (1/14 = 0.071428571428571); asymmetry of the operator
     matrix 5.6e-17
    non-zero eigenvalues of L on Lambda^3(R^7) (35-dim, minus the radial direction): {-1.666667:
         27, 1.0: 7}; zero eigenvalues: 309 (of 343)
(b) U*: eight largest tangent multipliers and sector weights of their eigenvectors
    mu = 2.179655: h,V,V same copy 0.7904, hhh 0.2096
    mu = 2.179655: h,V,V same copy 0.7904, hhh 0.2096
    mu = 2.179655: h,V,V same copy 0.7904, hhh 0.2096
    mu = 2.062500: h,V,V different copies 0.3295, h,V,V same copy 0.6705
    mu = 2.062500: h,V,V different copies 0.7035, h,V,V same copy 0.2965
    mu = 2.062500: h,V,V different copies 0.4212, h,V,V same copy 0.5788
    mu = 1.875000: h,V,V different copies 1.0000
    mu = 1.875000: h,V,V different copies 1.0000
    overlap of these eigenvectors with the span of the three copy-weight directions: [0.0, 0.0,
        0.0, 0.8188, 0.5446, 0.7608, 0.0, 0.0]
(c) kappa = 0.3, trajectories
    copy1(+1e-3), n = 100: su(5) block 0.1842, copy blocks [0.8158, 0.0, 0.0], lambda +0.011558,
         Gram rank 34 (min/max eigenvalue 0.347774)
    copy1(+1e-3), n = 500: su(5) block 0.1429, copy blocks [0.8571, 0.0, 0.0], lambda +0.071429,
         Gram rank 7 (min/max eigenvalue 1.000000)
    copy1(+1e-3), n = 3000: su(5) block 0.1429, copy blocks [0.8571, 0.0, 0.0], lambda
        +0.071429, Gram rank 7 (min/max eigenvalue 1.000000)
    copy1(-1e-3), n = 100: su(5) block 0.1740, copy blocks [0.0, 0.413, 0.413], lambda
        +0.007784, Gram rank 44 (min/max eigenvalue 0.679421)
    copy1(-1e-3), n = 500: su(5) block 0.1395, copy blocks [0.0, 0.4302, 0.4302], lambda
        +0.045292, Gram rank 11 (min/max eigenvalue 0.504572)
    copy1(-1e-3), n = 3000: su(5) block 0.1395, copy blocks [0.0, 0.4302, 0.4302], lambda
        +0.045292, Gram rank 11 (min/max eigenvalue 0.504572)
(d) kappa = 0.3, symmetry breaking and a second generic direction
    copy1(-1e-3) + copy2(+1e-6), n = 3000: su(5) block 0.1429, copy blocks [0.0, 0.8571, 0.0],
        lambda +0.071429, Gram rank 7 (min/max eigenvalue 1.000000)
    copy1(-1e-3) + copy2(+1e-6), n = 6000: su(5) block 0.1429, copy blocks [0.0, 0.8571, 0.0],
        lambda +0.071429, Gram rank 7 (min/max eigenvalue 1.000000)
    gen'(1e-06), n = 6000: su(5) block 0.1429, copy blocks [0.4711, 0.0011, 0.0428], lambda
        +0.071429, Gram rank 7 (min/max eigenvalue 1.000000); fixed-point residual 1.6e-16
    gen'(0.001), n = 6000: su(5) block 0.1428, copy blocks [0.4294, 0.007, 0.0348], lambda
        +0.071429, Gram rank 7 (min/max eigenvalue 1.000000); fixed-point residual 1.7e-16
    gen'(0.1), n = 6000: su(5) block 0.1319, copy blocks [0.2429, 0.0264, 0.0532], lambda
        +0.071429, Gram rank 7 (min/max eigenvalue 1.000000); fixed-point residual 1.6e-16
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.20
\texttt{hexagon\_\allowbreak{}exp7\_\allowbreak{}two\_\allowbreak{}block\_\allowbreak{}ratio\_\allowbreak{}map\_\allowbreak{}exact\_\allowbreak{}v0.py} (Sections
6.1, 8.5, 11.3,
11.4)}{D.20 hexagon\_exp7\_two\_block\_ratio\_map\_exact\_v0.py (Sections 6.1, 8.5, 11.3, 11.4)}}\label{d.20-hexagon_exp7_two_block_ratio_map_exact_v0.py-sections-6.1-8.5-11.3-11.4}

\begingroup\footnotesize

\begin{verbatim}
Experiment 7: the two-block ratio map (exact)

(a) phi from the octonion table, split into the su(2) block on {0,1,2} and the rest
   phi: 42 non-zero entries (|phi|^2 = 42); Tri(phi) = c phi with c in {3}; entries of Tri(phi)
       outside supp(phi): 0
   block sizes: su(2) block 6 entries, rest 36 entries; extra entries of Tri outside supp(phi):
       0
   Tri(x A + y B) = P0 A + P1 B with P0 = {-x**3 + 4*y**3}, P1 = {y**2*(2*x + y)}
   ratio map g(r) = P0(r,1)/P1(r,1) = (4 - r**3)/(2*r + 1)
   fixed point r* = 1: g'(r*) = -5/3, P1(r*,1) = 3
   fixed point r* = -3/2 - sqrt(7)*I/2: g'(r*) = 11*(sqrt(7) + 5*I)/(2*(4*sqrt(7) + 3*I)),
       P1(r*,1) = -2 - sqrt(7)*I
   fixed point r* = -3/2 + sqrt(7)*I/2: g'(r*) = 11*(sqrt(7) - 5*I)/(2*(4*sqrt(7) - 3*I)),
       P1(r*,1) = -2 + sqrt(7)*I
   pure su(2) block: Tri(A) = -1 A

(b) Fibonacci flat crystals in the family su(N) + k(N + Nbar) (Theorem 8.1 coefficients, exact)
   (N,k) = (2,1): anti-Jacobi root r* = -1/2: g'(r*) = -5/3 (|g'| > 1: True), P1(r*) = 3/4;  r =
        1 (the untruncated sign): P0(1)-P1(1) = -Q(1) = -3/4 (a crystal only if 0); real roots
       of Q: [-1/2]
   (N,k) = (5,3): anti-Jacobi root r* = -3/5: g'(r*) = -21/8 (|g'| > 1: True), P1(r*) = 8/5;  r
       = 1 (the untruncated sign): P0(1)-P1(1) = -Q(1) = -8/5 (a crystal only if 0); real roots
       of Q: [-3/5]
   (N,k) = (13,8): anti-Jacobi root r* = -8/13: g'(r*) = -296/105 (|g'| > 1: True), P1(r*) =
       105/26;  r = 1 (the untruncated sign): P0(1)-P1(1) = -Q(1) = -105/26 (a crystal only if
       0); real roots of Q: [-8/13]
   (N,k) = (34,21): anti-Jacobi root r* = -21/34: g'(r*) = -2037/715 (|g'| > 1: True), P1(r*) =
       715/68;  r = 1 (the untruncated sign): P0(1)-P1(1) = -Q(1) = -715/68 (a crystal only if
       0); real roots of Q: [-21/34]
   (N,k) = (89,55): anti-Jacobi root r* = -55/89: g'(r*) = -6985/2448 (|g'| > 1: True), P1(r*) =
        2448/89;  r = 1 (the untruncated sign): P0(1)-P1(1) = -Q(1) = -2448/89 (a crystal only
       if 0); real roots of Q: [-55/89]

(c) iteration of the ratio map of (a) in mpmath 50 digits; stop when |r| > 1e30 (ray -> pure
    su(2) block)
   r0 =  1.000001: |r| > 1e30 after 35 steps
   r0 =  0.999999: |r| > 1e30 after 36 steps
   r0 =      1.01: |r| > 1e30 after 17 steps
   r0 =      0.99: |r| > 1e30 after 18 steps
   r0 =       0.5: |r| > 1e30 after 9 steps
   r0 =         2: |r| > 1e30 after 8 steps
   r0 =        -1: |r| > 1e30 after 8 steps
   r0 =      -0.4: |r| > 1e30 after 6 steps
   r0 =      -0.6: |r| > 1e30 after 6 steps
   r0 =        10: |r| > 1e30 after 6 steps
   r0 =       -10: |r| > 1e30 after 6 steps
   r0 =         0: |r| > 1e30 after 8 steps

(d) V5: images of W = {x1 = x2 = -x3} under Tri and Tri^2 (exact)
   Tri(W):   x2' - x3' = 0,  x1' + x2' = 0,  x1' - x2' = -2*t*(-sqrt(7)*a*t - b**2 + t**2)/7
   => Tri(W) lies in W' = {x2 = x3 = -x1}
   Tri^2(W): x1'' - x2'' = 0,  x1'' + x3'' = 0  => Tri^2(W) lies in W

(e) in-plane multiplier at the flat crystal and the in-plane kappa-window (exact)
   g'(r* = -k/N) = -k*(N + 3*k)/(N*k + 1)   (general N, k with C2 = (N^2-1)/(2N), I_V = k, h =
       N)
   m =  1: (N,k) = (2,1), k/N = 0.500000000, g' = -5/3 = -1.666666667, kappa-window kappa < 3/4
       = 0.750000000
   m =  2: (N,k) = (5,3), k/N = 0.600000000, g' = -21/8 = -2.625000000, kappa-window kappa <
       16/29 = 0.551724138
   m =  3: (N,k) = (13,8), k/N = 0.615384615, g' = -296/105 = -2.819047619, kappa-window kappa <
        210/401 = 0.523690773
   m =  4: (N,k) = (34,21), k/N = 0.617647059, g' = -2037/715 = -2.848951049, kappa-window kappa
        < 715/1376 = 0.519622093
   m =  5: (N,k) = (89,55), k/N = 0.617977528, g' = -6985/2448 = -2.853349673, kappa-window
       kappa < 4896/9433 = 0.519028941
   m =  6: (N,k) = (233,144), k/N = 0.618025751, g' = -95760/33553 = -2.853992191, kappa-window
       kappa < 67106/129313 = 0.518942411
   m =  7: (N,k) = (610,377), k/N = 0.618032787, g' = -656357/229971 = -2.854085950,
       kappa-window kappa < 229971/443164 = 0.518929787
   m =  8: (N,k) = (1597,987), k/N = 0.618033813, g' = -2249373/788120 = -2.854099629,
       kappa-window kappa < 1576240/3037493 = 0.518927945
   m =  9: (N,k) = (4181,2584), k/N = 0.618033963, g' = -30834872/10803705 = -2.854101625,
       kappa-window kappa < 21607410/41638577 = 0.518927676
   m = 10: (N,k) = (10946,6765), k/N = 0.618033985, g' = -211345365/74049691 = -2.854101917,
       kappa-window kappa < 74049691/142697528 = 0.518927637
   limit k/N -> 1/phi: g' -> 1/2 - 3*sqrt(5)/2 = -2.854101966250; kappa-window -> -1/11 +
       3*sqrt(5)/11 = 0.518927630227
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.21
\texttt{hexagon\_\allowbreak{}exp8\_\allowbreak{}seed\_\allowbreak{}depth\_\allowbreak{}saddles\_\allowbreak{}v0.py} (Section
11.2)}{D.21 hexagon\_exp8\_seed\_depth\_saddles\_v0.py (Section 11.2)}}\label{d.21-hexagon_exp8_seed_depth_saddles_v0.py-section-11.2}

\begingroup\footnotesize

\begin{verbatim}
Experiment 8: depth of the seed valley at saddle-type structures (no random numbers)

(c) V5 great circle from phi toward O8, eps = tan(theta), mpmath 60 digits
   eps = 1e-1  : leaves the 0.1-ball around phi at n = 1; captured by the O8 orbit at n = 6
   eps = 1e-2  : leaves the 0.1-ball around phi at n = 4; captured by the O8 orbit at n = 9
   eps = 1e-4  : leaves the 0.1-ball around phi at n = 11; captured by the O8 orbit at n = 16
   eps = 1e-8  : leaves the 0.1-ball around phi at n = 24; captured by the O8 orbit at n = 29
   eps = 1e-12 : leaves the 0.1-ball around phi at n = 37; captured by the O8 orbit at n = 42
   eps = 1e-16 : leaves the 0.1-ball around phi at n = 50; captured by the O8 orbit at n = 55
   eps = 1e-20 : leaves the 0.1-ball around phi at n = 64; captured by the O8 orbit at n = 69
   eps = 1e-30 : leaves the 0.1-ball around phi at n = 97; captured by the O8 orbit at n = 102
   eps = 1e-40 : leaves the 0.1-ball around phi at n = 130; captured by the O8 orbit at n = 135
   fitted steps per decade of 1/eps (n_phi): 3.3122; predicted 1/log10(2) = 3.3219 (largest
       multiplier of phi in V5 is 2)

(b) O8 + non-zero-cell seed, 64-component map, mpmath 60 digits, 2000 steps: orbit residual
    r(U_n)
   d(U_n) = distance (60 digits) from U_n to the nearer of the two points x_O, F(x_O) of the
       period-2 orbit of O8;
   r(U_n) = orbit residual (double precision; it cannot resolve values below about 1e-16)
   abc (1,2,3), rel +1, eps = 1e-4: n=1: d=6.859e-5, r=6.67e-04; n=10: d=6.374e-5, r=9.00e-04;
       n=100: d=6.374e-5, r=9.00e-04; n=1000: d=6.374e-5, r=9.00e-04; n=2000: d=6.374e-5,
       r=9.00e-04
   abc (1,2,3), rel +1, eps = 1e-8: n=1: d=6.859e-9, r=6.67e-08; n=10: d=6.374e-9, r=9.00e-08;
       n=100: d=6.374e-9, r=9.00e-08; n=1000: d=6.374e-9, r=9.00e-08; n=2000: d=6.374e-9,
       r=9.00e-08
   abc (1,2,3), rel +1, eps = 1e-12: n=1: d=6.859e-13, r=6.67e-12; n=10: d=6.374e-13,
       r=9.00e-12; n=100: d=6.374e-13, r=9.00e-12; n=1000: d=6.374e-13, r=9.00e-12; n=2000:
       d=6.374e-13, r=9.00e-12
   abc (1,2,3), rel +1, eps = 1e-20: n=1: d=6.859e-21, r=0.00e+00; n=10: d=6.374e-21,
       r=0.00e+00; n=100: d=6.374e-21, r=0.00e+00; n=1000: d=6.374e-21, r=0.00e+00; n=2000:
       d=6.374e-21, r=0.00e+00
   abc (1,2,3), rel +1, eps = 1e-30: n=1: d=6.859e-31, r=0.00e+00; n=10: d=6.374e-31,
       r=0.00e+00; n=100: d=6.374e-31, r=0.00e+00; n=1000: d=6.374e-31, r=0.00e+00; n=2000:
       d=6.374e-31, r=0.00e+00
   000 (0,0,0), rel +1, eps = 1e-4: n=1: d=8.325e-5, r=2.67e-04; n=10: d=8.104e-5, r=3.00e-04;
       n=100: d=8.104e-5, r=3.00e-04; n=1000: d=8.104e-5, r=3.00e-04; n=2000: d=8.103e-5,
       r=3.00e-04
   000 (0,0,0), rel +1, eps = 1e-8: n=1: d=8.323e-9, r=2.67e-08; n=10: d=8.101e-9, r=3.00e-08;
       n=100: d=8.101e-9, r=3.00e-08; n=1000: d=8.101e-9, r=3.00e-08; n=2000: d=8.101e-9,
       r=3.00e-08
   000 (0,0,0), rel +1, eps = 1e-12: n=1: d=8.323e-13, r=2.67e-12; n=10: d=8.101e-13,
       r=3.00e-12; n=100: d=8.101e-13, r=3.00e-12; n=1000: d=8.101e-13, r=3.00e-12; n=2000:
       d=8.101e-13, r=3.00e-12
   000 (0,0,0), rel +1, eps = 1e-20: n=1: d=8.323e-21, r=0.00e+00; n=10: d=8.101e-21,
       r=0.00e+00; n=100: d=8.101e-21, r=0.00e+00; n=1000: d=8.101e-21, r=0.00e+00; n=2000:
       d=8.101e-21, r=0.00e+00
   000 (0,0,0), rel +1, eps = 1e-30: n=1: d=8.323e-31, r=0.00e+00; n=10: d=8.101e-31,
       r=0.00e+00; n=100: d=8.101e-31, r=0.00e+00; n=1000: d=8.101e-31, r=0.00e+00; n=2000:
       d=8.101e-31, r=0.00e+00

(d) su(3) crystal, direction R = 8 (multiplier 2), theta = 10^-k degrees, mpmath 40 digits
    (Lambda^3 components)
   theta = 1e-0  deg: lambda leaves -1/16 by 0.01 at n = 5; reaches -1/6 (su(2)) at n = 9
   theta = 1e-2  deg: lambda leaves -1/16 by 0.01 at n = 11; reaches -1/6 (su(2)) at n = 15
   theta = 1e-4  deg: lambda leaves -1/16 by 0.01 at n = 18; reaches -1/6 (su(2)) at n = 22
   theta = 1e-6  deg: lambda leaves -1/16 by 0.01 at n = 25; reaches -1/6 (su(2)) at n = 29
   theta = 1e-8  deg: lambda leaves -1/16 by 0.01 at n = 31; reaches -1/6 (su(2)) at n = 35
   theta = 1e-10 deg: lambda leaves -1/16 by 0.01 at n = 38; reaches -1/6 (su(2)) at n = 42
   theta = 1e-12 deg: lambda leaves -1/16 by 0.01 at n = 44; reaches -1/6 (su(2)) at n = 49
   fitted steps per decade of 1/theta (n_s): 3.2857; predicted 1/log10(2) = 3.3219 (multiplier
       of the d-symbol direction is 2)

(a) O8 + zero-cell seed at (0,1,0): first step n_d with orbit residual r > 0.5 (mpmath 60
    digits, full map)
   eps = 1e-2  : n_d = 6
   eps = 1e-4  : n_d = 14
   eps = 1e-8  : n_d = 33
   eps = 1e-12 : n_d = 51
   eps = 1e-16 : n_d = 69
   eps = 1e-20 : n_d = 87
   eps = 1e-30 : n_d = 132
   eps = 1e-40 : n_d = 178
   fitted n_d = a + b * log10(1/eps): b = 4.5299 steps per decade  ->  growth per step 10^(1/b)
       = 1.66249  (compare sqrt(25/9) = 5/3 = 1.66667)

elapsed 141 s
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.22
\texttt{hexagon\_\allowbreak{}exp9\_\allowbreak{}54d\_\allowbreak{}saddle\_\allowbreak{}depth\_\allowbreak{}v0.py} (Sections 11.2,
11.4)}{D.22 hexagon\_exp9\_54d\_saddle\_depth\_v0.py (Sections 11.2, 11.4)}}\label{d.22-hexagon_exp9_54d_saddle_depth_v0.py-sections-11.2-11.4}

\begingroup\footnotesize

\begin{verbatim}
Experiment 9: saddle structure and seed-valley depth of the 54-dim crystal U* (no random
    numbers)
   lambda(U*) = 0.006172839506173
(a) saddle index (pure map, tangent space of Lambda^3)
   120 largest multipliers: max 2.179655047, min of these 1.479870335; number > 1: 120
       (INCOMPLETE: the 120th is still above 1)
   120 smallest multipliers: min -2.625000000, max of these -1.604870335; number < -1: 120
       (INCOMPLETE: the 120th is still below -1)
   multipliers > 1 with multiplicities: 2.179655 (x24), 2.0625 (x8), 1.875 (x33), 1.842319
       (x33), 1.47987 (x22)
   multipliers < -1 with multiplicities: -2.625 (x1), -2.125 (x28), -2.100042 (x24), -1.680975
       (x21), -1.638086 (x19), -1.62183 (x18), -1.60487 (x9)

(b) seed-valley depth: steps n_d until the iterate leaves the 0.1-ball around +-U*
   kappa = 1.0: delta = 1e-2 : n_d = 7; endpoint lambda after 2000 more steps -0.166667
   kappa = 1.0: delta = 1e-4 : n_d = 13; endpoint lambda after 2000 more steps -0.166667
   kappa = 1.0: delta = 1e-6 : n_d = 18; endpoint lambda after 2000 more steps -0.166667
   kappa = 1.0: delta = 1e-8 : n_d = 23; endpoint lambda after 2000 more steps -0.166667
   kappa = 1.0: delta = 1e-10: n_d = 28; endpoint lambda after 2000 more steps -0.166667
   kappa = 1.0: delta = 1e-12: n_d = 32; endpoint lambda after 2000 more steps -0.166667
   kappa = 1.0: delta = 1e-14: n_d = 37; endpoint lambda after 2000 more steps -0.166667
   kappa = 1.0: fitted steps per decade of 1/delta: 2.4643; predicted from the largest
       |multiplier| rho = 2.625000: 1/log10(rho) = 2.3859
   kappa = 0.3: delta = 1e-2 : n_d = 19; endpoint lambda after 2000 more steps +0.071429
   kappa = 0.3: delta = 1e-4 : n_d = 35; endpoint lambda after 2000 more steps +0.071429
   kappa = 0.3: delta = 1e-6 : n_d = 50; endpoint lambda after 2000 more steps +0.071429
   kappa = 0.3: delta = 1e-8 : n_d = 66; endpoint lambda after 2000 more steps +0.071429
   kappa = 0.3: delta = 1e-10: n_d = 81; endpoint lambda after 2000 more steps +0.071429
   kappa = 0.3: delta = 1e-12: n_d = 96; endpoint lambda after 2000 more steps +0.071429
   kappa = 0.3: delta = 1e-14: n_d = 111; endpoint lambda after 2000 more steps +0.071429
   kappa = 0.3: fitted steps per decade of 1/delta: 7.6607; predicted from the largest
       |multiplier| rho = 1.353897: 1/log10(rho) = 7.5996
   elapsed 585 s
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.23
\texttt{hexagon\_\allowbreak{}exp10\_\allowbreak{}54d\_\allowbreak{}symmetry\_\allowbreak{}restricted\_\allowbreak{}v0.py} (Section
11.5)}{D.23 hexagon\_exp10\_54d\_symmetry\_restricted\_v0.py (Section 11.5)}}\label{d.23-hexagon_exp10_54d_symmetry_restricted_v0.py-section-11.5}

\begingroup\footnotesize

\begin{verbatim}
Experiment 10: 54-dim crystal U* restricted by required symmetry (no random numbers)
   lambda(U*) = 0.006172839506173
[su(5)-invariant, all candidates] dim S = 10; su(5)-invariance defect 2.1e-17; Tri leakage out
    of S 1.7e-15; |U* - P_S U*| = 1.4e-15
   tangent multipliers of F inside S: [np.float64(-2.625), np.float64(2.0625),
       np.float64(2.0625), np.float64(2.0625), np.float64(2.0625), np.float64(2.0625),
       np.float64(2.0625), np.float64(2.0625), np.float64(2.0625)]
   => multipliers on both sides of 1: no real kappa stabilises U* inside S
[su(5) x S3 (copy permutations, group average)] dim S = 3; su(5)-invariance defect 1.4e-17; Tri
    leakage out of S 3.3e-15; |U* - P_S U*| = 3.6e-15
   tangent multipliers of F inside S: [np.float64(-2.625), np.float64(2.0625)]
   => multipliers on both sides of 1: no real kappa stabilises U* inside S
[su(5), same-copy blocks only] dim S = 4; su(5)-invariance defect 2.1e-17; Tri leakage out of S
    1.1e-15; |U* - P_S U*| = 2.0e-15
   tangent multipliers of F inside S: [np.float64(-2.625), np.float64(2.0625),
       np.float64(2.0625)]
   => multipliers on both sides of 1: no real kappa stabilises U* inside S
[two-block plane (su(5) x copy rotations)] dim S = 2; su(5)-invariance defect 1.4e-17; Tri
    leakage out of S 4.5e-16; |U* - P_S U*| = 1.6e-15
   tangent multipliers of F inside S: [np.float64(-2.625)]
   => G_kappa (convention A) linearly stable inside S for 0 < kappa < 0.551724 (all multipliers
       < 1)
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.24
\texttt{hexagon\_\allowbreak{}exp10b\_\allowbreak{}copy\_\allowbreak{}group\_\allowbreak{}u3\_\allowbreak{}v0.py} (Section
11.5)}{D.24 hexagon\_exp10b\_copy\_group\_u3\_v0.py (Section 11.5)}}\label{d.24-hexagon_exp10b_copy_group_u3_v0.py-section-11.5}

\begingroup\footnotesize

\begin{verbatim}
Experiment 10b: su(5) invariance with all 24 generators; copy group U(3); the eight unstable
    directions (no random numbers)
(a) su(5) invariance of the 10 basis tensors, all 24 generators: max |X_a . T| = 4.4e-16
(b) copy group U(3), 9 generators: max |X . U*| = 0.0e+00; plane span(B_f, sum B_cc): max |X .
    T| = 0.0e+00; 10-dim subspace closed under U(3): leakage 2.5e-15
(c) eight directions (traceless Hermitian 3x3 in copy space = adjoint of U(3), i.e. su(3)): dim
    8, max |<v, U*>| = 9.7e-17
    tangent operator on them: eigenvalues [2.0625, 2.0625, 2.0625, 2.0625, 2.0625, 2.0625,
        2.0625, 2.0625]; max |L v - (33/16) v| = 2.3e-15
    in-plane direction: <v, L v> = -2.625000000 (expected -21/8 = -2.625)
(d) uniform mixing direction sum_{c<d} B_cd^0 (S3-invariant, inside the eight): |L v - (33/16)
    v| = 7.1e-16
(e) copy symmetries inside the 10-dim su(5)-invariant subspace:
    su(5) only                                           invariant dim 10; tangent multipliers
        [-2.625, 2.0625, 2.0625, 2.0625, 2.0625, 2.0625, 2.0625, 2.0625, 2.0625]; |mu|>1: 9
    su(5) x U(1) (overall phase of the copies)           invariant dim 10; tangent multipliers
        [-2.625, 2.0625, 2.0625, 2.0625, 2.0625, 2.0625, 2.0625, 2.0625, 2.0625]; |mu|>1: 9
    su(5) x U(3)                                         invariant dim  2; tangent multipliers
        [-2.625]; |mu|>1: 1
    su(5) x SU(3)                                        invariant dim  2; tangent multipliers
        [-2.625]; |mu|>1: 1
    su(5) x SO(3) (real rotations of the copies)         invariant dim  2; tangent multipliers
        [-2.625]; |mu|>1: 1
    su(5) x S3 (permutations)                            invariant dim  3; tangent multipliers
        [-2.625, 2.0625]; |mu|>1: 2
    su(5) x Z3 (cyclic permutations)                     invariant dim  4; tangent multipliers
        [-2.625, 2.0625, 2.0625]; |mu|>1: 3
    su(5) x Z2xZ2 (sign flips of two copies)             invariant dim  4; tangent multipliers
        [-2.625, 2.0625, 2.0625]; |mu|>1: 3
    su(5) x Z2^3 (sign flip of each copy)                invariant dim  4; tangent multipliers
        [-2.625, 2.0625, 2.0625]; |mu|>1: 3
    su(5) x A4 = (Z2xZ2) x| Z3 (order 12)                invariant dim  2; tangent multipliers
        [-2.625]; |mu|>1: 1
    su(5) x S4 = Z2^3 x| S3 / signed permutations (order 48) invariant dim  2; tangent
        multipliers [-2.625]; |mu|>1: 1
\end{verbatim}

\endgroup

\subsubsection{\texorpdfstring{D.25
\texttt{plot\_\allowbreak{}hexagon\_\allowbreak{}figures\_\allowbreak{}v0.py} (Sections 5.4, 6.4, 9; data
behind the figures, the list of all 1798 angles abbreviated here, see
the
file)}{D.25 plot\_hexagon\_figures\_v0.py (Sections 5.4, 6.4, 9; data behind the figures, the list of all 1798 angles abbreviated here, see the file)}}\label{d.25-plot_hexagon_figures_v0.py-sections-5.4-6.4-9-data-behind-the-figures-the-list-of-all-1798-angles-abbreviated-here-see-the-file}

\begingroup\footnotesize

\begin{verbatim}
plot_hexagon_figures_v0: data behind Figures 2, 3 and 5 (double precision)

Figure 3 (great circle, 0.1-degree grid): 1798 angles; endpoints {'e000': 816, 'captured': 982}
   captured for |theta| in [0.1, 49.1] deg; e000 for |theta| in [49.2, 89.9] deg
   angles with 1 step to capture: [33.6, 33.7, 33.8, 33.9, 34.0, 34.1, 34.2, 34.3, 34.4, 34.5,
       34.6, 34.7, 34.8, 34.9, 35.0, 35.1, 35.2, 35.3, 35.4, 35.5, 35.6, 35.7, 35.8, 35.9, 36.0,
        36.1, 36.2, 36.3, 36.4, 36.5, 36.6, 36.7, 36.8, 36.9, 37.0, 37.1, 37.2, 37.3, 37.4,
       37.5, 37.6, 37.7, 37.8, 37.9]
   max steps to capture 95 at |theta| = 45.1 deg; max steps to e000 13 at |theta| = 49.2 deg
   all angles: -89.9:e2 -89.8:e2 -89.7:e2 -89.6:e2 -89.5:e2 -89.4:e3 -89.3:e3 -89.2:e3 -89.1:e3
       -89.0:e3 -88.9:e3 -88.8:e3 -88.7:e3 -88.6:e3 -88.5:e3 -88.4:e3 -88.3:e3 -88.2:e3 -88.1:e3
        -88.0:e3 -87.9:e3 -87.8:e3 -87.7:e3 -87.6:e3 -87.5:e3 -87.4:e3 -87.3:e3 -87.2:e3
       -87.1:e3 -87.0:e3 -86.9:e3 -86.8:e3 -86.7:e3 -86.6:e3 -86.5:e3 -86.4:e3 -86.3:e3 -86.2:e3
        -86.1:e3 -86.0:e3 -85.9:e3 -85.8:e3 -85.7:e ... (abbreviated; full list in the file)

Figure 2(a) (r(U_n), 64-component map):
   imag (1,2,3), rel +1, $\varepsilon=10^{-3}$: n=1: 6.680e-03, n=10: 9.008e-03, n=100:
       9.007e-03, n=1000: 8.990e-03, n=10000: 8.834e-03, n=100000: 7.639e-03, n=320000:
       6.081e-03
   imag (1,2,3), rel +1, $\varepsilon=0.1$: n=1: 7.663e-01, n=10: 7.732e-01, n=100: 4.243e-01,
       n=1000: 1.980e-01, n=10000: 1.717e-01, n=100000: 2.000e+00, n=320000: 2.000e+00
   000, rel +1, $\varepsilon=0.1$: n=1: 4.886e-01, n=10: 1.857e-01, n=100: 6.842e-02, n=1000:
       2.317e-02, n=10000: 7.454e-03, n=100000: 2.367e-03, n=320000: 1.325e-03
   000, rel +1, $\varepsilon=0.18$: n=1: 1.569e+00, n=10: 2.000e+00, n=100: 2.000e+00, n=1000:
       2.000e+00, n=10000: 2.000e+00, n=100000: 2.000e+00, n=320000: 2.000e+00

Figure 5 (lambda(n) for the su(3) starts):
   R = 27, theta = 1 deg: lambda(0) = -0.062475, lambda(10) = -0.063503, lambda(40) = -0.166667;
        first n with |lambda + 1/6| < 1e-6: 17
   R = 27, theta = 10 deg: lambda(0) = -0.059978, lambda(10) = -0.166667, lambda(40) =
       -0.166667; first n with |lambda + 1/6| < 1e-6: 10
   R = 27, theta = 45 deg: lambda(0) = -0.034952, lambda(10) = -0.166667, lambda(40) =
       -0.166667; first n with |lambda + 1/6| < 1e-6: 4
   R = 8, theta = 1 deg: lambda(0) = -0.062538, lambda(10) = -0.166667, lambda(40) = -0.166667;
       first n with |lambda + 1/6| < 1e-6: 9
   R = 8, theta = 10 deg: lambda(0) = -0.066022, lambda(10) = -0.166667, lambda(40) = -0.166667;
        first n with |lambda + 1/6| < 1e-6: 5
   R = 8, theta = 45 deg: lambda(0) = -0.089495, lambda(10) = -0.166667, lambda(40) = -0.166667;
        first n with |lambda + 1/6| < 1e-6: 4
\end{verbatim}

\endgroup

\end{document}